\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{lmodern,mathpazo}
\usepackage[letterpaper,textwidth=6.37in,textheight=8.93in,headheight=15pt,headsep=17pt]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{RGB}{16,66,91}
\usepackage{mathrsfs}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The second term in the maximal degree of the symmetric group and the local structure of Young diagrams},pdfsubject={Revision 13C. Cubic expansion of maximal degrees, asymmetric cells and local boundary words},pdfkeywords={symmetric group, maximal degree, Young diagrams, rook strips, hook length formula},pdfdisplaydoctitle=true,bookmarksopen=true,bookmarksopenlevel=1}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\mathfrak d}
\newcommand{\ind}{\mathbf1}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cT}{\mathcal T}
\newcommand{\cJ}{\mathcal J}
\newcommand{\ep}{\varepsilon}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\e}{\mathrm e}
\newcommand{\floor}[1]{\lfloor #1\rfloor}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\eps}{\varepsilon}
\renewcommand{\arraystretch}{1.09}
\allowdisplaybreaks[1]
\title[Maximal degrees and local structure]{The second term in the maximal degree of the symmetric group\\ and the local structure of Young diagrams}

\author{Caihua Luo}
\address{School of Science and Engineering\\
  The Chinese University of Hong Kong, Shenzhen\\
  Guangdong 518172, China.}
\email{luocaihua@cuhk.edu.cn}

\author{Xu Song}
\address{School of Mathematical Sciences, Hebei Normal University, Shijiazhuang, Hebei 050024, China}
\email{songx@hebtu.edu.cn}

\author{Wei Xiong}
\address{School of Mathematics\\ Hunan University\\ Changsha, Hunan 410082\\ China.}
\email{weixiong@amss.ac.cn}

\date{Revision 13C, 30 December 2026}
\thanks{An earlier version of this article (Revision~9) was posted on ResearchGate on 22~December 2026
as part of the series now titled \href{https://www.researchgate.net/publication/419738067_Maximal_Degrees_of_Symmetric_Groups_and_the_Arithmetic_of_Hook_Lengths}{\emph{Maximal Degrees of Symmetric Groups and the Arithmetic of Hook Lengths}}
(collection DOI \href{https://doi.org/10.13140/RG.2.2.26402.06088}{\nolinkurl{10.13140/RG.2.2.26402.06088}}).
The main theorem of Revision~9 already established the expansion in Theorem~\ref{th:main}
through the term $(\log N)^4/(1536\pi^4)$.}
\newcommand{\ii}{\mathrm i}
\newcommand{\cE}{\mathcal E_{\mathbb T}}
\newcommand{\raw}{\Phi^{\rm raw}}
\newcommand{\wc}{W^\circ}
\newcommand{\gc}{G^\circ}

\newcommand{\Q}{\mathcal Q}
\newcommand{\LL}{\mathcal L}
\newcommand{\EE}{\mathcal E}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\wt}{\widetilde}
\newcommand{\avg}{\operatorname{Av}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\pa}[2]{\langle #1,#2\rangle_\partial}

\newcommand{\fr}{\Phi^{\rm raw}}
\begin{document}

\begin{abstract}
Let $d_N$ be the largest irreducible degree of the symmetric group $S_N$.
Aggarwal and Elboim proved that $N^{-1/2}\log(\sqrt{N!}/d_N)$
converges to a constant $\dd$. Writing $x=\log N$, we prove
\[
 \log d_N=\tfrac12\log(N!)-\dd\sqrt N+
 \frac{x^4}{1536\pi^4}-\frac{x^3\log x}{192\pi^4}+C_*x^3+o(x^3),
\]
where $C_*$ is explicit. We derive the expansion directly from the
hook product. A weighted sum of squared divisor counts produces the
fourth power of the logarithm. Integrality of interval counts removes
half the leading energy. The next term comes from the displacement of
a frequency cutoff that depends on the denominator of the local
rational slope. For the cubic coefficient we match a smoothed
comparison for maximizers with a rounded trial by approximating a
semicircle density.

Independently of the coefficient calculation, we prove matching order
bounds and a quantitative law for boundary words in individual
diagrams of near-maximal dimension. At fixed size we prove a stronger
form of the structural conjecture of Duzhin and Smirnov-Maltsev.
In every maximizer the cells outside the largest self-conjugate
subdiagram lie on one side of the diagonal, with at most one in each
row and each column. Balancing diagonal hooks in a diagram and its
rotated complement also bounds the asymmetry of near-maximizers.
\end{abstract}
\maketitle
\markboth{Maximal degrees and local structure}{Maximal degrees and local structure}

\section*{Guide to the results}
The proof of Theorem~\ref{th:main} proceeds in two stages.
Theorem~\ref{main} accounts for the $x^4$ and $x^3\log x$ terms.
It also controls the excess in a comparison of interval means.
This control allows us to evaluate the term of order $x^3$ by
using the same smoothing profile in the comparison and the trial.

\medskip
\noindent\emph{Shape of the diagrams.}
Theorem~\ref{th:interlace} gives interlacing of the Frobenius
coordinates at fixed size. Theorems~\ref{th:order} and~\ref{th:local}
give the order of the saving and the local boundary statistics.
Their proofs are complete by Section~\ref{sec:words} and can be read
independently of the subsequent frequency analysis.

\medskip
\noindent\emph{Notation for the comparison.}
The following symbols recur in the two stages of the proof.
\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}llr@{}}
\hline
Symbols & Meaning & Section\\
\hline
$D_j,\ A_{i,r}$ & Prefix error and reference count on $[i,i+r)$ & \ref{sec:hooks}\\
$S,\ U$ & Integer slack and coefficient of the linear term & \ref{sec:reduction}\\
$R,\ l,\ Q$ & Length block, averaging scale and band denominator & \ref{sec:discrepancy}\\
$\mathcal Q,\ \mathcal L$ & Squared seminorm and low-frequency cost & \ref{sec:reduction}, \ref{sec:soft}\\
$X,\ z=a/q$ & Frequency block and reduced slope & \ref{sec:packets}\\
$\lambda_z,\ \ell,\ b_z$ & $1/|\rho'(x_z)|$, packet width and smoothing width & \ref{mov:freq}\\
$G,\ P,\ W$ & First test, trial prefix and correction to the jumps & \ref{mov:start}--\ref{mov:del}\\
$\Gamma$ & Excess retained in the first comparison & \ref{mov:excess}\\
$\zeta_A,\ G^a,\ P^a$ & Smoothing density, second test and trial prefix & \ref{sec:cubic}\\
$W^a,\ W^b$ & Primary and secondary corrections & \ref{sec:cubic}, \ref{mov:fourth}\\
$\mathsf p,\ \Lambda$ & Slope scale and scale of $1/|\rho^\prime|$ & \ref{mov:fourth}\\
\hline
\end{tabular}
\end{center}

{\linespread{1.15}\selectfont\tableofcontents}

\section{Introduction and results}\label{sec:intro}
How many standard Young tableaux of size $N$ can have the same shape? What restrictions does maximality impose on that shape? The largest possible number $d_N$ is also the largest degree of an irreducible complex representation of $S_N$. If $f^\lambda$ denotes the degree indexed by $\lambda\vdash N$, put
\[
 d_N=\max_{\lambda\vdash N}f^\lambda,\qquad
 L_N=\log\frac{\sqrt{N!}}{d_N},\qquad
 s=\sqrt N,\qquad H=\log(2+N).
\]
The largest atom of Plancherel measure has mass $\exp(-2L_N)$. We study the logarithmic corrections to $L_N$ and the boundary of a diagram whose degree is close to $d_N$.

Vershik and Kerov \cite{VK} proved that $L_N$ has order $\sqrt N$. Aggarwal and Elboim \cite[Theorem~1]{AE} proved that $L_N/\sqrt N$ converges to a positive constant $\dd$ with error $O(1/\log N)$. Following \cite[(1.2)]{AE}, they suggest a rate closer to $N^{-1/2}$. The correction we obtain has that power of $N$ times a fourth power of the logarithm. More precisely, the normalized cost approaches its limit from below, and the difference
\[
                          R_N=\dd s-L_N
\]
diverges. We call $R_N$ the saving over the leading cost.

Write $p$ for the occupation density of the Logan--Shepp and Vershik--Kerov curve \cite{LS,VKshape}. The functions entering our formula are
\[
 p(u)=\begin{cases}
 1&u\le-2,\\
 \pi^{-1}\arccos(u/2)&-2<u<2,\\
 0&u\ge 2,
 \end{cases}\qquad
 V(y)=\{y\}(1-\{y\}),\qquad
 w_r=\log\frac{r^2}{r^2-1}\quad(r\ge2).
\]
Here $\{y\}$ is the fractional part. Our formula for the constant is
\begin{equation}\label{eq:constant}
 \dd=\frac12\int_{-2}^2\left(\log(\pi)\,V(p(u))+
                  \sum_{r\ge2}w_r V(rp(u))\right)du .
\end{equation}
The series converges uniformly since $V\le1/4$ and $\sum_{r\ge2}w_r=\log2$.
Paper~I \cite[Theorems~1.1 and~1.2]{BW} evaluates $\dd$ by minimizing the local energy at each slope.
We derive $\dd$ and all three logarithmic terms directly from the hook product.
Section~\ref{sec:checks} gives a rapidly converging series for $\dd$ and proves the bounds
\[
  0.7003423461344486<\dd<0.7003423461344488 .
\]

\subsection{The expansion through cubic order}
Let $\gamma$ denote Euler's constant and $\zeta_{\rm R}$ the Riemann
zeta function. Define
\begin{equation}\label{eq:universal}
\begin{aligned}
 B_{\varphi}&=\frac{\gamma-\zeta_{\rm R}'(2)/\zeta_{\rm R}(2)}
                   {\zeta_{\rm R}(2)}-1=-0.30260021898\ldots,\\
 C_*&=\frac{B_{\varphi}}{384\pi^2}
      +\frac{\gamma+\tfrac12\log(2\pi)+11/12}{96\pi^4}
      =0.00017817732387364\ldots
\end{aligned}
\end{equation}
\begin{theorem}[Expansion of the maximal degree]\label{th:main}
With $\dd$ as in \eqref{eq:constant} and $x=\log N$, as $N\to\infty$,
\begin{equation}\label{eq:main}
  R_N=\frac{x^4}{1536\pi^4}-\frac{x^3\log x}{192\pi^4}
                        +C_*x^3+o(x^3).
\end{equation}
In particular $\log d_N=\tfrac12\log(N!)-\dd\sqrt N+R_N$ and
$R_N/(\log N)^4\to 1/(1536\pi^4)$.
\end{theorem}
The following order bound isolates the part of the analysis required for the local results.
\begin{theorem}[Order of the saving]\label{th:order}
There are absolute constants $0<c<C$ such that, for all sufficiently large $N$,
\[
                    cH^4\le R_N\le CH^4 .
\]
\end{theorem}
For the largest Plancherel atom the logarithmic correction is twice the saving. Theorem~\ref{th:main} gives
\[
 \log\max_{\lambda\vdash N}\frac{(f^\lambda)^2}{N!}
 =-2\dd\sqrt N+\frac{x^4}{768\pi^4}
      -\frac{x^3\log x}{96\pi^4}+2C_*x^3+o(x^3).
\]
Theorem~\ref{th:order} already excludes a bounded error in $L_N-\dd\sqrt N$.
\pagebreak[3]
\subsection{Boundary statistics of near-maximizers}
Encode the boundary by $\eta_i=\ind_{\{i=\lambda_j-j\text{ for some }j\ge1\}}$ and put
$b_\lambda=\log(d_N/f^\lambda)$. The reference count on $[i,i+r)$ is $A_{i,r}=\int_i^{i+r}p(x/s)\,dx$. Write $k_{i,r}$ for the observed number. A single bound controls all the intervals of an individual diagram.

\begin{theorem}[Boundary counts and words]\label{th:local}
For every $\lambda\vdash N$,
\begin{equation}\label{eq:headline}
 \sup_{i\in\Z,\,r\in\Z_{\ge1}}|k_{i,r}-A_{i,r}|\ll H^2+\sqrt{H b_\lambda}.
\end{equation}
Fix $C_{\rm loc}>0$ and suppose in addition that $b_\lambda\le C_{\rm loc} H^4$.
Let $I$ be a set of $L\ge1$ consecutive integers. Choose a start uniformly
from $I$ and read $k\ge1$ consecutive boundary symbols. Denote their law by $\mu_{\lambda,I,k}$. For $q\in[0,1]$ let $\nu_{q,k}$ be the law of
\[
 \big(\floor{(r+1)q+\theta}-\floor{rq+\theta}\big)_{0\le r<k},
 \qquad \theta\ \text{uniform on }[0,1).
\]
With $\omega=\sup_{i\in I,\,i\le x\le i+k}|p(x/s)-q|$, we have
\begin{equation}\label{eq:headlineword}
 \|\mu_{\lambda,I,k}-\nu_{q,k}\|_{\TV}
      \ll_{C_{\rm loc}} k^2\omega+\frac{k^3 H^4}{L}.
\end{equation}
Here total variation distance is half the $\ell^1$ distance on words.
\end{theorem}

The estimate \eqref{eq:headlineword} concerns spatial frequencies in a
single diagram. Section~\ref{sec:words} derives the rotation law
directly from interval counts. For $b_\lambda=O(H^4)$ we can prescribe
the window even when $L=o(s)$.
For example, in a window centered at the origin with $H^4=o(L)$ and $L=o(s)$, the two alternating words of any fixed positive length each have limiting frequency $1/2$. Indeed $p(0)=1/2$, and every increment sequence in the model then alternates. For a diagram sampled from Plancherel measure, Bufetov \cite{Buf}
proved convergence in probability of the normalized logarithmic cost
$N^{-1/2}\log(\sqrt{N!}/f^\lambda)$. In that setting the local correlations
at a fixed bulk location are described by the discrete sine kernel \cite{BOO}.

Theorem~\ref{th:compare} compares the maxima at nearby sizes. For example, the change in $\log(d_m/\sqrt{m!})$ is $O_A(H)$ when $|m-N|\le A\sqrt N$. Corollary~\ref{cor:trialedit} allows the same logarithmic cost when a rounded trial diagram with bounded prefix error has to be brought to size $N$.

\subsection*{Asymmetric cells at fixed size}
Write $\lambda^{\mathsf t}$ for the transpose. The largest self-conjugate subdiagram is $\lambda\cap\lambda^{\mathsf t}$. McKay \cite{McK} tabulated the maxima and their shapes through $N=75$.
Vershik and Pavlov \cite{VP} computed the maxima by exhaustive enumeration
through $N=130$. Craven's \texttt{symmetric} package lists the three
largest distinct degrees and the partitions attaining them through
$N=150$ \cite[\S4]{Cr}. Craven asks whether a bounded number of
cell deletions always suffices to make a maximizer self-conjugate.
Theorem~\ref{th:interlace} proves a stronger form of the
structural conjecture of Duzhin and Smirnov-Maltsev \cite[\S3, pp.~42--43]{DS}. In every maximizer the remaining cells lie on one side of the diagonal and form a rook strip, so no two share a row or a column. After a possible transposition the Frobenius arm and leg lengths satisfy
\[
      a_i-b_i\in\{0,1\},\qquad
      a_1\ge b_1\ge a_2\ge b_2\ge\cdots\ge a_r\ge b_r .
\]
Balancing the diagonal hooks gives the row bound. Applying a weighted form of the same argument to the rotated complement in a square gives the column bound. Neither step uses an asymptotic estimate. For arbitrary $\lambda$, put $h=\max(\lambda_1,\lambda_1^{\mathsf t})$. Corollary~\ref{cor:row-deficit} bounds the number of indices $j$ with $|\lambda_j-\lambda_j^{\mathsf t}|\ge2$ by $2h b_\lambda$. Lemma~\ref{lem:content} and \eqref{eq:balance-content} give complementary bounds on the total content.

\subsection{Why a fourth power of the logarithm appears}
The hook product yields a sum of squares of integer interval counts with weights $w_r$. At fixed mean $y$, the least possible variance of an integer is $V(y)$. A single phase realizes this minimum on all intervals of the equilibrium profile at once. The expected cost is $\dd s+O(H)$. The diverging saving arises because the means themselves can be changed before rounding.

Away from the integers, $V'(y)=1-2\{y\}$. An interval of length $r$ in a region of nearly constant density $u$ therefore contributes a sawtooth at $ru$. The harmonic of frequency $n$ receives a contribution from every divisor $r$ of $n$. The square of the divisor count, summed with weight $1/n$, grows as the fourth power of a logarithm. Two effects determine the coefficient for a curved profile.

First, averaging the starting site imposes the frequency cutoff $r|n|\le s$ to leading order. Second, at a jump of the sawtooth the integer count cannot move freely in both directions. An inequality for the interval cost allows us to smooth a family of these jumps. This removes the contribution of small denominators to the possible saving. For $|n|\asymp X$ the surviving reduced denominators lie, up to boundary margins, in
\[
                    \max(1,X^2/s)\le q\le\sqrt X .
\]
The weight at a reduced fraction is then $\log(X/q^2)/q$. On writing $X=s^a$ and $q=s^b$, summing over its possible numerators and squaring the weight leads to the integral of $(a-2b)^2$ on the first two regions in Figure~\ref{fig:window}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=12.3cm,y=11.7cm,font=\small]
 \definecolor{water}{RGB}{20,77,108}
 \definecolor{cedar}{RGB}{145,68,9}
 \definecolor{ash}{RGB}{78,85,89}
 \fill[water!14] (0,0)--(.5,0)--(.5,.25)--cycle;
 \fill[cedar!20] (.5,0)--(.666667,.333333)--(.5,.25)--cycle;
 \fill[ash!11] (.5,0)--(1,0)--(.666667,.333333)--cycle;
 \draw[gray!65,dotted] (0,.333333)--(.666667,.333333)--(.666667,0);
 \draw[water,thick] (0,0)--(.666667,.333333);
 \draw[ash,thick] (.666667,.333333)--(1,0);
 \draw[cedar,thick] (.5,0)--(.666667,.333333);
 \draw[black!65,dashed] (.5,0)--(.5,.25);
 \draw[->] (0,0)--(1.06,0) node[right] {$a$};
 \draw[->] (0,0)--(0,.39) node[above] {$b$};
 \node[below left] at (0,0) {$0$};
 \foreach \a/\b in {.5/{1/2},.666667/{2/3},1/{1}}
    \draw (\a,0)--(\a,-.008) node[below] {$\b$};
 \draw (0,.333333)--(-.008,.333333) node[left] {$1/3$};
 \node[above,water] at (.305,.173) {$b=a/2$};
 \node[above,ash] at (.881,.205) {$b=1-a$};
 \node[water] at (.332,.069) {$1/384$};
 \node[cedar,font=\scriptsize] at (.549,.201) {$1/1152$};
 \node[ash] at (.773,.073) {$1/288$};
 \draw[cedar,thin] (.575,.150)--(.69,.150) node[anchor=west,font=\scriptsize] {$b=2a-1$};
\end{tikzpicture}
\caption{The three contributions in logarithmic coordinates. The two regions to the left of $b=2a-1$ together have weight $1/288$ under $(a-2b)^2$. The region to its right has weight $1/288$ under $(1-a-b)^2$ and is removed by smoothing. The dashed line marks $X=s^{1/2}$.}\label{fig:window}
\end{figure}

The limiting region is the triangle $0\le b\le1/3$, $2b\le a\le(1+b)/2$. Its weighted area is
\begin{equation}\label{eq:volume}
 \int_0^{1/3}\int_{2b}^{(1+b)/2}(a-2b)^2\,da\,db
       =\frac1{24}\int_0^{1/3}(1-3b)^3\,db=\frac1{288}.
\end{equation}
The part $a\le1/2$ contributes $1/384$ and the remaining part
contributes $1/1152$. Thus the frequencies $X>s^{1/2}$ supply one
quarter of the leading energy. Appendix~\ref{sec:energycheck}
checks the result by counting pairs of divisors and estimating
the energy removed by smoothing.

The following factors convert the surviving weight to the coefficient in Theorem~\ref{th:main}. The density of reduced fractions and the Fourier coefficients give $6/\pi^4$, the hook expansion contributes $1/2$, and changing from $\log s$ to $\log N$ gives $1/16$. Thus
\[
                    \frac{1}{288}\cdot\frac6{\pi^4}\cdot\frac12\cdot\frac1{16}
                            =\frac1{1536\pi^4}.
\]

\subsection*{The two terms of cubic scale}
Near a reduced slope $z=a/q$ put $\lambda_z=2\pi s\sin(\pi z)$.
A perturbation of height $H/q$ and spatial width $\ell$ has second
derivative of order $H/(q\ell^2)$. The equilibrium density there has
derivative $-1/\lambda_z$. Comparing the two puts the transition at
$\ell^2\asymp H\lambda_z/q$. As $\ell=\lambda_z/X$, the lower
denominator cutoff now involves $HX^2/\lambda_z$. This shift replaces
$\log s$ by $\log s-\log H$ in the leading fourth power. Its expansion
accounts for the negative $x^3\log x$ term in \eqref{eq:main}.

At order $x^3$, constant factors in the width matter.
Proposition~\ref{prop:fixedenergy} shows how a fixed choice of frequency
margins produces a cubic coefficient depending on the partition of
unity. To compute $C_*$ we instead keep the contribution of the
transition to both bounds. The arithmetic part includes the constant
$B_{\varphi}$ from summing over reduced fractions with $q\ge2$.
A one-dimensional minimization gives the remaining profile contribution.

\subsection*{Organization of the proof}
Sections~\ref{sec:hooks} and \ref{sec:stability} turn the hook product into an interval energy and prove the size and stability estimates. The fixed-size argument in Sections~\ref{sec:rook} and \ref{sec:transfer-rook} can be read independently. Section~\ref{sec:elementary} constructs an elementary gain of order $H^4$. Sections~\ref{sec:reduction}--\ref{sec:discrepancy} prove the matching bound using discrepancy estimates. Section~\ref{sec:words} deduces Theorems~\ref{th:order} and \ref{th:local}. These arguments are independent of the exact coefficient.

Sections~\ref{sec:fluxapprox}--\ref{sec:packets} reduce the
frequency sum to rational slopes. Sections~\ref{mov:start}--\ref{mov:comparison}
prove the first comparison with moving cutoffs and recover the estimates
for fixed margins. Sections~\ref{sec:cubic}--\ref{mov:match} compare
the two sides at cubic precision. Section~\ref{mov:arith} evaluates the two bounds and
proves Theorem~\ref{th:main}. Section~\ref{sec:checks} evaluates $\dd$
and discusses the remaining error and local rigidity.

\subsection*{Precision of the comparison}
Fix a family of smooth probability densities as in
Section~\ref{sec:cubic}, with a common support bound and a strict
curvature margin in \eqref{c:curv}. The trial changes the reference
interval means. Rounding them to integer counts costs the \emph{slack}
in Section~\ref{sec:reduction}. To bound the saving from above, we
modify this cost near rational slopes and estimate the part of the linear
term left over after the modification. The errors below are in the
logarithm of the degree, before division by $x^3$.
\smallskip
\begin{center}
\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}lll@{}}
\hline
Quantity estimated & Error bound & Reference\\
\hline
Linear pairing on the trial & $O(H^2)$ & \eqref{c:rawpair}\\
Expected slack after rounding & $O(H^2(1+\log H))$ & \eqref{c:round}\\
Residual pairing with the prefix difference & $O(H^{5/2})$ & Proposition~\ref{c:low}\\
Upper comparison with modified slack & $O(H^2(1+\log H)^2)$ & \eqref{c:dual}\\
\hline
\end{tabular}
\end{center}
\smallskip\noindent Proposition~\ref{audit:fixed} gives the resulting bounds for each
fixed Lipschitz family. For smooth approximations to the semicircle
density, Corollary~\ref{cor:normalized} separates the dependence
on the smoothing parameter from the error at finite $N$.
The parameter tends to zero after the limit in $N$.

All logarithms are natural. We write $e(t)=\exp(2\pi\mathrm i t)$. The positive constants $c,C$ may change from line to line. Dyadic scales run over powers of two. We may assume $s\ge4$ in asymptotic estimates.

\section{From hooks to interval counts}\label{sec:hooks}
We express the hook product in terms of interval counts. We retain
the linear term because its interaction with the integer counts
determines the saving.

Let $\rho(x)=p(x/s)$ and $\eta_i=\ind_{\{i=\lambda_j-j\text{ for some }j\ge1\}}$. This binary sequence differs from $\eta_i^0=\ind_{\{i<0\}}$ in finitely many places and $\sum_i(\eta_i-\eta_i^0)=0$. Conversely such a sequence gives a partition by listing the occupied sites in decreasing order and adding $j$ to the $j$th site. Its size is $\sum_i i(\eta_i-\eta_i^0)$. Define
\[
 A_r(x)=\int_x^{x+r}\rho(v)\,dv,\quad A_{i,r}=A_r(i),\quad
 k_{i,r}=\sum_{j=i}^{i+r-1}\eta_j,\quad p_i=A_{i,1}.
\]
With $f_i=\eta_i-p_i$, let $D_j=\sum_{i<j}f_i$ and $M=\sup_j|D_j|$. Symmetry gives $\sum_i f_i=0$, so $D$ is finitely supported. We have
\[
 D_{i+r}-D_i=k_{i,r}-A_{i,r},\qquad
 Y_r=\sum_i\big((D_{i+r}-D_i)^2-V(A_{i,r})\big).
\]
Set $E_s(\eta)=-\log(e^{-s^2/2}s^m f^\lambda/m!)$ for a diagram of size $m$. At $m=N$, Stirling's formula gives
\begin{equation}\label{eq:stirling}
 E_s(\eta)=\log\frac{\sqrt{N!}}{f^\lambda}
                   +\tfrac14\log(2\pi N)+O(N^{-1}).
\end{equation}
\begin{proposition}[Hook expansion]\label{prop:hook}
Let $K(0)=\log 2$ and $K(d)=-\log|d|$ for $d\in\Z\setminus\{0\}$. On finitely supported sequences $f$ of sum zero, with primitive $D$, set
\[
 Q(f)=\frac12\sum_{i,j}K(i-j)f_i f_j
     =\frac12\sum_{r\ge2}w_r\sum_i(D_{i+r}-D_i)^2 .
\]
There are a constant $C_s$ and coefficients $B_i,b_i$ depending only on $s$ such that, for every diagram,
\begin{equation}\label{eq:exact}
 E_s(\eta)=C_s+\sum_i(B_i+b_i)f_i+Q(f),\qquad
 \|b\|_\infty+\sum_i|b_{i+1}-b_i|\ll1 .
\end{equation}
Here $B_i=0$ on cells $[i,i+1]\subset[-2s,2s]$. On cells wholly outside this interval $B_i$ has the sign of $i$, and on the remaining edge cells $B_i=O(1)$. In particular, if the changes from $\eta^0$ are supported on $|i|\le 4N$, then
\begin{equation}\label{eq:expansion}
 E_s(\eta)=s\dd+\sum_i B_i f_i+\frac12\sum_{r\ge2}w_rY_r+O(H+M),
 \qquad \sum_i B_i f_i\ge-C.
\end{equation}
If $\eta_i=\eta_i^0$ on all cells wholly outside $[-2s,2s]$, the potential term is $O(1)$.
\end{proposition}
\begin{proof}
\emph{The lattice form.}
Write $L_r=\log(\max(1,r)/s)$ for $r\ge0$ and introduce
\[
 \mathcal E(a)=s^2/2+\sum_{i>j}L_{i-j}a_i(1-a_j)
                    +\tfrac12 L_0\sum_i a_i(1-a_i).
\]
For binary $\eta$ this is $E_s$ by the hook-length formula \cite{Sa}. Indeed the holes are $j-1-\lambda'_j$ for $j\ge1$. Subtracting one of them from the particle $\lambda_i-i$ gives the hook length in cell $(i,j)$ precisely when the difference is positive. The two lists are complementary, as is also seen by following the boundary of the diagram.
Expanding at the sequence $(p_i)$, the quadratic term is
\begin{equation}\label{eq:sbp}
 -\tfrac12\sum_{i,j} L_{|i-j|} f_i f_j
 =\tfrac12\sum_{r\ge1}w_r\sum_i(D_{i+r}-D_i)^2,\qquad w_1=-\log 2.
\end{equation}
In fact $2L_r-L_{r-1}-L_{r+1}=w_r$ for $r\ge1$, and $\sum_{r\ge1}w_r=0$. Substitution of $f_i=D_{i+1}-D_i$ gives the identity.
Since $\sum_i f_i=0$, adding $(\log 2)\sum_i f_i^2/2$ to both sides of \eqref{eq:sbp} gives the two expressions for $Q(f)$. For binary occupations,
\begin{equation}\label{eq:binary}
                f_i^2=V(p_i)+(1-2p_i)f_i .
\end{equation}
We will use this identity to put the length-one term into the affine part of the expansion.

\emph{The continuum normalization.}
For a function equal to the vacuum outside a compact interval set
\[
 \mathcal C(a)=s^2/2+\int_{x>y}\log((x-y)/s)\,a(x)(1-a(y))\,dx\,dy .
\]
Take $T=2s\cos\theta$, with $\theta$ uniform on $[0,\pi]$, so that $\rho(x)=\Pr(T>x)$. Its first variation has coefficient
\[
 B(x)=\E[(x-T)(\log(|x-T|/s)-1)],\qquad B_i=\int_i^{i+1}B(x)\,dx.
\]
This follows by integrating the logarithm separately on each side of $x$. Its derivative almost everywhere is $\E\log(|x-T|/s)$, zero for $|x|<2s$ and nonnegative outside. Indeed, on the unit circle factor $z^2-(x/s)z+1$ and use the circle mean $\log\max(1,|a|)$ of $\log|z-a|$. The derivative assertion also follows in the locally absolutely continuous sense by Fubini. Oddness gives $B=0$ in the bulk. On cells meeting an edge, $|B|\le C$ by the same derivative formula. Elsewhere $B_i f_i\ge0$.

To evaluate $\mathcal C(\rho)$ put $W(v)=v^2\log(|v|/s)/2-3v^2/4$, with $W(0)=0$. Integrating twice and using independent copies $T,T'$ gives $\mathcal C(\rho)=s^2/2+\E W(T-T')/2$. The function $\E W(x-T)$ has derivative $B(x)$ and is constant on the bulk. Its value at zero is $-s^2$, since $\E T^2=2s^2$ and $\E T^2\log(|T|/s)=s^2$. For the last identity use $2\cos^2\theta=1+\cos(2\theta)$, the zero mean of $\log(2|\cos\theta|)$ and integration by parts on the two half intervals. Thus $\mathcal C(\rho)=0$.
Let $\bar p(x)=p_{\floor{x}}$ and $a=\bar p-\rho$. On $I_j=[j,j+1)$ we have $\int_{I_j}a=0$. Also $|a|\le1$ and $\sum_j q_j\le1$ for $q_j=\int_{I_j}|a|$, by monotonicity of $\rho$. The linear error $\int Ba$ is $O(1)$, and the quadratic error is $O(H)$ by the support bound and local integrability of the logarithm. Hence $\mathcal C(\bar p)=O(H)$.

For the change of the first variation write
\[
 \epsilon_i=\sum_j\epsilon_{ij},\qquad
 \epsilon_{ij}=-\int_{I_j}a(y)\int_{I_i}\log|x-y|\,dx\,dy .
\]
The omitted constant $\log s$ cancels on each source cell. We claim
\[
 |\epsilon_{ij}|\ll\frac{q_j}{1+|i-j|},\qquad
 |\epsilon_{i+1,j}-\epsilon_{ij}|\ll\frac{q_j}{(1+|i-j|)^2}.
\]
At distance at most three integrate the absolute logarithm first in $x$. Farther away subtract the kernel at $y=j+1/2$. The first bound then follows from the derivative in $y$ and the second from the mixed derivative in $x,y$, translating $I_i$ by one. Summing gives $\|\epsilon\|_\infty+\sum_i|\epsilon_{i+1}-\epsilon_i|\ll1$.

\emph{Cell corrections.}
Let
\[
 t_r=L_r-\int_0^1\int_0^1\log(|r+u-v|/s)\,du\,dv .
\]
We have $t_0=3/2$, $t_r=O(r^{-2})$ for $r\ge1$ by Taylor expansion for $r\ge2$, and
\[
 \tfrac12t_0+\sum_{r\ge1}t_r=\tfrac12\log(2\pi).
\]
Indeed the partial sum through $n$ is $\log(n!)-\int_0^1\int_0^{n+u}\log x\,dx\,du$, and the result follows by Stirling's formula. Consequently
\[
 \mathcal E(p)-\mathcal C(\bar p)
 =\tfrac12 t_0\sum_i V(p_i)+\sum_{r\ge1}t_r\sum_j p_{j+r}(1-p_j)
 =\tfrac12\log(2\pi)\sum_i V(p_i)+O(H).
\]
The inner sum differs from $\sum_i V(p_i)$ by $O(\min(r,s))$, by monotonicity and telescoping. Differentiating the cell correction and using \eqref{eq:binary} gives \eqref{eq:exact} with
\begin{align*}
 C_s&=\mathcal E(p)-\tfrac12\log 2\sum_i V(p_i)
     =\tfrac12\log\pi\sum_i V(p_i)+O(H),\\
 b_i&=\epsilon_i+t_0(1/2-p_i)+\sum_{r\ge1}t_r(1-p_{i-r}-p_{i+r})
                       -\tfrac12\log 2\,(1-2p_i).
\end{align*}
The claimed bound for $b$ follows from $\sum_r |t_r|<\infty$ and the monotonicity of $p_i$. Thus $\sum_i b_i f_i=O(M)$ by summation by parts.

\emph{The variance sum.}
For $1\le r\le s$ we claim
\begin{equation}\label{eq:push}
 \sum_i V(A_{i,r})=s\int_{-2}^2 V(rp(u))\,du+O(r).
\end{equation}
The error in replacing the sum by an integral is $O(r)$ by total variation. Over $[-2s,2s-r]$, the function $v=A_r(x)/r$ is decreasing and
\[
 |v'(x)|=\frac1r\int_x^{x+r}\frac{dy}{2\pi s\sin(\pi\rho(y))}
                   \ge\frac{1}{2\pi s\sin(\pi v)}
\]
by convexity of the cosecant on $(0,\pi)$. Its pushforward of length is therefore dominated by $2\pi s\sin(\pi v)\,dv$, with missing mass exactly $r$. The two edge strips have combined length $2r$, proving \eqref{eq:push}. For $r>s$ only $O(s)$ starts can give a nonintegral mean since an interval containing the entire profile has integral equal to that of the vacuum at integer endpoints. The weighted error is $O(1)$ on this tail. Combining \eqref{eq:sbp}--\eqref{eq:push}, the length-one coefficient is $(\log(2\pi)-\log 2)/2$ and the other coefficients are $w_r/2$. This gives \eqref{eq:expansion}.
\end{proof}

\subsection{Rounding the equilibrium profile}
The primitive
\[
             F(x)=\int_{-\infty}^x(\rho(v)-\ind_{\{v<0\}})\,dv
\]
vanishes outside $[-2s,2s]$. For a uniform $\theta\in[0,1)$ set
$Z_j=\floor{F(j)+\theta}$ and $\eta_i=\eta_i^0+Z_{i+1}-Z_i$.
The increments of $F$ are in $[-1,0]$ on negative cells and $[0,1]$ on nonnegative cells. Thus the occupations are binary, and they give a diagram since $Z$ vanishes on both tails. Here $D_j=Z_j-F(j)$, so $M\le1$ and $\E D_j=0$. For each interval, $k_{i,r}$ is one of the nearest integers bracketing $A_{i,r}$ with expectation $A_{i,r}$. Its variance is exactly $V(A_{i,r})$. In particular $\E Y_r=0$ for every $r$, and \eqref{eq:expansion} gives
\begin{equation}\label{eq:rounded}
                       \E E_s(\eta)=s\dd+O(H).
\end{equation}
The expectation passes through the series since only $O(s)$ starts per length can have nonzero prefix difference or nonintegral mean. We use a single phase for every site. This choice realizes the minimum variance for each integer interval count simultaneously.

\section{Stability, comparison of sizes and asymmetric cells}\label{sec:stability}

Allowing the number of boxes to vary makes a particle--hole exchange available at every pair of sites. We use such exchanges to control the potential of a maximizing diagram and then change its size at small cost. To compare two nearly maximizing diagrams, we round the midpoint of their cumulative occupation counts.

Put $d_0=1$, $F_m^*=d_m/\sqrt{m!}$ and
\[
 a_N(m)=e^{-N/2}\frac{N^{m/2}}{\sqrt{m!}}F_m^*,
 \qquad \mathcal G(s)=\max_{m\ge0}a_N(m)=\max_\eta e^{-E_s(\eta)},
 \qquad s=\sqrt N .
\]
The maxima exist. In fact $\sum_{\lambda\vdash m}(f^\lambda)^2=m!$ gives $F_m^*\le1$, so $a_N(m)$ tends to zero as $m\to\infty$ for each fixed $N$. Write
\[
             \ell_s(\eta)=E_s(\eta)+\log\mathcal G(s)\ge0 .
\]

\begin{theorem}[Comparison of sizes]\label{th:compare}
For every fixed $A>0$, uniformly over integers $m\ge0$ with $|m-N|\le AsH$,
\begin{equation}\label{eq:comparison}
  0\le\log\mathcal G(s)-\log a_N(m)\ll_A H^2,
  \qquad \big|\log F_m^*-\log F_N^*\big|\ll_A H^2 .
\end{equation}
On the shorter interval one has
\begin{equation}\label{eq:shortcomparison}
 \big|\log F_m^*-\log F_N^*\big|\ll_A H
                 \qquad (|m-N|\le As).
\end{equation}
In particular, for a trial diagram $\eta$ of \emph{any} size,
\begin{equation}\label{eq:bridge}
                  R_N\ge s\dd-E_s(\eta)-O(H^2).
\end{equation}
\end{theorem}

\subsection{Support and potential at the maximum}
If the first row of $\lambda\vdash m$ has length $h$, deleting that row gives a diagram $\mu$ with
$f^\lambda\le\binom{m}{h} f^\mu$. Indeed, a standard tableau is determined by the entries in its first row and the standardized tableau on the remaining cells \cite{Sa}. Thus
\begin{equation}\label{eq:rowsupport}
            e^{-E_s(\eta)}\le \frac{s^h}{h!}\,\mathcal G(s).
\end{equation}
Transposition gives the same inequality for the first column. At a maximizer of $\mathcal G(s)$ both lengths are at most $\e s$, since $h!\ge(h/\e)^h$. Hence the changes from $\eta^0$ and the sequence $f$ are supported on $|i|\le 4s$. More generally, a length $h\ge 2\e s$ forces $\ell_s(\eta)\ge h\log 2$.

\begin{lemma}[Potential and size]\label{lem:potentialsize}
Suppose that $\eta$ realizes $\mathcal G(s)$ and has size $u$. Then
\[
        \sup_{i\in\Z}|(K*f)_i|\ll H,\qquad M\ll H^2,\qquad |u-N|\ll sH .
\]
\end{lemma}
\begin{proof}
Set $\mathcal L_i=(K*f)_i$. Whenever $f_i>0$ and $f_j<0$, site $i$ is occupied and $j$ is vacant. Moreover $p_i<1$ and $p_j>0$, so $B_i\ge -C$ and $B_j\le C$ by the sign of the potential outside the bulk and its bound on edge cells. Moving the particle to $j$ preserves total charge and hence gives another diagram. The change of the quadratic form is $\mathcal L_j-\mathcal L_i+\log(2|i-j|)$. By \eqref{eq:exact} and minimality,
\[
   0\le B_j-B_i+b_j-b_i+\mathcal L_j-\mathcal L_i+\log(2|i-j|).
\]
Both sites are in the support of $f$, and the oscillation of $b_i$ is bounded. Consequently
\begin{equation}\label{eq:siteorder}
                  \mathcal L_i\le \mathcal L_j+CH\qquad(f_i>0,\ f_j<0).
\end{equation}

On the complex plane form the truncated logarithmic potential
\[
                    W(z)=-\sum_j f_j\log\max\{|z-j|,1/2\}.
\]
It satisfies $W(i)=\mathcal L_i$ at real integer sites. The zero sum of $f$ makes $W$ harmonic near infinity with value zero there. Outside the closed discs of radius $1/2$ about the positive charges, $W$ is subharmonic. The maximum principle on the sphere puts a maximum on one of those discs. The same argument for $-W$ puts a minimum on a disc about a negative charge. The case $f=0$ is immediate. On $|z-i|\le1/2$ the contribution from $i$ is constant and
\[
            |W(z)-\mathcal L_i|\le C\sum_{j\ne i}\frac{|f_j|}{|i-j|}\ll H
\]
by the support bound and $|f_j|\le1$. Thus \eqref{eq:siteorder} bounds the oscillation of $W$ by $O(H)$, and $W(\infty)=0$ gives $\|W\|_\infty\ll H$.

To bound any interval sum of $f$, clip the integer interval $[a,b)$ to the support range, so $b-a=O(s)$. At height $y\ge1$ a disc of radius $y/3$ lies in the harmonic region. The interior gradient estimate gives $|\nabla W(x+\mathrm i y)|\ll H/y$. Integrating the harmonic equation on $[a,b]\times[1,s]$ bounds the top flux by $O(H)$ and the two side fluxes by $O(H\log s)$. The bottom flux is therefore $O(H^2)$. On the other hand it equals
\[
  \int_a^b -\partial_y W(x+\mathrm i)\,dx
   =\sum_j f_j\big(\arctan(b-j)-\arctan(a-j)\big)
   =\pi\sum_{a\le j<b} f_j+O(H).
\]
Indeed the error from each endpoint $v$ is at most $C\sum_j|f_j|/(1+|v-j|)$. This proves the bound for $M$.

Finally the first cosine coefficient of $W(8s\,\e^{\mathrm i t})$ is $(8s)^{-1}\sum_j j f_j$ by the convergent logarithmic series. Thus $|\sum_j j f_j|\ll sH$. The size formula gives
\[
   \sum_j j f_j =u-\sum_j j(p_j-\eta_j^0)=u-N+O(1).
\]
In fact $\int x(\rho(x)-\ind_{\{x<0\}})\,dx=\E T^2/2=s^2$ for $T=2s\cos\theta$ as in Proposition~\ref{prop:hook}. Replacing $\rho$ by its cell averages changes this moment by at most one, by cellwise cancellation and $\|\bar p-\rho\|_1\le1$. The resulting half-cell offset vanishes by zero charge. This proves the size bound.
\end{proof}

\subsection{Two nearly maximizing diagrams}
The following estimate uses the two rounded midpoints of integer sequences, as in discrete midpoint convexity \cite{MMTT}.

\begin{lemma}[Distance between diagrams]\label{lem:midpoint}
Let $\eta,\zeta$ be two diagrams with changes from $\eta^0$ supported on $|i|\le4N$. Define
\[
   P_j=\sum_{i<j}(\eta_i-\zeta_i),\qquad b=\ell_s(\eta)+\ell_s(\zeta).
\]
Then
\begin{equation}\label{eq:midpoint}
   \sum_{i<j}\frac{(|P_j-P_i|-1)_+^2}{(j-i)^2}\le4b,\qquad
   \sup_j|P_j|\ll H+\sqrt{Hb}.
\end{equation}
\end{lemma}
\begin{proof}
Let $X_j=\sum_{i<j}(\eta_i-\eta_i^0)$ and define $Y_j$ using $\zeta$. Round $(X_j+Y_j)/2$ down and up at each site to give $X_j^-,X_j^+$. Both sequences are zero on the tails. Their increments lie in $\{-1,0\}$ for $j<0$ and in $\{0,1\}$ for $j\ge0$, since the corresponding unrounded increments lie in $[-1,0]$ and $[0,1]$. Adding the vacuum back to the increments therefore gives two diagrams with the same sum of occupations as the original pair, site by site.

Put $e_j=X_j^+-X_j^-\in\{0,1\}$. The affine terms in \eqref{eq:exact} cancel from the difference of the two total costs. Expanding the two squares at their common midpoint, the original cost minus the rounded cost is
\[
      \frac14\sum_{r\ge2}w_r\sum_i
         \big((P_{i+r}-P_i)^2-(e_{i+r}-e_i)^2\big).
\]
The parity of $P_i$ equals $e_i$. Thus when $P_{i+r}=P_i$ the subtracted term vanishes, and otherwise it is at most one. Each bracket is at least $(|P_{i+r}-P_i|-1)_+^2$. The analogous lower bound at length one is zero. Since $w_r\ge r^{-2}$ and each rounded diagram has cost at least $-\log\mathcal G(s)$, the first inequality follows.

Start at a point where $|P|$ is largest and double the interval to its right, keeping the left endpoint fixed, until its length reaches $64N$. The final mean has modulus at most $\sup|P|/2$ by support. For successive halves $I,J$ of length $l$, the absolute difference of their means is at most
\[
     1+\left(\frac1{l^2}\sum_{i\in I,j\in J}(|P_i-P_j|-1)_+^2\right)^{1/2}.
\]
Each pair occurs at most once along the chain and satisfies $j-i<2l$ there. Telescoping the means and using Cauchy--Schwarz over $O(H)$ levels gives the second inequality.
\end{proof}

\subsection{Changing the number of boxes}
We first choose moves whose endpoints are spread over many sites. This lets us average the interaction with all previous moves.

\begin{lemma}[Edits in the bulk]\label{lem:edits}
Start from a maximizer of $\mathcal G(s)$ of size $u$, and fix $A>0$. For every integer $m\ge0$ with $|m-N|\le AsH$, a diagram of size $m$ can be obtained at a cost increase at most
\begin{equation}\label{eq:editcost}
                  C_A\big((1+|m-u|/s)H+(|m-u|/s)^2\big).
\end{equation}
The same bound holds for a starting diagram with changes supported on $|i|\le4s$ and $M\le1$.
\end{lemma}
\begin{proof}
For the maximizer, Lemma~\ref{lem:potentialsize} gives $|u-N|\ll sH$, $M\ll H^2$ and $\sup_i|\mathcal L_i|\ll H$. For the other starting diagrams summation by parts gives $|\sum_i i f_i|\ll s$, hence $|u-N|\ll s$. It also gives $|\mathcal L_i|\ll H$ in $|i|\le 3s/2$ since the total variation of $K(i-\cdot)$ on the support range is $O(H)$. In either case the required number of moves below is $O_A(H)$. Each move changes any interval count by at most one, so throughout the construction the interval discrepancy remains $O_A(H^2)=o(s)$.

Put $I=[-s,-s/2]\cap\Z$ and $I'=[s/2,s]\cap\Z$. Let the remaining change be the target size minus the current size. If it is less than $s$, move a particle from $I'$ to a hole in $I$ repeatedly until it is at least $s$. Each such move increases the remaining change by an amount in $[s,2s]$. Both sets of eligible endpoints have cardinality $\gg s$ by the bulk density and the discrepancy bound.

Now the remaining change $D$ is positive, with $s\le D\le\max(3s,m-u)$. Split $D$ as evenly as possible into $\lceil D/s\rceil$ integer lengths. For large $s$ each length $d$ lies in $[s/3,\,s+1]$. For each in turn, move a particle from $i\in I$ to a hole at $i+d$. There are $\gg s$ choices, since
\[
  \#\{i\in I:\eta_i=1,\ \eta_{i+d}=0\}
     \ge\sum_{i\in I}(\eta_i-\eta_{i+d})\ge cs-O_A(H^2)
\]
for the current occupations. The last inequality follows by strict decrease of $p$ on the compact bulk range containing both intervals after rescaling. All endpoints used lie in $[-3s/2,3s/2]$ and the number of moves is at most $C(1+|m-u|/s)$. This a priori bound justifies the discrepancy estimate at every step.

Let $v$ be the cumulative change of occupations after $k$ moves, so $\sum_i v_i=0$ and $\|v\|_1\le2k$. For a move $i\to j$, the change in $Q$ equals
\[
           \mathcal L_j-\mathcal L_i+(K*v)_j-(K*v)_i+\log(2|j-i|),
\]
where $\mathcal L$ is the initial potential. The terms involving $\mathcal L$ and the logarithm cost $O(H)$. For $|z|\le3s/2$,
\[
            \sum_{|i|\le3s/2}|K(i-z)+\log s|\ll s
\]
by summing $|\log(d/s)|$ for $1\le d\le3s$ and including the diagonal separately. The added constant drops out against $v$, so $\sum_{|i|\le3s/2}|(K*v)_i|\ll ks$. Under the uniform law on the available moves each endpoint has mass $O(1/s)$ at every site. For a decrease the two endpoints range over a Cartesian product, and for an increase the displacement is fixed. Hence there is a choice with $|(K*v)_i|+|(K*v)_j|\ll k$. The $B$ term vanishes on the edited cells and $b_j-b_i$ is bounded. Summing $O(H+k)$ over the moves proves \eqref{eq:editcost}. Bounded $N$ are covered by enlarging $C_A$, since both the initial and target families are finite there.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:compare}]
Lemma~\ref{lem:edits} gives the first inequality of \eqref{eq:comparison} since $|m-u|\ll_A sH$ and a best diagram at size $m$ can only improve the constructed cost. In this range Stirling's formula gives
\[
  -\log\left(e^{-N/2}N^{m/2}/\sqrt{m!}\right)
     =\tfrac12\big(N-m+m\log(m/N)\big)+O(H)=O_A(H^2)
\]
for large $N$. This proves the second assertion of \eqref{eq:comparison}. Taking $m=N$ and using $-\log\mathcal G(s)\le E_s(\eta)$ and \eqref{eq:stirling} gives \eqref{eq:bridge}.

For \eqref{eq:shortcomparison} we adjust the Poisson parameter so that a maximizing size is within $O(s)$ of $N$. For each integer $n\ge2$ choose $u_n$ attaining $\mathcal G(\sqrt n)$ and a realizing diagram. By Lemma~\ref{lem:potentialsize}, $u_n=n+O(\sqrt n\log(2+n))$. Comparing the two optima at parameters $n$ and $n+1$ gives
\[
  0\le\beta_n:=\log\frac{a_n(u_n)}{a_n(u_{n+1})}
        \le\frac{u_{n+1}-u_n}{2}\log(1+1/n).
\]
In particular $u_n$ is nondecreasing and $\beta_n=O(1)$. At parameter $n$ the two realizing diagrams have total loss $\beta_n$. Their prefix difference $P$ is supported in an interval $J$ of length $O(\sqrt n)$ by \eqref{eq:rowsupport}. Pair each $i\in J$ with the $\lceil\sqrt n\rceil$ sites immediately to the right of $J$ in \eqref{eq:midpoint}. Since the distances are $O(\sqrt n)$, this gives
\[
     \sum_{i\in J}(|P_i|-1)_+^2\ll\sqrt n\,\beta_n.
\]
Summation by parts and Cauchy--Schwarz imply
\[
  u_{n+1}-u_n=\left|\sum_i P_i\right|
        \le |J|+\left(|J|\sum_{i\in J}(|P_i|-1)_+^2\right)^{1/2}
        \ll\sqrt n.
\]

For large $N$ take the least $n$ with $u_n\ge N$. Then $n\sim N$, $u_n-N=O(s)$ and $|n-N|\ll sH$. At parameter $n$, Lemma~\ref{lem:edits} with target $N$ costs only $O(H)$ by \eqref{eq:editcost}. Thus
$\log a_n(m)\le\log\mathcal G(\sqrt n)\le\log a_n(N)+O(H)$.
For $|m-N|\le As$ the successive logarithmic increments of the factor
$e^{-n/2}n^{j/2}/\sqrt{j!}$ between sizes $N$ and $m$ are $\tfrac12\log(n/j)=O_A(H/s)$, where $j$ is the higher of two consecutive sizes. It follows that $\log F_m^*-\log F_N^*\le C_A H$. Interchanging $m,N$ gives the reverse bound since $m\sim N$. Enlarging the constants covers bounded $N$.
\end{proof}

\begin{corollary}[Interval discrepancy]\label{cor:stability}
For $\lambda\vdash N$ let $b=\log(d_N/f^\lambda)$. Uniformly for $b\ge0$,
\begin{equation}\label{eq:intervalbound}
       M+\sup_{i\in\Z,\,r\ge1}|k_{i,r}-A_{i,r}|
                    \ll H^2+\sqrt{Hb}.
\end{equation}
In particular the discrepancy is $O_{C_{\rm loc}}(H^2)$ if $b\le C_{\rm loc}H^3$.
\end{corollary}
\begin{proof}
At parameter $N$, the loss $\ell_s(\eta)$ is $b+\log\mathcal G(s)-\log a_N(N)\le b+CH^2$ by \eqref{eq:comparison}. Compare with a maximizer of $\mathcal G(s)$ in Lemma~\ref{lem:midpoint}. The supports satisfy the hypotheses since any partition of $N$ differs from the vacuum only on $[-N,N]$, and \eqref{eq:rowsupport} applies to the other diagram. Their prefix counts differ by $O(H+\sqrt{H(b+CH^2)})$. The maximizing prefix discrepancy is $O(H^2)$ by Lemma~\ref{lem:potentialsize}. Finally $k_{i,r}-A_{i,r}=D_{i+r}-D_i$ proves \eqref{eq:intervalbound}.
\end{proof}

\subsection{A direct comparison for bounded prefix errors}
The general bound \eqref{eq:bridge} allows a trial diagram of arbitrary size and support. The unperturbed rounding and the fixed-margin trial of Proposition~\ref{prop:primal} admit a sharper comparison.

\begin{corollary}[Adjusting a rounded diagram]\label{cor:trialedit}
Suppose that the changes of $\eta$ from $\eta^0$ are supported on $|i|\le4s$ and $M\le C_0$ for a fixed $C_0$. There is a diagram of size $N$ whose cost is at most $E_s(\eta)+O_{C_0}(H)$. Consequently
\begin{equation}\label{eq:trialbridge}
                       R_N\ge s\dd-E_s(\eta)-O_{C_0}(H).
\end{equation}
\end{corollary}
\begin{proof}
Let $u$ denote the trial size. The moment computation in Lemma~\ref{lem:potentialsize} uses only the profile in estimating $\sum_i i(p_i-\eta_i^0)$. Summation by parts therefore gives
\[
                 u-N=\sum_i i f_i+O(1)=-\sum_iD_i+O(1)=O_{C_0}(s).
\]
Use the choice of displacements from Lemma~\ref{lem:edits} with target $N$. The construction uses $O_{C_0}(1)$ moves. Indeed, right-to-left moves of distance in $[s,2s]$ first bring the remaining change to at least $s$ if needed. Its size is then $O_{C_0}(s)$, so only a bounded number of positive displacements remains. At each step the interval discrepancy is $O_{C_0}(1)$, and the bulk count in that lemma supplies eligible endpoints.

For the cost one can now use \eqref{eq:expansion} directly. Moving a particle by distance $d$ changes the count of at most $2\min(r,d)$ intervals of length $r$. Each squared discrepancy changes by $O_{C_0}(1)$ since each move changes any prefix by at most one. Hence the change in the weighted interval sum per move is bounded by a constant depending only on $C_0$ times
\[
                \sum_{r\ge2}r^{-2}\min(r,d)\ll H .
\]
The edited cells are in the bulk, so the potential term is unchanged. The errors in \eqref{eq:expansion} at the initial and final diagrams are $O_{C_0}(H)$. This proves the cost comparison, and \eqref{eq:stirling} gives \eqref{eq:trialbridge}.
\end{proof}

For the unperturbed rounding of Section~\ref{sec:hooks}, taking expectations in \eqref{eq:trialbridge} and using \eqref{eq:rounded} gives $R_N\ge-CH$. For the trial of Section~\ref{sec:elementary} and the moving cutoffs of Section~\ref{mov:start}, the prefix error can grow with $H$. In both cases we use \eqref{eq:bridge}.

\subsection{Reflection at a fixed size}
There is an exact way to compare a diagram with its transpose while keeping both sizes fixed. The floor and ceiling paths in Lemma~\ref{lem:midpoint} need not separately preserve the number of boxes. Here reflection lets us choose the rounding direction at a site and the opposite direction at its mirror site.

Let $\lambda\vdash N$ with $N\ge1$. Write $\lambda^{\mathsf t}$ for its transpose, and set
\[
 X_j=\sum_{i<j}(\eta_i-\eta_i^0),\qquad
 Y_j=\sum_{i<j}(\eta_i^{\mathsf t}-\eta_i^0),\qquad P_j=X_j-Y_j ,
\]
where $\eta^{\mathsf t}$ encodes $\lambda^{\mathsf t}$. The description of holes in Proposition~\ref{prop:hook} gives
$\eta_i^{\mathsf t}=1-\eta_{-i-1}$. The vacuum satisfies the same reflection identity. Using zero total charge we obtain $Y_j=X_{-j}$. Thus $P$ is odd and $P_0=0$. The size formula in Section~\ref{sec:hooks} gives $\sum_j X_j=\sum_jY_j=-N$ by summation by parts. For a cell $z=(i,j)$ let $c_z=j-i$ be its content.

\begin{lemma}[Size-preserving reflection and content]\label{lem:content}
Set $b_\lambda=\log(d_N/f^\lambda)$ and $h=\max(\lambda_1,\lambda^{\mathsf t}_1)$. Then
\begin{equation}\label{eq:reflect}
 \sum_{i<j}\frac{(|P_j-P_i|-2)_+^2}{(j-i)^2}\le 8b_\lambda .
\end{equation}
The total content satisfies
\begin{equation}\label{eq:content}
 c(\lambda):=\sum_{z\in\lambda}c_z=-\tfrac12\sum_j jP_j,
 \qquad |c(\lambda)|\ll h^2(1+\sqrt{b_\lambda}).
\end{equation}
In particular, if $f^\lambda=d_N$, then $|P_j|\le1$ at every site and $|c(\lambda)|\le h(h+1)/2$.
\end{lemma}
\begin{proof}
Put $g(k)=\operatorname{sgn}(k)\ind_{\{k\ {\rm odd}\}}$ for $k\in\Z$. This is an odd map preserving parity, with $|g(k+1)-g(k)|=1$. Consider
\[
              X_j^\pm=\tfrac12(X_j+Y_j\pm g(P_j)).
\]
These paths are integer valued and vanish on both tails. At each step the increments of $X,Y$ are either equal or differ by one. In the first case the increment of $g(P)$ vanishes. In the second it is $1$ or $-1$. Thus the two new increments are the original ones in some order. They give binary occupations after adding the vacuum. Since $g(P)$ is odd, both paths sum to $-N$ and the resulting diagrams $\lambda^\pm$ have size $N$.

More generally, suppose a sequence $R$ in place of $g(P)$ gives two diagrams $\lambda^\pm$ of size $N$ by this construction. Write $\Delta_r R_i=R_{i+r}-R_i$, and similarly for $P$. The two old occupations and the two new ones have the same sum site by site. In \eqref{eq:exact} the affine terms cancel. The two prefix discrepancies have unchanged sum and their difference changes from $P$ to $R$. Using $u^2+v^2=((u+v)^2+(u-v)^2)/2$ and the factor $1/2$ in $Q$, we find
\begin{equation}\label{eq:reflectiondrop}
 \log\frac{f^{\lambda^+}f^{\lambda^-}}{(f^\lambda)^2}
   =\frac14\sum_{r\ge2}w_r\sum_i
          \big((\Delta_rP_i)^2-(\Delta_r R_i)^2\big)
   \le 2b_\lambda .
\end{equation}
The logarithm equals the old total cost minus the new one, since transposition preserves degree and all four sizes agree.

For $R=g(P)$ we have $|\Delta_rR_i|\le\min(2,|\Delta_rP_i|)$. Each bracket in \eqref{eq:reflectiondrop} is at least $(|\Delta_rP_i|-2)_+^2$. Since $w_r\ge r^{-2}$ and $|\Delta_1P_i|\le1$, this proves \eqref{eq:reflect}. For $b_\lambda=0$ the pair $(-j,j)$ gives $2|P_j|\le2$ for each $j>0$.

The support of $P$ lies in $[-h,h]$. In \eqref{eq:reflect} pair each site of this interval with $h+1,\ldots,2h$. All distances are at most $3h$, so
\[
     \sum_i (|P_i|-2)_+^2\le72h b_\lambda,\qquad
     \sum_i|P_i|\ll h(1+\sqrt{b_\lambda})
\]
by Cauchy--Schwarz. Summing contents along each row and using $X_{i+1}-X_i=\eta_i-\eta_i^0$ yields
\[
 c(\lambda)=\frac12\sum_i i(i+1)(\eta_i-\eta_i^0)
           =-\sum_j jX_j=-\frac12\sum_j jP_j .
\]
The last equality uses $Y_j=X_{-j}$. This proves \eqref{eq:content}. For a maximizer use $|P_j|\le1$ to bound the absolute value by $\sum_{j=1}^h j$.
\end{proof}

\begin{remark}[The cost of changing signs]
When $|P_j|\le1$ for all $j$, we can also use
$R_j=\operatorname{sgn}(j)|P_j|$ in \eqref{eq:reflectiondrop}.
Indeed $P_0=0$ and consecutive nonzero entries of $P$ cannot have opposite signs.
Thus $|\Delta_1R_i|=|\Delta_1P_i|$, parity is preserved and oddness preserves both sizes.
Group the pairs of sites by the absolute values of their endpoints. For $0<i<j$
with $P_iP_j=-1$ we have $j-i\ge2$. The squared differences on $(i,j)$ and
$(-j,-i)$ drop by four and those on $(-i,j)$ and $(-j,i)$ increase by four.
Every other group contributes zero. Hence
\begin{equation*}
 \frac12\log\frac{f^{\lambda^+}f^{\lambda^-}}{(f^\lambda)^2}
    =\sum_{\substack{0<i<j\\P_iP_j=-1}}(w_{j-i}-w_{j+i})\le b_\lambda .
\end{equation*}
Each summand is positive. In particular, for a maximizer $P_j$ has one weak sign
on the positive half-line. This compares counts of arms and legs above a common
threshold. We next compare the lengths at each individual diagonal cell.
\end{remark}

\subsection{The asymmetric cells of a maximizing diagram}\label{sec:rook}
We use row indices increasing downwards and column indices increasing to the right.
Pad the parts of a partition by zeros. Write
$\lambda_{\rm sym}=\lambda\cap\lambda^{\mathsf t}$ and
$A(\lambda)=\lambda\setminus\lambda_{\rm sym}$.
A set of cells is a \emph{rook strip} if no two share a row or a column.
For $r$ diagonal cells the Frobenius coordinates are the strictly decreasing lists
$a_i=\lambda_i-i$ and $b_i=\lambda_i^{\mathsf t}-i$ for $1\le i\le r$.

\begin{theorem}[Asymmetry and interlacing at fixed size]\label{th:interlace}
Let $N\ge1$ and let $\lambda\vdash N$ satisfy $f^\lambda=d_N$. After transposition if necessary,
\[
 \begin{aligned}
      \lambda_i-\lambda_i^{\mathsf t}&\in\{0,1\} &&(1\le i\le r),\\
      \lambda_j^{\mathsf t}-\lambda_j&\in\{0,1\} &&(j>r).
 \end{aligned}
\]
Thus $A(\lambda)$ is a rook strip contained in $\{(i,j):i\le r<j\}$.
In particular $a_i-b_i\in\{0,1\}$, and
\begin{equation}\label{eq:interlace}
               a_1\ge b_1\ge a_2\ge b_2\ge\cdots\ge a_r\ge b_r .
\end{equation}
\end{theorem}

Duzhin and Smirnov-Maltsev \cite[\S3, pp.~42--43]{DS} conjectured one-sidedness
with a bound of one cell per row or per column according to the side. Both bounds
hold simultaneously here. Their reflection inequality assumes a rook strip.
Smirnov-Maltsev \cite[\S\S1--2]{SM} described a two-step balancing procedure
and stated that neither step decreases the dimension. To control \emph{every}
maximizer we need the equality cases. We obtain these by balancing diagonal
hooks, then use the same comparison on the complement in a square.

\subsubsection*{A comparison at fixed diagonal hooks}
For a partition $\nu$ put $\mathsf F(\nu)=f^\nu/|\nu|!$, with $\mathsf F(\varnothing)=1$.
Use $a_i,b_i$ for its Frobenius coordinates and set
\[
               h_i=a_i+b_i+1,\qquad z_i=a_i-b_i .
\]
The diagonal hooks partition the diagram, so $\sum_i h_i=|\nu|$.
The Frobenius dimension formula \cite[Ch.~1]{BO} gives
\begin{equation}\label{eq:frob-rook}
 \mathsf F(\nu)=\prod_i\frac{1}{h_i\,a_i!\,b_i!}
     \prod_{i<j}
       \frac{(h_i-h_j)^2-(z_i-z_j)^2}
            {(h_i+h_j)^2-(z_i-z_j)^2}.
\end{equation}
Indeed the pair factor is
$(a_i-a_j)(b_i-b_j)/((a_i+b_j+1)(a_j+b_i+1))$.
Let $\mathsf F_w$ denote the product in \eqref{eq:frob-rook} with
$1/(a_i!\,b_i!)$ replaced by $w(a_i)w(b_i)$.

\begin{lemma}[Balancing with weights]\label{lem:balance}
Suppose $w$ is positive on $\{0,\ldots,M\}$, all coordinates are at most $M$,
and $w(t)/w(t-1)$ is strictly decreasing for $1\le t\le M$.
Keep the $h_i$ fixed. Suppose integers $z_i'$ satisfy
\begin{equation}\label{eq:bal-contract}
 z_i'\equiv z_i\pmod 2,\qquad |z_i'|\le |z_i|,\qquad
 |z_i'-z_j'|\le |z_i-z_j|\quad(i<j).
\end{equation}
Then the new data define a partition $\nu'$ of the same size with
$\mathsf F_w(\nu')\ge \mathsf F_w(\nu)$. Equality holds exactly when $z'=z$ or $z'=-z$.
\end{lemma}
\begin{proof}
The new coordinates $(h_i-1\pm z_i')/2$ are integers between $a_i$ and $b_i$.
Both lists decrease strictly since $h_i-h_j>|z_i-z_j|\ge|z_i'-z_j'|$ for $i<j$.
Thus they are Frobenius coordinates. For $x\ge y+2$ the ratio hypothesis yields
$w(x-1)w(y+1)>w(x)w(y)$. At fixed sum the product of the weights therefore
increases strictly whenever the absolute difference decreases.

The pair factor in \eqref{eq:frob-rook} equals
\[
             1-\frac{4h_i h_j}{(h_i+h_j)^2-u},\qquad u=(z_i-z_j)^2 .
\]
It is positive and strictly decreasing in $u$ throughout the permitted range.
Equality consequently preserves every $|z_i|$ and $|z_i-z_j|$. Squaring gives
$z_i'z_j'=z_i z_j$. Any nonzero entry fixes the common sign of all nonzero
entries. The two possible signs give $\nu$ and $\nu^{\mathsf t}$, and the
all-zero case is immediate.
\end{proof}

\begin{corollary}[Optimal split of each hook]\label{cor:split}
Under the hypotheses of Lemma~\ref{lem:balance}, the maximizer of $\mathsf F_w$
at fixed diagonal hook lengths is unique up to transposition. Its coordinates can be chosen as
\[
       a_i^*=\left\lceil\frac{h_i-1}{2}\right\rceil,\qquad
       b_i^*=\left\lfloor\frac{h_i-1}{2}\right\rfloor .
\]
\end{corollary}
\begin{proof}
Let $\epsilon_2(z)\in\{0,1\}$ be the residue of $z$ modulo two. The choice
$z_i'=\epsilon_2(z_i)$ satisfies \eqref{eq:bal-contract}. In fact different residues
force $|z_i-z_j|\ge1$. Apply Lemma~\ref{lem:balance}, including its equality
criterion.
\end{proof}

\subsubsection*{The other side of the diagonal square}
For a partition $\nu$ inside $Q_D=(D^D)$ write $\nu^\vee$ for the complement
rotated through $180^\circ$. It has parts $\nu_i^\vee=D-\nu_{D+1-i}$.
This operation is an involution and commutes with transposition. Put
$C_D(\nu)=\prod_{z\in\nu}(D+c_z)$, where $c_{(i,j)}=j-i$.

\begin{lemma}[The weight on a square complement]\label{lem:dual-hook}
Let $\mu=\lambda^\vee$ have $r'$ diagonal cells. Then
\begin{equation}\label{eq:dual-hook}
 \mathsf F(\lambda)=\frac{\mathsf F(\mu)}{C_D(Q_D)}
       \prod_{z\in\mu}(D^2-c_z^2)
      =\frac{D^{2r'}}{C_D(Q_D)} \mathsf F_{w_D}(\mu),
 \qquad
 w_D(t)=\frac1{t!}\prod_{k=1}^t(D^2-k^2).
\end{equation}
The weight satisfies Lemma~\ref{lem:balance} on $\{0,\ldots,D-1\}$.
\end{lemma}
\begin{proof}
By the row form of the dimension formula \cite[Ch.~1]{BO},
\[
 \mathsf F(\nu) C_D(\nu)
    =\prod_{1\le i<j\le D}\frac{\nu_i-\nu_j+j-i}{j-i}.
\]
Here $C_D(\nu)=\prod_{i=1}^D(\nu_i+D-i)!/(D-i)!$.
The substitution $(i,j)\mapsto(D+1-j,D+1-i)$ gives the same product
for $\lambda$ and $\mu$. Rotation negates content, whence
$C_D(Q_D)=C_D(\lambda)\prod_{z\in\mu}(D-c_z)$.
These identities give the first equality in \eqref{eq:dual-hook}.
The contents in a diagonal hook of $\mu$ run from $-b_i$ to $a_i$.
The factor at zero is $D^2$ and the others give exactly the two weights
in the second equality. Finally
$w_D(t)/w_D(t-1)=D^2/t-t$ is positive and strictly decreasing for $1\le t<D$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:interlace}]
Apply Corollary~\ref{cor:split} to $\lambda$ with $w(t)=1/t!$.
Its successive ratios are $1/t$. Maximality forces
$a_i-b_i\in\{0,1\}$ after a single choice of orientation. In particular,
$b_i\ge a_i-1\ge a_{i+1}$ for $i<r$, proving \eqref{eq:interlace}.
The first $r$ rows contain the diagonal square. For $j>r$,
\[
       \lambda_j=\#\{i\le r:\lambda_i^{\mathsf t}\ge j\}
       \le\#\{i\le r:\lambda_i\ge j\}=\lambda_j^{\mathsf t}.
\]
All asymmetric cells therefore lie in rows $i\le r$ and columns $j>r$,
with at most one per row.

Choose $D=\max(\lambda_1,\lambda_1^{\mathsf t})$ and set $\mu=\lambda^\vee$.
Balancing the diagonal hooks of $\mu$ keeps its size and its number of
diagonal cells fixed. The new coordinates are at most $D-1$, so the new
diagram still fits inside $Q_D$. Its rotated complement is a competitor
of size $N$ for $\lambda$. By \eqref{eq:dual-hook} and Corollary~\ref{cor:split},
$|\mu_i-\mu_i^{\mathsf t}|\le1$ at each diagonal index of $\mu$.
Now $j=D+1-i$ gives
\[
       \mu_i\ge i\ \Longleftrightarrow\ \lambda_j<j\
           \Longleftrightarrow\ j>r,\qquad
       \mu_i-\mu_i^{\mathsf t}=\lambda_j^{\mathsf t}-\lambda_j .
\]
Thus each column has at most one asymmetric cell, as required.
\end{proof}

\begin{remark}[Distance to a self-conjugate diagram]
Craven \cite[Question~4.3]{Cr} asks whether every maximizer can be
obtained from a self-conjugate partition by adding a bounded number
of cells, uniformly in $N$. The minimum number is $k=|A(\lambda)|$,
since every self-conjugate subdiagram lies in
$\lambda\cap\lambda^{\mathsf t}$. For a maximizer,
Theorem~\ref{th:interlace} gives
\[
 k=\sum_{i=1}^r |a_i-b_i|
   =\#\{i\le r:a_i+b_i+1\text{ is even}\}.
\]
Indeed, a diagonal hook contains one asymmetric cell precisely when
its arm and leg lengths differ by one. Thus Craven's question is
equivalent to uniform boundedness of the number of even diagonal hooks.

The rook strip gives $k\le r$. The nonnegative occupied sites
correspond exactly to the diagonal cells. Since $\sum_i f_i=0$,
Corollary~\ref{cor:stability} with $b=0$ gives
\[
 k\le r=\sum_{i\ge0}\eta_i
   =s\int_0^2p(u)\,du-D_0
   =\frac{2}{\pi}\sqrt N+O\big((\log N)^2\big).
\]
Here $\int_0^2p(u)\,du=2/\pi$ by the substitution $u=2\cos\theta$.

For every $N$ we also have $r^2+k^2\le N$. Indeed, in the orientation
of Theorem~\ref{th:interlace}, the $k$ asymmetric cells end distinct
rows in distinct columns beyond the $r\times r$ square. Hence the
number $u$ of cells to its right is at least $1+\cdots+k$.
Exactly $u-k$ cells lie below it, so $N=r^2+2u-k\ge r^2+k^2$.
The bound $k\le\sqrt{N-r^2}$ is weaker than $k\le r$ for all
sufficiently large $N$, since $2/\pi<1/\sqrt2$. Whether $k$ is
uniformly bounded remains open.
\end{remark}

\subsection{Quantitative balancing and simultaneous transfers}\label{sec:transfer-rook}
We now measure the cost of unequal row lengths in a diagram and its transpose.

\begin{corollary}[Row differences and dimension loss]\label{cor:row-deficit}
For every nonempty $\lambda\vdash N$, let $h=\max(\lambda_1,\lambda_1^{\mathsf t})$.
Then
\begin{equation}\label{eq:balance-deficit}
 \sum_{j\ge1}\left\lfloor\frac{(\lambda_j-\lambda_j^{\mathsf t})^2}{4}\right\rfloor
       \le 2h\log\frac{d_N}{f^\lambda}=2h b_\lambda .
\end{equation}
\end{corollary}
\begin{proof}
Use $D=h$. In a single hook let $x\ge y$ be the two lengths in decreasing
order. For either $w(t)=1/t!$ or $w=w_D$ and $x\ge y+2$,
\[
 \log\frac{w(x-1)w(y+1)}{w(x)w(y)}
 \ge\log\frac{x}{y+1}
 \ge 1-\frac{y+1}{x}\ge\frac{x-y-1}{h}.
\]
For $w_D$ the ratio has the additional factor
$(D^2-(y+1)^2)/(D^2-x^2)\ge1$.
Starting at difference $m=|a_i-b_i|$, summing the numerators
$m-1,m-3,\ldots$ while positive gives $\lfloor m^2/4\rfloor$.
The steps compare factors only. Simultaneous balancing can only increase
the pair factors by \eqref{eq:bal-contract}.

Balancing $\lambda$ gives a logarithmic gain of at most $b_\lambda$, bounding
the sum for $j\le r$ by $h b_\lambda$. Balancing the original complement
$\lambda^\vee$ gives another competitor of size $N$ by \eqref{eq:dual-hook}.
Reversing the indices gives the same bound for the sum over $j>r$.
\end{proof}

For $\delta_j=\lambda_j-\lambda_j^{\mathsf t}$, \eqref{eq:balance-deficit} gives
$\sum_{j=1}^h\delta_j^2\le h(1+8b_\lambda)$ since each integer square is $0$ or $1$
modulo four. Summing column indices by rows and row indices by columns gives
\begin{equation}\label{eq:balance-content}
 c(\lambda)=\frac12\sum_{j=1}^h\delta_j(\lambda_j+\lambda_j^{\mathsf t}),
 \qquad |c(\lambda)|\le h\sqrt{N(1+8b_\lambda)} .
\end{equation}
The bound follows by Cauchy--Schwarz since $\sum_j(\lambda_j+\lambda_j^{\mathsf t})^2\le 4hN$.

\begin{proposition}[Simultaneous transfers]\label{prop:simultaneous}
Fix the diagonal hook lengths. Apply one of the maps
\[
 R(z)=|z|,\qquad
 T(z)=\begin{cases}
 z& (z\ge0),\\
 \epsilon_2(z)& (z<0)
 \end{cases}
\]
to all differences $z_i$ at once, where $\epsilon_2(z)\in\{0,1\}$ is the residue modulo two.
The dimension increases strictly unless the result is the original diagram
or its transpose, in which cases it is unchanged.
\end{proposition}
\begin{proof}
Both maps fix zero, preserve parity and send consecutive integers to integers
at distance one. They are $1$-Lipschitz on $\Z$, so \eqref{eq:bal-contract}
holds. Apply Lemma~\ref{lem:balance} with $w(t)=1/t!$.
\end{proof}

For leg excess $\ell>0$, $R$ transfers all $\ell$ excess cells to
the arm and $T$ transfers $\lceil\ell/2\rceil$. If the rule in
\cite[\S3, p.~42 and Fig.~6]{DS} is applied to all columns with
leg excess at once, the resulting map is $T$.
Proposition~\ref{prop:simultaneous} then gives the dimension comparison,
including the equality cases. Transposition gives the reverse orientation.
If there is excess on both sides, the increase is strict since the
result has excess on at most one side.

A single transfer can decrease the dimension even with excess on both
sides. For $\lambda=(6,4,3,3,2)$ the differences are $(1,-1,-1)$.
Moving a cell only from column three to row three gives $(6,4,4,2,2)$.
Moving at both negative differences gives $(6,5,4,2,1)$. By the hook formula,
\[
 f^{(6,4,4,2,2)}=6\,534\,528
   < f^\lambda=7\,876\,440
   < f^{(6,5,4,2,1)}=10\,720\,710 .
\]
For a one-sided example, $(3,2,2,1)$ has differences $(-1,-1)$.
Moving just the first excess cell gives $(4,2,2)$ and lowers the
dimension from $70$ to $56$. Moving both gives the transpose.

The hooks of $(3,3)$ are balanced, yet both asymmetric cells lie in column three.
Balancing the complement as in Figure~\ref{fig:balance} gives a competitor of dimension $16$
in place of $5$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.5mm,y=4.5mm,font=\small]
 \definecolor{corefill}{RGB}{219,232,237}
 \definecolor{extra}{RGB}{139,69,27}
 \foreach \u/\rows/\titlepart in
  {0/{3,3,0}/{(3,3)},8.5/{3,0,0}/{(3)},17/{2,1,0}/{(2,1)},25.5/{3,2,1}/{(3,2,1)}}{
  \begin{scope}[shift={(\u,0)}]
    \draw[gray!65,dashed,line width=.35pt] (0,0) rectangle (3,-3);
    \foreach \n [count=\i from 0] in \rows {
       \ifnum\n>0\relax
       \foreach \j in {1,...,\n}{
        \draw[fill=corefill,draw=ink,line width=.52pt] (\j-1,-\i) rectangle ++(1,-1);
       }\fi
    }
    \node[below] at (1.5,-3.08) {$\titlepart$};
  \end{scope}}
 \foreach \u/\v in {2/0,2/-1,9.5/0,10.5/0}{
    \draw[fill=extra,draw=ink,line width=.52pt] (\u,\v) rectangle ++(1,-1);
    \fill[white] (\u+.5,\v-.5) circle (1.05pt);}
 \foreach \u/\op in {3/complement,11.5/balance,20/complement}{
   \draw[->,ink,semithick] (\u+.38,-1.5) -- node[above,font=\footnotesize] {\op} (\u+5.12,-1.5);}
\end{tikzpicture}
\caption{Rotated complements in a $3\times3$ square. Dots mark the cells
outside each symmetric core. The middle step balances the diagonal hooks.}\label{fig:balance}
\end{figure}

\section{An elementary lower bound}\label{sec:elementary}

Rounding the equilibrium profile with a common phase gives the leading cost to within $O(H)$ in expectation. We can lower this cost before rounding. Near a point of rational density $a/q$, interval lengths divisible by $q$ give a systematic saving. We use several spatial scales at each such point and control the other lengths by grouping them in runs of $q$.

\begin{proposition}\label{prop:elementary}
There is an absolute $c>0$ such that $R_N\ge cH^4$ for all sufficiently large $N$.
\end{proposition}

\begin{proof}
\emph{Perturbing the integrated density.}
Write $C_j=F(j)=\sum_{i<j}(p_i-\eta_i^0)$ and take real $z_j$ supported on $|j|\le 3s/2$, with $0\le p_i+z_{i+1}-z_i\le1$. For one uniform $\theta\in[0,1)$ put
\[
 Z_j=\floor{C_j+z_j+\theta},\qquad
 \eta_i=\eta_i^0+Z_{i+1}-Z_i .
\]
The increments of $C_j+z_j$ belong to $[-1,0]$ on the negative half-line and to $[0,1]$ on the nonnegative half-line. Thus $\eta$ is binary. Both tails of $Z$ vanish, so $\eta$ gives a diagram. Here $D_j=Z_j-C_j$, with mean $z_j$. Put $d_{i,r}=z_{i+r}-z_i$. The count $k_{i,r}$ rounds $A_{i,r}+d_{i,r}$ to one of its two neighboring integers with that mean, since the fractional part of $C_i+z_i+\theta$ is uniform. Consequently
\[
 \E (D_{i+r}-D_i)^2=d_{i,r}^2+V(A_{i,r}+d_{i,r}).
\]
Denote by $\mathcal D(z)$ the change in $\E E_s(\eta)$ from $z=0$. The cells where $z_{i+1}-z_i\ne0$ lie in the bulk, so $B_i=0$ there. By \eqref{eq:exact},
\begin{equation}\label{eq:eltchange}
\begin{aligned}
 \mathcal D(z)
 &=\sum_i b_i(z_{i+1}-z_i)+\frac12\sum_{r\ge2}w_r\sum_i d_{i,r}^2\\
 &\quad+\frac12\sum_{r\ge2}w_r\sum_i\big[V(A_{i,r}+d_{i,r})-V(A_{i,r})\big].
\end{aligned}
\end{equation}
Uniformly in the phase, $D$ is supported on $O(s)$ sites and $|D_j|\le1+\|z\|_\infty$. At each length the sum of squared increments is therefore $O(s(1+\|z\|_\infty)^2)$. The convergence of $\sum_{r\ge2}w_r$ justifies exchanging the sums with expectation. Summation by parts bounds the first term by $C\|z\|_\infty$.

\emph{Choice of centers and scales.}
Take $0<\ep\le 1/100$ and $0<\delta\le1$. We shall fix $\ep$ first, then $\delta$, before letting $s$ tend to infinity. Set
\[
 Q_0=\floor{s^\ep},\qquad P=\floor{s^{2/3}},\qquad
 J_0=\floor{\ep\log s},\qquad L_j=4^j\lceil \sqrt{s}\,H\rceil
 \quad (0\le j<J_0).
\]
Use all reduced $u=a/q\in[1/3,2/3]$ with $q\le Q_0$. Define
\[
 x_u=2s\cos(\pi u),\qquad \alpha_q=\frac{\delta H}{q},\qquad
 \psi(v)=\min\{1,(2-|v|)_+\}.
\]
For $L$ among the $L_j$ let
\[
 z_i^{u,L}=-\alpha_q\psi((i-x_u)/L),\qquad z_i=\sum_{u,L}z_i^{u,L}.
\]
We have $\rho(x_u)=u$ and $|x_u|\le s$. Distinct centers are separated by at least $cs/Q_0^2$ by rational spacing and the lower bound on $\sin(\pi u)$. This exceeds $10P$ for large $s$, while every $L$ is at most $s^{0.53}$. At a single center the sloping portions $L\le |x-x_u|\le 2L$ of different scales have gaps of at least $L_0$. Thus
\[
 \|z\|_\infty\le J_0H,\qquad \sup_i|z_{i+1}-z_i|\le H/L_0.
\]
The support and increment hypotheses hold for large $s$, since $p_i$ stays bounded away from zero and one on the changed cells. The first term of \eqref{eq:eltchange} is $O(H^2)$.

\emph{Quadratic cost.}
Fix $u=a/q$, abbreviate $\alpha=\alpha_q$, and put $d^L_{i,r}=z^{u,L}_{i+r}-z^{u,L}_i$. There are $O(L)$ possible starts at length $r$, with $|d^L_{i,r}|\le\alpha\min(1,r/L)$. Hence
\[
 \|d^L_{\cdot,r}\|_2\ll\alpha\frac{\min(r,L)}{\sqrt L}.
\]
For $L\le L'$ use Cauchy--Schwarz and split the sum at $L,L'$ to get
\[
 \sum_{r\ge2}w_r\left|\sum_i d^L_{i,r}d^{L'}_{i,r}\right|
 \ll \frac{\alpha^2}{\sqrt{LL'}}
 \left(L+L\log(L'/L)+L\right).
\]
The bound is summable in the difference of scale indices for each fixed first scale. Products from distinct centers are nonpositive, since the functions have disjoint supports and the same sign. Therefore
\begin{equation}\label{eq:eltquadratic}
 \frac12\sum_{r\ge2}w_r\sum_i d_{i,r}^2\le C J_0\sum_{u=a/q}\alpha_q^2 .
\end{equation}

\emph{Change of variance at one center and scale.}
Take $h(y)=1-2\{y\}$ off the integers and $h(y)=0$ at integers. By absolute continuity,
\[
 V(y+d)-V(y)=d\int_0^1h(y+td)\,dt.
\]
Expand only the outside factor $d$. The last term in \eqref{eq:eltchange} is the sum over $u,L$ of
\[
 S_{u,L}=\frac12\sum_{r\ge2}w_r\int_0^1
       \sum_i d^L_{i,r} h(A_{i,r}+t d_{i,r})\,dt .
\]
In particular the argument of $h$ retains the perturbation from every scale and center. We show that for sufficiently small fixed $\ep$,
\begin{equation}\label{eq:eltgain}
 S_{u,L}\le -c_1\alpha H/q
\end{equation}
with an absolute $c_1>0$.

\emph{Short intervals.}
Fix a small absolute $\kappa>0$ and put $R=\floor{\kappa s/(qL)}$. Uniformly in the choices above, $R\ge s^{0.45}$ for large $s$, $R=o(L_0)$ and $q\le s^{0.01}$. When $2\le r\le R$ and $d^L_{i,r}\ne0$, the segment $[i,i+r]$ meets only one sloping portion of the entire construction. Thus $d_{i,r}=d^L_{i,r}$. Its points have distances from $x_u$ between $L-r$ and $2L+r$. Since $-\rho'\asymp s^{-1}$ there,
\[
 c rL/s\le |A_{i,r}-ru|\le C rL/s,\qquad
 |d^L_{i,r}|\le\alpha r/L=o(rL/s),
\]
where the last estimate follows from $\alpha s/L^2\le1/H$. The deviation from $ru$ is positive on the left of the center and negative on the right. Adding $td_{i,r}$ preserves these signs and keeps the magnitude below $1/(2q)$ for $0\le t\le1$ by choosing $\kappa$ small.

If $q\nmid r$, the deviation cannot cross an integer. The sawtooth equals $h(ru)+O(rL/s)$ and its constant part cancels because $\sum_i d^L_{i,r}=0$. If $q\mid r$, the sawtooth equals $1+O(rL/s)$ on the left and $-1+O(rL/s)$ on the right. The increments on these sides sum to $-r\alpha$ and $r\alpha$, respectively. Indeed, on each residue class modulo $r$ the values telescope from zero to $-\alpha$ on the plateau and back to zero. In either case $\sum_i|d^L_{i,r}|=2r\alpha$, giving
\begin{equation}\label{eq:eltshort}
 \sum_i d^L_{i,r}h(A_{i,r}+td_{i,r})
   =-2r\alpha\ind_{\{q\mid r\}}+O(\alpha r^2L/s).
\end{equation}
Since $q\ge2$ and $r^{-2}\le w_r\ll r^{-2}$, the contribution through $R$ to $S_{u,L}$ is at most
\begin{equation}\label{eq:eltshortsum}
 -\frac{\alpha}{q}\log(R/q)+C\alpha/q .
\end{equation}
Here the error from \eqref{eq:eltshort} is $O(\alpha RL/s)$.

\emph{Longer intervals.}
Fix $t\in[0,1]$. Divide $R<r\le P$ into blocks of $q$ consecutive integers, leaving at most one shorter block at the end. For a full block $m\le r<m+q$, the indices $i$ where some $d^L_{i,r}$ is nonzero number $O(L)$, since $q<L$ and at least one endpoint lies within $2L$ of $x_u$. For any such $i$ all right endpoints in the block lie within $2L+P+q$ of $x_u$. Writing $y_r=A_{i,r}+td_{i,r}$ gives
\[
 |y_{r+1}-y_r-u|
 =|p_{i+r}+t(z_{i+r+1}-z_{i+r})-u|
 \le C(P/s+H/L_0)=:\xi,\qquad q^2\xi=o(1).
\]
The $q$ phases therefore differ modulo one by at most $q\xi$ from the points of a translated $q$-grid in some order. On that grid the sum of $h$ has absolute value at most one by summing an arithmetic progression, with value zero for the sum if the grid contains an integer. At most two points can encounter a jump. Away from jumps the total change is at most $2q^2\xi$. Hence $\big|\sum_{r=m}^{m+q-1}h(y_r)\big|\le C$.

For each $i$ replace $w_rd^L_{i,r}$ by $w_md^L_{i,m}$ in the block. The error per term is $O(\alpha q/(Lm^2))$ by $|w_r-w_m|\ll q/m^3$, $|d^L_{i,m}|\le\alpha m/L$ and the Lipschitz bound $\alpha/L$. Applying the grid estimate to the common coefficient and summing the errors gives
\[
 \left|\sum_{r=m}^{m+q-1}w_r\sum_i d^L_{i,r}h(A_{i,r}+td_{i,r})\right|
 \ll\alpha\left(\frac{\min(m,L)}{m^2}+\frac{q^2}{m^2}\right).
\]
Here $m=R+1+jq$ and $q<R<L$ for large $s$. Integral comparison yields
\[
 \sum_{m<L}\frac1m\le\frac1R+\frac{\log(L/R)}q,\qquad
 \sum_{m\ge L}\frac{L}{m^2}\le\frac1L+\frac1q,\qquad
 \sum_m\frac{q^2}{m^2}\le\frac{q^2}{R^2}+\frac qR .
\]
The final incomplete block costs $O(\alpha qL/P^2)$ and the lengths beyond $P$ cost $O(\alpha L/P)$ by the support bound. These estimates are uniform in $t$, so the absolute contribution to $S_{u,L}$ beyond $R$ is at most
\begin{equation}\label{eq:eltlong}
 C\alpha\left(\frac{1+\log(L/R)}q+\frac qR+\frac LP\right).
\end{equation}

\emph{Summing the savings.}
Since $L\le2\sqrt{s}\,H s^{\ep\log 4}$ and $q\le s^\ep$, for all sufficiently large $s$ we have
\[
 \log(R/q)\ge H/5,\qquad q^2/R+qL/P=o(1),\qquad
 \log(L/R)\le\log\!\left(\frac{2qL^2}{\kappa s}\right)
 \le C_2\ep H+O_\kappa(1+\log H).
\]
For the first inequality the loss from $\tfrac12\log s$ is at most $(2+\log 4)\ep\log s+\log H+O_\kappa(1)$. The constants in \eqref{eq:eltshortsum} and \eqref{eq:eltlong} are independent of $\ep,\delta$. Choose $\ep$ so small that the term proportional to $\ep H$ in \eqref{eq:eltlong} costs at most $\alpha H/(20q)$. This proves \eqref{eq:eltgain} for large $s$, for instance with $c_1=1/10$.

Combining \eqref{eq:eltchange}, \eqref{eq:eltquadratic} and \eqref{eq:eltgain} gives
\[
 \mathcal D(z)\le CH^2+J_0 H^2(C\delta^2-c_1\delta)
                       \sum_{u=a/q}q^{-2}.
\]
Fix $\delta>0$ small enough that the coefficient in parentheses is negative. The number of reduced fractions in $[1/3,2/3]$ with denominator at most $X$ is at least $cX^2$ for large $X$. Indeed, before imposing coprimality there are $X^2/6+O(X)$ pairs. Subtracting the counts of pairs divisible by each $d\ge2$ removes at most
\[
 \frac{X^2}{6}\sum_{d\ge2}d^{-2}+O(X\log X),
\]
and the series is less than one. Partial summation now gives $\sum_{u=a/q}q^{-2}\gg\log Q_0$. Both $J_0$ and $\log Q_0$ are comparable to $H$ for the chosen $\ep$. Thus $\mathcal D(z)\le-cH^4$. By \eqref{eq:rounded} some phase gives $E_s(\eta)\le s\dd-c'H^4$. Applying \eqref{eq:bridge} to this diagram absorbs the $O(H^2)$ cost of prescribing the size and proves the proposition.
\end{proof}

\section{Integer slack and comparison of means}\label{sec:reduction}
Define the sawtooth $h(y)=1-2\{y\}$ off the integers and $h(y)=0$ at integers. For $k\in\Z$ put
\[
 J(k,y)=(k-y)^2-V(y)-h(y)(k-y).
\]
For $y\notin\Z$ this equals $(k-\floor y)(k-\floor y-1)$, and at an integer it equals $(k-y)^2$. In particular,
\begin{equation}\label{eq:slack}
 J(k,y)\ge\ind_{\{|k-y|\ge1\}},\qquad J(k,y)\ge (|k-y|-1)_+^2.
\end{equation}
For $i<j$ set $J_{ij}=J(k_{i,j-i},A_{i,j-i})$, extend symmetrically, and set $J_{ii}=0$. Write
\[
 \cJ_r=\sum_i J_{i,i+r},\qquad S=\sum_{r\ge2}w_r\cJ_r .
\]
All sums here converge absolutely since a nonzero term requires $D_i\ne D_{i+r}$ and $w_r\asymp r^{-2}$. At length one, positive slack counts holes on the filled tail and particles on the empty tail. The discrepancies at the inner ends of these tails give $\cJ_1\le2M$. We also have $\cJ_1\le \cJ_2\le S/w_2$. Pair each such hole with the preceding cell and each such particle with the next cell. These length-two intervals are distinct and have slack at least one.

\begin{lemma}[Prefix control]\label{lem:prefix}
Under the support condition of Proposition~\ref{prop:hook},
\[
                          M\ll H+\sqrt{HS}.
\]
\end{lemma}
\begin{proof}
Start with a site where $|D|=M$ and double the block to the right until the length is at least $64N$. Its final mean has absolute value at most $M/2$ by the support bound. For two consecutive children of length $l$, \eqref{eq:slack} bounds the difference of their means by
$1+(l^{-2}\sum_{i,j}J_{ij})^{1/2}$, summing across the children. Each pair occurs at most once, and $|i-j|<2l$. Telescoping through $O(H)$ steps and using Cauchy--Schwarz gives $M\ll H+\sqrt{HS}$. 
\end{proof}

\subsection{Comparison of means}
For a nonempty finite set $I\subset\Z$, let $m_I$ be the mean of $D_i$ on $I$ and $\ep_I$ the supremum over circular intervals, with arbitrary endpoint conventions, of the absolute difference between the empirical proportion of $\{D_i\}$ and the interval length. The fractional parts depend only on $\rho$ since the occupations are integral.

\begin{lemma}[Sharp comparison of means]\label{lem:means}
Let $i,j$ be independent random sites with any finitely supported laws, and let $\ep_i,\ep_j$ denote the circular interval discrepancies of $\{D_i\},\{D_j\}$ under these laws. For any $v\in\R$,
\begin{equation}\label{eq:sharp-means}
 \E J_{ij}\ge 2v\,\E(D_j-D_i)-v^2-2|v|(\ep_i+\ep_j).
\end{equation}
In particular, for uniform sampling on finite sets $I,F$, possibly overlapping,
\begin{equation}\label{eq:meangap}
 |m_I-m_F|\le\ep_I+\ep_F+
 \left(\frac1{|I||F|}\sum_{i\in I,j\in F}J_{ij}\right)^{1/2}.
\end{equation}
\end{lemma}
\begin{proof}
By symmetry take $v\ge0$. Put
\[
 L(t)=\sum_{n\ge1} n\big(2\ind_{\{t>n\}}+\ind_{\{t=n\}}\big).
\]
The explicit slack formula gives $J_{ij}=L(D_j-D_i)+L(D_i-D_j)$. We can couple $D_i$ to a variable $X$ uniform modulo one with $D_i\le X\le D_i+\ep_i$. Indeed let $F_i$ be the distribution function of $\{D_i\}$ and consider the values $F_i(t)-t$ and $F_i(t-)-t$ for $0\le t\le1$. They all lie in some $[a,b]$ of width at most $\ep_i$, since any difference is the signed error on an interval, with endpoints included or omitted. Given $\{D_i\}=t$ choose $U$ uniformly between $F_i(t-)$ and $F_i(t)$. Then $U$ is uniform on $[0,1]$ and $a\le U-t\le b$. Take $X=\floor{D_i}+U-a$. Independently use the upper endpoint of the analogous range for $D_j$ to couple it downwards to $Y$ with $D_j-\ep_j\le Y\le D_j$, uniform modulo one. Monotonicity gives $\E J_{ij}\ge\E L(Y-X)$.

For independent variables uniform modulo one, the latter expectation at prescribed means is minimized by uniform variables on unit intervals centered at their means. To see this, fix $Y$ and put $f(x)=\E L(Y-x)$. The increment $f(x+1)-f(x)$ is nondecreasing in $x$ because $L(t+1)-L(t)$ is nondecreasing in $t$, including at ties. Put $a=\E X-1/2$. Subtracting $(f(a+1)-f(a))x$ from $f(x)$ gives a function whose minimum on every coset of $\Z$ is attained in $[a,a+1)$. Replacing $X$ by its representative there preserves its mean and cannot increase the expectation. Repeat for $Y$.

If the resulting mean difference $t=\E Y-\E X$ is nonnegative, then $Y-X>-1$ almost surely. Thus $L(Y-X)$ equals the full slack, given by
$(Y-X)^2-V(X-Y)-h(X-Y)(Y-X)$. Its expectation is $t^2$, since the variance of the difference is $1/6$, the mean of $V$ is $1/6$, and the linear term has zero expectation by conditioning separately on each variable. For $t<0$ use nonnegativity. Hence $\E J_{ij}\ge t_+^2\ge2vt-v^2$, proving \eqref{eq:sharp-means}.
Optimizing over $v$ gives $(|\E(D_j-D_i)|-\ep_i-\ep_j)_+^2\le\E J_{ij}$, which yields \eqref{eq:meangap}.
\end{proof}

\subsection{A dyadic pairing}
Take $B=\floor s$ and define the actual coefficient sequence
\begin{equation}\label{eq:U}
 U_j=A^*_j=\sum_{r=2}^B w_r\sum_{a=0}^{r-1} h(A_r(j-a)).
\end{equation}
For any finitely supported sequence $W$ write
\[
 \cQ(W)=\sum_{d\ge1}\frac1{d^2}\sum_j|W_{j+d}-W_j|^2,\qquad
 b_l(j;W)=\tfrac12(W_{j-l}-2W_j+W_{j+l}).
\]
Let $I^-_{j,l}=[j-l+1,j]\cap\Z$ and $I^+_{j,l}=[j+1,j+l]\cap\Z$. Define
\[
 \ep_l(j)=\ep_{I^-_{j,l}}+\ep_{I^+_{j,l}},\qquad
 \cT(W)=\sum_{l=1,2,4,\ldots}\frac1{2l}\sum_j |b_l(j;W)|\ep_l(j).
\]
The two estimates proved in Sections~\ref{sec:quadratic} and \ref{sec:discrepancy} are
\begin{equation}\label{eq:target}
                  \boxed{\ \cQ(U)\ll H^4,\qquad \cT(U)\ll H^4.\ }
\end{equation}
The first holds for any contiguous range of lengths in \eqref{eq:U}, in particular for all lengths exceeding $s^{1/3}$.

\begin{proposition}\label{prop:pair}
For every such diagram,
\begin{equation}\label{eq:pair}
 \sum_{r\ge2}w_rY_r\ge \tfrac12 S-C\big(1+\cQ(U)+\cT(U)\big).
\end{equation}
\end{proposition}
\begin{proof}
Set $g_i=W_{i-1}-W_i$. Partition $\Z$ into nested blocks of sizes $1,2,\ldots,2^m$ (powers of two), translating the whole grid uniformly modulo $2^m$. On a parent with children $I^-_{j,l},I^+_{j,l}$, replacing parent by child means of $D$ in the pairing with $g$ changes it by $b_l(j;W)(m_{I^-_{j,l}}-m_{I^+_{j,l}})$. The coarsest pairing is bounded by $2^{-m}\|g\|_1\|D\|_1$. For each translation every pair occurs across at most one pair of children, giving
\[
 \sum_{\rm parents}\frac1{l^2}\sum_{i\in I^-_{j,l},\,i'\in I^+_{j,l}}J_{ii'}
                     \le 4(S+\cJ_1).
\]
A particular split occurs with probability $1/(2l)$. The expected sum of the squared coefficients is bounded by
\begin{equation}\label{eq:haar}
            \sum_{l\ {\rm dyadic}}\frac1{2l}\sum_j|b_l(j;W)|^2\ll\cQ(W).
\end{equation}
Indeed, with $E_d=\sum_j|W_{j+d}-W_j|^2$ the inner sum is at most $E_l$. Average $E_l\le2E_d+2E_{d-l}$ over $2l\le d<3l$ and use bounded overlap of $[l,3l)$.
Lemma~\ref{lem:means}, Cauchy--Schwarz over parents and translations, and passage to the limit give
\[
 \left|\sum_i g_iD_i\right|\le \cT(W)+C\sqrt{\cQ(W)S} .
\]
When $W=U$ the pairing is $\sum_{2\le r\le B}w_r\sum_i h(A_{i,r})(D_{i+r}-D_i)$ by telescoping. For $r>B$, put $d=k-y$. Completing the square gives
\[
 d^2-V(y)-\tfrac34 J(k,y)
    =\tfrac14(d+3h(y)/2)^2-\tfrac14 V(y)-\tfrac9{16}h(y)^2
    \ge-\ind_{\{y\notin\Z\}} .
\]
Only $O(s)$ starts have nonintegral mean at each tail length. The resulting loss is $O(1)$ and at least three quarters of the total slack remain before estimating the pairing. Spend at most $S/4$ on its square root by Young's inequality to get \eqref{eq:pair}.
\end{proof}

\begin{corollary}\label{cor:upper}
Assuming \eqref{eq:target}, every diagram of size $N$ satisfies
\begin{equation}\label{eq:coercive}
                E_s(\eta)\ge s\dd+cS-CH^4 .
\end{equation}
In particular $R_N\ll H^4$.
\end{corollary}
\begin{proof}
A partition of $N$ has all changes within $[-N,N]$. Apply \eqref{eq:expansion} and \eqref{eq:pair}, then absorb the $O(M)$ term by Lemma~\ref{lem:prefix} and Young's inequality. Use \eqref{eq:stirling} at a maximizer.
\end{proof}

\section{The fourth power in the constant-density model}\label{sec:flux}
At constant density $u$ the coefficient in \eqref{eq:U} becomes $\sum_{r=2}^B r w_r h(ru)$. We call its $L^2(\R/\Z)$ limit $\Phi$. Let $\widehat G(n)=\int_0^1G(u)e(-nu)\,du$. For $n\ne0$ the formula $\widehat h(n)=1/(\pi\mathrm i n)$ gives
\begin{equation}\label{eq:flux}
 \widehat\Phi(n)=\frac1{\pi\mathrm i n}\sum_{\substack{r\mid |n|\\r\ge2}}r^2w_r
      =\frac{\tau(|n|)+O(1)}{\pi\mathrm i n},\qquad \widehat\Phi(0)=0,
\end{equation}
where $\tau(n)$ counts positive divisors. Here $r^2w_r=1+O(r^{-2})$. The same majorant $C\tau(|n|)/|n|$ works for every partial sum. Square summability and hence the asserted convergence follow from the next calculation.

\begin{lemma}\label{lem:divisor}
For $X\ge2$,
\begin{equation}\label{eq:tau}
 \sum_{n\le X}\frac{\tau(n)^2}{n}=\frac{(\log X)^4}{4\pi^2}+O(\log^3(2X)).
\end{equation}
\end{lemma}
\begin{proof}
Write two ordered divisors as $ga,gb$ with $(a,b)=1$. Their least common multiple is $gab$. Removing coprimality by the M\"obius function gives
\[
 \sum_{\substack{gabk\le X\\(a,b)=1}}\frac{1}{gabk}
 =\sum_{d\le\sqrt X}\frac{\mu(d)}{d^2}
                       \sum_{gabk\le X/d^2}\frac1{gabk}.
\]
The four-variable sum through $Y$ is $(\log Y)^4/24+O(\log^3(2Y))$. This follows by successive summation using
$\sum_{j\le Y}j^{-1}\log^m(Y/j)=(\log Y)^{m+1}/(m+1)+O(\log^m(2Y))$
by integral comparison. Use $\sum d^{-2}\mu(d)=6/\pi^2$ and $\sum d^{-2}\log(2d)<\infty$.
\end{proof}

\begin{lemma}[Change of variables and sampling]\label{lem:transfer}
Let $G$ be smooth and one-periodic with $G(0)=0$. Set $F(x)=G(\rho(x))$ and $F_j=\int_j^{j+1} F(x)\,dx$. Then
\[
 \iint_{\R^2}\frac{|F(x)-F(y)|^2}{(x-y)^2}\,dx\,dy
 =4\pi^2\sum_n|n|\,|\widehat G(n)|^2+
 O\left(\int_0^1\frac{|G(u)|^2}{u(1-u)}\,du\right).
\]
The discrete cost $\cQ((F_j)_j)$ is at most a constant times the double integral.
\end{lemma}
\begin{proof}
Outside $[-2s,2s]$ we have $F=0$. Integrating in the exterior variable gives a bound of order $\int|G(u)|^2/[u(1-u)]\,du$. Indeed for $x=2s\cos(\pi u)$ the transformed measure is
$|dx|((2s-x)^{-1}+(2s+x)^{-1})=2\pi\,du/\sin(\pi u)$.
For the two interior variables $x=2s\cos(\pi u),\,y=2s\cos(\pi v)$ put $\alpha=\pi(u+v)/2$, $\beta=\pi(u-v)/2$. Then
\begin{equation}\label{eq:kernel}
 \frac{|dx\,dy|}{(x-y)^2}=\frac{\pi^2}4
       \big(\csc^2\beta-\csc^2\alpha\big)\,du\,dv .
\end{equation}
The circle kernel is $\pi^2\csc^2(\pi(u-v))=(\pi^2/4)(\csc^2\beta+\sec^2\beta)$. The nonnegative difference of the kernels integrates in $v$ to $O(1/[u(1-u)])$ by the elementary primitives. Use symmetry and $|G(u)-G(v)|^2\le2|G(u)|^2+2|G(v)|^2$. Orthogonality gives
\begin{equation}\label{eq:circle}
 \int_0^1\int_0^1\frac{\pi^2|G(u)-G(v)|^2}{\sin^2(\pi(u-v))}\,du\,dv
       =4\pi^2\sum_n|n|\,|\widehat G(n)|^2
\end{equation}
since $\int_0^1|\sin(\pi nt)/\sin(\pi t)|^2dt=|n|$. Finally apply Jensen's inequality to two distinct unit cells, on which $|x-y|\le2|i-j|$.
\end{proof}

\begin{proposition}[Truncated flux]\label{prop:flux}
Let $\Phi_X$ retain the harmonics $0<|n|\le X$ of $\Phi$ and $F_{s,X}=\Phi_X\circ\rho$. Uniformly in $s>0$,
\begin{align*}
 \sum_{0<|n|\le X}|n|\,|\widehat\Phi(n)|^2
         &=\frac{(\log X)^4}{2\pi^4}+O(\log^3(2X)),\\
 \iint_{\R^2}\frac{|F_{s,X}(x)-F_{s,X}(y)|^2}{(x-y)^2}\,dx\,dy
         &=\frac{2}{\pi^2}(\log X)^4+O(\log^3(2X)).
\end{align*}
\end{proposition}
\begin{proof}
Use \eqref{eq:flux} and \eqref{eq:tau} for the first equality. The bounded coefficient error costs $O(\sum_{n\le X}\tau(n)/n)=O(\log^2(2X))$. For the second, write
\[
 \Phi_X(u)=\frac2\pi\sum_{2\le r\le X}r w_r
                  \sum_{k\le X/r}\frac{\sin(2\pi kru)}k .
\]
The inner sum is bounded uniformly. If $\delta=\dist(ru,\Z)>0$, split at $1/\delta$, using the bound $2\pi\delta$ per term before the split and partial summation with the geometric sum afterwards. At $\delta=0$ the sum vanishes. Thus $\|\Phi_X\|_\infty\ll\log(2X)$ and $\|\Phi_X'\|_\infty\ll X\log(2X)$. Since $\Phi_X$ vanishes at the endpoints, splitting at distance $1/X$ from each gives an $O(\log^3(2X))$ error in Lemma~\ref{lem:transfer}.
\end{proof}

The leading constants in this proposition refer to a frequency cutoff of a constant-density model. The next two sections return to the actual coefficient $U$, which averages different interval means even at one fixed site.

\section{The quadratic estimate for all interval lengths}\label{sec:quadratic}

For a block of lengths $R\le r<2R$, the midpoint approximation to $A_r$ is effective sufficiently far from the edges. Its integrated error becomes too large on the whole profile when $R^3>s$. We use a different estimate on the portion where the approximation loses precision. There the phases at two distinct lengths separate fast enough to give cancellation in mean square.

\begin{proposition}\label{prop:quadratic}
Let $U^{\mathcal I}$ denote \eqref{eq:U} restricted to any interval $\mathcal I$ of lengths in $[2,B]$. Then $\cQ(U^{\mathcal I})\ll H^4$. In particular the same bound holds for the contribution of $r>s^{1/3}$ alone.
\end{proposition}

Write $\|W\|_{\cQ}=\cQ(W)^{1/2}$ and $\Delta W(j)=W(j)-W(j-1)$. By the triangle inequality it suffices to show $\|U^{\mathcal I}\|_{\cQ}\ll H$ for $\mathcal I=[a,b]\cap\Z$ with $R\le a\le b<2R$. We use
\begin{equation}\label{eq:qsplit}
 \cQ(W)\ll R\|\Delta W\|_2^2+R^{-1}\|W\|_2^2 .
\end{equation}
Indeed a shift difference by $v$ has $\ell^2$ norm at most $\min(v\|\Delta W\|_2,2\|W\|_2)$. Split the defining sum at $v=R$.

\subsection{The centered coefficient}
Set $c_r=\floor{r/2}$ and
\[
 E_r(i)=h(A_r(i))-\int_0^1 h\big(r\rho(i+c_r+v)\big)\,dv .
\]
First replace $h(A_r(i))$ by the integral in this formula. For $a\le t\le b$ put
\[
 G_t(u)=\sum_{r=a}^t r w_r h(ru),\qquad V_t(j)=\int_j^{j+1}G_t(\rho(x))\,dx.
\]
We claim $\|V_t\|_{\cQ}\ll H$ uniformly. Truncate $G_t$ at Fourier frequency $X=\lceil s^3\rceil$, calling the resulting polynomial $G_{t,X}$. As $r^2w_r\ll1$, its coefficients satisfy
\begin{align*}
 \sum_n |n|\,|\widehat G_{t,X}(n)|^2
 &\ll\sum_{n=1}^X\frac1n\left(\sum_{\substack{a\le r\le t\\r\mid n}}1\right)^2\\
 &\ll\log(2X)\sum_{R\le r,r'<2R}\frac{\gcd(r,r')}{rr'}\ll H^2 .
\end{align*}
The common multiples contribute a harmonic sum divided by the least common multiple. Grouping by the greatest common divisor $g$ and dropping coprimality bounds the double sum by
\[
 \sum_{g\le2R}\frac1g\left(\sum_{R/g\le j<2R/g}\frac1j\right)^2\ll H ,
\]
where the inner harmonic sum over positive integers is bounded uniformly.

The sine sums $\sum_{k\le y}\sin(2\pi k u)/k$ are uniformly bounded, by splitting at $1/\dist(u,\Z)$ and using the geometric sum on the tail. Since $\sum_{r=a}^t r w_r\ll1$, we obtain $\|G_{t,X}\|_\infty\ll1$ and, by differentiation, $\|G_{t,X}'\|_\infty\ll X$. The polynomial vanishes at both endpoints. Splitting at distance $X^{-1}$ from them gives
\[
 \int_0^1\frac{|G_{t,X}(u)|^2}{u(1-u)}\,du\ll\log(2X).
\]
Lemma~\ref{lem:transfer} now gives the asserted seminorm bound for the truncated cell averages. For each $h(ru)$ the omitted harmonics have $L^2(\R/\Z)$ norm $O(\sqrt{r/X})$. Thus $\|G_t-G_{t,X}\|_{L^2(\R/\Z)}^2\ll R/X$. Both functions vanish at $0,1$, so the substitution $x=2s\cos(\pi u)$ and Jensen's inequality bound the squared $\ell^2$ error of the cell averages by $CsR/X\ll1$. This proves the claim since $\cQ(W)\ll\|W\|_2^2$.

Let $P_r$ average the shifts by $c_r-v$, $0\le v<r$ integral. These sets of shifts are nested and grow by one site. Hence $\|P_r\|\le1$ and $\|P_r-P_{r+1}\|\le2/(r+1)$ in the seminorm, by translation invariance. With $V_{a-1}=0$, the centered coefficient is
\[
 \sum_{r=a}^b P_r(V_r-V_{r-1})
       = P_bV_b+\sum_{r=a}^{b-1}(P_r-P_{r+1})V_r .
\]
Its seminorm is therefore $O(H)$.

\subsection{The two endpoint sums}
For $\sigma=0,1$ set
\[
 F_t^\sigma(j)=\frac1R\sum_{r=a}^t E_r(j-\sigma r),\qquad a\le t\le b .
\]
The key estimate is
\begin{equation}\label{eq:qend}
                   \|F_t^\sigma\|_2^2\ll R H^2 .
\end{equation}
Uniformity in $t$ here means a bound for each partial sum. The two choices of $\sigma$ are needed because differencing the interval average leaves a term at each end.

Put $d(x)=2s-|x|$. For a large absolute constant $C_0$ use the cutoff
\[
                     D_*=\max(C_0 R,R^4/s).
\]
Outside $[-2s,2s]$ and farther than $C_0 R$ from it the errors vanish. The strips $|d(j)|\le C_0R$ contribute $O(R)$ to \eqref{eq:qend} by boundedness.

\emph{Interior comparison.}
On $d(j)>D_*$ we show, for either endpoint,
\begin{equation}\label{eq:qinside}
   \sum_{d(j)>D_*}|E_r(j-\sigma r)|
        \ll R+\frac{R^3}{\sqrt{sD_*}}\ll R .
\end{equation}
The assertion is vacuous if $D_*\ge2s$. Both $h(A_r(x))$ and $h(r\rho(x))$ have total variation $O(r)$ by monotonicity of their arguments. Passing to unit cell averages in the first term and replacing $c_r$ by $r/2$ in the second thus cost $O(R)$ in $\ell^1$. For the latter change one integrates the translation difference of a function of bounded variation over disjoint cells.

We are left with the real integral of $|h(\alpha(x))-h(\gamma(x))|$ over a subset of $d(x)>D_*/2$, where
\[
 \alpha(x)=A_r(x-r/2),\qquad \gamma(x)=r\rho(x).
\]
For every $x$ with $d(x)>D_*/3$ we have $d(x+v)\asymp d(x)$ for $|v|\le r/2$, since $D_*\ge C_0R$. On this larger region, symmetry of the interval and the bound on $\rho''$ give
\[
 |\alpha(x)-\gamma(x)|\ll\frac{r^3}{\sqrt s\,d(x)^{3/2}} .
\]
Its integral is $O(R^3/\sqrt{sD_*})$, controlling the linear part of the sawtooth. For a jump at $1\le m<r$, let $x_m=2s\cos(\pi m/r)$ and $\alpha(y_m)=m$. Monotonicity gives $|x_m-y_m|\le r/2$. A jump affecting the integral requires $d_m=d(x_m)>D_*/3$. On the segment between $x_m$ and $y_m$, $|\alpha'|\gg r/\sqrt{s d_m}$. The preceding Taylor estimate at $x_m$ gives $|x_m-y_m|\ll r^2/d_m$. The two level indicators differ only between these points, apart from null sets. Since $d_m\asymp s\min(m,r-m)^2/r^2$, their total cost is
\[
 \sum_{d_m>D_*/3}|x_m-y_m|
 \ll\frac{r^4}{s}
       \sum_{\substack{k\ge1\\ k\ge c r\sqrt{D_*/s}}}k^{-2}
 \ll\frac{r^3}{\sqrt{sD_*}} .
\]
Neither endpoint level occurs here. This proves \eqref{eq:qinside}, and boundedness then gives a contribution $O(R)$ to \eqref{eq:qend} by Cauchy--Schwarz in $r$.

\emph{Mean square near the edges.}
The remaining region $C_0R<d(j)\le D_*$ is present only if $D_*=R^4/s>C_0R$. Divide it on each side of zero into shells $d\le d(x)<2d$, starting at $C_0R$ and doubling, clipping the last shell at $D_*$ and the center. Write $I$ for such a real interval and set $L=\sqrt{sd}$, $P=d/L$. We have $L\le R^2$, $d\le\sqrt2 L$, and throughout the $3R$ enlargement of $I$,
\begin{equation}\label{eq:qscape}
  -\rho'(x)\asymp L^{-1},\qquad
  |\rho^{(m)}(x)|\ll L^{-1}d^{1-m}\quad(m=2,3).
\end{equation}
These estimates follow from $-\rho'(x)=1/(\pi\sqrt{4s^2-x^2})$.

For fixed $\sigma$ and $0\le v\le1$, consider either family
\[
 \phi_r(x)=A_r(x-\sigma r)
 \quad\text{or}\quad
 \phi_r(x)=r\rho(x+c_r-\sigma r+v).
\]
For each family $|\phi_r'|\asymp R/L$ and, when $r\ne r'$,
\begin{equation}\label{eq:qdiff}
 |(\phi_r-\phi_{r'})'|\asymp |r-r'|/L,\qquad
 |(\phi_r-\phi_{r'})''|\ll |r-r'|/(Ld).
\end{equation}
For the integrals subtract the two nested intervals with one common endpoint. For the second family write $z_r=c_r-\sigma r+v$, so $|z_r-z_{r'}|\le |r-r'|$. The first derivative difference is
$(r-r')\rho'(x+z_r)+O(R|r-r'|/(Ld))$, with the error absorbed by taking $C_0$ large. The second derivative estimate follows similarly using $\rho'''$.

Choose $K=\floor{c L/R}$ for a sufficiently small absolute $c>0$. Since $L/R\ge d/(\sqrt2 R)\ge C_0/\sqrt2$, taking $C_0$ large ensures $K\ge2$ and $K\asymp L/R$. For $1\le k\le K$ and $r\ne r'$ put $f=k(\phi_r-\phi_{r'})$ and $\delta=k|r-r'|/L$. Then the successive increments $f(j+1)-f(j)$ on $I$ have one sign, magnitude comparable to $\delta$ and at most $1/2$, and total variation $O(\delta)$ by \eqref{eq:qdiff}. Consequently
\[
 \left|\sum_{j\in I\cap\Z}e(f(j))\right|\ll\delta^{-1}.
\]
Indeed write $e(f(j))$ as $(e(f(j))-e(f(j+1)))/(1-e(f(j+1)-f(j)))$ up to the last site. The reciprocal denominator has supremum and variation $O(\delta^{-1})$. Sum by parts. Squaring the partial sum, separating the diagonal and summing $1/|r-r'|$ off the diagonal gives
\begin{equation}\label{eq:shellq}
 \sum_{j\in I\cap\Z}
 \left|\frac1R\sum_{r=a}^t e(k\phi_r(j))\right|^2
 \ll\frac dR+\frac{LH}{kR}.
\end{equation}

Let $h_K$ be the Fej\'er mean of degree $K$ of $h$. It has zero mean, coefficients $O(1/|k|)$ for $0<|k|\le K$, supremum at most one and variation at most that of $h$, by convolution with a probability density. For $q=|h-h_K|$ we have $\|q\|_1\ll\log(2K)/K$ on the circle. Indeed $\|h(\cdot+u)-h\|_1\ll |u|$ for $|u|\le1/2$, and the Fej\'er kernel is $O(\min(K,1/(Ku^2)))$ there. Monotonicity of $\phi_r$ gives
\begin{equation}\label{eq:qfejer}
 \sum_{j\in I\cap\Z} q(\phi_r(j))
 \ll(1+dR/L)\left(1+\frac{L\log(2K)}{RK}\right)
 \ll (1+dR/L)H .
\end{equation}
In fact $\phi_r(I)$ meets $O(1+dR/L)$ unit periods. The integral over each preimage costs $O((L/R)\|q\|_1)$ and the passage to lattice points costs $O(1)$ per period by total variation. This includes exact integer values of the phase.

Using \eqref{eq:shellq} and the triangle inequality in $\ell^2$ for the Fourier polynomial costs at most
\[
 C\sum_{k=1}^K\frac1k\left(\sqrt{d/R}+\sqrt{LH/(kR)}\right)
       \ll H\sqrt{d/R}+\sqrt{LH/R}
\]
in norm. By boundedness and Cauchy--Schwarz, \eqref{eq:qfejer} bounds the squared norm of the averaged error by $C(1+dR/L)H$. Thus either family satisfies
\[
 \sum_{j\in I\cap\Z}
 \left|\frac1R\sum_{r=a}^t h(\phi_r(j))\right|^2
 \ll \frac{dH^2}{R}+\frac{LH}{R}+(1+dR/L)H .
\]
Integrate the second family in $v$ using Jensen's inequality. The quantities $d,L,d/L$ all increase geometrically over the shells and have respective maxima $O(R^2),O(R^2),O(1)$. There are $O(H)$ shells. Adding the interior and boundary estimates proves \eqref{eq:qend}.

\begin{proof}[Proof of Proposition~\ref{prop:quadratic}]
It remains to restore the errors. Let $T_r$ be the average over the shifts $0,-1,\ldots,1-r$ and put
\[
 W(j)=\sum_{r=a}^b r w_r T_r E_r(j),\qquad
 \Delta W(j)=\sum_{r=a}^b w_r\big(E_r(j)-E_r(j-r)\big).
\]
The scalar sequences $Rr w_r$ and $R^2w_r$ have bounded supremum and total variation on the block, by differentiation of $w_r$. The operators $T_r$ are contractions on $\ell^2$ and $\|T_{r+1}-T_r\|\le2/(r+1)$. Summation by parts with $F_t^0$ and operator coefficients $Rr w_rT_r$ gives $\|W\|_2\ll\sqrt R H$. For $R\Delta W$ use $F_t^0-F_t^1$ and coefficients $R^2w_r$ to obtain $\|\Delta W\|_2\ll H/\sqrt R$. Now \eqref{eq:qsplit} gives $\|W\|_{\cQ}\ll H$. Adding the centered coefficient and summing the seminorms over the $O(H)$ blocks proves the proposition.
\end{proof}

\section{Discrepancy at the jumps}\label{sec:discrepancy}

\begin{proposition}\label{prop:T}
For the actual coefficient $U$ in \eqref{eq:U},
\[
              \cT(U)\ll H^4+H^{3/2}\sqrt{\cQ(U)}\ll H^4.
\]
\end{proposition}

We give the proof in steps. The split into low and high frequencies depends on the observation length $l$ and the distance to an edge. In particular it is independent of the interval length $r$ in $U$. This lets us keep the entire coefficient together when applying \eqref{eq:haar} at high frequencies.

\subsection{Two elementary exponential sum bounds}\label{old:8.1}
For any $l$ points $z_i$ on the circle, their interval discrepancy is bounded by
\begin{equation}\label{eq:ET}
 C\left(\frac1l+\sum_{1\le k\le l}\frac1k
               \left|\frac1l\sum_i e(kz_i)\right|\right).
\end{equation}
Here is a proof of the Erd\H os--Tur\'an inequality in this form. Take the periodic primitive $F$ of the empirical measure minus Lebesgue measure. Its oscillation, including the one-sided limits at jumps, is the discrepancy. Let $K_l$ be the Fej\'er kernel of degree $l$, normalized to mass one. Its mass within $a=C_1/l$ of zero is at least $3/4$ for large fixed $C_1$, by the bound $K_l(x)\ll1/(l\dist(x,\Z)^2)$. We may assume $a<1/4$, adjusting the constant for smaller $l$. For points $x,y$ near a maximum and minimum of $F$, compare $F*K_l$ at $x+a$ and $y-a$. A forward shift by $v>0$ decreases $F$ by at most $v$, and a backward shift increases it by at most $v$. The kernel mass inside the indicated arc thus gives a difference at least $\operatorname{osc} F-4a$ per unit mass in the limit. The remainder costs at most $\operatorname{osc} F$ per unit mass. Hence $\operatorname{osc} F\le 2\operatorname{osc}(F*K_l)+O(1/l)$. The nonconstant Fourier coefficients of $F$ have modulus $|\sum_i e(kz_i)|/(2\pi l|k|)$, proving \eqref{eq:ET}.

If $\phi'$ is monotone on an interval and stays in $[m+\delta,m+1-\delta]$ for some integer $m$ and $0<\delta\le1/2$, then
$|\sum_n e(\phi(n))|\ll1/\delta$ over the integers there. Indeed the successive increments are monotone in the same range. Sum the differences $e(\phi(n))-e(\phi(n+1))$ by parts after dividing by $1-e(\phi(n+1)-\phi(n))$. The reciprocal has supremum and variation $O(1/\delta)$ by the cotangent formula. The final endpoint costs at most one. If $|\phi''|\asymp\lambda>0$ with fixed sign on an interval of length at most $l$, this gives
\begin{equation}\label{eq:vdC}
             \left|\sum_n e(\phi(n))\right|
                   \ll l\sqrt\lambda+1/\sqrt\lambda .
\end{equation}
For $\lambda\ge1/16$ the trivial bound suffices. Otherwise cut the derivative range at distance $\sqrt\lambda$ from the integers. There are $O(1+l\lambda)$ pieces. Each near piece has length $O(1/\sqrt\lambda)$, and the preceding first derivative argument applies to each intervening piece.

\subsection{Density ranges and rational centers}
Write $U=\sum_R U_R$, restricting \eqref{eq:U} to $R\le r<2R$ and $r\le B$ in each dyadic block. Directly from the moving sum,
\begin{equation}\label{eq:sup}
 \|U_R\|_\infty\ll1,\qquad
 \|U_R(\cdot+1)-U_R\|_\infty\ll R^{-1},\qquad
 \frac{|b_l(j;U_R)|}{l}\ll\frac1{\max(l,R)} .
\end{equation}
The support lies in $[-2s-2R,2s+2R]$. Thus $\|U\|_1\ll sH$, and $l>s$ costs $O(H)$ in $\cT$. Fix a dyadic $l\le s$.

Split the bulk into one-sided ranges $\mathcal I$ with $d\le 2s-|j|<2d$ for dyadic $d$, treating positive and negative sides separately. In the estimates for discrepancy use only ranges with $d\ge C_0 l$ for a sufficiently large absolute constant $C_0$. On each put
\[
             P=\sqrt{d/s},\qquad \Lambda=\sqrt{sd},\qquad p_j^*=\rho(j).
\]
Thus $d=P\Lambda$, $\min(p_j^*,1-p_j^*)\asymp P$ and $-\rho'(x)\asymp 1/\Lambda$ within a small fixed multiple of $d$ of the range. Each side has $O(H)$ relevant ranges and $\sum P,\sum\sqrt P\ll1$ on it.

A primitive of $-\rho$ at the integers agrees with $D_j$ modulo one up to a constant, by integrality of the occupations. Apply \eqref{eq:ET} to the two blocks in $\ep_l(j)$. Let $E_k(j)$ denote the larger modulus of the two normalized exponential sums. In a dyadic frequency block $K\le k<2K$ (written $k\asymp K$ below), $k\le l$, let $a_k$ be a nearest integer to $kp_j^*$ and $h_k=|p_j^*-a_k/k|$. From the derivative tests,
\begin{align}
 E_k(j)&\ll\sqrt{K/\Lambda}+\sqrt{\Lambda/K}/l,\label{eq:secondT}\\
 E_k(j)&\ll\min(1,1/(lK h_k))\qquad(h_k\ge C_2 l/\Lambda).\label{eq:firstT}
\end{align}
For the second bound the variation of the phase derivative about its value at $j$ is $O(k l/\Lambda)$, less than half its distance to the integers for large $C_2$. The first bound uses the second derivative of the primitive.

We record the counting convention used below. Choose $c_0>0$ small. If $h_k<c_0P$, the reduced fraction $b/q=a_k/k$ is strictly between zero and one, with $\min(b/q,1-b/q)\asymp P$. In a dyadic denominator range $Q\le q<2Q$ there are $O(PQ^2)$ such fractions, by counting positive numerators from the nearer endpoint. Distinct ones are separated by at least $1/(4Q^2)$. A fixed fraction receives weight at most $C/Q$ from $\sum_{k\asymp K}1/k$, since $q\mid k$ and $q\le2K$. Let $N_{Q,t}(j)$ be the number of these fractions within $t$ of $p_j^*$, allowing the whole indicated range of numerators. We have
\begin{equation}\label{eq:pack}
 \sup_j N_{Q,t}(j)\ll1+Q^2t,\qquad
 \sum_{j\in\mathcal I} N_{Q,t}(j)\ll P Q^2\Lambda t\quad(\Lambda t\ge1).
\end{equation}
The second bound follows by inverting the slope on $\mathcal I$ and counting lattice sites.

\subsection{High frequencies in mean square}\label{old:8.3}
Let $F_l(j)$ be the sum of $\sum_{k\asymp K,\,k\le l} E_k(j)/k$ over dyadic $K>\Lambda/l^2$ in the indicated ranges. Put $F_l=0$ elsewhere. We claim
\begin{equation}\label{eq:F}
                     \left(\frac1l\sum_j F_l(j)^2\right)^{1/2}\ll H .
\end{equation}
Below, the norm on a range is $\|f\|_{l,\mathcal I}=(l^{-1}\sum_{j\in\mathcal I}|f(j)|^2)^{1/2}$.
For $K\ge\Lambda/l$, \eqref{eq:secondT} gives norm $O(\sqrt{P K/l})$ on the range. Summing these dyadic $K$ costs $O(\sqrt P)$.

For $\Lambda/l^2<K<\Lambda/l$, put $A=\sqrt{\Lambda/K}/l<1$. The terms with $h_k\ge c_0P$ are bounded by $C/(l K P)$ after summing the block, by \eqref{eq:firstT} and $d\ge C_0 l$. Choose $C_0$ large in relation to $C_2/c_0$. Summed over these $K$ the pointwise cost is $O(l/(\Lambda P))$, hence the norm is $O(\sqrt{l/d})$. For the nearer terms, \eqref{eq:secondT} and \eqref{eq:firstT} yield
\[
                 E_k(j)\ll A\min(1,l/(\Lambda h_k)).
\]
Indeed $1/(lK)\le A l/\Lambda$ in this regime. At zero distance we take the minimum to be one. Majorize by dyadic bands $t=2^v l/\Lambda$, with weights $C A2^{-v}$, from $v=0$ up to the first $t\ge c_0P$. By \eqref{eq:pack} the contribution at $Q,t$ has norm at most
\[
 \frac{C A2^{-v}}{Q}
 \left(\frac{(1+Q^2t)P Q^2\Lambda t}{l}\right)^{1/2}
 \ll \sqrt P\, A\big(2^{-v/2}+Q\sqrt{l/\Lambda}\big).
\]
Summing over $v$ and dyadic $Q\le2K$ gives
$O(H\sqrt P\,(A+\sqrt{K/l}))$.
Both terms sum geometrically over the indicated $K$, from opposite ends. Finally $\sum_d\sqrt{l/d}\ll1$ and $\sum_d\sqrt P\ll1$, proving \eqref{eq:F}.

Let $L_l(j)$ be the complementary sum over $K\le\Lambda/l^2$, plus $1/l$, capped at one. Put $L_l(j)=1$ outside the indicated ranges. As $\ep_l(j)\le2$, we have
$\ep_l(j)\ll F_l(j)+L_l(j)$. By \eqref{eq:haar}, \eqref{eq:F} and Cauchy--Schwarz, the full contribution from $F_l$, summed over $l\le s$, is
\begin{equation}\label{eq:highcost}
 \sum_{l\le s\ {\rm dyadic}}\frac1l\sum_j|b_l(j;U)|F_l(j)
                \ll \sqrt{\cQ(U)}\,H^{3/2}.
\end{equation}

\subsection{How much of a second difference lies near a rational slope?}
We now split into $R$ blocks for the low contribution. Write
$\mu_j=|b_l(j;U_R)|/l$ and $m_0=\min(l,R)$. Regions outside the bulk and those with $d<C_0\max(R,l)$ cost $O(1)$ per $R,l$, by the support and \eqref{eq:sup}, since $L_l\le1$. Work on a remaining range $\mathcal I$. In the formulas below $\sum_r$ is restricted to this $R$ block.

Put $H_r(n)=h(A_r(n))$. A first difference of $U_R$ is
\[
 U_R(n)-U_R(n-1)=\sum_r w_r\big(H_r(n)-H_r(n-r)\big).
\]
Each $A_r$ decreases, with $|A_r'|\ll R/\Lambda$ in the enlarged range. Each crossing $A_r(y)=m$, $1\le m<r$, contributes a jump of magnitude two, with half weight at a tied endpoint. If $l\le R$, subtract two such first differences $l$ sites apart and average over $l$ starts. If $l>R$, use each first difference directly, comparing $H_r(n)$ to $H_r(n-r)$. The smooth parts in either case cost at most $C m_0/\Lambda$ per site. In the first case each crossing can affect only $O(l)$ sites near $y$ or $y+r$, with weight $O(R^{-2})$ per site. In the second, at most $O(R)$ starts per crossing enter the average at one site, giving weight $O(1/(Rl))$ on $O(l)$ sites. Thus for any subset $E\subset\mathcal I$,
\begin{equation}\label{eq:atoms}
 \sum_{j\in E}\mu_j\ll
 \frac{m_0}{\Lambda}|E|+\frac{m_0}{R^2}
 \#\{(r,m):\,\dist(\{y,y+r\},E)\le C_3 l,\ A_r(y)=m\}.
\end{equation}
Here $y$ denotes the unique crossing for the pair. Only $m$ with $\min(m/r,1-m/r)\asymp P$ occur since the entire interval is in the enlarged bulk. In particular there are $O(PR^2)$ pairs and
\begin{equation}\label{eq:mass}
                       \sum_{j\in\mathcal I}\mu_j\ll Pm_0 .
\end{equation}

For a reduced fraction $b/q$ as above use the band
$E=\{j\in\mathcal I: |p_j^*-b/q|\le t\}$, with $t\le c_0P$ and $\Lambda t\ge l$. Then $|E|\ll\Lambda t$. Let $x=2s\cos(\pi b/q)$, so $|j-x|\ll\Lambda t$ for $j\in E$. If $E$ is nonempty, all segments used below remain in a fixed enlargement of the range, by choosing $c_0$ small and $C_0$ large.

\emph{Case $l\le R$.} A counted crossing forces one of
\[
           |A_r(x)-m|\ll Rt,\qquad |A_r(x-r)-m|\ll Rt,
\]
by the bound for $|A_r'|$. As functions of real $r$ the two phases have derivatives $\rho(x+r),\rho(x-r)$, respectively, each equal to $b/q+O(R/\Lambda)$. On a string of $q$ consecutive lengths either phase therefore differs from a translated $q$-grid modulo one by $O(qR/\Lambda)$.
The number of pairs of lengths and integers on that string is
$O(1+qRt+q^2R/\Lambda)$, by grid spacing, counting all integers when the width exceeds one. The same upper bound holds on a final shorter string. Since $q\le2K\le2l\le2R$, the total number of pairs is
\[
                    O\big(R(1/q+Rt+qR/\Lambda)\big).
\]
This count uses the phase at a fixed spatial location. Replacing it by the unshifted slope $m/r$ at this step could lose the effect of curvature. Substitution into \eqref{eq:atoms} and summation over the $O(PQ^2)$ centers with weight $1/Q$ gives
\begin{equation}\label{eq:shortband}
 \frac1Q\sum_{j\in\mathcal I}\mu_j N_{Q,t}(j)
           \ll P\big(l/R+lQt+lQ^2/\Lambda\big).
\end{equation}

\emph{Case $l>R$.} Now $R\le\Lambda t$. Any counted crossing satisfies $|m/r-b/q|\ll t$ since the slope varies by $O((l+R)/\Lambda)$ between the site and the interval. For $Q\le R$, runs of $q$ consecutive $r$ applied to $r b/q$ give $O(R(1/Q+Rt))$ pairs for each center. For $Q>R$, count in the other order. Each of the $O(PR^2)$ possible pairs is within $O(t)$ of at most $C(1+Q^2t)$ centers by spacing. Including the smooth part yields
\begin{equation}\label{eq:longband}
 \frac1Q\sum_{j\in\mathcal I}\mu_j N_{Q,t}(j)
      \ll P\big(\min(1,R/Q)+RQt\big).
\end{equation}

\subsection{Summing the low frequencies}
The term $1/l$ in $L_l$ costs $O(P)$ by \eqref{eq:mass}. Terms with $h_k\ge c_0P$ cost $O(1)$ per range after summing the blocks, by \eqref{eq:firstT}, $\sum_K 1/K\le2$ and \eqref{eq:mass}. For the remaining terms use
\[
 E_k(j)\ll\min(1,1/(lK h_k)).
\]
This follows from \eqref{eq:firstT} and the trivial bound, since $K\le\Lambda/l^2$. Majorize by bands of widths $t=\min(c_0P,2^v/(lK))$ with weights $C2^{-v}$ through the first saturation. All these bands have $\Lambda t\ge l$. The weight of a reduced center in a frequency block is $O(1/Q)$ as before. In \eqref{eq:shortband} one has $lQ^2/\Lambda\ll1$ because $Q\le2K$, $K\le l$ and $K\le\Lambda/l^2$. Thus both \eqref{eq:shortband} and \eqref{eq:longband} give after the $v$ sum
\[
                       O\big(P(1+H Q/K)\big)
\]
per $K,Q$. There are $O(H)$ dyadic $Q\le2K$ and $\sum_Q Q/K\ll1$. Summing over $K$ gives $O(PH^2)$ on the range, in addition to the $O(1)$ for the far terms. Since $\sum_d P\ll1$, the total per $R,l$ is $O(H^2)$. There are $O(H^2)$ pairs of dyadic scales. Together with \eqref{eq:highcost} and Proposition~\ref{prop:quadratic}, this proves Proposition~\ref{prop:T} and completes \eqref{eq:target}. \qed

\section{Order of the saving and local boundary words}\label{sec:words}

\begin{proof}[Proof of Theorem~\ref{th:order}]
Proposition~\ref{prop:elementary} supplies the lower bound. Propositions~\ref{prop:quadratic} and \ref{prop:T} establish \eqref{eq:target}. Corollary~\ref{cor:upper} therefore gives the upper bound. Dividing by $s$ identifies \eqref{eq:constant} with the limit of $s^{-1}\log(\sqrt{N!}/d_N)$.
\end{proof}

\subsection{One phase on a curved window}
For a diagram of size $N$ define
\[
 B_r^{\rm exc}=\#\{i\in\Z:k_{i,r}\notin
             \{\floor{A_{i,r}},\lceil A_{i,r}\rceil\}\}.
\]
The count includes an interval of integral mean whenever its occupation differs from that mean.

\begin{proposition}[Exceptional intervals]\label{prop:exc}
For a diagram of deficit $b_\lambda$ one has
\begin{equation}\label{eq:exc}
 S+\sum_{r\ge1}\frac{B_r^{\rm exc}}{r^2}\ll H^4+b_\lambda .
\end{equation}
Apart from $O(k^3(H^4+b_\lambda))$ starts $i$ on the entire lattice there is a $\theta_i\in[0,1)$ such that simultaneously
\[
             k_{i,j}=\floor{A_{i,j}+\theta_i}
                    \qquad(0\le j\le k).
\]
We set $k_{i,0}=A_{i,0}=0$.
\end{proposition}
\begin{proof}
By \eqref{eq:stirling}, $E_s(\eta)=s\dd-R_N+b_\lambda+O(H)$.
Combining Theorem~\ref{th:order} with \eqref{eq:coercive} gives $S\ll H^4+b_\lambda$. Every exception has $|k_{i,r}-A_{i,r}|\ge1$, so \eqref{eq:slack}, $w_r\ge r^{-2}$ for $r\ge2$ and $\cJ_1\le\cJ_2$ give \eqref{eq:exc}.

An exceptional interval of length $r\le k$ affects at most $k$ starts. The union has size at most $k\sum_{r\le k}B_r^{\rm exc}\ll k^3(H^4+b_\lambda)$. For any remaining start put $e_j=k_{i,j}-A_{i,j}$. Every pair $e_j,e_l$ differs by strictly less than one since the subinterval between them is unexceptional. Thus $\theta_i=\max_{0\le j\le k} e_j$ lies in $[0,1)$ by $e_0=0$, and $0\le\theta_i-e_j<1$ for every $j$.
\end{proof}

\subsection{From interval errors to word frequencies}
The preceding proposition permits a different phase at each start. To determine the frequencies one must also compare the masses of the different words. We do this by ordering the prefix counts according to the fractional parts of the model prefixes. This argument allows ties and is uniform in the slope.

\begin{proof}[Proof of Theorem~\ref{th:local}]
Corollary~\ref{cor:stability} gives \eqref{eq:headline}. Assume $b_\lambda\le C_{\rm loc}H^4$. Then $S\ll_{C_{\rm loc}}H^4$ by Proposition~\ref{prop:exc} and $M\ll_{C_{\rm loc}}H^{5/2}$ by \eqref{eq:intervalbound}.

Order $r=0,\ldots,k$ by increasing $\{rq\}$, placing $0$ first and resolving the other ties arbitrarily. For each start $i$ put $a_r(i)=k_{i,r}-\floor{rq}$, with $k_{i,0}=0$. Append one last entry of value $1$ to the ordered $a_r(i)$ and also to the ordered fractional parts. Denote the successive differences in the two lists by $d_j(i)$ and $\gamma_j$, respectively, for $0\le j\le k$. Both sums are one.

For each gap $j$ let $W_j$ be the word obtained from a single unit step across that gap in the ordered $a$ list, undoing the order, adding back the floors and differencing the resulting prefixes. If that prescription is nonbinary choose any fixed binary word instead. Such exceptions can occur only at a zero gap since a uniform phase realizes each positive gap with probability $\gamma_j$. Thus $\nu_{q,k}=\sum_j\gamma_j\delta_{W_j}$. The actual point mass at the word starting at $i$ differs in total variation from $\sum_j d_j(i)\delta_{W_j}$ by at most $2\sum_j(-d_j(i))_+$. Indeed, if there is no negative entry, the integral list of differences is a unit vector and the word is reproduced even at a tie. Otherwise its negative mass is at least one, and the triangle inequality gives the bound.

Fix one gap. Write its signed difference as $d(i)=c+\sigma k_{i+a,r}$ with $c\in\Z$, $\sigma=\pm1$, $1\le r\le k$ and $0\le a\le k-r$. This also covers the last gap by subtracting its preceding prefix from one. Then $\gamma=c+\sigma rq\ge0$. Set $y(i)=c+\sigma A_{i+a,r}$. It is monotone in $i$ and $|y(i)-\gamma|\le r\omega$. On every subinterval $I'\subset I$,
\[
 \left|\sum_{i\in I'}(d(i)-y(i))\right|
    =\left|\sum_{i\in I'}(D_{i+a+r}-D_{i+a})\right|\le2rM .
\]
This bounds $|\E_I d-\gamma|$ by $r\omega+2rM/L$. When $y(i)\ge0$, $(-d(i))_+\le J(d(i),y(i))$. On the subinterval where $y(i)<0$ we have $(d(i))_+\le J(d(i),y(i))$. Use $(-d)_+=(d)_+-d$ there and the preceding estimate. Since $J$ is invariant under simultaneous integer translation and sign reversal of its arguments, this gives
\[
       \E_I(-d)_+\le \cJ_r/L+r\omega+2rM/L .
\]
Now $\cJ_r\le r^2(S+2M)$ including length one. Summing the mean errors and twice the negative masses over the $k+1$ gaps bounds the total variation distance by
\[
       O\left(k^2\omega+k^2M/L+k^3(S+2M)/L\right).
\]
This gives \eqref{eq:headlineword}.
\end{proof}

\begin{corollary}[Bulk windows]\label{cor:words}
Let $u$ range over a fixed compact subinterval $J$ of $(-2,2)$, and choose the $L$ starts closest to $su$, breaking ties arbitrarily. Uniformly over $b_\lambda\le C_{\rm loc}H^4$, the distance to $\nu_{p(u),k}$ tends to zero for fixed $k$ if $H^4=o(L)$ and $L=o(s)$. More generally, if $k^5H^4=o(s)$, taking $L=\lceil\sqrt{ks}\,H^2\rceil$ gives
\[
       \|\mu_{\lambda,I,k}-\nu_{p(u),k}\|_{\TV}
         \ll_{J,C_{\rm loc}} k^{5/2}N^{-1/4} H^2 .
\]
\end{corollary}
\begin{proof}
The derivative of $p$ is bounded on a slightly larger compact subinterval. Thus $\omega\ll_J(L+k)/s$ in both regimes. Substitution into \eqref{eq:headlineword} proves the assertions.
\end{proof}

\section{The effective frequency cutoff}\label{sec:fluxapprox}
We return to the signed term in the hook expansion. Proposition~\ref{prop:quadratic} bounds $\|U\|_{\cQ}$ by $O(H^2)$. To determine the leading coefficient in Theorem~\ref{th:main} we need to identify the harmonics contributing at this scale, with error $o(H^2)$ in the seminorm.

At constant density a frequency $n=kr$ comes from length $r$ and harmonic $k$. In \eqref{eq:U} the spatial average over $r$ sites suppresses frequencies beyond the scale $s/r$. This suggests retaining $kr^2\le s$. Define
\begin{equation}\label{eq:effflux}
 \Phi^{\rm raw}(u)=\frac2\pi\sum_{r=2}^{\floor s}r w_r
                  \sum_{1\le k\le s/r^2}\frac{\sin(2\pi k r u)}k ,
 \qquad
 (\mathrm{Av} F)_j=\int_j^{j+1}F(x)\,dx .
\end{equation}

\begin{proposition}\label{prop:fluxapprox}
For the coefficient $U$ in \eqref{eq:U} and $F=\Phi^{\rm raw}\circ\rho$,
\begin{align}
 \|U-\mathrm{Av} F\|_{\cQ}+\|\Delta U\|_2&\ll H^{3/2},\label{eq:approxflux}\\
 \left|\|U\|_{\cQ}-
 \left(2\pi^2\sum_{n\ne0}|n|\,|\widehat{\Phi^{\rm raw}}(n)|^2\right)^{1/2}\right|
 &\ll H^{3/2}.\label{eq:normflux}
\end{align}
\end{proposition}

\begin{remark}[The fraction of denominator one]
The circle identifies slopes $0$ and $1$, while the profile has two
distinct endpoints. The size of this distinction can be seen in the
divisor decomposition of Section~\ref{old:13.2}. For $q=1$ the leading
weight in $\pi\ii n\widehat{\raw}(n)$ is
$h_s(n)=\log\min(n,s/n)$ for $1\le n\le s$, up to a bounded error.
Writing $t=\log s$, the square of this component alone in the
normalization of \eqref{eq:normflux} is
\[
 4\sum_{1\le n\le s}\frac{h_s(n)^2}{n}
   =4\int_0^t\min(v,t-v)^2\,dv+O(H^2)
   =t^3/3+O(H^2).
\]
Here one can compare sums with integrals on each side of $\sqrt s$.
This is a diagonal contribution, with no assertion about mixed terms
or the sign of the discrepancy in \eqref{eq:normflux}. Its norm is
of order $H^{3/2}$, within the error allowed there. At cubic precision
Section~\ref{n:section} separates the endpoints by reflection.
The reduced fractions in the calculation of $C_*$ have $q\ge2$.
\end{remark}

We first center the intervals as in Section~\ref{sec:quadratic}. In a dyadic block $R\le r<2R$, $2\le r\le\floor s$, we discard frequencies $kr>s/R$ and remove the spatial averages on those remaining. The change from this block cutoff to \eqref{eq:effflux} is made at the end. All sums over scales below are dyadic.

\subsection{Centering with a smaller error}\label{old:10.1}
Let $P_r$ be the average of the shifts by $\floor{r/2}-v$ for integers $0\le v<r$. We claim that
\[
   \left\|U-\sum_{r=2}^{\floor s}r w_r P_r\mathrm{Av}\big(h(r\rho(\cdot))\big)\right\|_{\cQ}
          \ll H^{3/2}.
\]
To see the saving, retain the dependence on $R$ in the endpoint estimates of Section~\ref{sec:quadratic}. On a shell of depth $d$ put $L=\sqrt{sd}$. The diagonal and off-diagonal terms of \eqref{eq:shellq}, after summing the Fourier coefficients with weights $O(1/k)$ in norm, contribute $O(dH^2/R+LH/R)$ to the squared norm. The Fej\'er error in \eqref{eq:qfejer} contributes $O((1+dR/L)H)$, including at ties. On these shells $d\ll\min(s,R^4/s)$, $L\ll R^2$, and $d,L,d/L$ grow geometrically with $\sum_d d/L\ll1$. Adding the $O(R)$ cost of \eqref{eq:qinside} and the boundary strips gives the following refinement of \eqref{eq:qend}, uniform in $t$ and $\sigma$,
\[
   \|F_t^\sigma\|_2^2\ll
     R+\frac{H^2}{R}\min(s,R^4/s)+RH+H^2=:B_R .
\]
The last term allows for $O(H)$ shells. The final summation by parts in the proof of Proposition~\ref{prop:quadratic} bounds both $\|W\|_2$ and $R\|\Delta W\|_2$ for the centering error $W$ on this block by $C\sqrt{B_R}$. By \eqref{eq:qsplit},
\[
 \|W\|_{\cQ}\ll\sqrt{B_R/R}
 \ll\sqrt H+H\min(R/\sqrt s,\sqrt s/R)+H/\sqrt R .
\]
The first term sums to $O(H^{3/2})$ and the other two to $O(H)$, proving the claim.

In the centered sum we may truncate at $n=kr\le\lceil s^3\rceil$. For each $r$ the squared $\ell^2$ error of the cell averages of $h(r\rho)$ is $O(sr/s^3)$ by Section~\ref{sec:quadratic}. Since $P_r$ is a contraction and $\sum_r r w_r\ll H$, the combined error is $O(H/\sqrt s)$ in $\ell^2$ and hence also in the seminorm.

\subsection{Harmonic bands and the high-frequency tail}\label{old:10.2}
Within one length block split $n=kr$ into bands $Y\le n<2Y$, clipping each band at the truncation and splitting at $s/R$ if necessary. For an interval $I$ of lengths in the block set
\[
   G_I(u)=\frac2\pi\sum_{r\in I} r w_r
                 \sum_{k:\,kr\ {\rm in\ the\ band}}\frac{\sin(2\pi k r u)}k ,
   \qquad V_I=\mathrm{Av}(G_I\circ\rho).
\]
For any family of disjoint intervals $I$ we have
\begin{equation}\label{eq:orthobands}
 \sum_I\|V_I\|_2^2\ll sH/Y,\qquad
 \sum_I\|V_I\|_{\cQ}^2\ll H .
\end{equation}
These bounds hold even if each sine term is multiplied by a coefficient of modulus at most one depending on $(k,r)$. Indeed
$|\widehat G_I(n)|\ll |n|^{-1}\sum_{r\in I,\,r\mid n}1$ for $n\ne0$.
The sum of squares of these divisor counts is bounded by the square of the full count. There are at most $2Y/\operatorname{lcm}(r,r')$ common multiples in the positive band. Hence the greatest common divisor sum of Section~\ref{sec:quadratic} gives
\[
   \sum_I\sum_n |n||\widehat G_I(n)|^2
   \ll\sum_{r,r'\asymp R}\frac{\gcd(r,r')}{rr'}\ll H .
\]
Changing variables in $L^2$ and averaging over cells gives the first assertion of \eqref{eq:orthobands}. For the second, the harmonic mass of the $k$-sum at each $r$ is bounded, so
$\|G_I\|_\infty+Y^{-1}\|G_I'\|_\infty\ll |I|/R$.
Since $G_I(0)=G_I(1)=0$, splitting at distance $Y^{-1}$ from the endpoints bounds the error in Lemma~\ref{lem:transfer} by $O(H(|I|/R)^2)$. Thus
$\sum_I\iint_{\R^2}|G_I(\rho(x))-G_I(\rho(y))|^2/(x-y)^2\,dx\,dy\ll H$,
which implies the second assertion.

Fix a high band $n>s/R$ and put $W=\sum_r P_r V_{\{r\}}$ on the block. On the lattice use the Fourier variable $\xi\in[-1/2,1/2]$ with phase $e(-j\xi)$. The multiplier of $\cQ$ is $2\pi^2|\xi|(1-|\xi|)$ by the Fourier series of $V(y)=\{y\}(1-\{y\})$. Let $\mathsf{Proj}_z$ project onto $z/2<|\xi|\le z$ for $z=1/2,1/4,\ldots$. Here $P_r$ has operator norm $O(1/J)$ by the geometric sum, where $J=1+Rz$. Divide the length block into $O(J)$ consecutive pieces $I$ of at most $\lceil R/J\rceil$ terms each. The operator variation on each piece is $O(1/J)$ because consecutive averages differ in norm by $O(1/R)$. Abel summation yields
\[
 \left\|\mathsf{Proj}_z\sum_{r\in I}P_r V_{\{r\}}\right\|_2
     \ll J^{-1}\max_{I'\ {\rm prefix\ of}\ I}\|\mathsf{Proj}_z V_{I'}\|_2 .
\]
For each fixed $z$ choose a maximizing prefix $I'$ in each piece. The prefixes are disjoint even though their choice may depend on $z$. Cauchy--Schwarz over the pieces and \eqref{eq:orthobands} give
\[
 z\|\mathsf{Proj}_z W\|_2^2
   \ll J^{-1}\sum_{I'}z\|\mathsf{Proj}_z V_{I'}\|_2^2
   \ll \frac H{1+Rz}\min(1,sz/Y).
\]
Put $a=RY/s\ge1/2$. For $a\ge1$, the last factor including the denominator is bounded by $Rz/a$ for $Rz\le1$, by $1/a$ for $1<Rz\le a$, and by $1/(Rz)$ above $a$. For $1/2\le a<1$ splitting at $Rz=1$ suffices. Thus
$\|W\|_{\cQ}^2\ll H(1+\log(2a))/a$.
Summing square roots over the high bands costs $O(\sqrt H)$ per $R$.

\subsection{Sampling and averaging at low frequencies}\label{old:10.3}
To compare discrete and continuous seminorms put
\[
 \mathfrak B(f)^2=\iint_{|x-y|\le2}\frac{|f(x)-f(y)|^2}{(x-y)^2}\,dx\,dy,\qquad
 \mathfrak D(f)^2=\frac12\iint_{\R^2}\frac{|f(x)-f(y)|^2}{(x-y)^2}\,dx\,dy .
\]
For $v=\mathrm{Av} f$ we have
\begin{equation}\label{eq:pccompare}
             \|\Delta v\|_2+\big|\|v\|_{\cQ}-\mathfrak D(f)\big|\ll\mathfrak B(f).
\end{equation}
Indeed, Jensen's inequality bounds both the nearest-neighbor differences and the $L^2$ error of replacing $f$ by its cell averages in norm by $C\mathfrak B(f)$. In $\mathfrak D$ the pairs in equal or adjacent cells have norm at most $\mathfrak B(f)$. On all other pairs $|x-y|\ge1$, so the replacement costs $O(\mathfrak B(f))$ in norm. The factor $1/2$ counts each unordered pair once. The integral of the kernel over two cells at index distance $d\ge2$ is $w_d$. Replacing $w_d$ by $d^{-2}$ changes the squared norm by $O(\|\Delta v\|_2^2)$ since $w_d-d^{-2}\ll d^{-4}$ and $\|v(\cdot+d)-v\|_2\le d\|\Delta v\|_2$. Adding the $d=1$ term proves \eqref{eq:pccompare}.

\emph{Endpoint ranges.}
For a partial length interval $I$ combine all low bands $kr\le s/R$ before estimating the endpoints. Put $t=\dist(u,\Z)$ and multiply the combined sum by a smooth cutoff equal to one for $t\le1/(16R)$, supported on $t\le1/(8R)$ and with derivative $O(R)$. Call the product $g$. For $t>0$,
\[
            |g(u)|\ll1,\qquad |g'(u)|\ll\min(s/R,1/t).
\]
The first bound uses the uniform sine sum estimate. On the support $rt\le1/4$, so $\dist(ru,\Z)=rt$. Differentiation at fixed $r$ gives a geometric sum bounded by $C\min(s/R^2,1/(Rt))$, since $r^2w_r\ll1$. There are at most $R$ lengths. The cutoff derivative obeys the same final bound because $R^2\le s$ whenever low bands occur.

It follows that $\mathfrak D(g\circ\rho)^2\ll H$. The endpoint integral in Lemma~\ref{lem:transfer} is $O(H)$ by $g(0)=0$ and the derivative bound. For the circle kernel at $u$, shifts $|v|\le t/2$ give a difference bounded by $C|v|\min(s/R,1/t)$. For larger shifts use $C\min(1,(s/R)|v|)$. Writing $L=s/R$, we thus bound the integral of the squared difference against $v^{-2}\,dv$ on $[-1/2,1/2]$, uniformly in the partial interval of lengths, by a constant times
\[
 t\min(L,1/t)^2+\int_{t/2}^{1/2}\min(L^2,v^{-2})\,dv
 \ll\min(L,1/t).
\]
Integration in $u$ costs $O(H)$. Thus the endpoint term costs $O(\sqrt H)$ in $\mathfrak B$ and in lattice seminorm per $R$. The lattice bound also holds after applying the averages $P_r$, by Abel summation in $r$ and $\sum_{r\asymp R}\|P_r-P_{r+1}\|\ll1$.

\emph{Interior ranges.}
On the complement use a smooth dyadic partition in $t$ into pieces $t\asymp P$, $P\gg1/R$, with derivatives bounded by $C/P$. Return to a single low band $R\le Y\le s/R$, set $A=\min(R,Y/R)$ and let $\|\cdot\|_{2,P}$ denote the $L^2$ norm over the indicated range of $u$. We claim
\begin{equation}\label{eq:localpack}
 \sqrt Y\left(\|G_I\|_{2,P}+Y^{-1}\|G_I'\|_{2,P}\right)
 \ll \sqrt{PH}+\frac{AH\sqrt P}{\sqrt Y}+\frac1{\sqrt{YP}} .
\end{equation}
Write $kr=ab$ with $a$ the variable on the shorter scale, so $a\asymp A$ and $b\asymp Y/A$. For fixed $a$ the admissible $b$ form an interval. The coefficient $r w_r/k$ and its variation in $b$ are $O(1/Y)$. The same holds after differentiation and division by $Y$, since $r^2 w_r$ is bounded and monotone. Abel summation against $e(abu)$ therefore bounds both $|G_I(u)|$ and $|G_I'(u)|/Y$ by
\[
            C\sum_{a\asymp A}\frac1a
                   \min\left(1,\frac{a}{Y\dist(au,\Z)}\right).
\]
The terms for which a nearest fraction $m/a$ is at distance at least $cP$ from $u$ contribute $O(1/(YP))$ in total. Take $c$ small enough that all other fractions reduce to $b'/q$ in $(0,1)$ at distance comparable to $P$ from the nearer endpoint. The total weight of a fixed reduced fraction is $O(1/q)$ since $q\mid a$. For $q\le C A$ let $Z_h(u)$ be the sum of the weights $1/q$ over these reduced fractions within $h$ of $u$. Then
\[
                   \|Z_h\|_{2,P}\ll\sqrt{PHh}+Ah\sqrt P .
\]
Indeed the arcs of radius $h$ for $q\le 1/(2\sqrt h)$ are disjoint up to endpoints by rational spacing. There are $O(Pq)$ eligible numerators at each $q$, giving the first term upon integrating the squares. For larger denominators in a dyadic block $Q\le q<2Q$ the count at each point is $O(1+Q^2h)\ll Q^2h$. Summing the weights gives the second term.

For a nearest fraction at distance $v$, the minimum in the pointwise bound equals $\min(1,1/(Yv))$. Majorize it by a constant times the sum of the indicators $v\le 2^j/Y$ weighted by $2^{-j}$ for $0\le j\le\lceil\log_2Y\rceil$. Consequently
\[
 \|G_I\|_{2,P}+Y^{-1}\|G_I'\|_{2,P}
 \ll \frac1{Y\sqrt P}
      +\sum_j 2^{-j}\left(\sqrt{PH\,2^j/Y}
                           +\frac{A\,2^j\sqrt P}{Y}\right).
\]
Only the last term incurs a logarithm in this summation, which proves \eqref{eq:localpack}.

\emph{Removing the averages.}
Let $f$ be the localized $G_I$ composed with $\rho$ and let $B_*$ denote the right side of \eqref{eq:localpack}. The change of variables has $|dx/du|\asymp sP$, and $1/P\ll Y$ controls the derivative of the cutoff. Thus
\[
       \|f\|_2\ll\sqrt{sP/Y}\,B_* ,\qquad
       \|f'\|_2\ll\sqrt{Y/(sP)}\,B_* .
\]
For integers $|v|\le2R$ and $\lambda=RY/s\le1$, we obtain
\begin{equation}\label{eq:lowshift}
 \mathfrak B(f)+\|(\mathrm{Av} f)(\cdot+v)-\mathrm{Av} f\|_{\cQ}
                       \ll \min(1,\sqrt{\lambda/P}) B_* .
\end{equation}
Indeed $\mathfrak D(f)^2\ll\|f\|_2\|f'\|_2$ by splitting the shift integral, and $\mathfrak B(f)\ll\|f'\|_2$. For the translated difference use the same interpolation with $L^2$ norm at most $|v|\|f'\|_2$ and derivative norm at most $2\|f'\|_2$, then apply cell averaging. The bound without the factor $\sqrt{\lambda/P}$ follows directly from $\mathfrak D(f)\ll B_*$.

To remove $P_r$ in the sum over $r$, apply Abel summation to $P_r-\mathrm{Id}$ acting on the partial sums. Each $P_r-\mathrm{Id}$ averages shift differences as in \eqref{eq:lowshift}. If $v_r$ is the new shift at length $r+1$ and $\tau_{v_r}$ denotes translation by $v_r$, then
\[
 P_{r+1}-P_r=\frac{(\tau_{v_r}-\mathrm{Id})-(P_r-\mathrm{Id})}{r+1}.
\]
Thus the same estimate controls the cost on the full length block.

For fixed $R,Y$ the sum over $P$ of $\sqrt P\min(1,\sqrt{\lambda/P})$ is $O(\sqrt\lambda(1+|\log\lambda|))$ by splitting at $P=\lambda$. The last term of $B_*$ sums to $O(\sqrt{R/Y})$ even without the minimum. The first and last terms therefore cost $O(\sqrt H)$ over all low $Y$ for each $R$. For the middle term use $\sqrt\lambda(1+|\log\lambda|)\ll\lambda^{1/4}$ and
\[
 \sum_{R\le Y\le s/R}
    \min(\sqrt Y/R,R/\sqrt Y)(RY/s)^{1/4}
 \ll\min\big((R^3/s)^{1/4},(s/R^3)^{1/2}\big).
\]
For $R^3\le s$ split at $Y=R^2$, where the summand is largest. For $R^3>s$ the summand increases geometrically up to $Y\asymp s/R$ whenever the range is nonempty. The right side sums to $O(1)$ in $R$, so the middle term costs $O(H)$ over all blocks.

\begin{proof}[Proof of Proposition~\ref{prop:fluxapprox}]
Let $F_0$ use the cutoff $kr\le s/R$ on each length block. Combining the centering estimate, the high-frequency tail and the low-frequency bounds gives
\[
 \|U-\mathrm{Av} F_0\|_{\cQ}+\mathfrak B(F_0)\ll H^{3/2}.
\]
Changing to $kr^2\le s$ removes only terms with $s/(2R)<kr\le s/R$. These occupy at most two dyadic bands per block. The proof of \eqref{eq:orthobands} allows the corresponding indicators depending jointly on $k,r$ and gives cost $O(\sqrt H)$ per band in $\mathfrak D$, hence also in $\mathfrak B$ and in lattice seminorm after cell averaging. The same bound thus holds with $F$ in place of $F_0$.

The length-one term gives $\|\Delta(U-\mathrm{Av} F)\|_2\le\|U-\mathrm{Av} F\|_{\cQ}$. Applying \eqref{eq:pccompare} to $F$ proves \eqref{eq:approxflux} and compares $\|U\|_{\cQ}$ to $\mathfrak D(F)$ within $O(H^{3/2})$. Finally \eqref{eq:effflux} and the uniform sine bound give $\|\Phi^{\rm raw}\|_\infty\ll H$ and $\|(\Phi^{\rm raw})'\|_\infty\ll sH$. Splitting at distance $1/s$ from the endpoints gives an $O(H^3)$ error in Lemma~\ref{lem:transfer}. Taking square roots for the half double integral proves \eqref{eq:normflux}.
\end{proof}

\section{Discrepancy for smooth averages}\label{sec:soft}
The estimate in Section~\ref{sec:discrepancy} pays for absolute values of individual harmonics. To study a leading coefficient we need an error smaller than $H^4$. Two changes suffice for this part of the problem. We use convolutions of three boxes when comparing means of $D$ and keep together the harmonics associated with one reduced fraction. The resulting estimate concerns the signed pairing itself. It does not require a sharper estimate of the original $\cT$.

\subsection{The low-frequency cost}\label{old:11.1}
Use the ranges $\mathcal I$ and parameters $d,P,\Lambda$ of Section~\ref{sec:discrepancy} with $d\ge C_0l$ and $l\le s$. Enlarge the absolute $C_0$ if needed. Put $K_{\rm low}=\min(l,\Lambda/l^2)$, and let $N_{Q,t}(j)$ count the reduced fractions of denominator $Q\le q<2Q$ in \eqref{eq:pack}. For each dyadic $Q\le K_{\rm low}$ set $t_v=\min(c_0P,2^v/(lQ))$ and stop at the first $v\ge0$ attaining the cap. Define
\begin{align}
 \mathcal L_l(j)&=\min\left(1,\ \frac{1}{lP}+
          \sum_{Q\le K_{\rm low}\ {\rm dyadic}}\frac1Q
                  \sum_{v\ge0}^{\rm stop}4^{-v}N_{Q,t_v}(j)\right),\label{eq:softlow}\\
 \mathcal L(V)&=\sum_{l\ {\rm dyadic}}\sum_j\frac{|b_l(j;V)|}{l}\mathcal L_l(j).\label{eq:softcost}
\end{align}
Take $\mathcal L_l(j)=1$ everywhere outside the specified ranges, including $l>s$.
The depth constant $C_0$ here may be any sufficiently large fixed number.
All estimates for $\mathcal L$ below allow dependence on this choice.
In particular one can fix it after choosing the support multiples in
Sections~\ref{mov:res} and~\ref{mov:fourth}.

\begin{proposition}[Smooth comparison]\label{prop:soft}
For every finitely supported real sequence $V$,
\begin{equation}\label{eq:softbound}
 \left|\sum_i (V_{i-1}-V_i)D_i\right|
 \ll \mathcal L(V)+\big(\sqrt S+H^{3/2}\big)\sqrt{\cQ(V)} .
\end{equation}
Moreover $\mathcal L(U)\ll H^3$. In particular if $S=O(H^4)$, $\cQ(U-W)=o(H^4)$ and $\mathcal L(W)=o(H^4)$, the pairing with $U-W$ is $o(H^4)$.
\end{proposition}

\begin{proof}
Let $\tau$ be the shift $\tau V(j)=V(j+1)$ and for dyadic $l$ put
\[
 P_l=l^{-1}\sum_{a=0}^{l-1}\tau^a,\qquad
 Q_l=P_lP_l^*,\qquad C_l=(\tau^l+\tau^{-l})/2,\qquad
 M_l=P_l^*Q_l(3I+C_l)/4 .
\]
Here $*$ is the adjoint. Since $Q_{2l}=Q_l(I+C_l)/2$,
\[
 Q_l^2-Q_{2l}^2=(I-C_l)Q_l^2(3I+C_l)/4 .
\]
Since $(\tau^l-I)/l=(\tau-I)P_l$ and $P_lP_l^*=Q_l$, we have
\[
 \frac{\tau^l-I}{l}\,M_l=(\tau-I)Q_l^2\,\frac{3I+C_l}{4},
 \qquad b_l(\cdot;V)=(C_l-I)V.
\]
Write the pairing as $\langle V,(\tau-I)D\rangle_{\ell^2}$ and
telescope $Q_l^2-Q_{2l}^2$ from $Q_1=I$. All these shift operators
commute. Moving the self-adjoint factor $I-C_l$ onto $V$ gives
$-b_l(\cdot;V)$, hence
\[
 \sum_i (V_{i-1}-V_i)D_i
     =-\sum_{l\ {\rm dyadic}}\frac1l\sum_j b_l(j;V)
                                  \big[(\tau^l-I)M_lD\big](j).
\]
The final averaging term tends to zero by finite support and the $O(1/l)$ maximum averaging weight.

Both means in the bracket use probability weights $\alpha_i$ supported within $3l$ of $j$. For $\Delta=\tau-I$ they satisfy
\[
 \|\alpha\|_\infty\le1/l,\qquad
 \|\Delta\alpha\|_1\le2/l,\qquad \|\Delta^2\alpha\|_1\le4/l^2,
\]
by differencing distinct box factors. Lemma~\ref{lem:means} applies directly to these probability weights. For the two weights $\alpha_i,\beta_{i'}$ the slack term is controlled by
\[
 \sum_l\frac1l\sum_j\sum_{i,i'}\alpha_i\beta_{i'}J_{ii'}
 \ll\sum_{i\ne i'}J_{ii'}\sum_{l\ge |i-i'|/6\ {\rm dyadic}}l^{-2}
 \ll S .
\]
Indeed a given pair admits $O(l)$ centers $j$ at scale $l$, and $\cJ_1\ll S$. Together with \eqref{eq:haar}, this gives the $\sqrt{S\cQ(V)}$ term.

For the discrepancy use the Fej\'er argument of \eqref{eq:ET} for the weighted empirical measure. Before taking separate absolute values, the term besides $O(1/l)$ is bounded by a constant times the supremum over $x$ of
\[
 \left|\sum_{1\le k\le l}\frac{1-k/(l+1)}{k}
              \sum_i\alpha_i\sin\big(2\pi k(D_i-x)\big)\right|.
\]
The high part $k>K_{\rm low}$ has the estimate \eqref{eq:F}. In detail, summation by parts using $\|\alpha\|_\infty+\|\Delta\alpha\|_1\ll1/l$ bounds each weighted exponential sum by $C/l$ times the maximal unweighted partial sum on $[j-3l,j+3l]$. Both derivative bounds \eqref{eq:secondT} and \eqref{eq:firstT} hold for that maximum after normalization, with changed constants. For $K\ge\Lambda/l$ the second derivative bound suffices. In the intermediate range the first block may be partial, with $K>\Lambda/(2l^2)$. Here $A=\sqrt{\Lambda/K}/l\le\sqrt2$, so $1/(lK)\le\sqrt2 A l/\Lambda$. Thus the near fractions still cost $O(H\sqrt P\,(A+\sqrt{K/l}))$ per block in the norm $\|\cdot\|_{l,\mathcal I}$ of Section~\ref{sec:discrepancy}. The two terms sum geometrically from opposite ends. The far fractions together cost $O(\sqrt{l/d})$ on the range. Summing over $d$ gives the bound $O(H)$ in \eqref{eq:F}. Cauchy--Schwarz over the $O(H)$ scales $l$ and \eqref{eq:haar} now give a total high-frequency cost of $O(H^{3/2}\sqrt{\cQ(V)})$.

For $k\le K_{\rm low}$ put $u=\rho(j)$ and $\delta_k=|u-a_k/k|$ with $a_k$ a nearest integer to $ku$. In this range
\begin{equation}\label{eq:softdecay}
       \left|\sum_i\alpha_i e(kD_i)\right|\ll
                    \min(1,(lk\delta_k)^{-2}).
\end{equation}
Indeed, modulo one $D_i$ agrees with a primitive of $-\rho$ up to a constant. After removing its linear term of slope $-u$, the remaining phase multiplied by $k$ has first differences $O(kl/\Lambda)=O(1/l)$ and second differences $O(k/\Lambda)=O(1/l^2)$ on the support enlarged by two sites. Thus the product of its exponential with $\alpha_i$ has second differences of $\ell^1$ norm $O(l^{-2})$. Summing twice by parts against $e(-kiu)$ proves \eqref{eq:softdecay}. For $\delta_k\ge c_0P$ the contribution sums to $O(1/(lP))$, using just one power of decay.

For a fixed remaining reduced fraction $b/q$ at distance $\delta$ from $u$, the frequencies with $a_k/k=b/q$ form an initial string $k=mq$ constrained by $k\le K_{\rm low}$ and $k\delta\le1/2$, with a possible endpoint tie. If $lq\delta>1$, \eqref{eq:softdecay} gives a total $O(q^{-1}(lq\delta)^{-2})$. Otherwise sum the signed harmonics of this fraction before taking absolute values. If $J$ is the length of the string, then uniformly in $z\in\R$,
\[
 \left|\frac1q\sum_{m=1}^{J}
 \left(1-\frac{mq}{l+1}\right)\frac{\sin(2\pi mqz)}m\right|
 \ll \frac1q,\qquad Jq\le l.
\]
Indeed, put $\theta=\dist(qz,\Z)$. At $\theta=0$ the sum vanishes. For $\theta>0$ the partial sums of $\sum_{m\ge1}\sin(2\pi mqz)/m$ are uniformly bounded. Up to $1/\theta$ use $|\sin(2\pi mqz)|\le 2\pi m\theta$, and above it apply partial summation to the geometric sum of size $O(1/\theta)$. A second partial summation with the decreasing Fej\'er factors gives the displayed estimate. A tie can affect only the last term. Taking $z=D_i-x$ and averaging with the weights $\alpha_i$ preserves the bound uniformly in $x$.

For $q\asymp Q$ the first $v$ with $\delta\le t_v$ has $2^v\asymp\max(1,lQ\delta)$. Thus the contribution is $O(4^{-v}/Q)$, which explains the weights in \eqref{eq:softlow}. We may cap the low part as in that formula since discrepancy itself is at most one. This proves \eqref{eq:softbound}.

To bound $\mathcal L(U)$ use the same $R,l$ decomposition as in Section~\ref{sec:discrepancy}. The tail $l>s$ costs $O(H)$ and the boundary strips cost $O(1)$ per $R,l$. On the remaining ranges the first term $1/(lP)$ costs $O(1)$ per range by \eqref{eq:mass}. We have $\Lambda t_v\ge l$, $lQ^2\le\Lambda$, and $lQt_v\le2^v$. Both \eqref{eq:shortband} and \eqref{eq:longband} therefore cost at most $CP\sum_{v\ge0}4^{-v}(1+2^v)\ll P$ per $Q$. There are $O(H)$ choices of $Q$. The cost at fixed $R,l$ is thus at most $C\sum_d(1+PH)\ll H$, since there are $O(H)$ depth ranges and $\sum_d P\ll1$. Summation over $R,l$ completes the proof.
\end{proof}

\subsection{Two classes of modified coefficients}
Here are bounds for \eqref{eq:softcost} that allow the removal of narrow jumps and the use of smooth test functions. Write $u=b/q$ in lowest terms, $0<u<1$, $x_u=2s\cos(\pi u)$ and $P_u=\sin(\pi u)$. In the proofs below $A$ denotes a dyadic range of center denominators $q$, while $Q$ continues to denote a denominator in \eqref{eq:softlow}.

\begin{lemma}[Smoothing selected jumps]\label{lem:softjumps}
Fix $1\le \sigma\le\sqrt H$, possibly depending on $s$.
For $q\mid r$, $2\le r\le B$, let $y_{r,u}$ satisfy $A_r(y_{r,u})=ru$. In \eqref{eq:U} select any subset of the jumps of $h(A_r)$ with
\[
             r\le C B_u,\qquad B_u=\sqrt{sP_u/q}.
\]
Replace each selected step at $y_{r,u}$ by a smooth step of the same height,
agreeing outside $|x-y_{r,u}|\le C\sigma B_u$ and with derivatives of
orders $a=1,2$ bounded by $C(\sigma B_u)^{-a}$. Use half height at a tie for the original step. Let $W$ be the difference of the original and modified coefficients after the interval averages and weights in \eqref{eq:U}. Then $\mathcal L(W)\ll H^3$ uniformly in $\sigma$, the selections and the
steps with these fixed bounds.
\end{lemma}

\begin{proof}
Group by $r\asymp R$, $q\asymp A$, $P_u\asymp P$, all dyadic. Put $\Lambda=sP$, $d=P\Lambda$, $B'=\sigma\sqrt{\Lambda/A}$. Here $2s-|x_u|\asymp d$, $|y_{r,u}-x_u|\le r$, $A\ll R\ll B'$, and $B'/d\ll \sigma s^{-1/6}=o(1)$, since $P\gg1/A$ and $A\ll s^{1/3}$. There are $O(PA^2)$ centers and $O(R/A)$ lengths per center. Each difference of steps after summation over the shifts has height $O(1/R)$ and support length $O(B')$. For $l\ge c d$ with a sufficiently small fixed $c>0$, using $\mathcal L_l\le1$ and summing over these $l$ costs
\[
             O\big(PA B'/d\big)=O(\sigma^2/B')=O(1)
\]
per group since $B'\gg\sigma\sqrt s/A\gg\sigma s^{1/6}$. The total is $O(H^3)$.

For $l<cd$, split the original and smoothed steps after taking the second difference. Either difference is supported within $O(B'+l)$ of $x_u$. The relevant $j$ have depth comparable to $d$, hence lie in a bounded number of the ranges used in \eqref{eq:softlow}. Their depths exceed $C_0\max(R,l)$ for small enough $c$ and large $s$, since $R\ll B'=o(d)$ uniformly.

For the original steps, fix $R,l$ and pool the selected crossings over \emph{all} eligible groups $A,P$ before applying \eqref{eq:atoms}. In fact each pair $(r,m)$ with $A_r(y)=m$ determines a unique reduced center $u=m/r$, hence belongs to just one group. The proof of \eqref{eq:atoms} counted crossings by absolute values, so its crossing term bounds even the sum of the absolute contributions of the selected steps. On each spatial range $\mathcal I$ we can therefore use \eqref{eq:mass}--\eqref{eq:longband} once for the entire collection. As for $\mathcal L(U)$, the total over spatial ranges costs $O(H)$ per $R,l$.

For the smoothed steps keep the groups separate. The contribution of one center over all its lengths to $|b_l|/l$ has mass $O(m/A)$, where $m=\min(1,l/B')$. It is supported within $O(B'+l)$ of $x_u$ and is pointwise $O(m/(A(B'+l)))$. For $l\le B'$ use the second derivative bound and for $l>B'$ use bounded height. The cost from $1/(lP)$ is $O(Am/l)$ per group.

Consider a band of radius $t=t_v$ in \eqref{eq:softlow}. The fraction of the mass bound from a center that can occur in a given band is $O(\min(1,\Lambda t/(B'+l)))$ because the band contains $O(\Lambda t)$ sites. Only pairs of centers a slope distance $O(t+B'/\Lambda)$ apart can contribute, since $\Lambda t\gg l$. The number of these pairs is
\[
          O\left(P\big(A^2Q^2(t+B'/\Lambda)+\min(A^2,Q^2)\big)\right).
\]
This follows by counting from the smaller denominator range and using spacing in the other. Multiplication by the mass, the band fraction and $1/Q$ bounds this part by
\[
                   CPm\big(AQt+\min(A/Q,Q/A)\big).
\]
Sum against $4^{-v}$, then over $Q$, obtaining $O(Pm(HA/l+1))$. Including the $1/(lP)$ term, the cost for fixed $R,l,P$ is bounded by
\[
 C(1+PH)\sum_A mA/l+CP\sum_A m\ll 1+PH .
\]
Indeed $m/l\le1/B'$ and $A/B'=A^{3/2}/(\sigma\sqrt{\Lambda})\ll1$ increases geometrically with $A$, while $\sum_A m\ll H$. Since $P\gg s^{-1/3}$ and $\sum_P P\ll1$, the $O(H)$ possible values of $P$ cost $O(H)$ in total per $R,l$. Summing over the $O(H^2)$ pairs $R,l$ proves the result.
\end{proof}

\begin{lemma}[Localized test functions]\label{lem:softpackets}
For each dyadic $1\le X\le s$ use any set of reduced centers $u=b/q$.
Write $\ell_u=sP_u/X$, where $P_u=\sin(\pi u)$. Suppose
\[
  H^{-2}\le u\le1-H^{-2},\qquad q^2/X\le H^{-8},
       \qquad q/\ell_u\le H^{-8}.
\]
Suppose $G$ is the sum, sampled at the integers, of functions satisfying
\[
 |G_{X,u}^{(a)}(x)|\le C\frac{H}{q\ell_u^a}
      (1+|x-x_u|/\ell_u)^{-5},\qquad a=0,2 .
\]
Then $\mathcal L(G)\ll H^3$ uniformly in the chosen sets. The constant
may depend on $C$ and the fixed depth constant in \eqref{eq:softlow}.
\end{lemma}

\begin{proof}
Group by $q\asymp A$ and $P_u\asymp p$. Set $d=sp^2$,
$\Lambda=sp$, $L_p=\Lambda/X$ and $m=\min(l/L_p,L_p/l)$.
There are $O(pA^2)$ centers and $L_p/d=1/(pX)=o(1)$.
Taylor's formula for $l\le L_p$ and the three values for $l>L_p$ give
\[
 \frac{|b_l(j;G_{X,u})|}l\ll
 \frac{Hm}{A L_p}\sum_{a=-1}^1(1+|j+al-x_u|/L_p)^{-5}.
\]
The mass per center is $O(Hm/A)$. For any fixed small $c>0$,
summing over $l\ge cd$ costs $O(HpA L_p/d)=O(HA/X)$ per group.
Choose $c$ small enough for the depth constant. For $l<cd$ the sites
outside a small fixed multiple of $d$ about $x_u$ cost altogether
$O(HpA(L_p/d)^2)$ by the tails and $\sum_l m\ll1$.

The remaining sites are in a bounded number of depth ranges with
slope scale comparable to $p$. Decompose each translate into shells
of radii $2^wL_p$, $w\ge0$, including the middle interval at $w=0$.
For $t=t_v$ in \eqref{eq:softlow}, $\Lambda t\gg l$, so the displacement
of the translate costs at most a constant factor in the slope tolerance.
By spacing, the number of possible pairs with a band center is
\[
 \ll p\{A^2Q^2(t+2^w L_p/\Lambda)+\min(A^2,Q^2)\}.
\]
The band contains $O(\Lambda t)$ sites. Each pair thus contributes
at most $C(Hm/A)2^{-4w}\min(1,\Lambda t/(2^wL_p))$ before the
factor $1/Q$. Multiplying and summing in $w$ gives
\[
 \ll Hmp\big(AQt+\min(A/Q,Q/A)\big).
\]
Since $Qt_v\le 2^v/l$, summing with $4^{-v}$ and then in $Q$,
and adding the term $1/(lp)$, costs
$O(Hm(p+(1+pH)A/l))$. Hence the total per $(X,A,p)$ is
\[
 \ll H\left(\frac AX+pA(L_p/d)^2+p+
                 (1+pH)\frac{HA}{L_p}\right)\ll Hp .
\]
Indeed $\sum_l m/l\ll H/L_p$, $A/L_p\ll H^{-8}$,
$A^2/X\ll H^{-8}$ and $p\gg H^{-2}$. Summing first over $p$
and then over the $O(H^2)$ pairs $(X,A)$ proves the assertion.
\end{proof}

\subsection{A slack bound for the coefficient calculation}
We record a direct consequence of the smooth comparison. It permits the proof of the exact coefficient to use the high-frequency and counting estimates of Section~\ref{sec:discrepancy} without its final summation over the low frequencies.

\begin{corollary}\label{cor:smoothslack}
Every maximizing diagram at size $N$ satisfies $S\ll H^4$ and $M\ll H^{5/2}$ with absolute constants.
\end{corollary}
\begin{proof}
It suffices to use the unperturbed trial bound $R_N\ge-CH$ from Corollary~\ref{cor:trialedit}. At the maximum, \eqref{eq:stirling} then gives $E_s\le s\dd+O(H)$. On the other hand,
\[
 \sum_{r\ge2}w_rY_r=S+\sum_i(U_{i-1}-U_i)D_i+O(M).
\]
Indeed the signed terms through $\floor s$ telescope, and at larger lengths only $O(s)$ starts per length have nonintegral mean. By Proposition~\ref{prop:quadratic}, $\cQ(U)\ll H^4$. Apply \eqref{eq:softbound} with $\mathcal L(U)\ll H^3$ and insert the result into \eqref{eq:expansion}. We obtain
\[
 E_s\ge s\dd+\tfrac12 S-C\big(M+H^3+H^{7/2}+H^2\sqrt S\big).
\]
By Lemma~\ref{lem:prefix}, $M\ll H+\sqrt{HS}$. Absorb both square-root terms into $S/4+O(H^4)$ to get $S\ll H^4$. The prefix estimate gives the stated bound for $M$.
\end{proof}

For a maximizer, Corollary~\ref{cor:stability} improves the prefix bound to $O(H^2)$. The weaker exponent $5/2$ already suffices in Section~\ref{mov:excess}.

\section{Removing jumps near rationals of small denominator}\label{sec:delete}

Fix $0<\delta<1/4$ and consider reduced fractions $z=a/q$ with
$\delta\le z\le1-\delta$. Write
\[
 x_z=2s\cos(\pi z),\qquad B_q=c\sqrt{s/q},\qquad
 \tau_z=\frac{B_q}{2\pi s\sin(\pi z)},
\]
where $c=c(\delta)>0$ is sufficiently small. In this section implicit constants may depend on $\delta$ and $c$. Use only centers for which $q\le B_q$, unless otherwise indicated. Fix an even nonnegative $\zeta\in C_c^\infty(-1,1)$ of integral one. Let $Z_0(v)=\int_{-\infty}^v\zeta(w)\,dw$ and let $\Theta(v)$ be the indicator of $v>0$, with value $1/2$ at zero. For $q\mid r$ and $2\le r\le B_q$ let $y_{z,r}$ be the unique solution of $A_r(y)=rz$. Define
\begin{equation}\label{eq:deleteW}
 a_{z,r}(i)=2\left[Z_0\left(\frac{i-y_{z,r}}{B_q}\right)-\Theta(i-y_{z,r})\right],
 \qquad W_j=\sum_{z}\sum_{\substack{q\mid r\\2\le r\le B_q}}
      w_r\sum_{v=0}^{r-1}a_{z,r}(j-v).
\end{equation}
The sign here uses the decrease of $A_r$. Subtracting $a_{z,r}$ from $h(A_r)$ replaces its downward jump by a smooth transition.

Call $(i,i+r)$ altered if $r,z$ are as in \eqref{eq:deleteW} and $|i-y_{z,r}|\le B_q$. Let $S_{\rm keep}$ denote $S$ restricted to all unaltered pairs. Both endpoints of an altered pair lie within $2B_q$ of $x_z$ because $x_z-r\le y_{z,r}\le x_z$. In fact the intervals $[x_z-C_\delta B_q,x_z+C_\delta B_q]$ are disjoint for any prescribed $C_\delta$ on choosing $c$ small enough. Indeed $q,q'\le(c^2s)^{1/3}$, so $qq'B_q/s\le c^2$, and different centers have separation at least $c_\delta s/(qq')$ in space.

\begin{lemma}\label{lem:deleteenergy}
For any of the diagrams considered above,
\[
 \sum_{r\ge2}w_rY_r\ge S_{\rm keep}
       +\sum_i\big((U-W)_{i-1}-(U-W)_i\big)D_i-O_\delta(H^2+M).
\]
\end{lemma}
\begin{proof}
For an altered pair put $e_0=A_{i,r}-rz$, $m=k_{i,r}-rz$. We have
$|e_0|\ll_\delta r B_q/s<1/2$ by taking $c$ small, and $a_{z,r}(i)$ has the sign of $e_0$ and magnitude at most one. If $m$ has the opposite sign then $J(k_{i,r},A_{i,r})=|m|(|m|+1)$, so in every case
\[
 J(k_{i,r},A_{i,r})+a_{z,r}(i)(m-e_0)\ge-|e_0|.
\]
This also holds at a tie since the correction vanishes there. The sum of the errors with weights $w_r$ is bounded by
\[
 C_\delta\sum_{q\le (c^2s)^{1/3}}q
           \sum_{\substack{q\mid r\\r\le B_q}}\frac{B_q^2}{rs}
 \ll_\delta H^2.
\]
Telescope the linear terms through $\lfloor s\rfloor$. At larger lengths the total linear term is $O(M)$ since $O(s)$ starts per length have nonintegral means.
\end{proof}

\subsection{A circle approximation for the deleted coefficient}
Write $\zeta_t(v)=t^{-1}\zeta(v/t)$, periodized when used on the circle. Define
\[
 C_z(u)=2\left[\Theta(u-z)-Z_0\left(\frac{u-z}{\tau_z}\right)\right],
 \qquad
 W^\circ(u)=\sum_z\sum_{\substack{q\mid r\\2\le r\le B_q}}
                      r w_r(C_z*\zeta_{r/s})(u).
\]
The functions $C_z$ are extended periodically from $[0,1]$. Thus $W^\circ$ is smooth, supported inside $[\delta/2,1-\delta/2]$ for large $s$, with mean zero and supremum $O_\delta(H)$. For the supremum use disjointness of the enlarged neighborhoods and $\sum_{q\mid r,\,r\le B_q}r w_r\ll H/q$.

\begin{lemma}\label{lem:deletecell}
Put $W^\#_j=\int_j^{j+1}W^\circ(\rho(x))\,dx$. Then
$\cQ(W-W^\#)\ll_\delta H^3$.
\end{lemma}
\begin{proof}
For fixed $z,r$ define the error between the two averages by
\[
 E_{z,r}(j)=\frac1r\sum_{v=0}^{r-1}a_{z,r}(j-v)
                  -\int_j^{j+1}(C_z*\zeta_{r/s})(\rho(x))\,dx .
\] It vanishes off $|j-x_z|\le C_\delta B_q$. We claim
\[
                   \|E_{z,r}\|_2^2\ll_\delta r,\qquad
                   \|\Delta E_{z,r}\|_2^2\ll_\delta 1/r .
\]
For the first bound, within $C_\delta r$ of $x_z$ use boundedness. Elsewhere the step terms agree by monotonicity and $|y_{z,r}-x_z|\le r$. Taylor expansion on the support gives
\[
 \frac{\rho(x)-z}{\tau_z}=-\frac{x-x_z}{B_q}+O_\delta(B_q/s).
\]
All shifts, including the angular convolution, incur $O_\delta(r/B_q)$ in the smooth terms by the Lipschitz bound and $B_q^2/s\le1$. The sign reversal uses $Z_0(-t)=1-Z_0(t)$. These bounds give the claimed squared norm. For the second, each averaged sequence has bounded total variation and first differences $O_\delta(1/r)$, by telescoping the backward average or differentiating the convolution.

On a dyadic $r\asymp R$ block the sum of $r w_r$ at one center is $O(1/q)$. Sum the norms at each center, then use disjointness across centers. The two squared norms for the block are $O_\delta(RH)$ and $O_\delta(H/R)$ respectively, using $\sum_{q\le 2R}q/q^2\ll H$. Splitting the shifts defining $\cQ$ at $R$ gives $O_\delta(H)$ for the block. Summing square roots over blocks proves the result.
\end{proof}

\subsection{A sharp cutoff in the denominator}
For dyadic $X\ge1$ write
\[
 T=X^2/s,\qquad L=s/X,\qquad Q_X=\min(T,L).
\]
For $X\le|n|<2X$ set
\begin{equation}\label{eq:delsharp}
 d_n=\frac1{\pi\mathrm i n}
         \sum_{\substack{z=a/q\ {\rm reduced}\\\delta\le z\le1-\delta\\q\le Q_X}}
          \frac{\log(L/q)}q e(-nz).
\end{equation}
In this formula the restriction $q\le B_q$ is dropped. Notice $Q_X\le\sqrt X$.

\begin{lemma}\label{lem:delsharp}
One has $\sum_{n\ne0}|n|\,|\widehat{W^\circ}(n)-d_n|^2\ll_\delta H^3$.
\end{lemma}
\begin{proof}
We use the following estimate for separated rational points with an absolute implied constant, independent of $\delta$ and $c$. Let $z=a/q$
range over reduced fractions in $[0,1)$ with $1\le q\le A$, distinct
modulo one. For $z\ne z'$ the distance $\|z-z'\|_{\R/\Z}$ is at least
$1/(qq')\ge A^{-2}$, since $qq'(z-z'-m)$ is a nonzero integer for every
$m\in\Z$. For amplitudes $f_z\in C^1([1,2])$ we have
\begin{equation}\label{eq:delsieve}
 \frac1X\sum_{X\le n<2X}\left|\sum_z f_z(n/X)e(-nz)\right|^2
       \ll (1+A^2/X)\sum_z\|f_z\|_{C^1}^2 .
\end{equation}
For constant amplitudes this follows by duality. For a trigonometric polynomial $P$ on these frequencies, average $|P|^2$ on disjoint arcs of length $c_1/A^2$ about the fractions, adding the integral of $2|P P'|$ on each arc to bound its value at the center. The sum is $O((A^2+X)\|P\|_2^2)$ by Parseval. For varying amplitudes write $f_z(n/X)=f_z(1)+\int_1^2\ind_{\{t\le n/X\}} f_z'(t)\,dt$ and use the triangle inequality in $\ell^2$.

Let $Z(v)=\int_\R\zeta(u)e(-vu)\,du$. On positive frequencies the contribution of $z$ to $\pi\mathrm i n\widehat{W^\circ}(n)$ is $e(-nz)F_z(n/X)$, where
\[
 F_z(t)=(1-Z(tX\tau_z))
       \sum_{\substack{q\mid r\\2\le r\le B_q}}r w_r Z(tr/L).
\]
This follows by differentiating $C_z$ as a distribution. Define $F_z=0$ if $q>B_q$. Smoothness and evenness give
$\|1-Z(\cdot\,v)\|_{C^1[1,2]}\ll\min(1,v^2)$,
$\|Z(\cdot\,v)\|_{C^1[1,2]}\ll_j(1+|v|)^{-j}$ for each $j\ge1$.

First suppose $X\le s$. Subtract $D_q=\ind_{\{q\le Q_X\}}\log(L/q)/q$. For $q\le Q_X$,
\[
             \|F_z-D_q\|_{C^1}\ll_\delta
                         q^{-1}(1+H q/T).
\]
Indeed $B_q/L=c\sqrt{T/q}\ge c$, so the sum over $r$ differs in $C^1$ from $\log(L/q)/q$ by $O_\delta(1/q)$. To see this use $r w_r=1/r+O(r^{-3})$, $Z(tr/L)=1+O_{C^1}((r/L)^2)$ below $L$, and rapid decay above $L$. A missing range $B_q<r\le L$ costs $O_\delta(1/q)$, even if $B_q<q$. The prefactor contributes the second error since $X\tau_z\asymp_\delta\sqrt{T/q}$. For $q>Q_X$ we have
\[
             \|F_z\|_{C^1}\ll_\delta
       \frac{H}{q}\min(1,T/q)\min(1,(L/q)^2).
\]
For $q\le\sqrt X$ the sum of the squared errors over centers is thus $O_\delta(H^2)$. In the first range sum $\sum_{q\le Q_X}(1+H^2q^2/T^2)/q$, and in the second use the geometric decay in $q/Q_X$. Apply \eqref{eq:delsieve} once to this entire set.

For $q>\sqrt X$ a contribution requires $q\le(c^2s)^{1/3}$, hence $X<s^{2/3}$ for $c<1$. On $A/2<q\le A$ in this range, \eqref{eq:delsieve} bounds the square root of the mean square by $O_\delta(H T/\sqrt X)$. The number of blocks is $O(1+\log(s^{1/3}/\sqrt X))$, and $T/\sqrt X=(\sqrt X/s^{1/3})^3$, so their combined norm is $O_\delta(H)$. For $X>s$ the target is zero, all denominators are below $\sqrt X$, and the $r$ sum gives $O_\delta((L/q)^2/q)$ by rapid decay. These blocks have summable squared norms. Finally $|n|^{-1}\asymp1/X$ on a block and negative frequencies follow by conjugation. This proves the lemma.
\end{proof}

\section{The active frequencies and their energy}\label{sec:packets}

The cutoff $|n|r\le s$ in \eqref{eq:effflux} and the deletion in \eqref{eq:delsharp} have different effects. At angular frequencies $|n|\asymp X$, write $L=s/X$ and $T=X^2/s$. Large divisors $r>\sqrt X$ have complementary divisors of size between $T$ and $\sqrt X$, up to factors of two. The deletion cancels the contribution from the smaller denominators $q<T$ in the interior. The surviving coefficient of a reduced fraction is $\log(X/q^2)/q$. We now justify these statements in the norm needed for the variational problem.

\subsection{The test functions}\label{old:13.1}
Keep $\delta$ fixed as in Section~\ref{sec:delete}. In this section and in the fixed-margin estimates below, $\eta$ without a subscript is a small fixed positive exponent, $0<\eta<1/40$. The indexed $\eta_i$ still denote occupations. Choose $\chi\in C_c^\infty(\delta/2,1-\delta/2)$ equal to one on $[\delta,1-\delta]$. Take a smooth nonnegative $\psi$ supported in $[1/2,2]$ with $\sum_{X=2^j,\,j\in\Z}\psi(t/X)=1$ for $t>0$, obtained by differencing two dilations of a decreasing cutoff. On $\R$ use Fourier phase $e(-tu)$ and choose real Schwartz functions $K,K_1$ by
\[
 \widehat K(t)=\frac{\psi(|t|)}{\pi\mathrm i t},\qquad
 \widehat K_1(t)=\frac{-\mathrm i\,\operatorname{sgn}(t)}{2\pi}\widehat K(t),
\]
both zero at $t=0$. For dyadic $X$ let $\mathcal R_X$ be the reduced $z=a/q$ satisfying
\begin{equation}\label{eq:active}
 \delta\le z\le1-\delta,\qquad
 s^\eta\max(1,X^2/s)\le q\le \sqrt X\,s^{-\eta}.
\end{equation}
Thus $s^{4\eta}\le X\le s^{2/3-4\eta/3}$ whenever the set is nonempty. For an empty family take $G_X=P_X=0$. Unions of length ranges below run only over $X$ with $\mathcal R_X\ne\varnothing$. The partition of unity still uses all dyadic scales. Define
\begin{align}
 G_X(u)&=\chi(u)\sum_{z=a/q\in\mathcal R_X}
                 \frac{\log(X/q^2)}q K(X(u-z)),\qquad G^\circ=\sum_X G_X,\label{eq:activeG}\\
 P_X(u)&=\chi(u)\sum_{z=a/q\in\mathcal R_X}
                 \frac{\log(X/q^2)}q K_1(X(u-z)),\qquad P^\circ=\sum_X P_X.\label{eq:activeP}
\end{align}
Each summand is a smooth localized function, called a packet below. Set
\[
 G_j=\int_j^{j+1}G^\circ(\rho(x))\,dx,\qquad
 P(x)=P^\circ(\rho(x)),\qquad
 \mathcal E_0=\tfrac12\sum_n |n|\,|\widehat{G^\circ}(n)|^2 .
\]
For this notation $P(x)$ is a perturbation of the integrated density. The earlier parameter $P$ in the estimates on shells is local to those estimates.

The conditions on $q$ have two useful consequences. First, distinct centers at fixed $X$ are separated in angle by at least $s^{2\eta}/X$. Second, at the spatial length $L=s/X$ we have $q/L\le s^{-3\eta}$ and $qL^2/s\ge s^\eta$. The first ratio permits averaging over many strings of $q$ consecutive lengths. The second inequality ensures that a string samples the support of a packet with sufficiently small mesh. In Appendix~\ref{sec:energycheck} we remove the margins after taking the limit in $s$. For the full expansion Section~\ref{mov:start} introduces margins depending on $s$.

\begin{proposition}[Reduction to the active frequencies]\label{prop:packets}
With an absolute implied constant on the right,
\begin{equation}\label{eq:rawres}
 \limsup_{s\to\infty}\frac{\cQ(U-W-G)}{(\log s)^4}\ll\delta+\eta .
\end{equation}
\end{proposition}

The next two subsections prove Proposition~\ref{prop:packets}. We first pass from divisors to reduced fractions on sharp dyadic blocks. We then estimate the change when the blocks are smoothed.

\subsection{The divisor split}\label{old:13.2}
For positive integers $X\le n<2X$, $X$ dyadic, use the normalized block norm
$\|v\|_X^2=X^{-1}\sum_{X\le n<2X}|v_n|^2$. It is enough first to treat $X\le s$.
The quantity $\pi\mathrm i n\widehat{\Phi^{\rm raw}}(n)$ equals
\[
          \sum_{r\mid n,\,r\le s/n}1+O(1)
\]
because $r^2w_r=1+O(r^{-2})$ and the possible omitted divisor one has bounded weight. A count of divisors $r\mid n$ in any fixed-ratio interval $r\asymp A$ has squared block norm $O(H)$, by the common-multiple and gcd estimate used in \eqref{eq:orthobands}. We may therefore replace $s/n$ by $L=s/X$ at this cost. For $L\ge\sqrt X$ change to the complementary divisor $n/r$ for $r>\sqrt X$. At another cost $O(H)$ in squared norm, the count becomes
\[
 \sum_{\substack{r\mid n\\ r\le\sqrt X}}1
       +\sum_{\substack{k\mid n\\T<k\le\sqrt X}}1 .
\]
Indeed the two endpoints in the second sum vary by factors at most two as $n$ varies in the block. For $L<\sqrt X$ keep the count through $L$ without this change.

For an interval of divisors $A<r\le B'$ with $B'\le\sqrt X$, use
$\ind_{\{r\mid n\}}=r^{-1}\sum_{m=0}^{r-1}e(-nm/r)$.
After reducing fractions, the weight at $z=a/q$ is
\[
       \sum_{\substack{A<r\le B'\\q\mid r}}\frac1r
            =\frac1q\log\frac{B'}{\max(q,A)}+O(1/q)
                 \quad (q\le B').
\]
Here zero has denominator one and $A$ may be zero. Estimate \eqref{eq:delsieve} makes all the $O(1/q)$ errors together $O(H)$ in squared block norm. Consequently, up to such errors, the weights of the fractions in the raw coefficient are as follows.
\[
\begin{array}{c|c|c}
 \text{range of }L & \text{denominators} &\text{weight}\\ \hline
 L\ge\sqrt X & q\le T & \log(L/q)/q\\
 L\ge\sqrt X & T<q\le\sqrt X & \log(X/q^2)/q\\
 L<\sqrt X & q\le L & \log(L/q)/q
\end{array}
\]
All other weights vanish. In the first row we used $X/T=L$.

Subtract $\pi\ii n d_n$, with $d_n$ as in \eqref{eq:delsharp}, from $\pi\ii n\widehat{\raw}(n)$. Since $Q_X=\min(T,L)$, this cancels the displayed leading weights in the first and third rows on $[\delta,1-\delta]$. For each $q$, only $O(\delta q+1)$ fractions lie outside this interval. All weights are $O(H/q)$, so their squared block norm is $O(\delta H^3+H^2)$ by \eqref{eq:delsieve}, with an absolute constant. Imposing \eqref{eq:active} on the second row also costs at most $C(\eta H^3+H^2)$, since the sum of $1/q$ over the two removed strips is $O(1+\eta H)$, even if they overlap. Endpoint equalities are immaterial at this precision.

\subsection{From sharp blocks to smooth packets}\label{old:13.3}
Define
\[
 a_q(X)=\frac{\log(X/q^2)}q,\qquad
 B_X(n)=\sum_{z=a/q\in\mathcal R_X}a_q(X)e(-nz).
\]
The divisor split gives a sharp frequency partition. To localize the test functions in space we used smooth weights in \eqref{eq:activeG}--\eqref{eq:activeP}. We compare the two partitions before evaluating the energy.

The periodization of $K(X(u-z))$ has Fourier coefficient $X^{-1}\widehat K(n/X)e(-nz)$. The periodized uncut sums differ from \eqref{eq:activeG}--\eqref{eq:activeP} by $O_{A,\eta,\delta}(s^{-A})$ in each fixed $C^j$ norm for every $A$. Indeed $1-\chi$ vanishes to all orders at every center, the nonzero translates stay away from the centers on $[0,1]$, and $X\ge s^{4\eta}$. Taylor's formula and Schwartz decay absorb the polynomial number of terms, even for centers at $\delta$ or $1-\delta$. Consequently, for $n>0$,
\begin{equation}\label{eq:packetfourier}
 \pi\mathrm i n\widehat{G^\circ}(n)
     =\sum_Y\psi(n/Y)B_Y(n)+O_{A,\eta,\delta}(s^{-A}/n).
\end{equation}
Here two derivatives suffice for the summability of the error.

On $X\le n<2X$ only $Y=X,2X$ contribute. On the intersection of their denominator ranges the change of weight is $(\log 2)/q$. The squared changes there sum to $O(H)$ over the centers. The differing denominators lie in a bounded number of intervals of bounded endpoint ratio, even when one family is empty. The squared weights over those centers sum to $O(H^2)$ by summing $H^2/q$ over the indicated intervals. Apply \eqref{eq:delsieve} with denominator bound $O(\sqrt X)$, and use $\sum_Y\psi(n/Y)=1$. Summing over the $O(H)$ relevant blocks gives
\begin{equation}\label{eq:blockreplace}
 \sum_X\sum_{X\le n<2X}
       \frac{|\pi\mathrm i n\widehat{G^\circ}(n)-B_X(n)|^2}{n}
                \ll_{\eta,\delta} H^3 .
\end{equation}

For a periodic function $f$ put $[f]^2=\sum_n|n||\widehat f(n)|^2$. The divisor split, \eqref{eq:blockreplace} and Lemma~\ref{lem:delsharp} give
\begin{equation}\label{eq:circleres}
       [\Phi^{\rm raw}-W^\circ-G^\circ]^2
        \le C(\eta+\delta)H^4+O_{\eta,\delta}(H^3).
\end{equation}
Negative frequencies follow by conjugation. Above $s$ only the summable tail of the deletion and the cutoff error remain. The coefficient $C$ is absolute because the excluded numerators and denominator strips were estimated by \eqref{eq:delsieve} with an absolute constant.

For the transfer in Lemma~\ref{lem:transfer}, the endpoint integral for $\Phi^{\rm raw}$ is $O(H^3)$ by Section~\ref{sec:fluxapprox}. It is $O_\delta(H^2)$ for $W^\circ$ by the support and supremum bounds of Section~\ref{sec:delete}. For $G^\circ$ it is $o_{\eta,\delta}(1)$ since $\|G_X\|_2^2\ll H^3/X$ by separation and decay, and $X\ge s^{4\eta}$. To track the constant in \eqref{eq:rawres}, put $f=\raw-\wc-\gc$ and $f^\#=\mathrm{Av}(f\circ\rho)$. For $x\in[i,i+1]$ and $y\in[j,j+1]$ with $i<j$ we have $|x-y|\le2(j-i)$. Jensen's inequality on these cell pairs and Lemma~\ref{lem:transfer} give
\[
 \cQ(f^\#)\le 4\iint_{x<y}
 \frac{|f(\rho(x))-f(\rho(y))|^2}{(x-y)^2}\,dx\,dy
 \le 8\pi^2[f]^2+O_{\eta,\delta}(H^3).
\]
By \eqref{eq:approxflux} and Lemma~\ref{lem:deletecell},
$\|U-W-G-f^\#\|_{\cQ}\ll_\delta H^{3/2}$. Hence
\[
 \cQ(U-W-G)\le 16\pi^2[f]^2+O_{\eta,\delta}(H^3).
\]
Divide by $(\log s)^4$ and use \eqref{eq:circleres} and $H/\log s\to2$. At fixed $\eta,\delta$ the $O_{\eta,\delta}(H^3)$ errors vanish after division, leaving an absolute constant multiplying $\eta+\delta$. This proves Proposition~\ref{prop:packets}.\qed

\subsection{The energy with fixed margins}
The coefficient of $(\log s)^4$ in the energy can be read from the region
of active denominators. To compute the next coefficient we must also keep
track of the overlap between successive frequency bands. For $t=\log s$,
$a=(\log X)/t$ and $b=(\log q)/t$, the denominator conditions
in \eqref{eq:active} give the region
\[
 \Omega_\eta=\{(a,b):a\ge0,\quad
    \eta+\max(0,2a-1)\le b\le a/2-\eta\}.
\]
Define
\[
 \beta_\psi=\int_1^2\psi(u)\psi(u/2)\,\frac{du}{u},\qquad
 I_\eta=\frac{(1-8\eta)^2(1+32\eta^2)}{288},\qquad
 J_\eta=\frac{(1-8\eta)(1-4\eta+64\eta^2)}{36}.
\]

\begin{proposition}[Energy of the active frequencies]\label{prop:fixedenergy}
For fixed $0<\delta<1/4$, $0<\eta<1/40$ and cutoffs $\psi,\chi$ as in
\eqref{eq:activeG}, we have
\begin{equation}\label{eq:energy-vol}
 \mathcal E_0=\frac{6(1-2\delta)}{\pi^4}
           \big(I_\eta t^4-\beta_\psi J_\eta t^3\big)
           +O_{\eta,\delta,\psi,\chi}(t^2).
\end{equation}
Here $I_\eta$ is the integral of $(a-2b)^2$ over $\Omega_\eta$.
For each $b$ in the projection of $\Omega_\eta$ onto the $b$-axis, add
the values of $(a-2b)^2$ at the two ends of the allowed interval of $a$.
The integral of this sum with respect to $b$ is $J_\eta$.
In particular the cubic coefficient is strictly negative.
\end{proposition}

\begin{proof}
\emph{Overlap of adjacent scales.}
Write $\ell=\log 2$ and $X_j=2^j$. Index real vectors by reduced fractions
$z$ in $[\delta,1-\delta]$ and set, for $z$ of denominator $q$,
\[
 v_j(z)=a_q(X_j)\ind_{\{z\in\mathcal R_{X_j}\}},
 \qquad B_{X_j}(n)=\sum_z v_j(z)e(-nz).
\]
All sums over $j$ run over $\Z$, with zero vectors at empty scales.
There are only $O(t)$ nonempty scales. Since $\gc$ is real,
$\mathcal E_0=\sum_{n>0}n|\widehat{\gc}(n)|^2$. By
\eqref{eq:packetfourier}, for every fixed $A>0$,
\[
 \pi^2\mathcal E_0
   =\sum_{n>0}\frac1n\left|\sum_j\psi(n/X_j)B_{X_j}(n)\right|^2
       +O_A(s^{-A}).
\]
In this proof the implied constants may depend on the fixed margins and
cutoffs. The finite main sum has polynomial size and support in $s$, so
one may increase $A$ in \eqref{eq:packetfourier} before squaring.

Only $|j-k|\le1$ contribute to the square. For $k=j$ or $j+1$, set
$X=X_j$ and let $w(u)=\psi(u)\psi(2^{j-k}u)/u$ for $u>0$, extended by
zero elsewhere. Poisson summation gives the kernel between $z$ and $z'$,
\[
 \frac1X\sum_{n\in\Z}w(n/X)e(-n(z-z'))
     =\sum_{m\in\Z}\widehat w\big(X(m+z-z')\big).
\]
The denominators in the union of the two families are at most
$\sqrt{2X}\,s^{-\eta}$. Thus distinct centers have circular separation at
least $s^{2\eta}/(2X)$. Since $w$ is smooth and compactly supported, the
right side for such centers is $O_M(s^{-2\eta M})$ for every $M>1$.
For $z=z'$ it is $\int_\R w(u)\,du+O_M(X^{-M})$.
The number of terms and their weights grow at most polynomially, and
$X\ge s^{4\eta}$ whenever $v_j\ne0$. Taking $M$ sufficiently large
makes the aggregate error $O_A(s^{-A})$.

For $k=j$ the integral is $\alpha_\psi=\int_0^\infty\psi(u)^2\,du/u$,
and for $k=j+1$ it is $\beta_\psi$. On $[1,2]$ the partition of unity
gives $\psi(u)+\psi(u/2)=1$. Squaring and integrating against $du/u$
gives $\alpha_\psi+2\beta_\psi=\ell$. Both orders of each adjacent pair
occur. Consequently
\begin{align}
 \pi^2\mathcal E_0
 &=\alpha_\psi\sum_j\|v_j\|_2^2
       +2\beta_\psi\sum_j\langle v_j,v_{j+1}\rangle+O_A(s^{-A})\notag\\
 &=\ell\sum_j\|v_j\|_2^2
       -\beta_\psi\sum_j\|v_{j+1}-v_j\|_2^2+O_A(s^{-A}).
       \label{eq:orthpacket}
\end{align}
This identity keeps the contributions of a center at its first and
last active scales. Estimating the error in \eqref{eq:blockreplace} by
Cauchy--Schwarz in the energy would lose this information.

\emph{Summation over the denominators.}
Write $\nu_\delta(q)$ for the number of reduced fractions of denominator
$q$ in $[\delta,1-\delta]$ and $\kappa_\delta=6(1-2\delta)/\pi^2$.
For $y\ge2$ there is a constant $C_\delta$ independent of $y$ such that
\begin{equation}\label{ephi}
 \sum_{q\le y}\frac{\nu_\delta(q)}{q^2}
    =\kappa_\delta\log y+C_\delta
      +O\left(\frac{\log(2y)}y\right).
\end{equation}
Indeed, inclusion--exclusion gives
$\nu_\delta(q)=(1-2\delta)\varphi(q)+O(\tau(q))$, where $\varphi$
is Euler's totient and $\tau$ is the divisor count. The series of the
errors divided by $q^2$ has tail $O(\log(2y)/y)$ by dyadic summation of
$\sum_{q\le x}\tau(q)\ll x\log(2x)$. Expanding
$\varphi(q)/q=\sum_{d\mid q}\mu(d)/d$ gives
\[
 \sum_{q\le y}\frac{\varphi(q)}{q^2}
   =\sum_{d\le y}\frac{\mu(d)}{d^2}
           \big(\log(y/d)+\gamma+O(d/y)\big),
\]
where $\gamma$ is Euler's constant. The errors sum to $O(\log(2y)/y)$.
Extending the main terms to all $d$ costs $O(1/y)$ since
$\sum_{d>y}(1+\log(d/y))/d^2\ll1/y$. The coefficient of $\log y$
is $1/\zeta(2)=6/\pi^2$, proving \eqref{ephi}. The corresponding
Dirichlet series for $\varphi$ is $\zeta(z-1)/\zeta(z)$ for
$\operatorname{Re}z>2$ \cite[Eq.~27.4.6]{DLMF}.

For $\eta\le u\le v\le1$ and $g\in C^1([u,v])$, partial summation
in \eqref{ephi} yields
\[
 \sum_{u\le(\log q)/t\le v}\frac{\nu_\delta(q)}{q^2}
               g\left(\frac{\log q}{t}\right)
 =\kappa_\delta t\int_u^v g(b)\,db
       +O\left(\left(\|g\|_\infty+\int_u^v|g'(b)|\,db\right)t s^{-\eta}\right).
\]
The constant term cancels between the endpoints. Including a possible
atom at the left endpoint costs at most $\|g\|_\infty s^{-\eta}$.
This also covers a singleton interval.

\emph{The diagonal sum.}
For $a=j\ell/t$ the permitted interval of $b$ is
$[l(a),r(a)]$, where
\[
 l(a)=\eta+\max(0,2a-1),\qquad r(a)=a/2-\eta .
\]
Put $F(a)=\int_{l(a)}^{r(a)}(a-2b)^2\,db$ when $l(a)\le r(a)$, and
$F(a)=0$ otherwise. The preceding estimate with $g(b)=(a-2b)^2$ gives
\[
 \|v_j\|_2^2=\kappa_\delta t^3 F(j\ell/t)+O(t^3s^{-\eta})
\]
on each of the $O(t)$ scales with a nonempty real interval.

The function $F$ is continuous and piecewise cubic, supported on
$[4\eta,(2-4\eta)/3]$ and zero at both endpoints. Its piecewise
derivative has bounded variation. With $\Delta=\ell/t$ we have
\[
 \left|\Delta\sum_{j\in\Z}F(j\Delta)-\int_\R F(a)\,da\right|
        \ll \Delta^2 .
\]
Indeed, on each mesh interval the slope of the linear interpolant is
the mean of $F'$ there. The integral of the absolute interpolation error
is bounded by $\Delta^2$ times the variation of $F'$ on that interval.
This bound includes intervals containing a corner. The trapezoidal sum
on the whole line gives the displayed sum, so there is no boundary term
of order $\Delta$. It follows that
\[
 \ell\sum_j\|v_j\|_2^2=\kappa_\delta t^4\int_\R F(a)\,da+O_\eta(t^2).
\]
The change of variable $v=a-2b$ gives
\begin{align}
 \int_\R F(a)\,da
 &=\iint_{\Omega_\eta}(a-2b)^2\,da\,db
   =\int_\eta^{(1-5\eta)/3}\int_{2\eta}^{(1-\eta-3b)/2}v^2\,dv\,db\notag\\
 &=\frac13\int_{2\eta}^{(1-4\eta)/2}v^2(1-4\eta-2v)\,dv
   =\frac{(1-8\eta)^2(1+32\eta^2)}{288}=I_\eta .\label{epoly}
\end{align}

\emph{The two boundary contributions.}
Fix a center $z$ of denominator $q$ and write $b=(\log q)/t$.
The inequalities defining $\Omega_\eta$ now read
\[
 \eta\le b\le b_*=\frac{1-5\eta}{3},\qquad
 A(b)=2b+2\eta\le a\le B(b)=\frac{1+b-\eta}{2}.
\]
For $b$ in this range put $p=\lceil tA(b)/\ell\rceil$ and
$r=\lfloor tB(b)/\ell\rfloor$. If $p\le r$ the nonzero entries at
this center are $(j\ell-2\log q)/q$ for $p\le j\le r$. The first and
last values give the changes at the two ends. Every intervening
increment equals $\ell/q$. Hence
\begin{align*}
 \sum_j |v_{j+1}(z)-v_j(z)|^2
  &=\frac{(p\ell-2\log q)^2+(r\ell-2\log q)^2+(r-p)\ell^2}{q^2}\\
  &=\frac{t^2}{q^2}g_\eta(b)+O(t/q^2),\\
 g_\eta(b)&=(2\eta)^2+\left(\frac{1-\eta-3b}{2}\right)^2.
\end{align*}
When $p=r$ the same value occurs twice, once on entering and once on
leaving the active range. The error from rounding the two endpoints and
from the interior increments is $O(t^2)$ after summation, since
$\nu_\delta(q)\le q$ and $q\le s^{b_*}$.

If $p>r$ the contribution is zero. A real interval containing no mesh
point must satisfy $B(b)-A(b)=3(b_*-b)/2<\ell/t$. Such denominators
are confined to $2^{-2/3}s^{b_*}<q\le s^{b_*}$, on which
$\sum_q\nu_\delta(q)/q^2=O(1)$. Including them in the main sum thus
costs $O(t^2)$. Partial summation as above yields
\begin{align}
 \sum_j\|v_{j+1}-v_j\|_2^2
  &=\kappa_\delta t^3\int_\eta^{b_*}g_\eta(b)\,db+O_\eta(t^2)
    =\kappa_\delta J_\eta t^3+O_\eta(t^2),\label{eq:packet-edges}\\
 \int_\eta^{b_*}g_\eta(b)\,db
  &=\frac{4\eta^2(1-8\eta)}3+
          \frac{(1-4\eta)^3-(4\eta)^3}{36}
    =J_\eta .\notag
\end{align}
Combining the two sums in \eqref{eq:orthpacket} proves
\eqref{eq:energy-vol}. Finally, $\psi(1)=1$, $\psi(2)=0$ and
$\psi(u/2)=1-\psi(u)$ on $[1,2]$. Continuity gives
$0<\beta_\psi<\ell/4$. Since $J_\eta>0$, the cubic term has the
asserted sign.
\end{proof}

\begin{remark}
For fixed margins and cutoffs the error after the quartic term in
$\mathcal E_0$ has exact order $H^3$. Its coefficient depends on
$\psi$ through the overlap of adjacent bands. Passing from this energy
to $R_N$ requires a separate estimate of the residual pairings.
Corollary~\ref{fixed} shows that for fixed margins the pairing with a
maximizer still contributes at quartic order. We next vary the cutoffs
with $s$ to control that contribution.
\end{remark}

\section{Moving cutoffs and the first comparison}\label{mov:start}
Put $t=\log s$ and $T_0=t-\log H$. From here through
Section~\ref{mov:arith} the symbols $\mathcal R_X,G,P,W,\tau_z$
and $\EE$ refer to the moving cutoffs specified below. Where both
constructions occur together, the subscript $\mathrm f$ denotes the
fixed margins of Sections~\ref{sec:delete} and~\ref{sec:packets}.
We first prove an estimate that also supplies the bound on the
excess needed for the cubic term.

\begin{theorem}[First comparison]\label{main}
As $N\to\infty$,
\begin{equation}\label{goal}
 R_N=\frac{(t-\log H)^4}{96\pi^4}+O(H^3)
 =\frac{(\log N)^4}{1536\pi^4}
   -\frac{(\log N)^3\log\log N}{192\pi^4}
   +O((\log N)^3).
\end{equation}
In particular the difference from the quartic term alone, divided by
$(\log N)^3$, tends to $-\infty$.
\end{theorem}

The two residual pairings require different estimates. We evaluate the pairing
with the trial prefix $P$ directly. For a maximizing prefix $D$ we use the
positive excess left by the sharp comparison to pay for the pairing with
$D-P$. In the notation defined below, the estimates are
\begin{equation}\label{strategy}
 |\pa{V_*}{P}|\ll H^3,\qquad
 |\pa{V_*}{D-P}|\ll H^3+H^{3/2}\sqrt{\Gamma},
 \qquad \Gamma\ge0.
\end{equation}
The moving cutoffs in Sections~\ref{mov:freq} and~\ref{mov:del} enter both the packets and
the deletion. Section~\ref{mov:res} proves the second bound without assuming
a cubic bound for $\Gamma$. Section~\ref{mov:round} then gives the lower bound
needed to deduce $\Gamma\ll H^3$. Corollary~\ref{fixed} explains
why fixed margins give a different pairing with a maximizer.

At slope $z=a/q$ let $\lambda_z=2\pi s\sin(\pi z)$ be the local change
of scale. The width $b_z=\sqrt{H\lambda_z/q}$ is large enough to
remove additional jumps at total cost $O(H^3)$. On the trial side it
is also the scale at which perturbations of height $H/q$ can affect the
curvature. At angular frequency $X$ the spatial length is
$\ell=\lambda_z/X$. The inequality $\ell\ge C_0 b_z$ imposes a factor
$H$ in the lower denominator cutoff. In logarithmic coordinates this
changes the bound on $(2\log X-\log q)/t$ by $(\log H)/t$. A change by
a constant factor contributes only at cubic order.

\subsection{The two comparison inequalities}
We use the prefix $D$ of Section~\ref{sec:hooks} and the slack $S$ of Section~\ref{sec:reduction}.
Write $\Delta_r B(i)=B_{i+r}-B_i$ and
\[
 \pa{F}{B}=\sum_i F_i\Delta_1 B(i),\qquad
 \Q(F)=\sum_{r\ge1}r^{-2}\norm{\Delta_r F}_2^2 .
\]
With the lattice frequency $\xi$ in radians, the Fourier series of
$V$ gives the symbol of $\Q$ on $|\xi|\le\pi$,
\[
 A(\xi)=2\sum_{r\ge1}\frac{1-\cos(r\xi)}{r^2}
       =\pi|\xi|-\xi^2/2.
\]
Since $|e^{\ii\xi}-1|\ll A(\xi)$, Parseval and Cauchy--Schwarz give,
for square-summable sequences,
\begin{equation}\label{eq:latpair}
 |\pa{F}{B}|\ll\sqrt{\Q(F)\Q(B)} .
\end{equation}
Recall $U$ from \eqref{eq:U}. By \eqref{eq:stirling},
\eqref{eq:expansion}, \eqref{eq:bridge} and the telescoping in
Corollary~\ref{cor:smoothslack},
\begin{align}
 2R_N&\le -S-\pa{U}{D}+O(H+M) &&\text{at a maximizer},\label{upper0}\\
 2R_N&\ge -\E S-\pa{U}{\E D}-O(H^2+\E M)
 &&\text{for a bulk trial of any size}.\label{lower0}
\end{align}
Here $M=\sup|D_j|$. The trial agrees with the vacuum on cells wholly
outside the bulk. The linear tail $r>s$ costs $O(M)$ because only
$O(s)$ starts per length have nonintegral mean. At the maximum we use
$S\ll H^4$, $M\ll H^{5/2}$ and $\sum_i J_{i,i+1}\le 2M$.
The last three bounds follow from Corollary~\ref{cor:smoothslack}
and Section~\ref{sec:reduction}. In \eqref{lower0} we apply
\eqref{eq:bridge} to each realization before averaging. This allows
the prefix error of the trial to be as large as $O(H^2)$.

\subsection{The retained frequencies}\label{mov:freq}
Fix $K_0=2000$ and a sufficiently large absolute constant $C_0$.
Large powers of $H$ below serve to separate polynomial errors. Write
\[
 p_z=2\pi\sin(\pi z),\quad \lambda_z=sp_z,\quad x_z=2s\cos(\pi z),
 \qquad b_z=\sqrt{H\lambda_z/q}.
\]
For dyadic $X$ let $\mathcal R_X$ consist of reduced $z=a/q$ with
\begin{equation}\label{region}
 H^{-1}\le z\le 1-H^{-1},\qquad
 C_0^2 H X^2/\lambda_z\le q\le\sqrt X/H^{K_0}.
\end{equation}
In particular $q\ge2$. At such a center write $\ell=\lambda_z/X$,
$a_q(X)=\log(X/q^2)/q$, $T=X^2/s$ and $L=s/X$. Then
\begin{equation}\label{room}
 \ell\ge C_0 b_z,\quad X\ge4H^{2K_0},\quad
 X^{3/2}\ll sH^{-K_0-1},\quad q/\ell\ll H^{-2K_0-1}.
\end{equation}
All retained denominators are $\ll s^{1/3}H^{-4K_0/3}$.
These bounds follow by combining the two inequalities in
\eqref{region}. In particular the first family can be nonempty only
if $s\gg H^{4K_0+1}$. Conversely, for $s\ge C H^{4K_0+1}$ with
$C$ large enough, $z=1/2$ works at the first dyadic $X\ge4H^{2K_0}$.
Thus the construction is asymptotic and can give the unperturbed
trial even at very large finite sizes. The choice of $K_0$ leaves
room for the spatial cutoffs in Section~\ref{mov:grid}, where
$H^{720}\ll H^{2K_0-3}$ and the error contains $H^{690-2K_0}$.
We have made no attempt to minimize it. We use repeatedly
\begin{equation}\label{space}
 |x_z-x_{z'}|\gg s\max(p_z,p_{z'})|z-z'|
       \ge s\max(p_z,p_{z'})/(qq')\quad (z\ne z'),
\end{equation}
where the implicit constant applies to both inequalities. The first
follows by integrating the concave sine. On a dyadic shell $p_z\asymp p$
there are $O(pq)$ eligible numerators per denominator and $O(pA^2)$
centers with $q\asymp A$. In particular $\sum_{z\in\mathcal R_X}q^{-2}
\ll H$.

Use the smooth partition $\psi$ and Schwartz kernels $K,K_1$ from
Section~\ref{old:13.1}, with $e(v)=\exp(2\pi\ii v)$ and
\[
 \widehat K(v)=\psi(|v|)/(\pi\ii v),\qquad
 \widehat K_1(v)=-\ii\sgn(v)\widehat K(v)/(2\pi).
\]
Thus $K_1$ is even. Define $G^\circ,P^\circ$ on the circle by periodizing
the sums of $a_q(X)K(X(u-z))$ and $a_q(X)K_1(X(u-z))$. Set
$\EE=\tfrac12\sum_n |n||\widehat G^\circ(n)|^2$.
For the lattice arguments use the tangent functions
\begin{equation}\label{tangent}
 G(x)=\sum_{X,z}a_q(X)K(-(x-x_z)/\ell),\qquad
 P(x)=\sum_{X,z}a_q(X)K_1(-(x-x_z)/\ell).
\end{equation}
The same letters denote their integer samples.

\begin{lemma}[Transfer for both packet families]\label{transfer}
The following estimates hold for any subset of the dyadic scales
and reduced centers satisfying
\begin{equation*}
 H^{-2}\le z\le 1-H^{-2},\qquad
 q\le\sqrt X/H^{K_0},\qquad X^2\le16H\lambda_z q .
\end{equation*}
In both kernel transforms one may multiply $\psi(|v|)$ by the
same real even smooth function $m_{X,z}(v)$, uniformly bounded
in $C^{14}$ on $1/2\le |v|\le2$. Use these kernels throughout
the definitions of $G,P,G^\circ,P^\circ,\EE$. Then
\[
 \Q(P)=\Q(G)/(4\pi^2)=\EE+o(1),\qquad
 \pa{G}{P}=-2\EE+o(1).
\]
If $G,P$ are replaced by their curved versions, cut off smoothly at
$|u-z|\le c p_z$ and composed with $\rho$, the errors in total
variation and in $\Q^{1/2}$ are $O(H^{-100})$. Cell averages may
also be used at this cost.
\end{lemma}
\begin{proof}
The original family satisfies these hypotheses by \eqref{region}.
Write $Q_X=\sqrt X/H^{K_0}$ in this proof. Using $q\ge2$ gives
\[
 X\ge4H^{2K_0},\qquad X^{3/2}\ll sH^{1-K_0},\qquad
 q/\ell\le16Hq^2/X\le16H^{1-2K_0}.
\]
Each kernel and its first three derivatives decay as
$O((1+|y|)^{-14})$ by integration by parts. Take an even cutoff
equal to one on half the indicated interval with $0<c<1/(4\pi^2)$
fixed. For $y=(x-x_z)/\ell$ on its support, the argument
$X(\rho(x)-z)$ is $-y+O(y^2/(Xp_z))$, with first derivative
$-1+O(|y|/(Xp_z))$ and second derivative $O(1/(Xp_z))$ in $y$.
Its magnitude is comparable to $|y|$. The difference of the curved
and tangent packets and its first two derivatives in $y$ are
therefore $O(H(1+|y|)^{-12}/(qXp_z))$, including the tail beyond
the cutoff. With this decay an envelope of height $a$ on length
$\ell$ has variation and $\Q^{1/2}$ at most $Ca$, by splitting
shifts at $\ell$. Replacing samples by cell averages costs
$O(H/(q\ell))$ in these norms by one further derivative.

At fixed $X$ sum over at most $q$ numerators for each $q\le Q_X$.
Since $p_z\gg H^{-2}$, the respective totals, summed over dyadic
$X$, are bounded by
\[
 \sum_X H^3 Q_X/X\ll H^{3-2K_0},\qquad
 \sum_X H^3 XQ_X/s\ll H^{4-2K_0}.
\]
In angle the $C^2$ error from replacing periodizations by cut
packets is $O(\sum_X H X^2 Q_X (X/H^2)^{-4})=O(H^{9-4K_0})$,
using four powers of decay for the omitted tails and their translates.

On $p_z\asymp p$ put $L_p=sp/X$. At fixed $X$ the centers on
this shell are separated by $\gg H^{2K_0} L_p$ by \eqref{space},
and $\sum_{z:p_z\asymp p} H^2/q^2\ll p H^3$. Bounded overlap
of the decaying envelopes gives for either sum $F$ in
\eqref{tangent}, including its curved version,
\begin{equation}\label{Lp}
 \norm{F^{(j)}_{X,p}}_2\ll H^{3/2}\sqrt p\,L_p^{1/2-j}
 \quad(j=0,1,2)
\end{equation}
also for sampled differences. Summing geometrically in $X$ gives
$\norm{F'}_2\ll H^{3/2}(1+\log H)s^{-1/6}H^{(1-K_0)/3}$.
In angle the centers have circular spacing $\ge1/Q_X^2$,
so $\norm{F_X^\circ}_2^2\ll H^3/X$. The annuli have bounded
overlap, giving $\sum_n |n||\widehat F^\circ(n)|^2\ll H^4$.
The squared angular $L^2$ norm is $O(H^{3-2K_0})$ and the cut
packets stay $\gg H^{-2}$ from both ends. Hence the endpoint
error of Lemma~\ref{lem:transfer} is $O(H^{5-2K_0})$.
By \eqref{eq:pccompare} the cell error in the square root is
$O(\norm{F'}_2)$ for the curved sum. Combining the estimates gives
$\Q(F)=2\pi^2\sum_n |n||\widehat F^\circ(n)|^2+o(1)$.

For the tangent samples
Poisson summation has no aliases, and the multiplier from $G$ to
$P$ is $\ii\sgn(\xi)/(2\pi)$ for lattice frequency $\xi$ in radians.
This proves the exact ratio. For the pairing take the real part
of $(e^{\ii\xi}-1)\ii\sgn(\xi)/(2\pi)$, which is
$-|\sin\xi|/(2\pi)$. It differs from
$-(\pi|\xi|-\xi^2/2)/(2\pi^2)$ by $O(\xi^2)$, so the integrated
error is $O(\norm{\Delta_1G}_2^2)$.
\end{proof}

\begin{lemma}\label{volume}
The retained energy is
\[
 \EE=\frac{(t-\log H)^4}{48\pi^4}+O(H^3).
\]
\end{lemma}
\begin{proof}
For $X=2^j$ form the vector $v_j$ with entries $a_q(X)$ on
$\mathcal R_X$ and zero elsewhere. In the overlap calculation of
\eqref{eq:orthpacket}, distinct centers on neighboring scales have separation
$\gg H^{2K_0}/X$. For each row summing the Poisson kernel off the
diagonal costs $O_A(H^{-A})$ by spacing, for any fixed $A$.
The row and column bounds and $\sum_j\norm{v_j}_2^2\ll H^4$
justify the estimate without a factor for the number of centers.
Each center is active on an interval of indices, with increments
$(\log2)/q$ and two endpoint jumps of size $O(H/q)$. Hence
$\sum_j\norm{v_{j+1}-v_j}_2^2\ll H^3$, giving
\begin{equation}\label{diagonal}
 \pi^2\EE=(\log2)\sum_{j}\norm{v_j}_2^2+O(H^3).
\end{equation}
For clarity, the diagonal integral of $\psi(u)^2/u$ plus twice the
adjacent integral of $\psi(u)\psi(u/2)/u$ is $\log2$ by the partition
of unity. This accounts for both orders of the mixed product.

For each reduced fraction replace the sum in $\log X$ by the integral,
with total error $O(H^3)$ by monotonicity and the endpoint bound.
In the variable $v=\log(X/q^2)$ the inequalities on $q$ give
\[
 2K_0\log H\le v\le
 \tfrac12(t-\log H-3\log q+\log p_z-2\log C_0).
\]
An empty interval contributes zero. Restoring the strip $0\le\log(X/q^2)\le 2K_0\log H$ costs
$O(H(\log H)^3)$. Replacing $p_z/C_0^2$ by one at the other end
costs $O(H^3)$ since $\sum_{a=1}^{q-1}(1+|\log p_{a/q}|)\ll q$.
Restoring the excluded numerators costs
$O(H^3\sum_{q\ll s^{1/3}}(1+q/H)/q^2)=O(H^3)$.
Thus with $T_0=t-\log H$,
\[
 \pi^2\EE=\sum_{q\le\exp(T_0/3)}
 \frac{\varphi(q)}{q^2}\int_0^{(T_0-3\log q)/2}v^2\,dv+O(H^3).
\]
Inserting $q=1$ costs $O(H^3)$. Partial summation using
$\sum_{q\le y}\varphi(q)/q^2=(6/\pi^2)\log y+O(1)$ gives the
integral $(6/\pi^2)\int_0^{T_0/3}(T_0-3u)^3\,du/24
=T_0^4/(48\pi^2)$, as asserted.
\end{proof}

\section{Widening the smoothing and shortening the altered lengths}\label{mov:del}
For every reduced $z$ in the slope interval of \eqref{region} put
\[
 B_z=\sqrt{\lambda_z/q},\qquad b_z=\sqrt H B_z,\qquad
 r_z=B_z/H^{20},\qquad \tau_z=b_z/\lambda_z .
\]
Use this center only if $q\le r_z$. Form $W$ by the deletion formula
of Section~\ref{sec:delete}, with the new width and length cutoff. Explicitly,
take an even smooth probability density $\zeta$ supported in $(-1,1)$,
its distribution function $Z_0$, and the unit step $\Theta$ with
midpoint value $1/2$. For $q\mid r$, $2\le r\le r_z$, let
$A_r(y_{z,r})=rz$ and put
\[
 a_{z,r}(i)=2[Z_0((i-y_{z,r})/b_z)-\Theta(i-y_{z,r})],\qquad
 W_j=\sum_{z,r}w_r\sum_{v=0}^{r-1}a_{z,r}(j-v).
\]
Call $(i,i+r)$ altered when $|i-y_{z,r}|\le b_z$ for one of these
choices. Set $\omega_{i,r}=1/2$ on altered pairs, one on all others,
and $S_\omega=\sum_{r\ge2}w_r\sum_i\omega_{i,r}J_{i,i+r}$.

\begin{lemma}\label{del}
For $V_*=U-W-G$ one has
\begin{align}
 S+\pa{W}{D}&\ge S_\omega-O(H^3),\label{delcost}\\
 \Q(V_*)&\ll H^3,\qquad \LL(V_*)\ll H^3,\label{resnorm}
\end{align}
where $\LL$ is the low frequency cost of \eqref{eq:softcost}.
\end{lemma}
\begin{proof}
We have $q^3\le sp_z/H^{40}$ on the deletion set. By \eqref{space}
the spatial neighborhoods of radius $10b_z$ are disjoint. Indeed,
$qq'b_z/(s\max(p_z,p_{z'}))\ll H^{-19.5}$ by the two denominator
bounds. Also $b_z/(sp_z^2)\ll H^2/\sqrt s$. On an altered pair
$e_0=A_r(i)-rz$ satisfies $|e_0|\ll r b_z/\lambda_z\ll H^{-19.5}/q$.
The correction $a=a_{z,r}(i)$ has the sign of $e_0$ and $|a|\le1$.
If $m=k-rz$ has opposite sign then $J=|m|(|m|+1)\ge2|m|$.
Thus $J+a(m-e_0)\ge J/2-|e_0|$ in all cases, including ties. The
total error is bounded by
\[
 C\sum_z\frac{b_z^2}{\lambda_z}
             \sum_{q\mid r,\ r\le r_z}\frac1r
 \ll \sum_z H^2/q^2\ll H^3.
\]
This proves \eqref{delcost}. The shorter length cutoff is important
both here and in the sharp comparison.

\emph{Transfer of the deletion.}
Denote cell averaging by $(\avg f)_j=\int_j^{j+1}f(x)\,dx$.
Use the circular model
\[
 W^\circ=\sum_{z,r} r w_r(C_z*\zeta_{r/\lambda_z}),\qquad
 C_z(u)=2[\Theta(u-z)-Z_0((u-z)/\tau_z)]
\]
with the functions periodized and $\zeta_v(u)=v^{-1}\zeta(u/v)$.
For each $(z,r)$ the error between the backward average of the
correction and the cell average of the circular term composed with
$\rho$ has squared $\ell^2$ norm $O(r)$ and squared first-difference
norm $O(1/r)$. Indeed, the step terms can disagree only within $O(r)$
of $x_z$. The smooth terms differ by $O(r/b_z+b_z/(sp_z^2))$
on a set of length $O(b_z)$, by Taylor expansion. The curvature
contribution $b_z^3/(s^2p_z^4)\ll H^4/\sqrt s$ is bounded. Both averages
have bounded variation and first differences $O(1/r)$. Summing $r w_r$
at one center over $r\asymp R$ costs $O(1/q)$. Disjointness gives
squared norms $O(RH)$ and $O(H/R)$ on this block. Splitting shifts at
$R$ and summing square roots yields
$\Q(W-\avg(W^\circ\circ\rho))\ll H^3$.

\emph{The frequency cutoff.}
For $X\le s$ and $X\le n<2X$ the contribution at $z$ to
$\pi\ii n\widehat W^\circ(n)$ equals $e(-nz)F_z(n/X)$ with
\[
 F_z(u)=(1-\widehat\zeta(uX\tau_z))
     \sum_{q\mid r,\ 2\le r\le r_z}r w_r\,\widehat\zeta(ur/(p_zL)).
\]
Use $F_z=0$ for $q>r_z$. For every reduced fraction in the slope interval compare with $D_q=q^{-1}\log(L/q)\ind_{\{q\le\min(HT,L,\sqrt X)\}}$.
In $C^1[1,2]$ the errors satisfy
\begin{align*}
 \norm{F_z-D_q}&\ll q^{-1}(1+\log H+|\log p_z|+H p_z q/(HT))
                  &&(q\le\min(HT,L,\sqrt X)),\\
 \norm{F_z}&\ll (H/q)\min(1,HT/(p_z q))\min(1,(p_zL/q)^2)
                  &&\text{otherwise}.
\end{align*}
In the first range the harmonic sum cut at $\min(r_z,p_zL)$
differs from $\log(L/q)/q$ by $O((1+\log H+|\log p_z|)/q)$,
even when empty, since $r_z/(p_z L)=H^{-20}\sqrt{T/(p_z q)}$.
Replacing a sharp cut at $p_z L$ by $\widehat\zeta$ costs $O(1/q)$
by evenness and decay. The remaining estimates follow from
$(X\tau_z)^2=HT/(p_z q)$ and the same bounds for the differentiated
multipliers.

The sum of squared errors for $q\le\sqrt X$ is $O(H^2)$.
For the second range with $q>HT$, sum first over slope shells,
using $\sum_p p\min(1,u/p)^2\ll u$ for $0<u\le1$, then over
dyadic $q$ with $u\asymp HT/q$. For $q>L$ use the last factor
instead. The first range costs $O(H\log^2 H+H^2)$.
Apply the separated-point estimate in \eqref{eq:delsieve}. For $q>\sqrt X$
a nonzero contribution forces $HT/(p_zq)\le H^{-39}X^2/q^4$.
The additional sieve factor $1+A/\sqrt X$ in norm on $q\asymp A$
is therefore summable. For $X>s$ the target is zero and the last
factor gives a summable tail (all deletion denominators are then
below $\sqrt X$). Thus the squared block error in the normalized norm
$X^{-1}\sum_{n\asymp X}|\cdot|^2$ is $O(H^2)$, with summable tail.

Recall the angular series in \eqref{eq:effflux},
\[
 \fr(u)=\frac{2}{\pi}\sum_{2\le r\le s}r w_r
             \sum_{1\le k\le s/r^2}\frac{\sin(2\pi kru)}k .
\]
Use the raw divisor table of Section~\ref{old:13.2}. Its rows with
weight $\log(L/q)/q$ cancel against $D_q$ in the slope interval.
If $L\ge\sqrt X$, the other row has weight $\log(X/q^2)/q$ for
$T<q\le\sqrt X$. On $T<q\le\min(HT,\sqrt X,L)$ we subtract
the deletion from the raw coefficient. Since $TL=X$, the remaining
weight is
\[
 \frac{\log(X/q^2)}q-D_q
 =\frac{\log(X/q^2)-\log(L/q)}q
 =-\frac{\log(q/T)}q .
\]
Its absolute value is at most $(\log H)/q$. Summing its square over
at most $q$ numerators per denominator costs $O(1+(\log H)^3)$
on this strip. Outside the slope interval the squared cost is
$O(H^2\sum_{q\le\sqrt X}(1+q/H)/q^2)=O(H^2)$.
Changing $HT$ to $C_0^2 HT/p_z$ on the surviving row costs
$O(H^2\sum_p p(1+|\log p|))=O(H^2)$ by dyadic grouping.
The top strip $q>\sqrt X/H^{K_0}$ costs $O((1+\log H)^3)$
because its weight is $\log(X/q^2)/q$. Replacing sharp blocks by
$\psi$ costs $O(H^2)$ per block as in Section~\ref{old:13.3}.
Indeed the common weights change by $O(1/q)$, and on each slope
shell the changing endpoints lie in intervals of bounded ratio.
Consequently $[\fr-W^\circ-G^\circ]^2\ll H^3$, where
$[f]^2=\sum|n||\widehat f(n)|^2$ and $\fr$ is \eqref{eq:effflux}.
Before transfer use the angular cutoffs of Lemma~\ref{transfer}.
The endpoint integral of Lemma~\ref{lem:transfer} is $O(H^3)$ for the
raw term, $O(H^2\log H)$ for the deletion by disjointness and
$\norm{W^\circ}_\infty\ll H$, and negligible for the cut packets.
Jensen's inequality on unit cells, \eqref{eq:approxflux} and the transfer estimates above give the
first bound of \eqref{resnorm}.

\emph{Low frequency cost.}
Proposition~\ref{prop:soft} gives $\LL(U)\ll H^3$.
For $W$ use Lemma~\ref{lem:softjumps} with $\sigma=\sqrt H$.
Its $B_u$ is $B_z/\sqrt{2\pi}$ here, the lengths satisfy
$r\le H^{-20}B_z$, and the derivative bounds follow by rescaling $Z_0$.
For $G$, the length $\ell_u$ in Lemma~\ref{lem:softpackets} is
$\ell/(2\pi)$. The slope condition follows from \eqref{region}, and
\[
 q^2/X\le H^{-2K_0},\qquad q/\ell_u\ll H^{-2K_0-1}
\]
by \eqref{room}. The kernel is Schwartz and $|a_q(X)|\ll H/q$.
Thus both costs are $O(H^3)$ with a common depth constant, proving
the remaining bound in \eqref{resnorm}.
\end{proof}

\section{The trial pairing}\label{mov:trial}
\begin{proposition}\label{trialpair}
For the tangent samples in \eqref{tangent},
\[
 \pa{U}{P}=-2\EE+O(H^3),\qquad |\pa{W}{P}|\ll H^3 .
\]
Consequently $|\pa{V_*}{P}|\ll H^3$.
\end{proposition}
\begin{proof}
Let $\wt P$ be the curved version of $P$ in Lemma~\ref{transfer}.
We can use it in both pairings by the variation bound and
$\norm U_\infty+\norm W_\infty\ll H$. We first show that
\begin{equation}\label{trialtransfer}
 \big|\pa{U-\avg(\fr\circ\rho)}{\wt P}\big|\ll H^3 .
\end{equation}
The separate seminorm bounds in Section~\ref{sec:fluxapprox} would give
$H^{7/2}$. We keep the spatial length in each error before summing.

\emph{Centering and the high bands.}
For any sequence $E$ and length $R\ge1$, summation by parts and
\eqref{Lp} give, with $L_p=sp/X$,
\[
 |\pa{E}{\wt P_{X,p}}|
 \ll H^{3/2}\sqrt p\,\frac{\norm E_2+R\norm{\Delta_1 E}_2}{\sqrt R}
       \min\big(\sqrt{R/L_p},\sqrt{L_p/R}\big).
\]
Indeed one can place the difference on either factor. The minimum
sums to $O(1)$ over dyadic $X$ at fixed $p$. For the centering error
on $R\le r<2R$ the middle quotient is bounded in Section~\ref{old:10.1} by
\[
 C\big(\sqrt H+H\min(R/\sqrt s,\sqrt s/R)+H/\sqrt R\big).
\]
Since $\sum_p\sqrt p\ll1$, this costs $O(H^3)$ in total. The truncation
of the centered series at $kr\le\lceil s^3\rceil$ has $\ell^2$ error
$O(H/\sqrt s)$ and is harmless by \eqref{Lp}.

For a high band $Y\le kr<2Y$, $kr>s/R$, let $E$ be its centered
average and $\mathsf{Proj}_z$ the lattice projection to $z/2<|\xi|\le z$ in
cycles per site. The projection estimate of Section~\ref{old:10.2} gives
\[
 z\norm{\mathsf{Proj}_z E}_2^2\ll H\,\frac{\min(1,sz/Y)}{1+Rz}.
\]
Also $\sqrt z\norm{\mathsf{Proj}_z\wt P}_2\ll H^{3/2}$ by \eqref{Lp},
summing $\sqrt p\min(\sqrt{zL_p},1/\sqrt{zL_p})$ over $X,p$.
The difference multiplier is $O(z)$. Thus with $a=RY/s\ge1/2$
the band costs
\[
 \ll H^2\sum_z\sqrt{\frac{\min(1,sz/Y)}{1+Rz}}
 \ll H^2\frac{1+\log(2a)}{\sqrt a},
\]
by splitting at $Rz=1,a$. Summing over $Y$ and then $R$ costs $O(H^3)$.

\emph{Low bands.}
Here $R\le Y\le s/R$ and $R\le\sqrt s$. Write $G_I$ for the
angular sum of Section~\ref{old:10.2} on a prefix $I$ of the length
block and this band. Localize $G_I\circ\rho$ to the shell
$2\pi\sin(\pi\rho(x))\asymp p$ by a smooth cutoff equal to one on
the support of $\wt P_{X,p}$ with a buffer of $3R+3$ sites.
The shell has depth comparable to $sp^2\gg R$ and the cutoff can
have angular derivative $O(1/p)$. Write $f_I$ for the result.
With $A=\min(R,Y/R)$, the local estimate of Section~\ref{old:10.3}
and the change of variables give
\[
 \norm{f_I'}_2\ll \sqrt{Y/(sp)}\,B_p,\qquad
 B_p=
 \begin{cases}
 \sqrt{pH}+AH\sqrt{p/Y}+1/\sqrt{Yp},& p\ge c/R,\\
 \min(\sqrt{Yp},1/\sqrt{Yp}),&p<c/R .
 \end{cases}
\]
For the second line take $c$ small. The sine sums and their
differentiated geometric sums give
$|G_I|\ll\min(1,Yp)$ and $|G_I'|\ll\min(Y,1/p)$ there.
In particular $\sum_p B_p\ll\sqrt H+AH/\sqrt Y$.

Let $P_r$ denote the average of the $r$ centered translations in
Section~\ref{old:10.1}. In removing $P_r$ on this shell the error $E$
satisfies
\[
 \norm E_2+R\norm{\Delta_1 E}_2
       \ll R\sqrt{Y/(sp)}\,B_p .
\]
Indeed each translation difference through $2R$ has this bound on
$\avg f_I$ by integration of $f_I'$. Abel summation in $r$ applies
since $P_{r+1}-P_r$ is the difference of a new translation and
$P_r$, divided by $r+1$. For the final change to $kr^2\le s$ only
$Y\asymp s/R$ occurs. The same estimate follows directly from
$\norm{f_I}_2\ll\sqrt{sp/Y}\,B_p$ when $p\ge c/R$, since the added
restriction still gives intervals in the longer variable of the
divisor sum. For $p<c/R$ summation by parts in $k\asymp Y/R$ against the
geometric sum of size $O(1/(Rp))$ gives
$|G_I|\ll\min(1,1/(Yp))$, whence
$\norm{f_I}_2\ll\sqrt{sp/Y}\,B_p$ as well.
For $Y\asymp s/R$ the ratio of the two bounds
$\sqrt{sp/Y}\,B_p$ and $R\sqrt{Y/(sp)}\,B_p$ is
$sp/(RY)=O(1)$. Thus the cutoff change obeys the same estimate
for $\norm E_2+R\norm{\Delta_1E}_2$. Summing the first pairing
bound over $X,p$ costs at most
\[
 C H^{3/2}\sqrt{RY/s}\,(\sqrt H+AH/\sqrt Y)
\]
per $R,Y$. The first term sums to $O(H^3)$. For the second,
$\sum_{R\le Y\le s/R} A\sqrt{R/s}$ is
$O((R^3/s)^{1/2}(1+\log(s/R^3)))$ for $R^3\le s$ by splitting at
$R^2$, and $O((s/R^3)^{1/2})$ otherwise. This is summable over
dyadic $R$, proving \eqref{trialtransfer}.

\emph{Angular evaluation.}
On the support of the trial and adjacent cells the derivative of
$\fr\circ\rho$ has $L^2$ norm $O(H^{5/2})$, since the angular
frequencies are at most $s$, $[\fr]\ll H^2$ and $|\rho'|\ll H/s$.
For $F=\fr\circ\rho$ let $I$ be the union of the cells meeting
the support of $\wt P'$. The cell error is bounded by
\[
 \left|\sum_i\int_i^{i+1}
       \big((\avg F)_i-F(y)\big)\wt P'(y)\,dy\right|
 \le \norm{F'}_{L^2(I)}\norm{\wt P'}_2=o(1)
\]
by the unit-cell Poincar\'e inequality and \eqref{Lp}.
Changing variables in decreasing order and
removing the angular cutoffs gives
\[
 \pa{\avg(\fr\circ\rho)}{\wt P}
 =-\int_0^1\fr(u)(P^\circ)'(u)\,du+o(1)
 =-\sum_n |n|\widehat{\fr}(n)\overline{\widehat G^\circ(n)}+o(1).
\]
For $X/2\le n\le2X$ use the full divisor table of Section~\ref{old:13.2}
at the fixed scale $X$. It represents $\pi\ii n\widehat{\fr}(n)$
by $\sum_z c_q e(-nz)$ over all reduced centers of denominator
$q\le\sqrt X$, with normalized $\ell^2$ error $O(\sqrt H)$.
Indeed freezing the divisor endpoints changes only bounded-ratio
intervals, each of squared norm $O(H)$ by the common-multiple bound
of Section~\ref{old:10.2}. The harmonic sum errors $O(1/q)$ cost the
same by \eqref{eq:delsieve}. Here $|c_q|\ll H/q$ and $c_q=a_q(X)$ at
every retained center by \eqref{region}. The trial sum
$\sum_{z\in\mathcal R_X}a_q(X)e(-nz)$ has normalized norm
$O(H^{3/2})$ by the same sieve, so the replacement costs $O(H^2)$
per $X$ with weight $\psi(n/X)/n$.

For denominators $q,q'$ put $d=(q,q')$. The circular differences
of the two sets of fractions lie on a grid of mesh $d/(qq')$ with
multiplicity at most $d$, by counting before reduction.
Poisson summation for $\psi(u)/u$ bounds the absolute kernel sum
off the diagonal at these denominators by
$O_j(d^{1-j}(qq'/X)^j)$ for $j\ge2$. Multiplication by
$H^2/(qq')$ and summation to $\sqrt X$ give $O(H^2)$ per scale.
On the diagonal the integral is $\log2$ by the partition of unity,
with error $O_j(X^{-j})$. Including negative frequencies, the
angular sum is therefore
$2(\log2)\sum_j\norm{v_j}_2^2/\pi^2+O(H^3)=2\EE+O(H^3)$
by \eqref{diagonal}. This proves the first assertion.

\emph{The deleted coefficient.}
Take $q\asymp Q$ in the trial, $q'\asymp Q'$ in the deletion and
$p_z\asymp p$. A contributing deleted center has $p_{z'}\asymp p$
by the angular cutoff and $b_{z'}=o(sp_{z'}^2)$. Its coefficient
has height $O(H/Q')$ on a set of length $O(b')$, where
$b'=\sqrt{Hsp/Q'}$. The derivative of the trial packet bounds the
pairing for one pair by
\[
 \ll_j \frac{H^2}{QQ'}\frac{b'}{pL}
  \left(1+\frac{|x_z-x_{z'}|}{pL+b'}\right)^{-j}.
\]
By \eqref{space}, within $2^v(pL+b')$ there are at most
\[
 \ll p\left(Q^2Q'^2\,2^v(L/s+\sqrt{H/(spQ')})
                      +\min(Q^2,Q'^2)\right)
\]
pairs, counting from the smaller family and using spacing in the
other. This includes coincident centers. Summing in $v$ gives
\[
 \ll H^2\left(\sqrt{Hp}\,Q\sqrt{Q'/s}
    +H QX/s+\sqrt p\,\min(Q/Q',Q'/Q)\sqrt{HT/Q'}\right).
\]
The first term inside the parentheses sums to $O(1)$ by
$Q'\ll s^{1/3}H^{-40/3}$ and \eqref{room}. The second sums
geometrically in $Q,X$ to $O(H^{-2K_0})$ before the $O(H\log H)$
choices of $Q',p$. Summing the last term in $Q'$ gives
$O(\sqrt{pHT/Q})$. Since $Q\gg HT/p$, the sum over $Q$
is $O(p)$, summable over the shells at each $X$. This proves the second assertion. Lemma~\ref{transfer}
gives the conclusion.
\end{proof}

\section{Keeping the excess in the comparison of means}\label{mov:excess}
For two probability laws on endpoints let $\mu$ be the difference of
their means of $D$, $e$ the sum of their circular discrepancies, and
$J^*$ the mean slack under independent choices. By Lemma~\ref{lem:means},
for any real $v$ the quantity
\begin{equation}\label{localgap}
 g=J^*-2v\mu+v^2+2|v|e
\end{equation}
is nonnegative. Applying the inequality at $v+w$ and using
$|v+w|-|v|\le |w|$ gives
\[
 g\ge 2w(\mu-v)-w^2-2|w|e .
\]
Taking the supremum over $w$ yields $g\ge (|\mu-v|-e)_+^2$.
We will use the bounds
\begin{equation}\label{coerce}
 |\mu-v|\le\sqrt g+e,\qquad J^*\le 2g+2v^2 .
\end{equation}
For the latter use $|\mu|\le\sqrt{J^*}+e$ in \eqref{localgap}.
These two estimates will be used on different sets of windows.

\subsection{A common set of endpoint averages}
Choose a smooth nonnegative $\theta$ supported in $(1/4,64)$,
positive on $[4,22]$, with $\sum_{l\in2^\Z}\theta(d/l)=1$ for
$d>0$, by normalizing a bump by its dyadic sum. Use only dyadic
$l\ge1$, positive integers $d$, and write
\[
 w_{ld}=d^{-2}\theta(d/l),\quad m=\lceil H\rceil,\quad
 h_l=l/H^8,\quad \beta_l=
 \left(\text{uniform law on }[-\lfloor h_l/m\rfloor,
                                 \lfloor h_l/m\rfloor]\cap\Z\right)^{*m}.
\]
For $(l,d,i)$ take independent $\beta_l$ shifts of $i,i+d$ in
\eqref{localgap}. Thus $\mu=\Delta_d(\beta_l*D)(i)$. Put
$\alpha=1/2$ if any such shifts can produce an altered pair, and
$\alpha=1$ otherwise. Use subscripts $ldi$ when necessary.
The weight comparison is
\begin{equation}\label{weights}
 \sum_{l,d,i}w_{ld}\alpha J^*\le
 \kappa(S_\omega+2M),\qquad \kappa=1+O(H^{-8}),\quad\kappa\ge1 .
\end{equation}
To verify this, fix the realized edge $(a,a+k)$ and let $\nu_l$
be the law of the second shift minus the first. The length $k$ is
positive since $d>l/4$ and $|k-d|\le2h_l$. For each pair of shifts
there is exactly one possible $i$ at the left endpoint. With
$\omega_{a,1}=1$, the coefficient of $J_{a,a+k}$ is thus at most
\[
 \omega_{a,k}\sum_l\sum_{d\ge1}d^{-2}\theta(d/l)\nu_l(k-d)
 \le \omega_{a,k} k^{-2}\big(1+O(H^{-8})\big).
\]
Indeed, only boundedly many $l\asymp k$ occur. On each such scale
the mean value theorem permits replacing $d^{-2}\theta(d/l)$ by
$k^{-2}\theta(k/l)$ at cost $O(H^{-8}k^{-2})$ since
$\sum_{d\ge1}\nu_l(k-d)\le1$. The truncated partition sums to
at most one. Use $k^{-2}\le w_k$ for $k\ge2$ and the length-one bound.

\subsection{The linear identity and the quadratic cost}
We construct both tests with the same estimates. In this section
allow any subset of the dyadic $X$ and reduced $z=a/q$ satisfying
\begin{equation*}
 H^{-2}\le z\le1-H^{-2},\qquad q^2 H^{2K_0}\le X,\qquad
 X^2\le16H\lambda_z q,\qquad \ell=\lambda_z/X.
\end{equation*}
In particular
\[
 \ell\ge b_z/(4H),\quad q/\ell\le16H^{1-2K_0},\quad
 q^3\le16\lambda_z H^{1-4K_0},\quad
 \lambda_z\gg s/H^2,\quad X^{3/2}\ll s H^{1-K_0}.
\]
Each summand of $G$ is $H/q$ times a real Schwartz function of
$(x-x_z)/\ell$ with uniform seminorms and Fourier support in a fixed
annulus. Obtain $P$ by the multiplier $\ii\sgn(\xi)/(2\pi)$ in
the spatial variable. Sampling causes no aliasing since
$\ell\gg H^{2K_0-1}$. In \eqref{tangent} the sign is positive
because the angular coordinate decreases with $x$. The family
\eqref{region} satisfies these hypotheses by \eqref{room}. For
the moment write $\EE=\Q(G)/(4\pi^2)=\Q(P)$, which differs from
the circular energy by $o(1)$ in Lemma~\ref{transfer}.

Group the summands by dyadic $L_0\le\ell<2L_0$, writing
$G_{L_0},P_{L_0}$ for these groups. Their lattice Fourier support
is $c/L_0\le|\xi|\le C/L_0$ in radians. At fixed $X,p_z\asymp p$,
the centers are separated by $\gg H^{2K_0}sp/X$ by \eqref{space},
and $\sum_z q^{-2}\ll pH$ by the numerator count. Thus the
squared $\ell^2$ norm of this part of a group is
$O(H^3pL_0)$ by summing the decaying envelopes. For each $L_0,p$
there are boundedly many $X$. Summing $\sqrt p$ in norm and
using the Fourier support gives
$\Q(G_{L_0})\ll H^3$ and $\sum_{L_0}\Q(G_{L_0})\ll H^4$.

Put $I_{L_0}=\{l:L_0/H^2\le l\le H^2 L_0\}$ and
\[
 A_{L_0}(\xi)=\sum_{l\in I_{L_0},d}w_{ld}|e^{\ii d\xi}-1|^2
                  \widehat\beta_l(\xi),\qquad
 m_{L_0}=\frac{1-e^{-\ii\xi}}{2A_{L_0}(\xi)}.
\]
Here the transform of a symmetric lattice law uses radians.
On a fixed enlargement of the annulus,
\begin{equation}\label{inv}
 A_{L_0}=A(1+O(H^{-2})),\quad
 A=\pi|\xi|-\xi^2/2,\quad
 m_{L_0}=\ii\sgn(\xi)/(2\pi)+O(H^{-2}).
\end{equation}
The omitted tails cost $O(1/(L_0 H^2))$ by
$|e^{\ii d\xi}-1|\le\min(2,d|\xi|)$. The averaging error uses
$1-\widehat\beta_l=O((h_l\xi)^2)$. Multiply $m_{L_0}$ by a smooth
cutoff equal to one on the annulus and supported on its enlargement.
Let $Y_{L_0}$ be its action on $G_{L_0}$, and set
\[
 b_{ldi}=\sum_{L_0:\,l\in I_{L_0}}\Delta_dY_{L_0}(i).
\]
Use the weighted square-sum norm $\norm{\cdot}_w$ over $l,d,i$ and
put $p_{ldi}=\Delta_d(\beta_l*P)(i)$.

\begin{lemma}[Linear test]\label{lem:endpoint-linear}
For every such family and every finitely supported $D$,
\begin{align}
 2\sum_{l,d,i}w_{ld} b_{ldi}\mu_{ldi}&=-\pa{G}{D},\label{lin}\\
 \norm{b}_w^2&=\EE+O(H^2),\qquad \norm{b-p}_w^2\ll H^2 .\label{quad}
\end{align}
The individual summands of $Y_{L_0}$ have the same uniform
Schwartz bounds as those of $G_{L_0}$.
\end{lemma}
\begin{proof}
The operator
$2\sum_{l\in I_{L_0},d}w_{ld}\Delta_d^*\Delta_d(\beta_l*\,\cdot\,)$
has symbol $2A_{L_0}$. Applied to $Y_{L_0}$ it returns
$G_{L_0}(i)-G_{L_0}(i-1)$, since there is only one averaging factor
in the difference of the two means. Summation by parts gives
\eqref{lin}, also for rapidly decreasing $D$.
In the square of $b$ the length symbol on an intersection
of two $I$'s, with $\widehat\beta_l$ omitted, differs from $A$ by
$O(A/H^2)$ on the common annulus. Insert \eqref{inv} and use bounded
overlap of the annuli and the sum of the group energies. For the second
bound use $\norm p_w^2\le\Q(P)$ by Jensen and the partition of
unity. By \eqref{lin} with $D=P$ the cross term is
$2\langle b,p\rangle_w=-\pa{G}{P}=2\EE+o(1)$.
Indeed $|\sin\xi|/(2\pi)=A(\xi)/(2\pi^2)+O(\xi^2)$
and the integrated error is $\ll H^{1-2K_0}\Q(G)$ by the support.

The rescaled multipliers $m_{L_0}(u/L_0)$ with the cutoffs are
uniformly smooth to every fixed order. For $l\le L_0$ the contribution
to $L_0 A_{L_0}(u/L_0)$ and any fixed derivative is $O_j(l/L_0)$
by the double zero of $1-\cos$. For $l>L_0$ the constant part
costs $O_j(L_0/l)$ since $h_l/L_0\le H^{-6}$. For the oscillatory
part use $j+2$ differences in $d$ on the smooth weight, after
$j$ differentiations in $u$. This gives a factor
$O_j((L_0/l)^{j+2})$ against at most $(l/L_0)^j$ from the phase.
The resulting bounds sum, and \eqref{inv} permits reciprocation.
Consequently each contribution to $Y_{L_0}$ satisfies the same
Schwartz bounds as the tangent packet, uniformly with derivatives,
by inverse Fourier transformation on the rescaled annulus.
\end{proof}

\subsection{Discrepancy at the two endpoints}
Call a packet interior if $q\lambda_z/X^2\ge H^{100}$ and a boundary
packet otherwise. At each $X$ the boundary denominators lie between
$cX^2/(Hs)$ and $CH^{102}X^2/s$. Thus by counting numerators,
\begin{equation}\label{boundary}
 \sum_{\text{boundary at }X,\,p_z\asymp p} q^{-2}\ll p(1+\log H),
 \qquad \sum_{\text{boundary at }X}q^{-2}\ll1+\log H .
\end{equation}

\begin{lemma}[Endpoint discrepancy]\label{lem:endpoint-discrepancy}
Suppose $\lambda_z\gg s/H^2$, $q\ll s^{1/3}$,
$q^2/X\le H^{-2K_0}$ and $q/\ell\le16H^{1-2K_0}$, with
$\ell=\lambda_z/X$.
For $\ell/H^3\le l\le H^3\ell$, a $\beta_l$ law centered at $i$
with $|i-x_z|\le H^{10}\ell$ has discrepancy
\begin{equation}\label{disc}
 \eps(i,l)\ll
 \begin{cases}
 H^{-12}/q&\text{for an interior packet},\\
 1/q&\text{for any packet}.
 \end{cases}
\end{equation}
For the \emph{same range of $l$} and every $i\in\Z$, we have
\[
 \eps(i,l)\ll q^{-1}\left(1+\frac{q^2}{X}
                  (1+|i-x_z|/\ell+H^3)\right).
\]
The restriction on $l$ is essential. For example $\beta_1$ is a
point mass, with discrepancy one.
\end{lemma}
\begin{proof}
We have $|\rho(x)-z|\ll |x-x_z|/\lambda_z$ by \eqref{space}
and continuation to the tails. Split each of the $m$ boxes into
strings of $q$ sites and a remainder. The probability of choosing
only remainders is at most $(Cmq/h_l)^m=O_A(s^{-A})$ for every fixed
$A$, since $h_l\ge\ell/H^{11}$ and $m\asymp H$. On a full
string, conditional on all other
shifts, the fractional parts of $D$ differ from a translated $q$-grid
by at most $Cq(1+|i-x_z|+h_l+q)/\lambda_z$. This gives the global
bound and the second line of \eqref{disc}.

For the stronger bound use \eqref{eq:ET} through $k\le qH^{13}$.
Its Fej\'er argument applies to any probability weights and any degree.
On $|x-x_z|\le 2H^{10}\ell$ one has $-\rho'(x)\asymp1/\lambda_z$,
since $H^{10}\ell/(sp_z^2)=H^{10}/(Xp_z)\ll H^{12-2K_0}$.
For $k=nq$ the second
derivative estimate on one box gives, after summation with weights
$1/k$,
\[
 \ll \frac1q\left(\sqrt{\frac{qH^{13}}{\lambda_z}}+
                   \frac m{h_l}\sqrt{\frac{\lambda_z}{q}}\right)
 \ll H^{-12}/q .
\]
Indeed the two terms inside the parentheses are respectively
$O(H^{15/2}s^{-1/3})$ and $O(H^{12}(q\ell^2/\lambda_z)^{-1/2})$.
The latter is $O(H^{-38})$ for an interior packet.
For $q\nmid k$, write the phase at lattice points as $-kzx+kF(x)$
up to a constant modulo one, with $F'=z-\rho$. In the complex
$qH^4$ neighborhood of the shifted sites, $F$ has a holomorphic
branch with $|F'|\ll H^{11}/X$. Indeed the distance to a branch
point of the arccosine is $\gg sp_z^2$, and on a disk of half that
radius its derivative is $O(1/\lambda_z)$ from the square-root
formula. The shifted sites, enlarged by $m+qH^4$, remain within
$2H^{10}\ell$ of $x_z$ by the bound on $q/\ell$.
Since $kqH^{15}/X\le H^{28-2K_0}$, integration from the real axis
bounds $|e(kF)|$ there by an absolute constant.
Cauchy's derivative bound and the integral representation of finite
differences give $j$th differences bounded by $C j!/(qH^4)^j$ for
$j\le m$ on the required real sites. Also
$\norm{\Delta_1^j\beta_l}_1\le(Cm/h_l)^j$ by differencing distinct
box factors. The discrete product rule and $j!\le m^j$ give
\[
 \big\|\Delta_1^m\big(\beta_l(\cdot)\,e(kF(i+\cdot))\big)\big\|_1
 \le C\sum_{j=0}^m\binom mj
       (Cm/h_l)^{m-j}\big(m/(qH^4)\big)^j
 =C\big(Cm/h_l+m/(qH^4)\big)^m .
\]
Summing by parts $m$ times against $e(-kzx)$ now gives
\[
 \left|\sum_u\beta_l(u)e(kD_{i+u})\right|
 \le C(Cmq/h_l+Cm/H^4)^m=O_A(s^{-A}),
\]
since $|1-e(-kz)|\gg1/q$, $mq/h_l\ll H^{13-2K_0}$ and
$m/H^4\ll H^{-3}$. The endpoint error of the discrepancy
inequality is $O(1/(qH^{13}))$. This proves \eqref{disc}.
\end{proof}

For a contribution $b^{X,z}$ to the test, $d\asymp l$, the kernel
estimates give, with $u=\min(1,l/\ell)$,
\begin{equation}\label{env}
 |b^{X,z}_{ldi}|\ll_j \frac Hq\,u
  \sum_{x=i,i+d}(1+|x-x_z|/\ell)^{-j}.
\end{equation}
Use \eqref{disc} near either endpoint and the global bound outside.
If either endpoint lies outside $H^{10}\ell$, both are beyond $H^{10}\ell/2$ since $d\ll H^2\ell$. The resulting tail for both
endpoints costs $O(H^{-20})$ times the unrestricted envelope mass
divided by $q$, using $j=8$ in \eqref{env} and the global bound. As $\sum_d w_{ld}\ll l^{-1}$, the
cost per packet in $\sum w_{ld}|b|e$ is at most
$CH q^{-2}(1+\log H)$, with the additional factor $H^{-12}$ for
interior packets. Indeed $\sum_{l\in I_{L_0}}u\ell/l\ll1+\log H$.
By \eqref{boundary} the total is
\begin{equation}\label{edisc}
 \sum_{l,d,i}w_{ld}|b_{ldi}|e_{ldi}
   \ll H^2(1+\log H)^2+H^{-12}H^3(1+\log H) .
\end{equation}

\subsection{Where the test has significant squared mass}
For each $l$ let $\mathcal N_l$ be the union of the following sets of
integers $j$, always requiring $l\in I_{L_0}$ for the indicated packet.
For interior packets use $|j-x_z|\le H^5\ell+100l$.
For boundary packets require also $l\ge\ell/H^{1/4}$ and use
$|j-x_z|\le H^{1/4}\ell+100l$.

\begin{lemma}[Spatial tails]\label{lem:endpoint-tails}
Allow half weight when a shift can produce a pair of length
$r\le r_{z'}$ with both endpoints within $C b_{z'}$ of $x_{z'}$,
for any fixed $C$, reduced $z'$ in $[H^{-2},1-H^{-2}]$ and
$q'\le r_{z'}$. Elsewhere take $\alpha=1$.
Uniformly for $0\le R\le 30$,
\begin{equation}\label{far}
 \sum_{\dist(i,\Z\setminus\mathcal N_l)\le Rl}w_{ld}|b_{ldi}|^2\ll H^3,
 \qquad \sum_{\alpha_{ldi}=1/2}w_{ld}|b_{ldi}|^2\ll_C 1 .
\end{equation}
Both sums include all $l,d$.
\end{lemma}
\begin{proof}
If $j\notin\mathcal N_l$ and $|i-j|\le Rl$, then both $i$ and
$i+d$ lie beyond the indicated radii without the $100l$ term
for every contributing packet except the short boundary lengths,
since $R+64<100$. We quantify the tail estimate once for both
sums. In \eqref{env} use exponent $82$ beyond $H^{1/4}\ell$,
retaining two powers of decay and gaining $H^{-20}$. For fixed
$X,p,l,d$, the remaining envelopes about $i$ and about $i+d$
separately have bounded sum by spacing. Cauchy--Schwarz and
summation in $i,d$ therefore bound the squared weighted tail at
this $X,p,l$ by
\[
 C H^{-40}\sum_z \frac{H^2}{q^2}\min(1,l/\ell)^2\,\ell/l .
\]
The length factor sums geometrically in $l$. Since
$\sum_{X,z}q^{-2}\ll H^2$ and there are $O(H^2)$ groups $(X,p)$,
even Cauchy--Schwarz over these groups gives $O(H^{-34})$.

For the omitted short lengths of boundary packets, first enlarge
the sum of squares to \emph{all} spatial sites, then group by $L_0$.
This order matters because a spatial restriction can destroy Fourier
localization. At fixed $l,d$ the condition $l<\ell/H^{1/4}$ selects
whole packets. Their group annuli still have bounded overlap. Within one group sum
shells in norm using \eqref{boundary} and the spacing at fixed $X,p$. The squared norm for a fixed $L_0,l$, summed
over $d,i$, is $\ll H^2(\log H) l/L_0$ by \eqref{env}.
Summing the geometric tail and the $O(H)$ groups gives
$O(H^{3-1/4}\log H)$.

For the second estimate a shifted pair has $r\asymp l$, hence
$r_{z'}\gg l\gg\ell/H^2$ and $b_{z'}\gg H^{18.5}\ell$.
This excludes $z'=z$ even for $\ell=b_z/(4H)$. For different
centers, \eqref{space} gives
\[
 \frac{|x_z-x_{z'}|}{b_{z'}}
 \gg\frac{\sqrt{s p_{z'}}}{\sqrt H\,q\sqrt{q'}}
 \gg H^{(4K_0-1)/3-3/2},
\]
using $q^3\ll sH^{1-4K_0}$, $q'\ll s^{1/3}$ and $p_{z'}\gg H^{-2}$.
Both unshifted endpoints are within $O_C(b_{z'})$ of $x_{z'}$.
They are therefore beyond $H^{1/4}\ell$ from $x_z$, so the
$O(H^{-34})$ squared tail bound applies to the whole sum.
\end{proof}

We return to \eqref{region}, its circular energy and the altered
pairs of Section~\ref{mov:del}. These pairs satisfy
Lemma~\ref{lem:endpoint-tails} since $|y_{z,r}-x_z|\le r$.
In \eqref{localgap} choose $v=\kappa b/\alpha$ and define
\[
 \Gamma=\kappa^{-1}\sum_{l,d,i}w_{ld}\alpha g .
\]
Equations \eqref{weights}, \eqref{lin}, \eqref{quad}, \eqref{edisc}
and \eqref{far} give, for a maximizing diagram,
\begin{equation}\label{excess}
 S_\omega+\pa{G}{D}\ge-\EE+\Gamma-O(H^3),\qquad
 \norm{v-p}_w^2\ll H^2.
\end{equation}
To check the sign and the loss from altered pairs, the exact
identity before using \eqref{weights} is
\[
 \Gamma=\kappa^{-1}\sum w_{ld}\alpha J^*
       +\pa{G}{D}+\kappa\sum w_{ld} b^2/\alpha
       +2\sum w_{ld}|b|e .
\]
In particular the linear term is recovered on every test. The change
of the quadratic term from $\norm b_w^2$ is at most
$O(H^{-8})\norm b_w^2+O(1)$ by \eqref{far}. The same decomposition
gives $\norm{v-b}_w^2\ll H^{-16}\norm b_w^2+1$, so \eqref{quad}
yields the second bound of \eqref{excess}.

\section{Transferring the excess to the residual}\label{mov:res}
\begin{proposition}\label{res}
For every maximizing prefix $D$ one has
\[
 |\pa{V_*}{D-P}|\ll H^3+H^{3/2}\sqrt{\Gamma},\qquad
 2R_N\le\EE-\tfrac12\Gamma+O(H^3).
\]
\end{proposition}

We first establish a bound independent of the lower estimate.
For any real rapidly decreasing coefficient $F$,
\begin{equation}\label{generalt}
 |\pa{F}{D-P}|
 \ll \LL(F)+(H^{3/2}+\sqrt\Gamma)\sqrt{\Q(F)} .
\end{equation}
In this formula the packets, shifts and $\Gamma$ remain fixed as $F$
varies. This separation will also allow us to compare the two choices
of margins in Section~\ref{mov:comparison}.
Write $C_l=(\tau^l+\tau^{-l})/2$, $T_l=l^{-1}\sum_{a=0}^{l-1}\tau^a$,
$M_l=T_l^*T_l T_l^*(3I+C_l)/4$ and $c_l=(C_l-I)F$.
By the telescoping identity in the proof of Proposition~\ref{prop:soft} and \eqref{eq:haar}, for $B=D-P$,
\begin{equation}\label{soft}
 \pa{F}{B}=-\sum_{l,j}\frac{c_l(j)}l \Delta_l M_l B(j),\qquad
 \sum_{l,j}l^{-1}|c_l(j)|^2\ll\Q(F).
\end{equation}
Here $\tau$ is forward translation by one. For the second telescope
in Section~\ref{mov:fourth} we also allow $c_l=(I-C_l)^2F$ in
the square-sum bound, since $\|I-C_l\|_{2\to2}\le2$.
The pairing identity for rapidly decreasing sequences follows by
absolute convergence, with a bound $O(l^{-1})$ times the product
of their $\ell^1$ norms at each scale.

\begin{lemma}[Discrepancy for translated averages]\label{lem:endpoint-laws}
Fix $B_0,B_1\ge1$. Let each $\gamma_{jl}$ be any probability law on
$[j-B_0l,j+B_0l]\cap\Z$ with
\begin{equation}\label{laws}
 l\norm\gamma_\infty+l\norm{\Delta_1\gamma}_1+
 l^2\norm{\Delta_1^2\gamma}_1\le B_1 .
\end{equation}
Write $\eps(\gamma)$ for its discrepancy on $D$ modulo one.
For either choice of $c_l$ above use $L_l=\LL_l$ of
\eqref{eq:softlow} or the same weight with $1/(l\mathsf{p})$ replaced by
$1/l+(l\mathsf{p})^{-2}$, where $\mathsf{p}$ here is the slope scale. Choose the
depth constant in those ranges sufficiently large in terms of $B_0$.
Then
\begin{equation}\label{broad}
 \sum_{l,j}\frac{|c_l(j)|}l\eps(\gamma_{jl})
 \ll_{B_0,B_1}\mathcal C(F):=
 \sum_{l,j}\frac{|c_l(j)|}l L_l(j)+H^{3/2}\sqrt{\Q(F)} .
\end{equation}
\end{lemma}
\begin{proof}
Outside the indicated ranges $L_l=1$. Inside them use the
weighted Fej\'er estimate in Section~\ref{old:11.1}.
The high frequencies are bounded by $O(B_1)$ times the sum in
Section~\ref{old:8.3} formed with maximal interval sums on
$[j-B_0l,j+B_0l]$, normalized by $l$, by summation by parts.
The slope varies there by $O_{B_0}(l/\Lambda)$, with derivative
of magnitude $\asymp1/\Lambda$. Thus in \eqref{eq:firstT}
one enlarges the threshold by a constant depending on $B_0$,
taking the depth large enough that it is below $c_0\mathsf{p}$.
In \eqref{eq:secondT} only the constant changes. The counts
\eqref{eq:pack} are unchanged, and the first partial block has
$K>\Lambda/(2l^2)$. Consequently the high part has squared norm
$\ll_{B_0,B_1} H^2$ with measure $l^{-1}\sum_j$, as in
\eqref{eq:F}. Summing over $O(H)$ scales by Cauchy--Schwarz
and \eqref{soft} gives the second term.

For $k\le K_{\rm low}$ the nonlinear part of the phase has
first and second differences $\ll_{B_0}l^{-1}$ and
$\ll_{B_0}l^{-2}$ on the support enlarged by two sites.
The product rule and \eqref{laws} give \eqref{eq:softdecay}
with a constant depending only on $B_0,B_1$. For
$\delta_k\ge c_0\mathsf{p}$ one or two powers of decay give respectively
$O(1/(l\mathsf{p}))$ or $O((l\mathsf{p})^{-2})$, in addition to the Fej\'er
error $O(1/l)$. For the other fractions the signed harmonic
bound of Section~\ref{old:11.1} holds pointwise before averaging
and hence for every $\gamma_{jl}$. This gives the stated capped
weights.
\end{proof}

\begin{lemma}[Separated comparisons]\label{lem:endpoint-separation}
Keep the first test, its trial $P$ and its excess $\Gamma$ fixed.
Let $M_l'$ be a probability average obtained by translating the
convolution $T_l^*T_lT_l^*$ or taking a convex combination of
such translates. At the two bases $j,j+l$ suppose its sites
are within $Rl$ of $j$, $R\le 6$. Suppose a third base $j+hl$
has sites within $20l$ of $j$ and lies to the right in the sense
that every possible separation from either initial law is in
$[4l,22l]$. Then for either choice in Lemma~\ref{lem:endpoint-laws},
with $B_0=30$ and $B_1$ sufficiently large,
\[
 \sum_{l,j}\frac{|c_l(j)|}l\big|\Delta_l M_l'(D-P)(j)\big|
 \ll \mathcal C(F)+\sqrt{\Gamma\Q(F)} .
\]
\end{lemma}
\begin{proof}
\emph{Introducing the same shifts.}
Replace $M_l'$ by $M_l'\beta_l$ (composition of convolutions).
This costs $O(\mathcal C(F))$. To show this, let $E_l$ denote
the signed difference between an original averaging law and the
shifted one. The three box factors imply
\[
 \norm{E_l}_\infty\ll H^{-8}/l,\qquad
 \norm{\Delta_1^j E_l}_1\ll H^{-8}/l^j\quad (j=1,2).
\]
Indeed the original first difference is $O(l^{-2})$ in supremum
and its differences of orders two and three are $O(l^{-2})$ and
$O(l^{-3})$ in $\ell^1$. Telescope over shifts of size at most $h_l$.
Since $E_l$ has mass zero it is a constant times $H^{-8}$ times
a difference of two laws satisfying \eqref{laws}. To construct them
use three convolved boxes of radius $10l$ centered in total at $j$,
whose mass is $\gg1/l$ throughout the support of $E_l$, and add a
small constant times $H^8 E_l$ to this law.

For $D$ the comparison of the resulting means costs, before the
factor $H^{-8}$, at most $O(\mathcal C(F)+\sqrt{S\Q(F)})$ by
\eqref{broad}, Lemma~\ref{lem:means}, and Cauchy--Schwarz. Indeed the
sum of expected slacks weighted by $1/l$ is $O(S)$ since a fixed
edge of length $r$ receives at most $C\sum_{l\gtrsim r}l^{-2}$,
and the length-one slack is $O(S)$ by Section~\ref{sec:reduction}.
For $P$ use Jensen with the same counting and $\Q(P)$ in place of
$S$. The replacement thus costs at most a constant times
\[
 H^{-8}\big(\mathcal C(F)+(\sqrt S+\sqrt{\Q(P)})\sqrt{\Q(F)}\big)
 \ll \mathcal C(F),
\]
using $S+\Q(P)\ll H^4$.

\emph{Separated means.}
Compare each initial shifted law to the same third shifted law.
For the comparison from $j+al$ to $j+hl$, $a\in\{0,1\}$, let
$\mathbb E_{jl}^{a}$ average independent base sites $i,i+d$
under $M_l'$ before the independent $\beta_l$ shifts.
Each base pair has probability $\ll l^{-2}$ and
$w_{ld}\gg l^{-2}$ since $\theta$ is positive on $[4,22]$.
For any nonnegative array $f$ we have
\begin{equation}\label{count}
 \sum_{a,l,j}l^{-1}\mathbb E_{jl}^{a} f_{ldi}
       \ll\sum_{l,d,i} w_{ld} f_{ldi}.
\end{equation}
This counts $O(l)$ possible $j$ for each fixed $(l,d,i)$.
In particular the left side is $O(\Gamma)$ for $f=g$ since
$\alpha\ge1/2$, and $O(H^2)$ for $f=|v-p|^2$ by \eqref{excess}.

If $j\in\mathcal N_l$, apply the first inequality of \eqref{coerce}
at the base pairs. For either comparison its absolute mean
difference on $D-P$ is bounded by
$\mathbb E_{jl}^{a}(\sqrt g+|v-p|+e)$. The squared discrepancies have total weighted
cost $O(H^3)$ on these windows. In fact the base sites are within
$20l$ of $j$, so \eqref{disc} applies at every witnessing packet.
For an interior packet the number of $j$ divided by $l$ is
$O(1+H^5\ell/l)$. Summing over the allowed $l$ gives $O(H^7)$.
Multiplying by $H^{-24}/q^2$ and summing packets gives $O(1)$.
For a boundary packet the analogous count sums to
$O(H^{1/2}+\log H)$ since $l\ge\ell/H^{1/4}$. Thus
\eqref{boundary} bounds the cost by
$O(H(H^{1/2}+\log H)\log H)$. Counting more than one witness only
enlarges the upper bound. Jensen and \eqref{count} yield
\[
 \sum_{l,\ j\in\mathcal N_l}l^{-1}
   |\Delta_l M_l'\beta_l(D-P)(j)|^2\ll\Gamma+H^3 .
\]
Thus the cost on these windows is $O(\sqrt{\Q(F)}\sqrt{\Gamma+H^3})$
by \eqref{soft}.

If $j\notin\mathcal N_l$, then
$\dist(i,\Z\setminus\mathcal N_l)\le Rl$. Thus \eqref{count}
restricted to these windows, \eqref{far} and \eqref{excess}
give total weighted cost $O(H^3)$ for $v^2+p^2$.
Apply the comparison of means to the two \emph{full} laws
$M_l'\beta_l$ at once. The discrepancies
of these laws cost $O(\mathcal C(F))$ by \eqref{broad}. The mean slack of
their product is exactly the base average of $J^*$, bounded by
the base average of $2g+2v^2$ by \eqref{coerce}. The mean difference
of $P$ is the base average of $p_{ldi}$. Thus, apart from the two
full-law discrepancies, each comparison is bounded in modulus by
\[
 \big(2\mathbb E_{jl}^{a}(g+v^2)\big)^{1/2}
       +\big(\mathbb E_{jl}^{a}|p_{ldi}|^2\big)^{1/2}.
\]
The sum of its square with weight $1/l$ is $O(\Gamma+H^3)$ by
\eqref{count} restricted to these windows. Cauchy--Schwarz now
gives the claimed bound, using full-law discrepancies on the
far windows only.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{res}]
Take $M_l'=M_l$, whose offsets are in $[-3l,3l]$,
and use $R=4$, $h=14$. The separations are in $[7l,20l]$.
Lemma~\ref{lem:endpoint-separation} and \eqref{soft} give
\eqref{generalt} with $c_l=(C_l-I)F$ and $L_l=\LL_l$.
Taking $F=V_*$ and applying \eqref{resnorm} gives the first assertion.
Finally insert \eqref{delcost} and \eqref{excess} into \eqref{upper0},
using the decomposition $U=W+G+V_*$. Proposition~\ref{trialpair}
gives
\[
 2R_N\le\EE-\Gamma+O(H^3+H^{3/2}\sqrt\Gamma).
\]
Absorb the square-root term into $\Gamma/2+O(H^3)$.
\end{proof}

\pagebreak[2]
\section{Rounding at the moving cutoff}\label{mov:round}
\begin{proposition}\label{lowerbound}
For the energy of Section~\ref{mov:freq} one has $2R_N\ge\EE-O(H^3)$.
\end{proposition}

The trial uses all the centers in \eqref{region}. Its displacement
can exceed one, and the ratio of the change in curvature to the
original curvature need not tend to zero. We sample the crossings
at every intermediate density. The Jacobian of that density will
cancel in the corresponding integral.

\subsection{The interpolating densities}\label{mov:int}
Let $Z=H^{30}$. Multiply each summand of $P$ in \eqref{tangent}
by a smooth cutoff equal to one on $|x-x_z|\le Z\ell/2$ and zero
for $|x-x_z|\ge Z\ell$, obtained by rescaling one fixed even function.
Write $f_{X,z}$ for the product, $\Pi_z=\sum_X f_{X,z}$ and
$\Pi=\sum_z\Pi_z$. For every fixed $j,n\ge0$,
\begin{equation}\label{lowdecay}
 |f_{X,z}^{(j)}(x)|\ll_{j,n}
 \frac{H}{q\ell^j}(1+|x-x_z|/\ell)^{-n}.
\end{equation}
The support at $z$ has depth $2s-|x|\asymp sp_z^2$ by \eqref{room}.
At fixed $X$ the supports are disjoint by \eqref{space} and
$q\le\sqrt X/H^{K_0}$. Thus
\[
 \norm{\Pi}_\infty\ll H^2,\qquad
 \norm{\Pi}_2+\norm{\Pi|_\Z}_2\ll \sqrt{s}\,H^{-100},
 \qquad \norm{\Pi'}_2=o(1/H^{10}).
\]
The last two bounds follow by summing \eqref{Lp}, valid also after
truncation. In addition
\begin{equation}\label{lowtail}
 \Q(\Pi-P)^{1/2}\ll H^{-100}.
\end{equation}
Indeed the removed tails satisfy the same envelope bounds as in
\eqref{lowdecay} with an extra factor $Z^{-10}$ by Schwartz decay.
Apply \eqref{Lp} with this factor on each shell, using bounded
overlap of the decaying envelopes. Splitting shifts at $L_p$ and
using the first derivative for shorter shifts gives a bound
$O(Z^{-10}H^{3/2}\sqrt p)$ in $\Q^{1/2}$ per shell.

For distinct retained centers the global denominator bound after
\eqref{room} gives
\begin{equation}\label{lowsep}
 |x_z-x_{z'}|\gg H^{2K_0-1}(b_z+b_{z'}).
\end{equation}
Indeed the ratio to $b_z$ is at least a constant times
$\sqrt{sp_z/(Hqq'^2)}$. At the same center, \eqref{region} gives
$q^3\le\lambda_z/(C_0^2H^{4K_0+1})$, hence
$b_z/q\ge C_0 H^{2K_0+1}$. At one center geometric summation in
$\ell\ge C_0 b_z$ yields
\begin{equation}\label{lowlocal}
 \lambda_z\norm{\Pi_z'}_\infty\ll b_z,\qquad
 \lambda_z\big(\norm{\Pi_z''}_\infty+\norm{\Pi_z'''}_1\big)
       \ll C_0^{-2},\qquad
 \lambda_z\norm{\Pi_z''}_1\ll b_z .
\end{equation}
The packets with $\ell\le Z^5b_z$ are supported in disjoint
neighborhoods $|x-x_z|\le Z^6b_z$ as $z$ varies. The remaining
packets together have second derivative bounded by
$O(H Z^{-10}|\rho'(x)|)$, by disjointness at each $X$ and
$|\rho'(x)|\asymp1/\lambda_z$ on the support. In particular, for
$C_0$ sufficiently large and $0\le\sigma\le1$,
\[
 \rho_\sigma=\rho+\sigma\Pi',\qquad
 \tfrac12|\rho'|\le-\rho_\sigma'\le 2|\rho'|
       \quad(-2s<x<2s).
\]
Each density decreases from one to zero. At $x_z$ we also have
\begin{equation}\label{lowanchor}
 |\rho_\sigma(x_z)-z|\ll H^{-100}b_z/\lambda_z .
\end{equation}
Indeed every packet centered at $x_z$ has zero derivative there
by evenness. A contributing packet at $z'\ne z$ has
$Z\ell'\gg\lambda_z/(qq')$ by \eqref{space}, so its derivative
is $O(HZq/\lambda_z)$. Sum over the $O(H)$ scales using
$b_z/q\gg H^{2K_0}$.

\subsection{The crossing identity}\label{mov:cross}
Let $F$ be the primitive of $\rho-\ind_{(-\infty,0)}$ vanishing
at $-\infty$. With a common uniform $\theta\in[0,1)$ take
\[
 T_j=\lfloor F(j)+\Pi(j)+\theta\rfloor,\qquad
 \xi_j=\ind_{\{j<0\}}+T_{j+1}-T_j .
\]
These occupations are binary since $0\le\rho_1\le1$. The two tails
of $T$ vanish, so this is a diagram, agreeing with the vacuum
on cells wholly outside the bulk. Its prefix satisfies
$D_j=T_j-F(j)$, $\E D_j=\Pi(j)$ and $M\ll H^2$.

Write $\Delta_r f(y)=f(y+r)-f(y)$ for real arguments as well.
Set $r_*=c s/H^2$ with a sufficiently small absolute $c>0$ so
that any interval of length at most $2r_*$ meeting a support at $z$
lies at depth comparable to $sp_z^2$. For $2\le r\le r_*$ put
\[
 v_r(y)=\Delta_r\Pi(y),\qquad
 B_{\sigma,r}(y)=A_r(y)+\sigma v_r(y)
             =\int_y^{y+r}\rho_\sigma(x)\,dx .
\]
For $1\le m<r$ let $y_{\sigma,r,m}$ be the unique solution of
$B_{\sigma,r}(y)=m$. Define two quadratic forms, keeping the roots
fixed when changing the argument $f$,
\begin{align*}
 \B_\sigma(f)&=\sum_{2\le r\le r_*} w_r\sum_{m=1}^{r-1}
     \frac{|\Delta_r f(y_{\sigma,r,m})|^2}
          {|\partial_y B_{\sigma,r}(y_{\sigma,r,m})|},\\
 \A(f)&=\sum_{2\le r\le r_*}w_r\int_\R|\Delta_r f(y)|^2\,dy .
\end{align*}
The following estimate will also apply to the trial of Section~\ref{c:trialsec}.
We record the hypotheses so the change of profiles can be checked
separately.

\begin{lemma}[Rounding]\label{g:rounding}
For dyadic $X$ and reduced $z=a/q$ use the notation above, allowing slopes in
$[H^{-2},1-H^{-2}]$ and $cs/H^4\le r_*\le cs/H^2$ chosen so that
the stated depth condition holds. Assume
\begin{gather*}
 X\ge q^2 H^{2K_0},\qquad \ell=\lambda_z/X\ge b_z/(4H),\qquad
 b_z/q\gg H^{2K_0},\\
 |x_z-x_{z'}|\gg H^{2K_0-3}(b_z+b_{z'})\qquad(z\ne z').
\end{gather*}
Retain the cutoffs at $Z\ell$, evenness about $x_z$, and
\eqref{lowdecay} with the additional factor
$\nu_\ell=(1+b_z/\ell)^{-10}$ on its right. Suppose
$-\rho_\sigma'\asymp|\rho'|$ throughout the open bulk and
\eqref{lowanchor} holds at every active center, uniformly in $\sigma$.
Then the common uniform rounding satisfies
\begin{align}
 \E S&=2\int_0^1(1-\sigma)\B_\sigma(\Pi)\,d\sigma+o(1),
                  \label{lowcross}\\
 \E S&=\A(\Pi)+O\big(H^2(1+\log H)\big).\label{g:quadrature}
\end{align}
The constants may depend on the fixed bounds in the hypotheses.
\end{lemma}

The packets of Section~\ref{mov:int} satisfy these hypotheses since
$\ell\ge C_0 b_z$. For the general packets, at each scale
the supports are disjoint by \eqref{space}. We still have
\eqref{Lp} for the truncated sum by the same squared envelope
estimate, hence the three size bounds preceding \eqref{lowtail}.
Indeed $X^2\le16H\lambda_z q$ implies
$X^{3/2}\ll sH^{1-K_0}$, and the smallest $X$ is at least
$4H^{2K_0}$. Also \eqref{lowlocal} holds for any subset of
scales with a fixed constant in place of $C_0^{-2}$, since
$\sum_\ell\nu_\ell(b_z/\ell)^j\ll1$ for $j=1,2$.
The proof of the lemma occupies the rest of this subsection and
the next two.

Indeed the rounded count has mean $u+v$ and variance $V(u+v)$,
where $u=A_r(i)$ and $v=v_r(i)$. The expected slack is
$J_*(u,v)=g(u+v)-g(u)-(2u+h(u))v$, with $g(u)=u^2+V(u)$.
Between successive integers $g$ is affine and its slope jumps
by two. Thus each strictly crossed integer $m$ contributes
$2|u+v-m|$, an initial tie contributes $|v|$ and a terminal tie
contributes zero. This description allows several crossings.

For fixed $r,m$ abbreviate the root by $y_\sigma$. If
$v_r(y_0)=0$ the root is constant. Otherwise $v_r(y_\sigma)$
never vanishes by uniqueness, and the root moves monotonically with
$dy_\sigma/d\sigma=-v_r(y_\sigma)/\partial_y B_{\sigma,r}(y_\sigma)$.
The contribution as a function of the start $y$ is
$2|B_{1,r}(y)-m|$ between $y_0$ and $y_1$, with half height at
$y_0$ and zero elsewhere. Its integral is
\[
 2\int_0^1(1-\sigma)
   \frac{|v_r(y_\sigma)|^2}{|\partial_y B_{\sigma,r}(y_\sigma)|}
       \,d\sigma .
\]
Its variation is $4|v_r(y_0)|$ by monotonicity.
In fact its limiting height from inside the crossing interval at
$y_0$ is $2|v_r(y_0)|$. The half value at that point splits the
jump into two equal parts without changing its total variation. At $m=0,r$
the exterior plateaus for both profiles coincide, contributing
zero. Even when the crossing intervals overlap, comparison on the
unit cells gives
\[
 \left|\sum_i J_*(A_r(i),v_r(i))
       -\int_{\R}J_*(A_r(y),v_r(y))\,dy\right|
 \le 4\sum_{m=1}^{r-1}|v_r(y_{0,r,m})|.
\]
Sum this last bound packet by packet. For fixed $r$ the number
of $m$ for which either endpoint of the unperturbed root meets
$[x_z-Z\ell,x_z+Z\ell]$ is $O(1+rZ/X)$. Indeed the start belongs
to the union of this interval and its translate by $-r$, and
$|A_r'|\ll r/\lambda_z$ on both by the depth condition.
Each difference is $O((H/q)\min(1,r/\ell))$. The weighted
error for this packet is therefore at most
\begin{equation}\label{g:cell}
 \frac{CH}{q}\sum_{2\le r\le r_*}
   \frac{\min(1,r/\ell)}{r^2}(1+rZ/X)
 \ll\frac{H^2}{q}\left(\frac1\ell+\frac ZX\right).
\end{equation}
Since $1/\ell\le16Hq/X$, summing over at most $q$ numerators
and $q\le Q_X=\sqrt X/H^{K_0}$ gives
$O(H^2(HQ_X^2/X+ZQ_X/X))$ per $X$. This sums to $o(1)$
over the $O(H)$ scales, including the smallest scale.
For $r>r_*$, $J_*(u,v)\ll |v|+v^2$ by the Lipschitz bound for $V$.
The sampled $\ell^1$ and squared $\ell^2$ norms of $\Pi$ are
$O(sH^{-100})$ by its support and the preceding bounds. This tail
costs $o(1)$, proving \eqref{lowcross}.

\subsection{Separating the lengths}
Use a subscript $R$ to restrict either form to $R\le r<2R$,
$r\le r_*$, with $R$ dyadic. Uniformly in $\sigma$ we have
\begin{equation}\label{lowblock}
 \B_{\sigma,R}(f_{X,z})+\A_R(f_{X,z})
 \ll \frac{H^2\nu_\ell^2}{q^2}\left(
 \min\left(\frac R\ell,\frac\ell R\right)
 +\frac{b_z^2}{H\ell^2}\min\left(1,\frac{\ell^2}{R^2}\right)
 \right).
\end{equation}
For $\A_R$ apply \eqref{lowdecay} to the function and its derivative.
For the sampled form write $\lambda=\lambda_z$, $b=b_z$. Count
the pairs $(r,m)$ for which either endpoint lies within $J\ell$
of $x_z$, where $1\le J\le 2Z$. The corresponding phase
$\Phi(r)=B_{\sigma,r}(x_z)$ or $B_{\sigma,r}(x_z-r)$ satisfies
\[
 |\Phi(r)-m|\ll RJ\ell/\lambda,\qquad
 |\Phi'(r)-z|\ll(R+H^{-100}b)/\lambda .
\]
These follow from the bounds on $\rho_\sigma'$ and \eqref{lowanchor}.
If $q>2R$, then $r<q\ll\ell$, so $|m/r-z|\ll J\ell/\lambda
\ll Z/X=o(q^{-2})$, contradicting rational spacing. For $q\le2R$
the variation of $\Phi(r)-rz$ on a string of at most $q$ consecutive
lengths is $O(q(R+H^{-100}b)/\lambda)=O(R\ell/\lambda)$ since
$q\ll\ell$ and $H^{-100}b\ll\ell$. The points $m-rz$
on each string are distinct elements of $q^{-1}\Z$. Thus there
are $O(R/q+R^2J\ell/\lambda)$ pairs. On these pairs the weight
$w_r/|\partial_y B_{\sigma,r}|$ is $O(\lambda/R^3)$. Group by
dyadic distance to the nearer endpoint, using \eqref{lowdecay}
and the derivative gain $R/\ell$ for $R\le\ell$. This bounds the
sampled form by
\[
 \ll \frac{H^2\nu_\ell^2}{q^2}\frac{\lambda}{R^3}
  \min(1,R^2/\ell^2)(R/q+R^2\ell/\lambda),
\]
which proves \eqref{lowblock}.

At a fixed $X$ at most two centers occur in any difference, so
the form for any subset of these packets is bounded by twice the
sum of the individual forms. The bracket in \eqref{lowblock}
times $\nu_\ell^2$ sums to $O(1)$ over $R$. Indeed the first term
sums geometrically and the second costs $O(1/H)$ per scale by
$\nu_\ell b_z/\ell\ll1$. The triangle inequality
over $X$ now gives $O(H^5)$ for either full form, also for subsets
depending on $R$. In each block discard packets with
\[
 \ell<R/Z,\qquad\text{or}\qquad \ell>ZR\ \text{and}\ \ell>Zb_z .
\]
For them the bracket times $\nu_\ell^2$ is $O(Z^{-1})$. Their combined squared norm
over all blocks is $O(H^6/Z)$ by the same calculation. By
Cauchy--Schwarz this changes either full form by
$O(H^{11/2}/\sqrt Z+H^6/Z)=o(1)$, uniformly in $\sigma$.
In discarding terms we keep the roots fixed at those for the
\emph{full} perturbation.

Each remaining packet has $\ell\le Z\max(R,b_z)$.
If two distinct centers have $R\le\max(b_z,b_{z'})$, their shifted
supports are disjoint by the separation hypothesis. Otherwise the two lengths
are at most $ZR$, and
\[
 |x_z-x_{z'}|\gg H^{2K_0}\sqrt{\ell\ell'}
             \ge H^{2K_0}R/Z
\]
by \eqref{space} and the upper denominator cutoffs. This again
exceeds both support radii and the shifts. Thus only products at a
common center remain.

\emph{The shortest lengths.}
Fix $z$, write $b=b_z$, $\lambda=\lambda_z$, and take $R\le b/Z^3$.
Every remaining packet has $\ell\le Zb$. A root touching the
support at either endpoint satisfies
\[
 |m-rz|\ll RZ^2 b/\lambda\ll H/(Zq)=o(1/q),
\]
by \eqref{lowanchor} and the curvature bounds. Hence $q\mid r$
and $m=rz$. The interval must contain the point where
$\rho_\sigma=z$. Its distance from $x_z$ is $O(H^{-100}b)$ by
\eqref{lowanchor} and the lower curvature bound. Thus the two
endpoints are within $O(R+H^{-100}b)$ of $x_z$.
The sum at this center is even and has second derivative
$O(1/\lambda)$ by \eqref{lowlocal}. Its difference at the root
is $O(R(R+H^{-100}b)/\lambda)$. There are $O(R/q)$ such roots
with weight $O(\lambda/R^3)$, so this block costs at most
\[
 C\frac H{q^2}(R/b+H^{-100})^2
\]
in $\B_\sigma$. In $\A$ the cost is $O((H/q)^2 R/b)$ since
the $L^2$ derivative norm is
$O((H/q)\sum_\ell\nu_\ell/\sqrt\ell)=O(H/(q\sqrt b))$.
Geometric summation and $\sum_z q^{-2}\ll H$ show that all these
blocks together cost $o(1)$. It remains to compare the forms for
\begin{equation}\label{lowcomparable}
 R>b/Z^3,\qquad R/Z\le\ell_1,\ell_2\le Z\max(R,b)\le Z^4 R .
\end{equation}

\subsection{Quadrature at the perturbed crossings}\label{mov:grid}
Fix a product as in \eqref{lowcomparable}. Put $Z_1=Z^4$ for
the estimates below, keeping the cutoff of each packet at $Z\ell$.
Write $f_1,f_2$ for the packets, $d_j=\min(1,R/\ell_j)$,
$\lambda=\lambda_z$ and
$M_0=H^2\nu_{\ell_1}\nu_{\ell_2}\lambda/(q^2R^3)$.
For real $R\le r\le 2R$ set
\[
 u_r(y)=B_{\sigma,r}(y)-rz,\qquad
 L_r(y)=\frac{w_r\Delta_r f_1(y)\Delta_r f_2(y)}
                  {|\partial_y B_{\sigma,r}(y)|}.
\]
We use the same logarithmic formula for $w_r$ and extend $L_r$ by
zero off the relevant supports. Put $\mathcal H_r=L_r\circ u_r^{-1}$
on $(-rz,r(1-z))$, extending by zero elsewhere. Wherever the numerator
can contribute, $|y-x_z|\ll Z_1^2R$ and $Z_1^2R\le Z_1^3\ell_1=o(sp_z^2)$.
There
\[
 |\partial_y u_r|\asymp R/\lambda,\qquad
 |\partial_r u_r|\ll Z_1^2 R/\lambda,\qquad
 |u_r|\ll Z_1^2R^2/\lambda.
\]
Indeed the error in \eqref{lowanchor} is
$O(R/\lambda)$ because $b_z<Z^3R$. The last bound is
$o(r\min(z,1-z))$, so the extension is smooth across the moving
endpoints. The estimates needed below are
\begin{equation}\label{lowgrid}
 \norm{\mathcal H_r}_\infty\ll M_0,\qquad
 \norm{\partial_r\mathcal H_r}_\infty\ll M_0 Z_1^3/R,\qquad
 \operatorname{Var}(\mathcal H_r)\ll M_0 d_1d_2 .
\end{equation}
For the first two bounds use \eqref{lowdecay},
$|\partial_r(u_r^{-1})|\ll Z_1^2$, $|w_r'|\ll R^{-3}$
and the bounds $O(1/\lambda)$ for the two first derivatives
of $\partial_y B_{\sigma,r}=\rho_\sigma(y+r)-\rho_\sigma(y)$.

For the variation bound each difference $\Delta_r f_j$ has
supremum and variation $O(H\nu_{\ell_j}d_j/q)$, by integrating its first
and second derivatives when $R\le\ell_j$. We show that on
$I=[x_z-5Z_1^2R,x_z+5Z_1^2R]$,
\begin{equation}\label{lowjac}
 \int_I|\rho_\sigma'(y+r)-\rho_\sigma'(y)|\,dy\ll R/\lambda .
\end{equation}
The original profile satisfies this by
$|\rho''|\ll1/(\lambda sp_z^2)$ on the enlarged interval.
The center $z$ contributes at most $r\norm{\Pi_z'''}_1$
by \eqref{lowlocal}. For all other centers, packets with
$\ell'>Z_1^5 b_{z'}$ contribute $O(H Z_1^{-10}Z_1^2 R/\lambda)$.
For the rest, consider the neighborhoods of radius $Z_1^6 b_{z'}$
meeting $[x_z-8Z_1^2 R,x_z+8Z_1^2 R]$. By the separation
hypothesis and $Z_1^6=H^{720}\ll H^{2K_0-3}$ their centers
have distance $O(Z_1^2 R)$ from $x_z$ and
$b_{z'}\ll H^{3-2K_0} Z_1^2 R$. Enlarging each radius to
$H^{K_0} b_{z'}$ still gives disjoint intervals inside an interval
of length $O(Z_1^2 R)$. Hence $\sum_{z'} b_{z'}\ll H^{-K_0} Z_1^2 R$,
and $\lambda_{z'}\asymp\lambda$. The last bound of \eqref{lowlocal},
valid for any subset of scales, proves \eqref{lowjac}. Consequently
the reciprocal Jacobian has the uniform estimate
\[
 \operatorname{Var}_I\left(\frac1{|\partial_y B_{\sigma,r}|}\right)
 \le\left(\inf_I|\partial_y B_{\sigma,r}|\right)^{-2}
       \int_I|\rho_\sigma'(y+r)-\rho_\sigma'(y)|\,dy
 \ll (\lambda/R)^2(R/\lambda)=\lambda/R.
\]
In particular, estimating the derivative over all of $I$ by its
supremum, which would introduce a factor $Z_1^2$, is unnecessary.
The product rule for variation and monotonicity of $u_r$ now give
the last estimate in \eqref{lowgrid}.

At integer $r$ the sampled product is $\sum_{m\in\Z}\mathcal H_r(m-rz)$
and the integral product is $\int_\R\mathcal H_r(u)\,du$, since the
change of variables cancels the Jacobian. Split the lengths into
strings of $q$ consecutive integers with a possible final shorter
string. Here $q/R\ll Z^3H^{-2K_0}$ by $b_z/q\gg H^{2K_0}$.
Put $U_0=M_0q R^2/\lambda$. The quantity $qR^2/\lambda$
can be small. The grid count uses the enlarged support, for which
\[
 qZ_1^2 R^2/\lambda=H Z_1^2(R/b_z)^2>H Z^2 .
\]
Thus a possible extra grid point is absorbed by the length bound.
On a full string freeze $\mathcal H_r$ at its initial length. The
arguments traverse $q^{-1}\Z$ exactly once, with
$O(q Z_1^2 R^2/\lambda)$ points in the joint support. For the sum and
the integral together the freezing error is
$O(U_0 Z_1^5 q/R)$ by \eqref{lowgrid}. A final shorter string
costs $O(U_0 Z_1^2)$ in absolute value, since it uses a subset
of the same grid. For a frozen function $f$ the grid error satisfies
\[
 \left|\sum_{j\in\Z}f(j/q)-q\int_\R f(u)\,du\right|\le\operatorname{Var}(f),
\]
by integrating the difference from the left endpoint on each
grid cell. Thus the total error over this length block is
\[
 \ll \frac{H^2\nu_{\ell_1}\nu_{\ell_2}}{q^2}
       \left(Z_1^5\frac qR+\frac{\lambda}{qR^2}d_1d_2\right).
\]
Here the freezing errors were summed over $O(R/q)$ full strings,
the last string was charged once, and the grid errors are bounded
by $O((R/q)M_0 d_1d_2)$. The first term is negligible even after
summing $O(H^3)$ triples of scales per center since
$Z_1^5q/R\ll H^{690-2K_0}$. For the grid term we use
\[
 \sum_\ell \nu_\ell\min(1,R/\ell)\ll
 \begin{cases}
 R/b_z,&R\le b_z,\\
 1+\log(R/b_z),&R>b_z .
 \end{cases}
\]
The first line follows from $\sum_\ell\nu_\ell b_z/\ell\ll1$.
For the second, split at $b_z,R$ and sum geometric series on the
two outer intervals. Since $\lambda/q=b_z^2/H$, summing both
packet indices costs $O(H/q^2)$ per block for
$b_z/Z^3<R\le b_z$. There are $O(1+\log H)$ such blocks.
For $2^j b_z<R\le2^{j+1}b_z$, $j\ge0$, the cost is
$O((H/q^2)4^{-j}(1+j)^2)$, summable over $j$.
Summing over centers and including the discarded terms gives,
uniformly in $\sigma$,
\begin{equation}\label{lowquad}
 \B_\sigma(\Pi)=\A(\Pi)+O\big(H^2(1+\log H)\big).
\end{equation}
Substituting into \eqref{lowcross} and using
$2\int_0^1(1-\sigma)\,d\sigma=1$ proves
\eqref{g:quadrature} and completes the proof of
Lemma~\ref{g:rounding}.\qed

\begin{proof}[Proof of Proposition~\ref{lowerbound}]
Replacing the integrals in $\A(\Pi)$ by sums over integer starts
changes the square root by $O(\norm{\Pi'}_2)$, since the unit-cell
step approximation to $\Pi$ has this $L^2$ error and
$\sum_{r\ge2}w_r<\infty$. Extending the sums past $r_*$ costs
$O(\norm{\Pi|_\Z}_2^2/r_*)=o(1)$ in the squared form. The omitted
length one and the change from $w_r$ to $r^{-2}$ cost
$O(\norm{\Pi'}_2^2)$ by $w_r-r^{-2}=O(r^{-4})$ and
$\norm{\Delta_r\Pi}_2\le r\norm{\Pi'}_2$ for the sampled differences.
By \eqref{lowtail} and Lemma~\ref{transfer}, $\A(\Pi)=\EE+o(1)$.
Lemma~\ref{g:rounding} gives
$\E S=\EE+O(H^2(1+\log H))$.

Finally $\Q(U)\ll H^4$ by Proposition~\ref{prop:quadratic}. By \eqref{eq:latpair},
$|\pa{U}{\Pi-P}|\ll\sqrt{\Q(U)\Q(\Pi-P)}$, so
\eqref{lowtail} allows us to use Proposition~\ref{trialpair} in \eqref{lower0}.
As $M\ll H^2$, this gives
$2R_N\ge-\EE+2\EE-O(H^3)$.
\end{proof}

\section{The first comparison and the fixed margins}\label{mov:comparison}
\begin{proof}[Proof of Theorem~\ref{main}]
Propositions~\ref{res} and \ref{lowerbound} give
\[
 \EE-O(H^3)\le 2R_N\le\EE-\Gamma/2+O(H^3).
\]
Consequently $\Gamma\ll H^3$, with no use of this bound in proving
either inequality. By Propositions~\ref{trialpair} and~\ref{res},
\begin{equation}\label{finalres}
 |\pa{V_*}{P}|+|\pa{V_*}{D-P}|+|\pa{V_*}{D}|\ll H^3 .
\end{equation}
In particular $R_N=\EE/2+O(H^3)$. This and Lemma~\ref{volume}
give the first equality of \eqref{goal}.

To see the coefficient directly, put $u=\log q$, $v=\log(X/q^2)$
and integrate in the reverse order from Lemma~\ref{volume}. The
weighted area with $2v+3u\le T$, $u,v\ge0$, equals
\[
 I(T)=\frac13\int_0^{T/2}v^2(T-2v)\,dv,\qquad
 I'(T)=\frac{T^3}{72}.
\]
The normalization for the saving is $(1/2)\cdot\pi^{-2}\cdot
(6/\pi^2)=3/\pi^4$, from the hook formula, the energy and the
totient sum respectively. Differencing the explicit integrals gives
\[
 \frac{3}{\pi^4}\big(I(t-\log H)-I(t)\big)
 =-\frac{t^3\log H}{24\pi^4}
      +O\big(t^2(\log H)^2\big).
\]
Only the polynomial integral has been differentiated. All boundary
and comparison errors already sum to $O(H^3)$. Since $I(t)=t^4/288$,
$2t=\log N$ and $\log H=\log\log N+O(1/(N\log N))$, this yields
the coefficient $-1/(192\pi^4)$ in \eqref{goal}.
\end{proof}

\subsection{The pairing at fixed margins}
The estimate \eqref{finalres} uses the same moving cutoffs in the
residual and in the trial. With fixed margins the residual still
has a small pairing with its own trial, but its pairing with a
maximizer records the energy of the omitted frequencies.

\begin{corollary}\label{fixed}
Fix $0<\eta<1/40$ and $0<\delta<1/4$. Let $W_{\rm f}$ be the
deletion \eqref{eq:deleteW}. Use \eqref{eq:activeG} and
\eqref{eq:activeP} with the same $\psi$ as in \eqref{tangent},
and write $G_{\rm f}$ for the cell averages of $G^\circ_{\rm f}\circ\rho$,
$P_{\rm f}$ for the integer samples of $P^\circ_{\rm f}\circ\rho$
and $\EE_{\rm f}$ for the energy in \eqref{eq:energy-vol}.
Then
\begin{align*}
 \Q(G_{\rm f})/(4\pi^2)&=\EE_{\rm f}+o(1),&
 \Q(P_{\rm f})&=\EE_{\rm f}+o(1),\\
 \pa{G_{\rm f}}{P_{\rm f}}&=-2\EE_{\rm f}+o(1),&
 \pa{W_{\rm f}}{P_{\rm f}}&=o(1).
\end{align*}
Put $V_{\rm f}=U-W_{\rm f}-G_{\rm f}$. For every maximizing prefix $D$,
\begin{align*}
 |\pa{V_{\rm f}}{P_{\rm f}}|&\ll_{\eta,\delta}H^3,\\
 \pa{V_{\rm f}}{D}
 &=-\frac{1-(1-2\delta)(1-8\eta)^2(1+32\eta^2)}
           {24\pi^4}\,t^4+O_{\eta,\delta}(H^{7/2}).
\end{align*}
In particular the second residual pairing is negative and of quartic
order for all sufficiently large $s$.
\end{corollary}

\begin{proof}
Constants below may depend on the fixed margins and cutoffs.
Every center in \eqref{eq:active} at $X$ satisfies \eqref{region}
at $X/2,X,2X$ for large $s$, since $p_z\gg_\delta1$ and $s^\eta$
dominates every fixed power of $H$. Let $v_j^{\rm f}$ be the vector
of fixed weights at $X=2^j$, extended by zero, and put
\[
 A_{\rm f}=\frac{\log2}{\pi^2}\sum_j\norm{v_j^{\rm f}}_2^2
          =\EE_{\rm f}+O(H^3)
\]
by \eqref{eq:orthpacket} and \eqref{eq:packet-edges}.

\emph{Transfer for the fixed packets.}
Lemma~\ref{transfer} applies to the subfamily \eqref{eq:active}.
Indeed the variation and sampling errors are summed absolutely
over packets, and \eqref{Lp} uses only spacing and upper bounds
for sums of squared weights. The energy bound $O(H^4)$ here
follows from \eqref{eq:energy-vol}. Replacing the individual
angular cutoffs by $\chi$ costs $O_A(s^{-A})$ in $C^2$ for every
$A$, as in \eqref{eq:packetfourier}. This also suffices after
composition and sampling, since the supports lie in a compact
slope interval with $O(s)$ lattice sites. Thus both lattice
seminorms $\Q^{1/2}$ change by $O(H^{-100})$ in passing from
the restricted tangent samples to $G_{\rm f},P_{\rm f}$, including
the cell averages for $G_{\rm f}$. The circle energy changes by
$o(1)$. Squaring the seminorms and using Lemma~\ref{transfer}
proves the two energy statements. The pairing changes by $o(1)$
as well, since
$|\pa{F}{B}|\ll\sqrt{\Q(F)\Q(B)}$ by \eqref{eq:latpair}.
This gives $\pa{G_{\rm f}}{P_{\rm f}}=-2\EE_{\rm f}+o(1)$.

In the remaining pairings we may use the curved trial of
Lemma~\ref{transfer} for $P$ and its restriction to the fixed
centers for $P_{\rm f}$. The variation errors are $O(H^{-100})$,
the coefficients $U,W_{\rm f}$ are $O(H)$ by \eqref{eq:U} and
disjointness in \eqref{eq:deleteW}, and $G_{\rm f}=O(H^2)$ by
separation at each scale. Estimate \eqref{trialtransfer} holds
also for the fixed trial. Indeed the centering and high band
estimates use only \eqref{Lp} for the trial, and the low band
estimate also uses the shell support, preserved under restriction.

For the angular evaluation in Proposition~\ref{trialpair}, restrict
the trial sum to the fixed centers. Its normalized block norm is
still $O(H^{3/2})$ by \eqref{eq:delsieve}, so replacing the raw
coefficient by the divisor table costs $O(H^2)$ per scale as before.
The absolute off-diagonal bound only decreases. At each fixed center
the raw weight is $a_q(X)$, and the diagonal integral is $\log2$.
Together with Proposition~\ref{trialpair} this gives
\[
 \pa{U}{P_{\rm f}}=-2A_{\rm f}+O(H^3),\qquad
 \pa{U}{P}=-2\EE+O(H^3).
\]

\emph{The mixed product.}
For the curved moving trial $B=B^\circ\circ\rho$ and
$F=G^\circ_{\rm f}\circ\rho$,
replacing the cell pairing by $\int F B'$ costs at most
$\norm{F'}_2\norm{B'}_2=o(1)$ by \eqref{Lp} and the unit-cell
Poincar\'e inequality. The decreasing change of variable gives
$-\int_0^1 G^\circ_{\rm f}(B^\circ)'$. Removing the angular cutoffs
costs $o(1)$ by Lemma~\ref{transfer} and \eqref{eq:packetfourier},
using Cauchy--Schwarz in the circle seminorm. For the periodized
sums the multiplier from $G^\circ$ to $(P^\circ)'$ is $|n|$.
Use the Poisson calculation in \eqref{eq:orthpacket}. The row
and column bounds of Lemma~\ref{volume} apply by inclusion of the
fixed families. With $v_j$ the moving weights and
$\alpha_\psi=\log2-2\beta_\psi$, we obtain
\[
 -\pa{G_{\rm f}}{P}
 =\frac2{\pi^2}\sum_j\big\langle v_j^{\rm f},
      \alpha_\psi v_j+\beta_\psi(v_{j-1}+v_{j+1})\big\rangle+o(1)
 =2A_{\rm f}+o(1).
\]
Indeed on the support of $v_j^{\rm f}$ we have
$v_{j-1}+v_{j+1}=2v_j=2v_j^{\rm f}$ by the three inclusions
and linearity of $a_q(X)$ in $\log X$.

\emph{The fixed deletion.}
For either trial take dyadic denominators $q\asymp Q$ in the
trial and $q'\asymp Q'$ in $W_{\rm f}$. Write $L=s/X$ and
$B'=\sqrt{s/Q'}$. Each deleted center $z'$ contributes height
$O(H/Q')$ within $O(B')$ of $x_{z'}$. A contributing curved
packet has $p_z\gg_\delta1$ by its angular cutoff, so its
derivative bounds the pairing of one pair of centers by
\[
 \ll_m \frac{H^2}{QQ'}\frac{B'}L
       \left(1+\frac{|x_z-x_{z'}|}{L+B'}\right)^{-m}.
\]
By \eqref{space}, counting from the smaller family gives at most
$O(Q^2(Q')^2\,2^v(L+B')/s+\min(Q^2,(Q')^2))$ pairs within
$2^v(L+B')$, including coincidences. Summing with decay for
$v\ge0$ bounds the contribution at $X,Q,Q'$ by
\[
 \ll H^2\left(
 Q\sqrt{Q'/s}+\frac{QX}{s}
 +\min(Q/Q',Q'/Q)\sqrt{T/Q'}\right),\qquad T=X^2/s .
\]
Here $Q'\ll s^{1/3}$. For the fixed trial all three terms in
parentheses are $O(s^{-\eta/2})$ by \eqref{eq:active}, so
$\pa{W_{\rm f}}{P_{\rm f}}=o(1)$. For the moving trial the first
two are $O(H^{-K_0})$ by \eqref{room}. The last sums over $Q'$
to $O(\sqrt{T/Q})$, then over $Q\gg HT$ to $O(H^{-1/2})$.
There are $O(H)$ scales $X$, giving
$|\pa{W_{\rm f}}{P}|\ll H^{5/2}$.

Combining the pairings proves the trial estimate for $V_{\rm f}$
and gives $\pa{V_{\rm f}}{P}=-2(\EE-\EE_{\rm f})+O(H^3)$.
Finally $\Q(V_{\rm f})\ll H^4$ by \eqref{eq:rawres}, and
$\LL(V_{\rm f})\ll H^3$ by Proposition~\ref{prop:soft} and
Lemmas~\ref{lem:softjumps} and~\ref{lem:softpackets}.
Indeed $B_q\asymp_\delta\sqrt{s\sin(\pi z)/q}$ for the deleted
centers, and on the support of $\chi$ the chain rule gives the
packet bounds of Lemma~\ref{lem:softpackets} with $\ell_u\asymp_\delta L$.
Indeed $q^2/X\le s^{-2\eta}$ and $q/\ell_u\ll_\delta s^{-3\eta}$ by
\eqref{eq:active}, and the fixed slope interval is eventually inside
$[H^{-2},1-H^{-2}]$. Integrating unit translates preserves the bounds since $L\gg1$.
Apply \eqref{generalt} with $F=V_{\rm f}$ and $\Gamma\ll H^3$
from the proof of Theorem~\ref{main}. It follows that
\[
 \pa{V_{\rm f}}{D}=-2(\EE-\EE_{\rm f})+O(H^{7/2}).
\]
Lemma~\ref{volume} and \eqref{eq:energy-vol} give the stated
coefficient since $t^3\log H=O(H^{7/2})$. Its sign follows from
the strict inclusion $\Omega_\eta\subsetneq\Omega_0$ and the
positive weight on the interior of the omitted region.
\end{proof}

\subsection{Two estimates for the fixed-margin construction}
We give the direct comparison and the realization by a diagram for
the packets of Section~\ref{sec:packets}. Implied constants in this
subsection may depend on the fixed margins and cutoffs.

\begin{proposition}[Comparison after deletion]\label{prop:sharp}
Fix $C\ge1$. Remove from $S$ any collection of pairs $(i,i+r)$,
each admitting a reduced $z'=a'/q'\in[\delta,1-\delta]$ with
\[
 r\le B_{q'}\le C\sqrt{s/q'},\qquad
 |i-x_{z'}|+|i+r-x_{z'}|\le C B_{q'} .
\]
For the resulting $S_{\rm keep}$ and every diagram with
$M\le C H^{5/2}$,
\begin{equation}\label{eq:sharp-pair}
 S_{\rm keep}+\pa{G_{\rm f}}{D}
 \ge -\frac{\Q(G_{\rm f})}{4\pi^2}-O_{\eta,\delta,C}(H^2).
\end{equation}
\end{proposition}
\begin{proof}
Use the tangent packets restricted to \eqref{eq:active}. By the
variation estimate in the proof of Corollary~\ref{fixed}, replacing
the tangent coefficient by $G_{\rm f}$ in the pairing costs
$O(MH^{-100})$ by summation by parts. The difference of quadratic
energies is $o(1)$.

Construct $b_{ldi}$ as in Section~\ref{mov:excess} from this
subfamily. The proof of \eqref{lin} is unchanged. In \eqref{quad}
the group norms have the same bounds by \eqref{Lp} and the energy
is now $\EE_{\rm f}$. Moreover $q\lambda_z/X^2\gg_\delta s^\eta$,
so every packet is interior. The interior estimate in \eqref{edisc}
gives $\sum w_{ld}|b_{ldi}|e_{ldi}=o(1)$.

Use only windows with $l$ in some active $I_{L_0}$. Their shifted
lengths are at least two since $\ell\gg_\delta s^{1/3}$.
Omit any window whose shifts can realize a removed pair. The weight
argument in \eqref{weights} gives $\sum w_{ld}J^*\le\kappa S_{\rm keep}$
on the remaining windows, taking $\alpha=1$ there.
To bound the lost linear term, consider a packet contributing to
an omitted window. Since $r\asymp l\gg\ell/H^2$, we have
\[
 q'\ll H^4 X^2/s<q,\qquad
 \frac{|x_z-x_{z'}|}{\sqrt{s/q'}}
    \gg\frac{\sqrt s}{q\sqrt{q'}}\gg\frac{s^{3\eta}}{H^2}.
\]
Indeed $q\le s^{1/3-5\eta/3}$ by \eqref{eq:active}, and
$q'/q\ll H^4s^{-\eta}$. Both unshifted endpoints are within
$O(\sqrt{s/q'})$ of $x_{z'}$, hence at distance
$\gg\ell s^{3\eta}/H^4$ from $x_z$. The bound \eqref{env}
is therefore $O_A(s^{-A})$ for every $A$. There are polynomially
many such windows and packets, and $|\mu|\le2M$. The total loss
is $o(1)$.

Apply \eqref{localgap} with $v=\kappa b_{ldi}$ on the retained
windows. Restore the full quadratic penalty by nonnegativity and
divide by $\kappa$. Equations \eqref{lin} and \eqref{quad} give
$S_{\rm keep}\ge-\pa{G_{\rm f}}D-\kappa\EE_{\rm f}-O(H^2)$.
Use $\kappa=1+O(H^{-8})$ and Corollary~\ref{fixed}.
\end{proof}

\begin{proposition}[Rounding at fixed margins]\label{prop:primal}
Write $\Q_w(F)=\sum_{r\ge2}w_r\norm{\Delta_r F}_2^2$.
The common-phase rounding of the truncated curved trial defined
below has $M\le2$ for all sufficiently large $s$ and satisfies
\[
 \E S=\Q_w(P_{\rm f})+o(1)=\EE_{\rm f}+o(1).
\]
In particular,
\begin{equation}\label{eq:primal}
 R_N\ge-\tfrac12\big(\Q_w(P_{\rm f})+\pa U{P_{\rm f}}\big)
             -O_{\eta,\delta}(H).
\end{equation}
\end{proposition}

\begin{proof}
Put $Z_{\rm f}=s^{\eta/10}$ and abbreviate it to $Z$ in this proof.
Multiply each summand of $P^\circ_{\rm f}\circ\rho$ by a smooth
cutoff equal to one on $|x-x_z|\le Z\ell$ and zero beyond $2Z\ell$,
obtained by dilating a fixed bump. Denote the sum by $\Pi_{\rm f}$.
The chain rule on the support of $\chi$ gives \eqref{lowdecay}
before and after truncation, with $\ell=\lambda_z/X\asymp_\delta s/X$.
The total tails are $O(s^{-100})$ in $C^2$ by Schwartz decay.
The inequalities in \eqref{eq:active} imply
\[
 q\ge Z^{10},\qquad q^2/X\le Z^{-20},\qquad
 q/\ell\ll Z^{-30},\qquad \lambda_z/(q\ell^2)\ll Z^{-10}.
\]
At each $X$ the supports are disjoint by \eqref{space}. Consequently
$\norm{\Pi_{\rm f}}_\infty+s\norm{\Pi_{\rm f}''}_\infty
\ll H^2 Z^{-10}$. Thus $\rho_\sigma=\rho+\sigma\Pi_{\rm f}'$
has $-\rho_\sigma'\asymp|\rho'|$ and the rounding of
Section~\ref{mov:cross} has $M\le2$.

At an active center, the contributions to $\lambda_z
|\Pi_{\rm f}'(x_z)|$ of packets at this center sum to
$O(b_z^2/\ell_{\min})$, where $\ell_{\min}$ is its smallest
active length. Those at other centers sum to $O(H^2 Zq)$ by
\eqref{space}, as in the proof of \eqref{lowanchor}. Since
$\ell_{\min}/b_z\gg Z^5/\sqrt H$ and $b_z/q\gg\sqrt H Z^{25}$,
this proves \eqref{lowanchor} for the curved packets.

We adapt the proof of Lemma~\ref{g:rounding} to obtain an $o(1)$
error. The curved packets need not be even. Take $r_*=cs/H^2$.
The crossing argument through \eqref{g:cell} only uses monotonicity,
the derivative bounds and the depth condition. With
$Q_X=\sqrt X Z^{-10}$ it costs at most
\[
 O_\delta\big(H^2(Q_X X/s+ZQ_X/X)\big)
\]
per $X$, summing to $o(1)$ by $s^{4\eta}\le X\le s^{2/3-4\eta/3}$.
The tail $r>r_*$ costs $O(sH^2 Z^{-10}/r_*)=o(1)$.
This proves \eqref{lowcross} with $\Pi_{\rm f}$ in place of $\Pi$.

For \eqref{lowblock} take $\nu_\ell=1$. The count for $q>2R$
uses $Zq^2/X=o(1)$, and for $q\le2R$ we have
$q(R+b_z)\ll R\ell$. The second term in parentheses is
$O(Z^{-10})$. In both forms the packets outside
$R/Z\le\ell\le ZR$ therefore have squared norm
$O(H^2/(Zq^2))$ individually. At fixed $X$ at most two centers
occur in one difference. Summing squares there, using
$\sum_z q^{-2}\ll H$, and applying Cauchy--Schwarz over the
$O(H)$ scales shows that the discarded terms, including all
mixed products involving them, cost $o(1)$ after summing over $R$.
For the retained lengths distinct centers are separated by
$\gg Z^{20}\sqrt{\ell\ell'}\gg Z^{19}R$, so only products at
one center remain.

For each such product $q/R\ll Z^{-29}$,
$qR^2/\lambda_z\gg Z^8$ and $R\gg b_z$. In
Section~\ref{mov:grid} take $Z_1=Z$ up to absolute constant
factors and $M_0=H^2\lambda_z/(q^2R^3)$. The first two estimates
of \eqref{lowgrid} hold since the support has length $O(Z^2R)$
in the bulk. For the third, the weaker bound
$\operatorname{Var}(\mathcal H_r)\ll Z^2 M_0$ suffices. Indeed
each difference has supremum and variation $O(H/q)$, and the
reciprocal Jacobian has derivative $O(\lambda_z/R^2)$ on this
interval. Freezing on strings of $q$ lengths and comparing with
the grid as in Section~\ref{mov:grid} gives a total error per product and block of
\[
 \ll\frac{H^2}{q^2}\left(Z^5\frac qR+
                    Z^2\frac{\lambda_z}{qR^2}\right)
 \ll\frac{H^2}{q^2 Z^6}.
\]
This is summable with total $o(1)$ over centers and the $O(H^3)$
triples of scales. Thus $\B_\sigma(\Pi_{\rm f})=\A(\Pi_{\rm f})+o(1)$
uniformly in $\sigma$.

Finally \eqref{Lp} gives $\norm{\Pi_{\rm f}'}_2=o(H^{-10})$.
The unit-cell comparison in the proof of
Proposition~\ref{lowerbound}, the tail bound and Corollary~\ref{fixed}
give $\A(\Pi_{\rm f})=\Q_w(P_{\rm f})+o(1)=\EE_{\rm f}+o(1)$.
The expected prefix is the sampled $\Pi_{\rm f}$, which may be
replaced by $P_{\rm f}$ in the pairing at cost $o(1)$ by
\eqref{eq:latpair} and $\Q(U)\ll H^4$. Applying
\eqref{eq:trialbridge} before taking expectations, with the
telescoping used in \eqref{lower0}, proves \eqref{eq:primal}.
\end{proof}

\section{The cubic term and the smooth trials}\label{sec:cubic}
We now prove the full expansion \eqref{eq:main}, with
$B_{\varphi}$ and $C_*$ as in \eqref{eq:universal}. Keep $T_0=t-\log H$.
At this precision we must match the terms of size $H^3$ in the comparison.
The proof uses the already established bound $\Gamma=O(H^3)$
for the first test. We first control the residual pairing
against $D-P$, then pass to $D-P^a$ by the bound
$\Q(P^a-P)\ll H^3$ of Lemma~\ref{c:transfer}. This step requires
the squared seminorm of the new residual to be $o(H^3)$.
We shall keep the pairing on the trial, including its sign.
Two further choices are needed. Short resonant lengths are treated
using the same smoothing profile as the trial. At longer lengths a
second smoothing of much smaller width will remove the cost of
estimating individual jumps in absolute value.

The proof has four steps. Section~\ref{c:trialsec} computes the linear gain
with error $O(H^2)$ and uses Lemma~\ref{g:rounding} to identify
the rounding cost with the quadratic energy up to
$O(H^2(1+\log H))$. Sections~\ref{n:section} and~\ref{mov:fourth} bound the cost of replacing
the maximizer by this trial in the residual pairing by $O(H^{5/2})$.
Section~\ref{mov:match} then bounds the difference between the upper and lower
estimates by a sum of one-dimensional integrals. Section~\ref{mov:arith}
evaluates both cubic coefficients for a fixed family, identifies
the minimizer of the upper functional and shows that the two
coefficients agree in the semicircle limit.

\subsection{A family of profiles}
Use the same $b_z,\lambda_z$ as before, now taking reduced slopes
$H^{-2}\le z\le1-H^{-2}$. Put
\[
 m_q=\tfrac12(t-3\log q)_+,\qquad A_q=m_q/H\in[0,1/4].
\]
For $0\le A\le1/4$ take even smooth probability densities $\zeta_A$
supported on a common compact interval, depending continuously on $A$
in each $C^j$ norm. Constants may depend on this fixed family. Write
$\zeta_z=\zeta_{A_q}$ when indexed by a center $z=a/q$.
Define the Hilbert transform by
$\mathscr H f(y)=\pi^{-1}\operatorname{pv}\int f(v)/(y-v)\,dv$.
We require a uniform strict upper bound
\begin{equation}\label{c:curv}
 V_A(y)=\frac A\pi\mathscr H\zeta_A(y),\qquad
 V_A'(y)\le 1-c,\qquad c>0 .
\end{equation}
The family will be chosen at the end of the proof. Subscripts
$A$ and $z$ below denote respectively a profile parameter and a
rational center, according to the indicated variable.

With an even smooth cutoff $\chi$ equal to one on $[-1,1]$ and zero
outside $[-2,2]$, set
$\chi_z(v)=\widehat\zeta_z(v)\chi(v/H)$. In the tangent and circular
packets of Section~\ref{mov:freq} replace $\psi(|u|)$ in both kernel transforms by
\[
      \psi(|u|)\chi_z(Xu b_z/\lambda_z).
\]
Use all $X$ with $X\ge q^2H^{2K_0}$. Only $\ell\ge b_z/(4H)$
can occur. Write $G^a,P^a,\EE^a$ for the resulting samples and
energy, with superscript $a$ indicating this new choice throughout.
For positive frequencies put
\[
 D_z(n)=\chi_z(n b_z/\lambda_z)
       \sum_{X\ge q^2H^{2K_0}}\psi(n/X)a_q(X).
\]
Write $W^a$ for the deletion of Section~\ref{mov:del} using the new slope
interval and $\zeta_z$, with unchanged $r_z$. Call these the
primary corrections. In the definition of primary pairs use
$|i-y_{z,r}|\le C b_z$ with a fixed $C\ge1$ containing all
profile supports in $[-C,C]$.
All statements concern sufficiently large $N$ for the fixed profiles.

\begin{lemma}\label{c:transfer}
The identities of Lemma~\ref{transfer} hold for the new samples, and
\begin{equation}\label{c:diagonal}
 \EE^a=\pi^{-2}\sum_{z,\,n>0}D_z(n)^2/n+o(1),\qquad
 \Q(P^a-P)\ll H^3 .
\end{equation}
All such sums run over eligible centers and positive integers. Let $\Pi^a$ be the truncation in Section~\ref{mov:int}
with an even spatial cutoff. The size and tail estimates of that subsection hold.
For active centers use $b_z/q\gg H^{2K_0}$ and exponent $2K_0-3$
in \eqref{lowsep}. The right sides in \eqref{lowlocal} have fixed
profile constants in place of dependence on $C_0$. We have
$c'|\rho'|\le-\rho_\sigma'\le C'|\rho'|$ for some $c',C'>0$
and the anchor error in \eqref{lowanchor} at active centers is at
most $H^{-100}b_z/\lambda_z$.
Moreover, uniformly on each fixed bounded interval in $y$,
\begin{equation}\label{c:local}
 \frac{\lambda_z}{b_z}(\Pi^a)'(x_z+b_zy)
    =V_{A_q}(y)+O\big((1+\log H)/H\big)
\end{equation}
at every primary deletion center, including ones with no trial packet.
\end{lemma}
\begin{proof}
Put $h=b_z/\ell$ and $\nu_\ell=(1+h)^{-10}$. On
$1/2\le |v|\le2$ the multiplier is $m_{X,z}(v)=\chi_z(hv)$.
On the full support $h\le4H$ and for $0\le k\le14$,
\[
 |m_{X,z}^{(k)}(v)|\ll (1+h)^{k-24}\le\nu_\ell .
\]
Indeed differentiating the transform introduces moments of
$\zeta_z$ of order at most $k$. Integrating by parts 24 times
for $h\ge1$ uses only its uniform $C^{24}$ bound and common
compact support. Derivatives of the cutoff cost powers of $h/H$.
Thus the kernel estimates of Lemma~\ref{transfer} hold with the
factor $\nu_\ell$. More generally, replacing $14,24$ by $j,j+10$
gives the same factor through any fixed derivative order $j$.
For instance $j=82$ in Lemma~\ref{lem:endpoint-tails} uses the
uniform $C^{92}$ bound on the densities. We retain even $\ell<b_z H^{-1/10}$, using
$\sum_\ell\nu_\ell(b_z/\ell)^j\ll1$ for $j=1,2$ by geometric
summation on either side of $b_z$. The support inequality
$X^2\le16H\lambda_z q$ verifies the last scale condition of
Lemma~\ref{transfer}.
In particular its variation, sampling and endpoint errors apply
without restricting the scales further.

For the diagonal formula, on equal or adjacent scales the Poisson
kernel at distinct centers is $O((1+X\dist(z-z',\Z))^{-2})$
after removing the two coefficients $a_q(X),a_{q'}(X')$.
This follows by two integrations by parts in the normalized
frequency. The row and column sums off the diagonal are
$O(H^{-4K_0})$ by spacing, so their total is $O(H^{4-4K_0})$.
The equal-center terms give $\sum_{n>0}D_z(n)^2/(\pi^2n)$
including both orders of neighboring scales. For the difference
of the trials the extra slope strips cost at most
$C H^3\sum_{q\ll s^{1/3}}(2q/H)/q^2\ll H^3$ in squared norm,
counting $O(H)$ scales. At common slopes the cutoff differences
are $O((b_z/\ell)^2)$ for $\ell\ge C_0 b_z$ by evenness,
bounded for $b_z\le\ell<C_0 b_z$ and $O(\nu_\ell)$ below $b_z$.
The diagonal thus costs $O(H^2/q^2)$ per center, hence $O(H^3)$
in total. Lemma~\ref{transfer} applies to the difference by
subtracting multipliers, setting absent ones equal to zero.

For the spatial truncation \eqref{Lp} still holds by the product
rule. The omitted tails gain $Z^{-10}$ in that estimate, since
four powers of decay remain for overlap. This proves \eqref{lowtail}
as before. The two geometric sums above give \eqref{lowlocal}.
From $X\ge q^2H^{2K_0}$ we obtain
$q^3\le16\lambda_z H^{1-4K_0}$, so $b_z/q\ge H^{2K_0}/4$.
For distinct active centers, \eqref{space} gives a distance
divided by $b_z$ of at least a constant times
$\sqrt{sp_z/(Hqq'^2)}\gg H^{2K_0-2}$, using $p_z\gg H^{-2}$.
At a deletion center
$q^3\le\lambda_z H^{-40}$, a packet at $z'\ne z$ meeting a fixed
multiple of $b_z$ about $x_z$ must have
$Z\ell'\gg\lambda_z/(qq')$ by \eqref{space} and the global active
denominator bound. Its derivative is $O(Hq/\lambda_z)$, since the factor of decay
$(1+|x_z-x_{z'}|/\ell')^{-1}$ pays for the distance without a
factor $Z$. There is at most one packet per $X$ at any one point.
Their total scaled contribution is $O(H^2q/b_z)=o(1)$, and is
$O(H^{-100})$ at active centers. The packet sum at the center itself
has derivative zero there by evenness. This proves the anchor estimate.

We give the curvature calculation. In the variable $y$ write
$v=n b_z/\lambda_z$ with a continuous frequency $n>0$.
First take only the packets based at $z$, writing their uncut
sum as $P_z^a$. By \eqref{tangent}, the scaled derivative
$(\lambda_z/b_z)(P_z^a)'(x_z+b_z y)$ is given by the sine integral
\[
 \frac2\pi\int_0^\infty \sin(2\pi vy)\chi_z(v)
 \sum_{X\ge q^2H^{2K_0}}\psi\left(\frac{v\lambda_z}{Xb_z}\right)
                  \frac{\log(X/q^2)}{H}\,dv .
\]
This follows from the transform of $K_1$ with the decreasing
spatial coordinate. In the integral and its first derivative one
can replace the sum by $A_q$ with error $O((1+\log H)/H)$.
Indeed each active summand has coefficient within
$O((1+\log H+|\log v|)/H)$ of $A_q$, and if any summands are
missing the same bound holds for $A_q$, by the lower limit on $X$.
The bound is integrable against $(1+v)|\widehat\zeta_z(v)|$.
Removing $\chi(v/H)$ now costs $O(H^{-2})$ by integrating
$(1+v)|\widehat\zeta_z(v)|$ over $v\ge H$.
With our convention the inverse transform of
$-\ii\sgn(v)\widehat\zeta_z(v)$ is $\mathscr H\zeta_z$.
Thus the error from $V_{A_q}$ is $O((1+\log H)/H)$ in both
value and first $y$-derivative, uniformly on the whole real line,
for this single center. The spatial cutoff costs $O(H^{-100})$
in these two estimates by \eqref{lowdecay} with the decay factor
above, since $\sum_\ell\nu_\ell(b_z/\ell)^j\ll1$ for $j=1,2$.
On a fixed bounded $y$-interval the other centers contribute
$O(H^2q/b_z)=O(H^{-18})$ to the value even at a primary center
with no packet, proving \eqref{c:local}.

For curvature on growing neighborhoods use the uniform derivative
estimate for the single center. As in Section~\ref{mov:int}, packets of
length $>Z^5b_{z'}$ over all centers $z'$ have total second
derivative $O(H Z^{-10}|\rho'|)$. The shorter packets have
disjoint neighborhoods $|x-x_z|\le Z^6 b_z$ with
$|\rho'(x)|=(1+o(1))/\lambda_z$. There
$\lambda_z(\Pi^a)''(x)=V_{A_q}'((x-x_z)/b_z)+o(1)$.
Outside all these neighborhoods the long packets alone remain.
The upper bound \eqref{c:curv} and boundedness of $V_A'$ therefore
give both curvature bounds uniformly for $0\le\sigma\le1$.
\end{proof}

\section{The trial at cubic precision}\label{c:trialsec}
\begin{proposition}\label{c:trial}
The tangent trial and the rounded diagram associated to $\Pi^a$ satisfy
\begin{align}
 -\pa{U}{P^a}
 &=\frac{2}{\pi^2}\sum_{n>0,z}
   \frac{D_z(n)}{qn}\big(\log(n/q^2)+2\gamma\big)+O(H^2),
       \label{c:rawpair}\\
 \E S&=\EE^a+O\big(H^2(1+\log H)\big).\label{c:round}
\end{align}
Consequently $2R_N\ge-\pa{U}{P^a}-\EE^a-O(H^2(1+\log H))$.
\end{proposition}

\subsection{Reduction to a linear phase}
For one packet set $\lambda=\lambda_z$, $p=p_z$, $b=b_z$,
$\ell=\lambda/X$, $a_0=a_q(X)$ and
\[
 g(v)=\psi(v)\chi_z(Xvb/\lambda)\quad(v>0),\qquad
 \nu=(1+b/\ell)^{-10}.
\]
Each fixed derivative of $g$ is $O(\nu)$ by uniform rapid decay.
The packet is $f(x)=a_0 K_*((x-x_z)/\ell)$ with
$\widehat K_*(v)=-g(|v|)/(2\pi^2|v|)$, so each fixed Schwartz
seminorm is $O(\nu)$ for $K_*$. We use
\[
 \ell\ge b/(4H),\qquad \ell\ge X/(16Hq),\qquad
 \ell/q\gg H^{2K_0-1},\qquad b/q\gg H^{2K_0}.
\]
These follow from the frequency cutoff and $X\ge q^2H^{2K_0}$.
Cut off the packet smoothly at $|x-x_z|\le csp^2$
with sufficiently small fixed $c$. The total cost in the pairing is
$o(1)$ by the variation bound $O_j(a_0(Xp)^{-j})$ for the tail,
$\norm U_\infty\ll H$ and summation over denominators.

Choose smooth $\omega$ on $[0,\infty)$ equal to one on $[0,1]$
and zero on $[2,\infty)$, and set $Z=H^{30}$ as in Section~\ref{mov:round}.
We insert $\omega(r/(Z\ell))$ into the pairing with each
packet. To justify this, let $U_I$ be the sum defining
$U$ over an interval $I$ of integers in $[R,2R)$. On the union
$\Omega$ of the cut supports, enlarged by two sites,
\begin{equation}\label{c:partial}
 \norm{\Delta_1 U_I}_{\ell^2(\Omega)}\ll H^2/\sqrt R .
\end{equation}
We spell out the uniformity in $I$. By \eqref{eq:qend}, each of
the two normalized endpoint error sums has $\ell^2$ norm
$O(H\sqrt R)$ for every prefix of $I$. Differencing the moving
average leaves precisely these two sums. Abel summation with
$R^2w_r$, of bounded height and variation, gives $O(H/\sqrt R)$
for the centering error in first differences. Truncation at
$kr\le\lceil s^3\rceil$ costs $O(H/\sqrt s)$ by Section~\ref{old:10.1}. On a centered high band $Y\le kr<2Y$, $kr>s/R$,
the projection argument of Section~\ref{mov:trial} applies on $I$ since the
maximizing prefixes in the projection estimate following
\eqref{eq:orthobands} are still disjoint. The squared first-difference
norm on this band is at most
\[
 CH\sum_{\xi}\frac{\xi}{1+R\xi}\ll H^2/R
\]
by splitting the dyadic frequencies $0<\xi\le1/2$ at $1/R$.
Sum norms over $O(H)$ high bands.

Low bands occur only if $R\le\sqrt s$. Hence even on the
$3R+3$ enlargement of $\Omega$ we have $2s-|x|\gg s/H^4$,
so $|\rho'|\ll H^2/s$. For any prefix $I'$ of $I$ the angular
polynomial of a low band satisfies
$\norm{G_{I'}'}_2\ll\sqrt{YH}$ by the common-multiple bound in
Section~\ref{old:10.2}. Changing variables on this enlargement
costs $O(H/\sqrt s)$ in derivative norm. The same bound holds
for first differences of cell averages. Apply Abel summation
for the centered translations as in Section~\ref{mov:trial} and sum
$O(H\sqrt{YH/s})$ geometrically over $Y\le s/R$.
This proves \eqref{c:partial} for every partial block.

At fixed $X$ on a shell $p_z\asymp p$ set $L_p=sp/X$.
By \eqref{Lp} the sum of the cut packets weighted by
$1-\omega(r/(Z\ell))$ has $\ell^2$ norm
$O(H^{3/2}\sqrt{pL_p})$. Its derivative in $r$ has the same bound
divided by $R$ on this block. Indeed the bounds on the envelopes
hold with these factors for every packet. Summing by parts in the
site and then in $r$, \eqref{c:partial} bounds the deleted tail by
\[
 \ll H^{7/2}\sum_{X,p}\sqrt{pL_p}
               \sum_{R\gtrsim ZL_p}R^{-1/2}
 \ll H^{9/2} Z^{-1/2}=o(1).
\]

For $r\le 2Z\ell$ the pairing at this length, before multiplication
by $w_r$, is $\sum_i h(A_r(i))\Delta_r f(i)$. Write the centered
start as $i=x_z+y-r/2$. Replacing the sum by a real integral costs
$\ll a_0\min(1,r/\ell)(1+Zr/X)$.
In fact the variation of the difference of the two translates of
$f$ and its supremum are $O(a_0\min(1,r/\ell))$. On
$|y|\le 4Z\ell$ the monotone argument of $h$ varies by $O(Zr/X)$.
On larger dyadic annuli the same proof applies with a geometrically
growing radius and arbitrary decay of the packet. The spatial cutoff
keeps the relevant intervals at depth comparable to $sp^2$.

In this integral change variables to
$u=\lambda(z-A_r(x_z+y-r/2)/r)$. On $|y|\le 4Z\ell$,
\[
 u-y=O((Z\ell)^2/(sp^2)),\qquad
 du/dy=1+O(Z\ell/(sp^2)).
\]
These estimates follow by averaging the Taylor formula for $\rho$.
Changing the two translates in the difference from $y$ to $u$ and
replacing the Jacobian by one costs
$O(a_0\min(1,r/\ell)Z^3\ell^2/(sp^2))$, by the derivative bound
for the difference and $|h|\le1$. The outer annuli obey the same
summed estimate since $|u|\asymp |y|$ there and the derivatives
decay rapidly. The spatial cutoff can now be removed by the same
decay, extending the integral to the whole real line. The total of
both errors with weights $w_r$ for this packet is
$\ll a_0 H Z^3(1/\ell+1/(Xp))$.
This sums to $o(1)$ since $p\gg H^{-2}$, $1/\ell\le16Hq/X$,
$q\le\sqrt X/H^{K_0}$ and $a_0\ll H/q$.

\subsection{Both halves of the divisor sum}
Put $\operatorname{sinc}(u)=\sin(u)/u$ with value one at zero,
$c_1=0$ and $c_r=r^2 w_r$ for $r\ge2$. The resulting contribution
to the \emph{negative} pairing is $2a_0 S_{X,z}/\pi^2$ with
\begin{equation}\label{c:sinc}
 S_{X,z}=\sum_{k,r\ge1}\frac{c_r}{kr}\cos(2\pi krz)\,
 g(kr/X)\operatorname{sinc}(\pi kr^2/\lambda)\omega(r/(Z\ell)).
\end{equation}
Indeed the phase is $rz-ru/\lambda$ and the Fourier coefficient of
$h$ at $k\ne0$ is $1/(\pi\ii k)$. The two translates give
$2\ii\sin(\pi kr^2/\lambda)$, and the transform of $K_*$ gives the
stated sign and normalization. One may use Fej\'er means first,
since the integrand is dominated by the integrable difference
envelope and only finitely many harmonics survive.

Split \eqref{c:sinc} with $\omega(r/\sqrt X)$ and its complement.
In the first part fix $m=r$ and sum in $k$, in the second fix
$m=k$ and sum in $r$. In either case $m\le 2\sqrt X$ and the other
variable is on scale $M=X/m\ge\sqrt X/2$. After extracting $1/m$,
each sum has the form $M^{-1}\sum_j e(jmz) F(j/M)$
up to taking real parts. Here $F$ is supported on $[1/2,2]$ and
$\norm F_{C^d}\ll_d Z^d$ for each fixed $d\ge1$.
In the second part use the smooth extension of $c_r$ for $r\ge2$.
The differentiated sinc factor has this bound since $r\le2Z\ell$
on the support. Poisson summation gives the integral of $F$ if
$q\mid m$ and zero otherwise, up to a total error over all eligible
numerators at fixed $q,m$ of $O_d((Zq/M)^d)$ for $d\ge2$.
The functions $F$ may depend on the numerator, but all derivative
bounds are uniform. Indeed when $q\nmid m$ the nonzero residues have mesh
$(q,m)/q$ with multiplicity at most $(q,m)$, and the sum of the
inverse $d$th powers of their circular distances is $O_d(q^d)$.
When $q\mid m$ sum the nonzero Poisson modes directly.
With $Q_X=\sqrt X/H^{K_0}$ the total error at this $X$ is
\[
 \ll_d H\sum_{q\le Q_X}\frac1q\sum_{m\le2\sqrt X}
      \frac1m\left(\frac{Zqm}{X}\right)^d
 \ll_d H(Z/H^{K_0})^d.
\]
In particular no further factor counting the numerators occurs.

In the first integral sum the condition is $q\mid r$, so $r\ge2$.
Replacing $c_r$ by one costs $O(q^{-3})$. The sinc and length cutoff
can both be removed with cost $O(\nu X/(q\ell^2))$ by summing
$r/\ell^2$ over these multiples. In the second integral sum $q\mid k$,
$r\ge\sqrt X$ and $r\asymp X/k$. The respective costs are
$O(H/(qX))$ and $O(\nu X^2/(q^3\ell^2))$. The latter bound also
dominates the first sinc error, and is $O(1/(qH^2))$ since
$X/(q\ell)=(b/\ell)^2/H$ and $\nu(b/\ell)^4\ll1$.
After multiplication by $a_0$ and summation the cost at fixed $X$
is at most
\[
 CH\sum_{q\le Q_X}\left(q^{-3}+\frac{H}{qX}+\frac1{qH^2}\right)
 \ll H.
\]
Summing over $X$ gives $O(H^2)$.

For $1/2\le v\le2$ the two resulting harmonic sums, multiplied
by $q$, are
\[
 \sum_{j\ge1}\frac{\omega(jq/\sqrt X)}j,\qquad
 \sum_{j\ge1}\frac{1-\omega(v\sqrt X/(jq))}j .
\]
They equal $\log(\sqrt X/q)+\gamma+C_\omega$ and
$\log(v\sqrt X/q)+\gamma-C_\omega$ respectively, each up to
$O(q/\sqrt X)$. Indeed subtract the corresponding sharp harmonic
sums and compare the remaining sums to their integrals, where
$C_\omega=\int_0^\infty(\omega(u)-\ind_{\{u<1\}})\,du/u$.
Inversion gives the opposite sign in the second sum. Thus the
contribution of $S_{X,z}$ is given to the required precision by
\[
 \frac1q\int_0^\infty g(v)\big(\log(Xv/q^2)+2\gamma\big)\,\frac{dv}{v}.
\]
Replacing $v$ by $n/X$ in a Riemann sum costs $O(H/(qX))$ by
variation. The preceding harmonic errors cost $O(1/\sqrt X)$
per packet before multiplication by $a_0$. Both sums of errors
are $o(1)$ by the upper bound on $q$. This proves \eqref{c:rawpair}.

\subsection{Applying the rounding estimate}
For rounding we use the even cutoff at $Z\ell$ from
Section~\ref{mov:int}, with $Z=H^{30}$. The cutoff at $csp_z^2$
in the reduction to a linear phase was used only to evaluate the linear
pairing. We verify the hypotheses of Lemma~\ref{g:rounding} for $\Pi^a$.
Fix the family $(\zeta_A)_{0\le A\le1/4}$ satisfying
\eqref{c:curv}. In this application the constants and the threshold
for $N$ may depend on the family, including its strict curvature
margin. All bounds below are uniform in $0\le\sigma\le1$.

\emph{Scales and depth.}
For each nonzero packet, $H^{-2}\le z\le1-H^{-2}$,
$X\ge q^2H^{2K_0}$ and the multiplier cutoff gives
$\ell=\lambda_z/X\ge b_z/(4H)$. Thus
\[
 X^2\le16H\lambda_z q,\qquad
 q^3\le16\lambda_z H^{1-4K_0},\qquad
 \frac{b_z}{q}=\sqrt{\frac{H\lambda_z}{q^3}}\ge\frac14H^{2K_0}.
\]
Lemma~\ref{c:transfer} gives
$|x_z-x_{z'}|\gg H^{2K_0-3}(b_z+b_{z'})$ for distinct active centers.
Since $Z\ell/(sp_z^2)=Z/(Xp_z)=o(1)$, the support cut off at
$Z\ell$ has depth comparable to $sp_z^2\gg s/H^4$.
Choose $r_*=c_*s/H^4$ with $c_*$ sufficiently small. Then every
interval of length at most $2r_*$ meeting this support stays at
comparable depth.

\emph{Decay and interpolation.}
The kernel $K_*$ and the spatial cutoff are even. The Schwartz
bounds above and the product rule give \eqref{lowdecay} for the
truncated packet with the extra factor
$\nu_\ell=(1+b_z/\ell)^{-10}$. For $\rho_\sigma=\rho+\sigma(\Pi^a)'$,
Lemma~\ref{c:transfer} gives
\[
 -\rho_\sigma'\asymp|\rho'|\quad(-2s<x<2s),\qquad
 |\rho_\sigma(x_z)-z|\le H^{-100}b_z/\lambda_z
 \quad\text{at every active center}.
\]
The anchor bound concerns the full sum. Evenness makes the derivative
of the packets at their own center vanish, and the separation estimate
controls the contribution of the other centers.

In particular, throughout the comparison of the two quadratic forms
the roots solve $A_r(y)+\sigma\Delta_r\Pi^a(y)=m$ with the full
$\Pi^a$, even when only a subset of the packets is retained in the
numerator. Lemma~\ref{g:rounding} now gives, by \eqref{g:quadrature},
\[
 \E S=\A(\Pi^a)+O\big(H^2(1+\log H)\big).
\]
In the comparison after \eqref{lowquad},
the lattice tail now costs $O(H^4\norm{\Pi^a|_\Z}_2^2/s)=o(1)$ and
the cell error in the square root is $O(\norm{(\Pi^a)'}_2)$.
Thus $\A(\Pi^a)=\EE^a+o(1)$, giving \eqref{c:round}.
Finally \eqref{lowtail} and $\Q(U)\ll H^4$ allow replacement of
$\Pi^a$ by $P^a$ in the pairing. The rounded prefix satisfies
$M\ll H^2$. Applying \eqref{lower0} now proves
Proposition~\ref{c:trial}.\qed

\section{The residual seminorm and the two edges}\label{n:section}

The fraction of denominator one requires a separate treatment. A zero
extension from the bulk would charge an interaction across each edge.
We can instead reflect the interior values, since few particles or
holes lie beyond the edges.

\begin{proposition}\label{n:norm}
There is a sequence $E_{\rm ext}$ supported on cells whose interiors lie outside
$[-2s,2s]$ such that
\begin{align}
 \Q(U-W^a-G^a+E_{\rm ext})&\ll H^2,\label{n:estimate}\\
 \norm{E_{\rm ext}}_\infty+\operatorname{Var}(E_{\rm ext})&\ll H,\qquad
 \LL(E_{\rm ext})\ll H^2,\label{n:low}\\
 |\pa{E_{\rm ext}}{D}|+|\pa{E_{\rm ext}}{P^a}|&\ll H^{5/2}
                 \quad\text{at every maximum}.\label{n:pair}
\end{align}
Here variation on the lattice means the sum of absolute first differences.
\end{proposition}

\begin{proof}
Use dyadic $R\ge2$ and bands $R\le r<2R$, with $L_R=s/R$.
The variables $Y$ and $p$ in frequency and angular shells are
dyadic, with $p\asymp\operatorname{dist}(u,\Z)$ in angle. Let $\Phi_0$
be the series $\fr$ of \eqref{eq:effflux} with cutoff $kr\le L_R$ instead
of $kr^2\le s$. Only $R\le\sqrt s$ occur. Choose smooth functions
on the positive half-line, $\chi=1$ near zero, supported in $[0,1/8]$
(local to the endpoint calculation),
and $\chi_0$ zero up to $1/2$ and one from $1$ onwards. Put
\[
 D_R(u)=\chi(Ru)\chi_0(L_Ru)-\chi(R(1-u))\chi_0(L_R(1-u)),
\]
\[
 E^\circ=\sum_{R\le\sqrt s}a_R D_R,\qquad
 a_R=\sum_{r\asymp R}r w_r ,
\]
always starting at $r=2$. In spatial coordinates use
\[
 E_R=\sum_{r\asymp R}r w_r P_r\avg(D_R\circ\rho),
 \qquad E^{\rm lat}=\sum_{R\le\sqrt s}E_R ,
\]
where $P_r$ averages the shifts $\lfloor r/2\rfloor-v$, $0\le v<r$.

\emph{Transfer away from the two ends.}
We claim
\begin{equation}\label{n:transfer}
 \Q\big(U-E^{\rm lat}-\avg((\Phi_0-E^\circ)\circ\rho)\big)^{1/2}
 \ll H .
\end{equation}
Retain the frequency dependence in the proof of Proposition~\ref{prop:fluxapprox}. For lattice projection $\mathsf{Proj}_{\omega}$ to frequencies
$\omega/2<|\xi|\le\omega$ in cycles per site, $\omega=1/2,1/4,\ldots$, put
$B_{\omega}(F)=\sqrt\omega\,\norm{\mathsf{Proj}_{\omega}F}_2$ temporarily. By the lattice
symbol, $\Q(F)\asymp\sum_\omega B_{\omega}(F)^2$. Terms from length blocks
bounded in $B_{\omega}$ by $c_R\min(\sqrt{x},x^{-1/4})$, $x=\omega R$, cost
$O((\sum_R c_R^2)^{1/2})$ in $\Q^{1/2}$ by convolution with a
summable sequence on the dyadic indices.

For the centering error in Section~\ref{mov:trial} the first term $\sqrt H$ in
the middle quotient gains $\min(\sqrt x,1/\sqrt x)$ by using the
function and its first difference. The other two terms sum in norm
to $O(H)$. For a high band $Y\le kr<2Y$, $kr>L_R$, the projection
bound there gives
\[
 B_{\omega}\ll \sqrt H\min(1,x^{-1/2})\min(1,\sqrt{x/\delta}),
 \qquad \delta=RY/s .
\]
Summing over dyadic $\delta\ge1/2$ costs
$O(\sqrt H\min(\sqrt x,x^{-1/4}))$. These contributions to
\eqref{n:transfer} are therefore $O(H)$, including the negligible
initial truncation.

For the low bands first treat the cutoff $\chi(Ru)$ and its reflection.
Let $G_I$ be the sum through $kr\le L_R$ over a prefix $I$ of the
length block, with $a_I=\sum_{r\in I}r w_r$. Put
$g(u)=\chi(Ru)(G_I(u)-a_I\chi_0(L_Ru))$. Then
\[
 |g(u)|\ll \min(L_Ru,(L_Ru)^{-1})+Ru,\qquad
 |g'(u)|\ll\min(L_R,1/u).
\]
Indeed for $L_Ru\ge1$ the sine tail is $O((L_Ru)^{-1})$
by the geometric sum and the complete series at $ru$ equals
$1-2ru$ on this support. For $L_Ru<1$ use the derivative estimate
from the same geometric sum. On a smooth shell $u\asymp p$,
the spatial support has length $O(sp^2)$ and the spatial derivative
is $O(1/(sp^2))$, including the cutoff. The continuous half-order
seminorm bound $C(\norm f_2\norm{f'}_2)^{1/2}$ and cell averaging give
a cost $O((\min(L_Rp,(L_Rp)^{-1})+Rp)^{1/2})$ in $\Q^{1/2}$.
This sums over $p\ll1/R$. Abel summation for $P_r-\mathrm{Id}$
therefore costs $O(1)$ per $R$.

On the complementary shells $p\gg1/R$ use the local bound of
Section~\ref{old:10.3} for one low band and a prefix. With
$A=\min(R,Y/R)$, write
\[
 B=\sqrt{pH}+AH\sqrt{p/Y}+1/\sqrt{Yp},\qquad \delta=RY/s\le1.
\]
The spatial function has $L^2$ norm $\ll\sqrt{sp/Y}\,B$
and derivative norm $\ll\sqrt{Y/(sp)}\,B$. Translation by at most
$2R$ minus the identity thus gives after cell averaging and
projection the bound
\[
 B_{\omega}\ll B\min\left\{\sqrt x\min(\sqrt{\delta/p},\sqrt{p/\delta}),
                   x^{-1/2}\sqrt{\delta/p}\right\}.
\]
This applies also after Abel summation by the formula for
$P_{r+1}-P_r$ in Section~\ref{old:10.3}. For the first two parts of $B$ bound
the displayed minimum by $\min(\sqrt x,x^{-1/4})(\delta/p)^{1/4}$
by interpolation. In fact, with $a=\delta/p$, for $x\le1$ use
$\min(\sqrt a,1/\sqrt a)\le a^{1/4}$. For $x>1$ use the
second entry if $a\le x$ and $\sqrt{x/a}$ if $a>x$.
For the first part summing $p,Y$ gives
$O(\sqrt H\min(\sqrt x,x^{-1/4}))$. For the last part sum the
displayed minimum over $\omega$ directly. The result is
$O(\min(1,\sqrt{\delta/p}))$ by geometric summation on either
side of the maximum. Thus this part costs
$O(\sum_{Y\ge R}\sqrt{R/Y})=O(1)$ per $R$.
The middle part costs in total
\[
 CH\sum_R\sum_{R\le Y\le s/R}
       \min(\sqrt Y/R,R/\sqrt Y)(RY/s)^{1/4}\ll H
\]
by splitting at $Y=R^2$. This proves \eqref{n:transfer}.

\emph{The circular comparison.}
Use $W^{a,\circ}$ as in Section~\ref{mov:del} with the new smoothing at each
center, keeping the auxiliary mollifier at scale $r/\lambda_z$ fixed.
For one $z,r$ let $E_{z,r}$ denote the difference of the backward
average and the composed cell average, as in Lemma~\ref{lem:deletecell}
with the new scales. On its support $|x-x_z|\ll b_z$ we have
$b_z/(sp_z^2)\ll H^{7/2}/\sqrt s$ and
\[
 (\rho(x)-z)/\tau_z=-(x-x_z)/b_z+O(b_z/(sp_z^2)).
\]
The step terms agree outside $|x-x_z|\ll r$ since
$|y_{z,r}-x_z|\le r$ and the angular convolution has spatial radius
$O(r)$. The shifts in the smooth terms cost $O(r/b_z)$ in height.
Thus
\[
 \norm{E_{z,r}}_2^2\ll r+\frac{r^2}{b_z}
    +\frac{H^{3/2}}{\sqrt s\,q^{3/2}p_z^{5/2}}\ll r,
 \qquad \norm{\Delta_1 E_{z,r}}_2^2\ll 1/r .
\]
Indeed $r\le r_z\le b_z$ and the third term is $O(H^{13/2}/\sqrt s)$.
Both averages have bounded variation and first differences
$O(1/r)$, since $|\rho'|\asymp1/\lambda_z$ on this support.
For the weighted error $F_{R,p}$ on $r\asymp R$, $p_z\asymp p$,
sum $r w_r$ first at one center, at cost $O(1/q)$. The enlarged
supports, including one lattice shift, are disjoint by \eqref{space}
and $q^3\le sp_z/H^{40}$. Consequently
\[
 \norm{F_{R,p}}_2^2+R^2\norm{\Delta_1 F_{R,p}}_2^2
 \ll R\sum_{q\le2R}\frac{p q}{q^2}\ll RpH .
\]
As $\sum_p\sqrt p\ll1$, the full block $F_R$ satisfies
$B_{\omega}(F_R)\ll\sqrt H\min(\sqrt x,1/\sqrt x)$. The dyadic
convolution estimate used for \eqref{n:transfer} gives
\[
 \Q(W^a-\avg(W^{a,\circ}\circ\rho))\ll H^2 .
\]
Write $G^{a,\circ}$ for the angular packets. We show that
$F^\circ=\Phi_0-E^\circ-W^{a,\circ}-G^{a,\circ}$ satisfies
\begin{equation}\label{n:circle}
 [F^\circ]^2\ll H^2 .
\end{equation}
In the divisor table of Section~\ref{old:13.2}, changing the raw
cutoff to the block cutoff costs $O(H)$ in squared normalized
block norm, since the changed divisors are in a bounded-ratio
interval. At $n>0$ integration by parts gives
\[
 \pi\ii n\widehat D_R(n)=\ind_{\{R\le n\le L_R\}}
       +O\left(\min(n/R,R/n)+\min(n/L_R,L_R/n)\right).
\]
Indeed the two inner transitions have total rise two and the
outer transitions total fall two when $L_R/R$ is sufficiently
large. At comparable scales the bound follows by rescaling.
The errors sum to $O(1)$. Since $a_R=\log2+O(1/R)$ and
$R\le n\le L_R$ is equivalent to $R\le\min(n,s/n)$, the weighted
main terms sum to $\log\min(n,s/n)+O(1)$ for $1\le n\le s$.
Replacing $n$ by the lower endpoint $X$ of its dyadic block changes
this value by $O(1)$. This removes precisely the term at zero,
the fraction of denominator one, to bounded error.

For $n=uX$, $1\le u\le2$, $X\le s$, put $T=X^2/s$, $L=s/X$ and
$c_z(u)=\widehat\zeta_z(uXb_z/\lambda_z)$.
For $2\le q\le\sqrt X$ in the slope interval, the deletion weight
of Section~\ref{mov:del} is
\[
 (1-c_z(u))\frac{\log_+(L/q)}q
        +O_{C^1[1,2]}((1+\log H)/q).
\]
Here $\log_+ y=\max(0,\log y)$. The inner harmonic sum differs
from $\log_+(L/q)/q$ by at most
$C(1+\log H+\log_+(p_zq/T))/q$ in $C^1$, by comparison with
the cutoff $\min(r_z,p_zL)$, also for an empty sum.
The factor $1-c_z$ is $O(\min(1,HT/(p_z q)))$ in that norm.
For $y=p_zq/T$ we have
$\min(1,H/y)\log_+ y\ll1+\log H$. The remaining weight in
the raw table is consequently
\[
 c_z(u)\log(X/q^2)/q+O_{C^1[1,2]}((1+\log H)/q).
\]
To check the sign, subtract the deletion from the raw weight as in
Section~\ref{mov:del}. For $T<q\le\sqrt X$ we have $q\le L$,
and $TL=X$ gives the exact identity
\[
 \frac{\log(X/q^2)}q-(1-c_z(u))\frac{\log(L/q)}q
 =c_z(u)\frac{\log(X/q^2)}q-(1-c_z(u))\frac{\log(q/T)}q .
\]
The last term has $C^1$ norm $O((1+\log H)/q)$ by the bound on
$1-c_z$ and $p_z\gg H^{-2}$. For $q\le\min(T,L)$ the corresponding
remainder is $-c_z(u)\log(T/q)/q$, controlled by rapid decay of
$c_z$. If $L<q\le T$, both logarithmic weights before subtraction
vanish and $0\le\log(X/q^2)\le\log(T/q)$ gives the same bound.
Passing to $\chi_z$ costs
$O(H^{-10}/q)$ by rapid decay. The angular packets at $X,2X$
give this weight to the stated error by the partition
of unity, since the change of the logarithm is bounded and
omitted top denominators have $\log(X/q^2)=O(1+\log H)$.
We refine the square sum to avoid a logarithmic loss.
On each frequency block use the following estimates in $C^1[1,2]$,
with the possible omission of top packet denominators counted
separately.
\begin{itemize}
\item If $q\le H^{-50}T$, then
$r_z/(p_z L)=H^{-20}\sqrt{T/(p_zq)}\gg H^5$. The length cutoff
may therefore be removed in the mollified sum at cost $O(1/q)$
by rapid decay, even if that sum was empty. Comparison with
$\log_+(p_zL/q)/q$ costs $O(1/q)$ by summing the quadratic
error below $p_zL$ and the decaying tail above. Also $c_z$
is rapidly decreasing in $H$. The resulting error is
$O((1+|\log p_z|)/q)$.
\item If $q\ge H^{10}T$, then $1-c_z=O(H^{-7})$ since
$p_z\gg H^{-2}$. The deletion and the loss from the smooth
multiplier cost $O(H^{-6}/q)$, leaving the bounded change
$O(1/q)$ from adjacent scales.
\item In between, the previous error $O((1+\log H)/q)$ suffices.
This strip and the top strip $q\ge\sqrt X/H^{K_0}$ up to
$\sqrt X$ each have total $q^{-2}$ weight over centers
$O(1+\log H)$.
\end{itemize}
Since $\sum_{a=1}^{q-1}(1+|\log p_{a/q}|)^2\ll q$ by comparison
with the integral of the squared logarithm, the squared block
error by \eqref{eq:delsieve} is $O(H+(1+\log H)^3)=O(H)$.
The omitted slopes also cost $O(H)$ since at most $2q/H^2$
positive numerators are omitted per denominator.
The tail $q>\sqrt X$ of the deletion is negligible
by the factor $H^{-39}X^2/q^4$ of Section~\ref{mov:del}. For $n>s$ the
raw table and the packets vanish by the block cutoff and
Lemma~\ref{c:transfer}, respectively. The angular endpoint
coefficient decays as $O(s/n)$ after multiplication by $n$
since $\sum_{R\le\sqrt s}(R+s/R)\ll s$. For $X>s$ the deletion
has $C^1$ amplitude $O((p_z L/q)^2/q)$ per center, giving a
summable squared block norm $O(L^4)$.
This proves \eqref{n:circle}.

\emph{The endpoint integral.}
In \eqref{n:circle} we used periodized packets. Before applying
Lemma~\ref{lem:transfer}, insert the angular cutoffs of Lemma~\ref{transfer}.
This costs $O(H^{-100})$ in $C^2$ by Lemma~\ref{c:transfer}
and gives a function vanishing at the endpoints.
The cut packets contribute $o(1)$ to the endpoint integral by
their angular $L^2$ bound and distance $\gg H^{-2}$ from the ends.
The deletion has supremum $O(H)$ by disjointness. On a shell
of angular width $\asymp p$ each contributing center has $p_z\asymp p$
and support radius $O(\sqrt{H/(spq)})$, including the convolution.
The fraction of that shell covered by the supports is
\[
 \ll \sqrt{\frac H{sp}}
       \sum_{q\ll(sp/H^{40})^{1/3}}\sqrt q\ll H^{-39/2}
\]
by counting $O(pq)$ numerators at each $q$. Only $O(1+\log H)$
shells can meet these supports, so this cost is negligible.

For $\Phi_0-E^\circ$ use the shells $u\asymp p\ge1/s$ near zero.
For $R\ll1/p$ with a sufficiently small constant, sum the
bound for $g$ above to get $O(1)$, and for $R\asymp1/p$ use
boundedness per block. For $R\gg1/p$, Section~\ref{old:10.3}
bounds the angular $L^2$ norm divided by $\sqrt p$ by
\[
 C\sum_{R\gg1/p}\sum_{Y\ge R}
   \left(\sqrt{H/Y}+AH/Y+1/(Yp)\right)
 \ll 1+H\sqrt p .
\]
Squaring and summing gives $O(H^2)$ since $\sum_p p\ll1$.
Below $p=1/s$ use $O(sp)$ by the derivative bound summed over $R$.
Reflection gives the other end. Cell averaging, the angular transfer and
\eqref{n:transfer} prove \eqref{n:estimate} with $-E^{\rm lat}$
in place of $E_{\rm ext}$.

\emph{Reflection and exterior mass.}
Separate the two edge components of $E_R$. At the right edge put
$j_+=\lceil2s\rceil-1$, and at the left put $j_-=-\lceil2s\rceil$.
For $k\ge1$ replace the value of the right component at $j_++k$
by its value at $j_+-k$, and the value of the left component at
$j_--k$ by its value at $j_-+k$. Thus even when $2s$ is integral
we retain exactly the cells whose interiors meet the open bulk.
Write $\wt E_R$ for the sum after reflection. To see that
$\Q(\wt E_R)\ll1$, observe that a sequence $f$ of bounded height
supported on $O(L)$ sites with first differences $O(1/L)$,
$L\ge1$, has bounded variation and
\[
 \Q(f)\ll\sum_{r\ge1}r^{-2}\min(L,r^2/L)\ll1 .
\]
For the right component, the outer cutoff changes at depth
$\asymp d=s/R^2$ and the inner cutoff at depth
$\asymp R^2/s\le1$. The shifts in $P_r$ are at most $R$.
If $d\le C R$ the reflected sequence has support $O(R)$ and
first differences $O(1/R)$ by telescoping the moving average,
also across the reflection site. Take $C$ sufficiently large.

If $d>C R$, subtract $a_R$ times the reflected cell averages
of $\chi(R\rho(x))$, extended constantly through the right edge
before averaging the boundary cell. This bump has support
$O(d)$ and first differences $O(1/d)$, since $R|\rho'|\ll1/d$
on the outer transition. For $k=|j-j_+|$ the difference vanishes
on $C_1R\le k\le c_1 d$ for fixed sufficiently large $C_1$
and small $c_1>0$, increasing $C$ if necessary. Indeed every
translated cell there is on the common plateau. The difference
splits across this zero interval into a piece at $k\ll R$
with first differences $O(1/R)$ and a piece at $k\asymp d$
with first differences $O(1/d)$, where only translated outer
cutoffs occur. The displayed estimate applies to all three pieces.
The left component obeys the same bounds with $k=|j-j_-|$.
Set
\[
 E_{\rm ext}=\sum_R(\wt E_R-E_R).
\]
Since $\sum_R\Q(\wt E_R)^{1/2}\ll H$, adding the reflected
sum to the estimate with $-E^{\rm lat}$ proves \eqref{n:estimate}.
Each summand in $E_{\rm ext}$ has bounded variation,
height $O(1)$ and support of length $O(s)$. For $l\le s$ use
$\norm{(C_l-I)E_{\rm ext}}_1\le l\operatorname{Var}(E_{\rm ext})$ and for larger
$l$ use the $\ell^1$ norm. This gives \eqref{n:low}.

\emph{Exterior counts.}
Retain the exterior potential in the hook expansion. Denote the
occupation of cell $i$ by $\eta_i$ and put $f_i=\eta_i-A_1(i)$.
At a maximum, \eqref{eq:stirling} and \eqref{eq:expansion}, with the same linear
tail estimate as in Section~\ref{mov:start}, give
\[
 2R_N=-2\sum_i B_i f_i-S-\pa U D+O(H+M).
\]
Here $B_i$ is the coefficient of Proposition~\ref{prop:hook}.
In the first comparison, \eqref{delcost}, \eqref{excess}
and \eqref{finalres} give $-S-\pa U D\le\EE+O(H^3)$.
Since $2R_N\ge\EE-O(H^3)$ by Proposition~\ref{lowerbound},
$\sum_i B_i f_i\ll H^3$. The terms on exterior cells are
nonnegative and the two boundary cells cost $O(1)$. This
argument uses only the first comparison of Sections~\ref{mov:start}--\ref{mov:comparison}.

Put $x_*=2s$ and choose dyadic $d\asymp s^{1/3}H$. For
$x_*+[0,d]$ use left and right base sites in $x_*+[-2d,-d]$
and $x_*+[2d,3d]$, respectively, with $l=d/2$. Their separations
divided by $l$ belong to $[6,10]$, giving weights $\gg d^{-2}$.
All shifted intervals contain the given interval. Their means
under $\rho$ are $O(d^{3/2}/\sqrt s)=O(H^{3/2})$ by the square
root behavior at $x_*$. If $m$ sites of the given interval are
occupied, $J\ge (|k-A_r|-1)_+^2$ shows that the weighted total
of $J^*$ is $\gg(m-C H^{3/2})_+^2$. For the reverse bound the original
truncated trial vanishes at every shifted endpoint here. Hence
\eqref{coerce} and $\alpha\ge1/2$ give on these windows
\[
 \sum_{\rm windows} w_{l d'}J^*
 \le 4\kappa\Gamma+4\norm{v-p}_w^2+C\Q(P-\Pi)\ll H^3,
\]
where $d'$ is the base separation. Indeed the sum of $p^2$
restricted to these windows is bounded by the last term by
Jensen and the edge count in \eqref{weights}. Use \eqref{lowtail},
\eqref{excess} and Section~\ref{mov:comparison} for the final inequality.
Thus $m\ll H^{3/2}$. Beyond $x_*+d$ the potential satisfies
$B_i\gg d^{3/2}/\sqrt s\gg H^{3/2}$, by integrating
$B'(x)=\operatorname{arcosh}(x/(2s))$ for $x>2s$.
The potential bound therefore gives $O(H^{3/2})$ particles there
as well. Reflection gives the same bound for holes on the left.
The height bound now gives $|\pa{E_{\rm ext}}{D}|\ll H^{5/2}$.
The curved, cut packets vanish at both ends of each exterior
cell. Lemma~\ref{c:transfer} thus bounds the exterior sum of
$|\Delta_1 P^a|$ by $O(H^{-100})$, proving \eqref{n:pair}.
\end{proof}

\section{A comparison with fourth differences}\label{mov:fourth}
Use the one-sided ranges of Sections~\ref{sec:discrepancy} and~\ref{sec:soft}, enlarging
the absolute depth constant for the fixed supports below. Thus
$d\asymp2s-|j|$, $\mathsf{p}=\sqrt{d/s}$ and $\Lambda=s\mathsf{p}$.
We use $\mathsf{p}$ for the slope scale called $P$ in
Section~\ref{sec:discrepancy}, reserving $P,P^a$ for the trials.
Write $L_l^\sharp$ for \eqref{eq:softlow} with $1/(l\mathsf{p})$
replaced by $1/l+(l\mathsf{p})^{-2}$ and the same cap at
one. Use one outside those ranges. Put
\[
 \mathcal L^\sharp(F)=\sum_{l,j}\frac{|(I-C_l)^2F(j)|}l L_l^\sharp(j)
                  +\sum_j|(I-C_1)F(j)| .
\]
The scales $l$ are dyadic as in Section~\ref{mov:res}.
\begin{lemma}\label{c:soft}
For any rapidly decreasing $F$ and any maximizing prefix $D$,
\[
 |\pa F{D-P^a}|\ll \mathcal L^\sharp(F)+H^{3/2}\sqrt{\Q(F)} .
\]
\end{lemma}
\begin{proof}
First compare with the trial $P$ of Section~\ref{mov:freq}.
Use Lemma~\ref{lem:endpoint-laws} with $L_l=L_l^\sharp$.
Put $Q_l=T_l^*T_l$ and telescope $B_l=(4Q_l^2-Q_{2l}^2)/3$.
Since $C_{2l}=2C_l^2-I$,
\[
 B_l-B_{2l}=Q_l^2(I-C_l)^2
    (C_l^4+4C_l^3+8C_l^2+12C_l+11I)/12 .
\]
Thus in \eqref{soft} the coefficient is now $(I-C_l)^2F$ up to
sign, and the averaging operator is $T_l^*Q_l$ times the displayed
polynomial divided by 12. This is three times a probability law.
In particular the telescope starts at $B_1$, so one must
subtract $(I-Q_2^2)/3$. Since $(I-Q_2^2)/3=(I-C_1)(3I+C_1)/12$ and
$\norm{\Delta_1(D-P)}_\infty\le1+o(1)$ by \eqref{Lp},
this costs at most a constant times the last term of
$\mathcal L^\sharp$. More explicitly, writing
$P_4(x)=(x^4+4x^3+8x^2+12x+11)/12$, one has
\[
 \Delta_1(B_l-B_{2l})=
    (I-C_l)^2\,l^{-1}\Delta_l T_l^*Q_l P_4(C_l)
\]
by $\Delta_l/l=\Delta_1 T_l$. This explains both the fourth
difference and the use of three averaging factors. The squared bound persists since $\|I-C_l\|_{2\to2}\le2$.

Expanding $P_4(C_l)$ gives translates by $kl$, $|k|\le4$,
with nonnegative coefficients summing to three. Apply
Lemma~\ref{lem:endpoint-separation} separately to each translate
of $T_l^*Q_l$, with $R=6$ and $h=13$. Indeed its offsets
are in $[kl-2l,kl+l]$, so the initial sites are within $6l$
of $j$ and the third within $18l$. The common translation
cancels from the separations, which lie in $[9l,16l]$.
Taking $c_l=(I-C_l)^2F$ and using $\Gamma\ll H^3$ gives
the estimate with $P$. The change to $P^a$ follows by
\eqref{c:diagonal} and the lattice pairing bound.
\end{proof}

\subsection{An additional smoothing}
Keep $W^a$ for the primary deletion. A crossing at $(r,m)$ means
$1\le m<r$ and $A_r(y)=m$, with $z=m/r$ reduced as $a/q$.
For dyadic $R$ consider the crossings with
\begin{equation}\label{c:secondary}
 s^{1/3}H^{100}\le R\le sH^{-500},\qquad
 R\le r<2R,\qquad H^{-3}\le z\le1-H^{-3}.
\end{equation}
At every such crossing not selected for $W^a$ apply the same
replacement to the step with width $\delta_R=H^{-100}\sqrt{s/R}$ and
one fixed smooth even probability density on $(-1,1)$. Write $W^b$ for the sum of these secondary
corrections alone, with the same averaging and weights as $W^a$.
We have $\delta_R\ge H^{150}$ and $\delta_R/R\le H^{-250}$.
On each modified interval $|A_r(i)-m|\ll R\delta_R/\lambda_z=o(1)$
or, for a primary replacement, $|A_r(i)-m|\ll H^{-19.5}/q$.
Thus at most one modified interval can contain any start for this $r$.

\begin{lemma}\label{c:small}
For the secondary corrections $a_{i,r}$ defined as in Section~\ref{mov:del} we have
\[
 \sum_{i,r}w_r |a_{i,r}(A_r(i)-m)|=o(1),\qquad
 \Q(W^b)\ll H^{-100}.
\]
In the first sum $m$ is the integer at that correction.
\end{lemma}
\begin{proof}
The first cost is $\ll H^3 R\delta_R^2/s$ per block by counting
$O(R^2)$ crossings. A single correction after averaging and
weighting is supported within $O(R)$ of $x_z$, has height and
variation $O(\delta_R/R^2)$, hence squared seminorm $O(H \delta_R^2/R^4)$.
For shifts through $R$ use height times the $\ell^1$ shift bound
from variation, and beyond $R$ use its squared $\ell^2$ norm.
For $q\asymp A$, $p_z\asymp \mathsf{p}$ there are $O(\mathsf{p}A^2)$ centers,
each with $O(R/A)$ lengths. At a point the number of centers is
$O(1+A^2 R/(s\mathsf{p}))$ by \eqref{space}, and for a difference we may
count both endpoints. Thus the squared seminorm in one group is
\[
 \ll \mathsf{p} A^2 (R/A)^2(1+A^2R/(s\mathsf{p}))H \delta_R^2/R^4
 \ll H\big((\delta_R/R)^2+R\delta_R^2/s\big).
\]
Even summing square roots over $O(H^3)$ groups proves the claim.
\end{proof}

\subsection{Cancellation at the endpoints of long intervals}
Write $U_R$ for $U$ restricted to $R\le r<2R$, and retain the
one-sided depth range $\mathcal I$ of Section~\ref{sec:discrepancy}, with
$d=s\mathsf{p}^2$, $\Lambda=s\mathsf{p}$. Thus $-\rho'\asymp1/\Lambda$ in a fixed
small enlargement of the range. 
Write $N_{Q,t}(j)$ for the number of reduced fractions of denominator
in $[Q,2Q)$ within $t$ of $\rho(j)$, with numerator strictly between
zero and the denominator.

\begin{lemma}\label{b:long}
Let $C_0$ be a sufficiently large absolute constant. Assume
$\mathsf{p}\gg H^{-10}$, $d\ge C_0R$ and $R\ge H^{1000}\max(l,\Lambda/l^2)$.
For dyadic $1\le Q\le\min(l,\Lambda/l^2)$ take
$t_v=\min(c_0\mathsf{p},2^v/(lQ))$, stopping at the first cap as in \eqref{eq:softlow}. Then for $a=1,2$,
\[
 \sum_v\frac{4^{-v}}Q\sum_{j\in\mathcal I}
 N_{Q,t_v}(j)\frac{|(I-C_l)^a U_R(j)|}{l}\ll \mathsf{p}/H^2 .
\]
\end{lemma}
\begin{proof}
Fix $t=t_v$ and use the positive functional
\[
 \mathcal M f=\frac{1}{\mathsf{p}Q^2\Lambda t}
               \sum_{j\in\mathcal I}N_{Q,t}(j)f(j).
\]
Its mass is bounded, since $\Lambda t\gg l$ and there are
$O(\mathsf{p}Q^2)$ eligible fractions. We may suppose $\mathsf{p}Q\gg1$, since
otherwise the bands are empty. In particular the capped value
$c_0\mathsf{p}$ still satisfies $c_0\mathsf{p}\gg1/(lQ)$. The same observation
and $Q\le\Lambda/l^2$ justify the bound $\Lambda t\gg l$
also at the cap. It suffices to bound the mean of
the absolute difference divided by $l$ by $O(l/(\Lambda H^2))$.
Indeed the factor converting this mean to the weighted sum at
$v$ is $4^{-v}\mathsf{p} Q\Lambda t$, and $lQt\le2^v$.

Put $\alpha=R/\Lambda$, $W=l\alpha$ and $K=1/W\le lH^{-1000}$.
For the first power use
\[
\begin{aligned}
 2(C_l-I)U_R(j)&=\sum_{b=1}^l
   [\nabla U_R(j+b)-\nabla U_R(j-l+b)],\\
 \nabla U_R(x)&=\sum_{r\asymp R}w_r[h(A_r(x))-h(A_r(x-r))],
\end{aligned}
\]
where $\nabla$ is the backward difference and $r\asymp R$ uses
the specified block. For the second power also shift the base
by $\pm l$. Thus it is enough to estimate, uniformly for a fixed
integer shift $|b'|\le2l$, $x=j+b'$ and $\sigma=0,1$,
\[
 \mathcal M\left|\sum_{r\asymp R}w_r
       [h(\phi_r-u_r)-h(\phi_r)]\right|,\qquad
 \phi_r=A_r(x-\sigma r),\quad
 u_r=\phi_r-A_r(x+l-\sigma r).
\]
All the shifted arguments stay in the enlarged range. For real $r$
we have $u_r\asymp W$, $|\partial_r u_r|\ll W/R$ and
$\partial_r\phi_r=\rho(x+(1-2\sigma)r)$, a monotone function
differing from $\rho(j)$ by $O(\alpha)$, with derivative of
magnitude $\asymp1/\Lambda$. If $W\ge H^2$, the trivial $O(1/R)$
bound suffices. Otherwise $K\ge H^{-2}$ and $l\ge H^{998}$.

Let $E_k(j)$ be the maximum over subintervals of the length block
of $R^{-1}|\sum_r e(k\phi_r)|$. We first bound the expression
inside the absolute value pointwise in modulus by
\begin{equation}\label{b:interval}
 \ll\frac WR\left(H^{-6}+H^6\sum_{1\le k\le H^8K}E_k(j)\right).
\end{equation}
Indeed the difference of sawtooths is twice $u_r$ minus twice
the number of integers in $[\phi_r-u_r,\phi_r]$, with half
weight at the endpoints. Split the lengths into $\lceil H^6\rceil$
consecutive pieces of comparable sizes. On each, sandwich the counts
at $\phi_r$ by the periodizations of
$\ind_{[-\delta,\max u_r+\delta]}$ and
$\ind_{[\delta,\min u_r-\delta]}$, where $\delta=W/H^6$.
To keep the sandwich after smoothing, convolve these indicators with
the normalized $\nu$th power of the Fej\'er kernel of order
$m=\lceil C/\delta\rceil$, where $\nu=\lceil H\rceil$, then add or
subtract $\delta$. Indeed the kernel before taking powers is
$\gg m$ on $|x|\le 1/(4m)$ and $\ll 1/(mx^2)$ on
$\delta\le |x|\le1/2$. Hence the normalized tail has mass at most
$\delta$ for large absolute $C$, using $\log(1/\delta)=O(H)$.
Here is the pointwise justification, including ties. For
$|v|\le\delta$ the shifted, enlarged interval contains the
original interval and the shifted, contracted interval lies
inside it, up to endpoint coincidences on a null set of shifts.
For any other shift either inequality can fail by at most one
almost everywhere. Indeed a periodized interval of length $u$
counts between $\lfloor u\rfloor$ and $\lceil u\rceil$, also
at ties with the half-weight convention. Apply this to the
original length and use the ordering of the three lengths.
Thus the correction $\delta$ suffices even for $u_r>1$.
The constant terms differ from $u_r$ by $O(\delta)$, and each
nonconstant coefficient is $O(W)$ at degree at most $H^8K$.
Summation by parts on each piece, using the supremum and variation
$O(R^{-2})$ of $w_r$, gives \eqref{b:interval}.

For dyadic $J\le H^8K$ write $\delta_k$ for the distance of $\rho(j)$
from the nearest fraction of denominator $k$, before reduction.
For $\alpha\le D\le c_0\mathsf{p}$, taking $c_0$ small enough to keep
the fractions interior,
\[
 \mathcal M\sum_{k\asymp J}\ind_{\{\delta_k\le D\}}
 \ll J^2D+\frac JQ\min(1,J/Q)\min(1,D/t)
 \ll J^2D+JlD .
\]
In fact, grouping the second fractions by reduced denominator
$A\le2J$ dyadically, spacing and counting from the smaller family
give $O(\mathsf{p}[Q^2 A^2(t+D)+\min(Q^2,A^2)])$ pairs.
Each pair contributes at most $O(\Lambda\min(t,D))$ sites,
since $\Lambda D\ge R$ and $\Lambda t\gg l$. A reduced fraction
in the second family occurs with multiplicity $O(J/A)$ before
reduction. After division by $\mathsf{p}Q^2\Lambda t$ the two sums are bounded by
\[
 \ll\sum_{A\le2J}\frac JA\left(A^2D+
     \min(1,A^2/Q^2)\min(1,D/t)\right),
\]
using $(t+D)\min(t,D)\le 2tD$. Sum geometrically, splitting
the second sum at $A=Q$, then use $t\gg1/(lQ)$.

For $\delta_k\le C_1\alpha$ the second derivative estimate of
Section~\ref{old:8.1} gives $E_k\ll\sqrt{\Lambda/J}/R$ since
$J\alpha\le H^8/l$. Take $C_1$ large and then $C_0$ sufficiently
large. The contribution to $\mathcal M\sum_{k\asymp J}E_k$ is
\[
 \ll (J+l)\sqrt{J/\Lambda}
 =(1+J/l)\sqrt{l/R}\sqrt{J/K}\ll H^{-496}.
\]
For $\delta_k\asymp D>C_1\alpha$ up to a small multiple of $\mathsf{p}$,
the derivative of $k\phi_r$ stays at distance $\gg JD$ from
the integers throughout the block since $\delta_k$ dominates
the variation of $\partial_r\phi_r$. It is monotone, so the
first derivative estimate gives $E_k\ll1/(RJD)$, costing
$O((J+l)/R)$ per dyadic radius. Larger distances cost $O(1/(R\mathsf{p}))$
per block, which is $O(l/R)$ by $\mathsf{p}Q\gg1$. Summing over
$O(H^2)$ choices and using $J\le H^8K$ shows that
$\mathcal M\sum_{k\le H^8K}E_k\ll H^{-100}$. Equation
\eqref{b:interval} proves the required estimate since $W/R=l/\Lambda$.
\end{proof}

\subsection{The residual at low frequencies}
\begin{proposition}\label{c:low}
For $F=U-W^a-W^b-G^a+E_{\rm ext}$ we have
\[
 \LL^\sharp(F)\ll H^2(1+\log H),\qquad
 \big|\pa{U-W^a-W^b-G^a}{D-P^a}\big|\ll H^{5/2}.
\]
\end{proposition}

Write $\mu_l(V;j)=|(I-C_l)^2V(j)|/l$. We call its sum over
a set of sites the mass there. On a shell $\mathcal I$ the band
of denominator $Q$ and radius $t=t_v$ has weight
$4^{-v}N_{Q,t}(j)/Q$. For a term indexed by a reduced center $z$,
a coincidence means that the fraction counted in $N_{Q,t}$ is $z$.
We first estimate these terms for the packets, retaining all four
differences when $l$ is short.

\begin{lemma}[Coincident packet and band fractions]\label{c:packetband}
In $G^a$ group the packets by $X$, $q\asymp A$ and $p_z\asymp\mathsf{p}$.
Put $L_{\mathsf{p}}=s\mathsf{p}/X$ and $b=\sqrt{Hs\mathsf{p}/A}$.
The coincident band contribution of this group, summed over $l,Q,v$
and the spatial shells of depth $d\asymp s\mathsf{p}^2$, is
\[
 \ll \mathsf{p} H^{-1/2}\min\big((b/L_{\mathsf{p}})^3,L_{\mathsf{p}}/b\big).
\]
Its sum over all groups is $O(\sqrt H)$.
\end{lemma}
\begin{proof}
Put $\eta=\min(1,(L_{\mathsf{p}}/b)^4)$ and $u_l=\min((l/L_{\mathsf{p}})^3,L_{\mathsf{p}}/l)$.
The kernel estimates in Lemma~\ref{c:transfer} give, for one
packet $g$ and any fixed $n$,
\begin{equation}\label{c:fourpacket}
 \mu_l(g;j)\ll_n \frac{H\eta u_l}{A L_{\mathsf{p}}}
       \sum_{a=-2}^2 (1+|j+al-x_z|/L_{\mathsf{p}})^{-n}.
\end{equation}
Indeed, on $|v|\asymp1$ the multiplier $\chi_z(vb_z/\ell)$ and
its first $n$ derivatives are $O_n(\eta)$ by rapid decay, also
after multiplication by $v^4$. For $l\le L_{\mathsf{p}}$ integrate the fourth
derivative over four intervals of length $l$, using
$(I-C_l)^2=\tau^{-2l}(\tau^l-I)^4/4$.
For $l>L_{\mathsf{p}}$ use the five values. Thus the mass per center is
$O(H\eta u_l/A)$. There are $O(\mathsf{p}A^2)$ centers. At a coincidence
$Q\asymp A$ and $Q\le\Lambda/l^2$, hence $l\ll b/\sqrt H$.
The sum of $4^{-v}/Q$ over the admissible $v,Q$ for this fraction
is $O(1/A)$. The number of comparable spatial shells is bounded.
Consequently the cost is at most
\[
 C \mathsf{p} H\eta\sum_{l\ll b/\sqrt H}(l/L_{\mathsf{p}})^3
 \ll \mathsf{p} H^{-1/2}\eta(b/L_{\mathsf{p}})^3.
\]
For fixed $A,\mathsf{p}$ the ratio $b/L_{\mathsf{p}}$ doubles as $X$ doubles, so the
minimum in the statement sums to $O(1)$. Now use $\sum_{\mathsf{p}} \mathsf{p}\ll1$
and the $O(H)$ possible $A$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{c:low}]
We use the band estimates only on the interior shells. For a
nonempty band, $\mathsf{p}Q\gg1$ and
\[
 \Lambda t_v\gg l,\qquad lQ^2\le\Lambda,\qquad
 lQt_v\le 2^v,\qquad \sum_v4^{-v}(1+2^v)\ll1.
\]
The first bound at the cap follows from $d\ge C_0l$.
All scale sums below are dyadic. Outside the bands the weight is
at most $\min(1,l^{-1}+(l\mathsf{p})^{-2})\ll1/(l\mathsf{p})$ on the shell.

\emph{Counting reduced fractions.}
On comparable slope shells of size $\mathsf{p}$, denominator groups $A,Q$
give $O(\mathsf{p}A^2 Q^2 h)$ ordered pairs of distinct fractions at
distance at most $h$. For $A\le Q$, fix the first fraction and
count $O(1+Q^2 h)$ choices by spacing. A distinct pair requires
$h\gg1/(AQ)$, absorbing the one. Interchange the groups for $A>Q$.
There are at most $O(\mathsf{p}A^2)\ind_{\{A\asymp Q\}}$ coincidences.

Suppose the mass per center is $O(\beta/A)$, with supremum
$O(\beta/(Aw))$ on an interval of length $O(w)$ about $x_z$ or a
translate by $O(l)$. Only pairs with $h\ll t_v+w/\Lambda$
are needed, and the band for one fraction contains $O(\Lambda t_v)$
sites. Multiply the pair counts by
$\beta\min(1,\Lambda t_v/w)/(AQ)$ to get
\begin{equation}\label{c:count}
 \frac1Q\sum_{j\in\mathcal I}N_{Q,t_v}(j)\mu_l(V;j)
 \ll \mathsf{p}\beta\big(AQt_v+\ind_{\{A\asymp Q\}}\big)
\end{equation}
for the group $V$. After summing $4^{-v}$ and the $O(H)$ choices
of $Q$, the distinct pairs cost $O(\mathsf{p}H\beta A/l)$, and the weight
outside the bands costs $O(\beta A/l)$.

\emph{Other packet contributions.}
Use the notation of Lemma~\ref{c:packetband} and its proof.
For $l<cs\mathsf{p}^2$ with a small fixed $c$, the translated centers
remain at depth comparable to $s\mathsf{p}^2$. Apply \eqref{c:fourpacket}
on successive annuli of radii
$w=2^k L_{\mathsf{p}}$ about each translate and take $\beta\ll H\eta u_l2^{-(n-1)k}$
in \eqref{c:count}. Thus the distinct and nonband terms together
cost $O(H(1+\mathsf{p}H)A/L_{\mathsf{p}})$ per group, since $\sum_l u_l/l\ll 1/L_{\mathsf{p}}$.
The extra second difference at $l=1$ costs $O(H\mathsf{p}A/L_{\mathsf{p}})$ by integrating
the second derivative. With the weight capped at one, the spatial
tails outside comparable shells cost $O(H\mathsf{p}A(L_{\mathsf{p}}/(s\mathsf{p}^2))^2)$ by
$n\ge3$ and $\sum_l u_l\ll1$. For $l\ge cs\mathsf{p}^2$ the mass alone
sums to $O(H\mathsf{p}A L_{\mathsf{p}}/(s\mathsf{p}^2))=O(HA/X)$. All these costs sum to $o(1)$
over $O(H^3)$ groups by $\mathsf{p}\gg H^{-2}$, $A/L_{\mathsf{p}}\ll H^{1-2K_0}$,
$A\ll\sqrt X/H^{K_0}$ and $X\ge4H^{2K_0}$.
Lemma~\ref{c:packetband} accounts for the remaining packet terms.

\emph{Strips and smooth primary steps.}
For $E_{\rm ext}$ use twice its variation for the mass at $l\le s$
and $O(\|E_{\rm ext}\|_1/l)$ thereafter, costing $O(H^2)$
by \eqref{n:low} and support. In a length block $R$, the height
and first differences of $U_R-W^b_R$ are $O(1)$ and $O(1/R)$ by
\eqref{eq:sup} and nonoverlap. For $l\le s$, outside the bulk and at
depths $d<C_0\max(R,l)$ this costs $O(1)$ per $R,l$, using
$O(\max(R,l))$ sites. For $l>s$ the total is $O(1)$ per $R$
by support. These bounds include the extra second difference at $1$.

A primary correction at $z$ has $R\ll b_z=o(d_z)$, $d_z=sp_z^2$.
Its fourth difference reaches the strips only for $l\gtrsim d_z$,
since the support lies within $O(b_z+l)$ of $x_z$. Here keep
the two steps together. For $q\asymp A$, $p_z\asymp\mathsf{p}$ use
$b=\sqrt{Hs\mathsf{p}/A}$. Each of $O(R/A)$ lengths per center contributes
height $O(1/R)$ on $O(b)$ sites before differencing.
Summing $l\gtrsim d_z$ therefore costs
$O(\mathsf{p}A b/(s\mathsf{p}^2))=O(H/b)$ per $R,A,\mathsf{p}$, negligible in total by
$b\gg s^{1/3}H^{-2}$.

On the remaining shells $d\ge C_0\max(R,l)$, split the sawtooth
into drift $-2A_r$, steps and a constant killed by differences,
using the smoothed step at each selected crossing.
A contributing primary step has $p_z\asymp \mathsf{p}$.
In one $R$ block the smooth primary steps at that center have
mass $O(u/A)$ and supremum $O(u/(A(b+l)))$ for $u=\min(1,l/b)$,
on $|j-x_z|\ll b+l$. Indeed their summed height is $O(1/A)$
and the second derivative is $O(1/(Ab^2))$.
Use two differences at $l\le b$ and bounded height otherwise,
then take the remaining translates. This also covers the extra
second difference at $1$. Formula~\eqref{c:count} with $\beta=u$,
$w=b+l$ bounds distinct and nonband terms per $R,l,\mathsf{p}$ by
\[
 \ll(1+\mathsf{p}H)\sum_A A/b\ll(1+\mathsf{p}H)H^{-20},
\]
since $A^3\ll s\mathsf{p} H^{-40}$. A coincidence requires
$A\ll\Lambda/l^2$, so $\sum_A u\ll H^{-1/2}$ over such $A$ by
geometric summation. Its cost $O(\mathsf{p}H^{-1/2})$ per $R,l,\mathsf{p}$ sums
to $O(H^{3/2})$.

\emph{Drift and remaining steps.}
Put $m_0=\min(l,R)$. On a shell the drift costs $O(m_0/\Lambda)$
per site. Indeed its first two derivatives after the moving sums
are $O(R/\Lambda)$ and $O(R/(\Lambda d))$. Each of $O(\mathsf{p}R^2)$
crossings has mass $O(m_0/R^2)$ by \eqref{eq:atoms}, also for
a secondary step by averaging translates. For $l<R$ the latter
is supported within $O(l+\delta_R)$ of $y,y+r$ and gains
$\min(1,(l/\delta_R)^2)$ in mass. For $l<\delta_R$, telescope
one of the four differences of the moving sum to the two endpoints.
The other three on the smooth step give height
$O(l^3/(R^2\delta_R^3))$ for $\mu_l$ on $O(\delta_R)$ sites.
The total mass bound $O(\mathsf{p}m_0)$ without this gain gives per $R,l$
\[
 \sum_{\mathsf{p}} O\big(\mathsf{p}m_0(l^{-1}+\min(1,(l\mathsf{p})^{-2}))\big)=O(1),
\]
by splitting at $\mathsf{p}=1/l$. This includes the second difference at $1$
and costs $O(H^2)$ overall.

For $l\le R$ each band fraction sees
$O(R(1/Q+Rt_v+QR/\Lambda))$ crossings by the grid count in
\eqref{eq:shortband}. The enlarged neighborhoods when $\delta_R>l$
are allowed since $\Lambda t_v\gg\delta_R$. Indeed before the cap
$\Lambda t_v\ge\Lambda/l^2>\mathsf{p}R H^{200}$ with $\mathsf{p}\gg H^{-3}$,
and at the cap $\Lambda t_v=c_0d\gg R$.
Multiplying by the mass per crossing and by $O(\mathsf{p}Q^2)/Q$ gives
$O(\mathsf{p}(l/R+lQt_v+lQ^2/\Lambda))$. For $l>R$, \eqref{eq:longband}
gives $O(\mathsf{p}(\min(1,R/Q)+RQt_v))$. The drift alone costs
$O(\mathsf{p}m_0Qt_v)$ by \eqref{eq:pack}. Thus the bands cost $O(\mathsf{p}H)$
per $R,l,\mathsf{p}$ after summing $4^{-v}$ and $Q$. Any uniform gain in
mass for a subset of steps multiplies its bound.

\emph{Summing the interior bands.}
Write $R_\pm=s^{1/3}H^{\pm100}$, $R_*=sH^{-500}$ and
$J_H=1+\log H$. Use the first applicable row. The last two columns
bound the number of dyadic pairs at fixed $\mathsf{p}$ and the cost per pair
on that shell, respectively. Smooth primary steps were counted above.
\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\hline
Range & Pairs & Band cost\\
\hline
$\mathsf{p}<H^{-1}$ & $O(H^2)$ & $O(\mathsf{p}H)$\\
$H^{-2000}\le R/l\le H^{2000}$ & $O(HJ_H)$ & $O(\mathsf{p}H)$\\
$R_-\le R\le R_+$ or $R\ge R_*$ & $O(HJ_H)$ & $O(\mathsf{p}H)$\\
$R_+<R<R_*$, $H^{-1000}\le l/\delta_R\le H^{1000}$
 & $O(HJ_H)$ & $O(\mathsf{p}H)$\\
$l>RH^{2000}$ & $O(H^2)$ & $O(\mathsf{p}HR/l)$\\
$R<R_-$ & $O(H^2)$ & $O(\mathsf{p}Hl/d)$\\
$R_+<R<R_*$, $l<\delta_R H^{-1000}$
 & $O(H^2)$ & $O(\mathsf{p}H((l/\delta_R)^2+l/d))$\\
$R_+<R<R_*$, $l>\delta_R H^{1000}$
 & $O(H^2)$ & $O(\mathsf{p}/H)$\\
\hline
\end{tabular}
\end{center}
The first row costs $O(H^2)$ since $\sum_{\mathsf{p}<H^{-1}}\mathsf{p}\ll H^{-1}$.
Row three restricts $R$ to $O(J_H)$ scales. Rows two and four
each restrict $l$ to $O(J_H)$ scales for fixed $R$. Thus the next three rows cost $O(H^2J_H)$ since
$\sum_{\mathsf{p}} \mathsf{p}\ll1$.

In the last four rows $\mathsf{p}\ge H^{-1}$. If $R<R_-$, then
$r^2q\le8R^3=o(\lambda_z H^{-40})$, making all crossings primary.
For $R_+<R<R_*$ all others are secondary by \eqref{c:secondary}.
If $l>RH^{2000}$ a secondary step cannot coincide with a band
fraction, since $q\ll\Lambda/l^2$ would give
$r_z\gg lH^{-20}>2R$. Per denominator block $A\le2R$, each
center has mass $O(1/A)$ within $O(l)$ of $x_z$ from $O(R/A)$
lengths. The distinct pair count at distance $O(t_v)$ thus
costs $O(\mathsf{p}AQt_v)$ before $4^{-v}$. Sum over $A,v,Q$ to obtain
$O(\mathsf{p}HR/l)$, also sufficient for the drift.

In the last three rows $R>lH^{2000}$. Three differences on the
drift give $O(Rl^2/(\Lambda d^2))$ per site by
$|\rho'''|\ll1/(\Lambda d^2)$, gaining at least $l/d$.
This proves row six, and the secondary mass gain proves row seven.
Rows five through seven together cost $o(1)$.

For the last row,
\[
 Rl^2/\Lambda>R\delta_R^2 H^{2000}/(s\mathsf{p})=H^{1800}/\mathsf{p}.
\]
Hence $R\ge H^{1000}\max(l,\Lambda/l^2)$, and Lemma~\ref{b:long}
with $a=2$ applies to the whole $U_R$, including its drift.
This costs $O(\mathsf{p}/H^2)$ per $Q$, thus $O(\mathsf{p}/H)$ per $R,l,\mathsf{p}$.
We must subtract the corrections in this representation.
For $W^b_R$ the moving sum of the step difference has mass
$O(\delta_R/R^2)$ per crossing within $O(l)$ of its endpoints,
by telescoping one difference and using the $O(\delta_R)$ sites
of the correction. This gains $\delta_R/l$ in the crude band bound.

For $W^a_R$ the smooth part is already included. The raw steps
for $q\asymp A$ have mass $O(l/(AR))$ per center within $O(R)$
of $x_z$, by $O(R/A)$ lengths. At distance $O(t_v+R/\Lambda)$
the pair counts, multiplied by $l/(ARQ)$, cost
\[
 \ll \mathsf{p}\frac lR\big(AQt_v+AQ R/\Lambda+
                         \ind_{\{A\asymp Q\}}\big).
\]
Here $A\ll\Lambda/(R^2H^{40})$ and $R>R_+$, so $A/R\ll H^{-340}$.
The three terms are $O(\mathsf{p}2^v H^{-340})$, $O(\mathsf{p}(l/R)^2)$ and
$O(\mathsf{p}l/R)$ since $Q\le l$. Summing $4^{-v}$ and $O(H^2)$ choices
of $A,Q$ costs $o(\mathsf{p}/H)$. The last row therefore contributes $O(H)$.

Together these estimates give the first assertion. By
Proposition~\ref{n:norm} and Lemma~\ref{c:small},
$\Q(F)^{1/2}\ll H$. Lemma~\ref{c:soft} gives
\[
 |\pa F{D-P^a}|\ll \LL^\sharp(F)+H^{3/2}\Q(F)^{1/2}\ll H^{5/2}.
\]
Removing $E_{\rm ext}$ by \eqref{n:pair} proves the second assertion.
\end{proof}

\section{Matching the cubic contributions}\label{mov:match}
\subsection{The modified slack}
Write $a=a_{i,r}$ for either correction on its support, zero
elsewhere. On a modified pair put $e_0=A_r(i)-m$, $n=k-m$ and
\[
 \widetilde J=J+an,\qquad
 C_a=\sum_{\rm primary} w_r a e_0 .
\]
On unchanged pairs put $\widetilde J=J$. Both the primary and
secondary corrections have the sign of $e_0$ and modulus at most
one. Thus $\widetilde J\ge J/2$ as in Section~\ref{mov:del}. In particular
all corrected slacks are nonnegative.
We need a sharper bound at the secondary pairs, since many
endpoint averages can meet at least one of them.

\begin{lemma}\label{c:slack}
With the notation above, at a maximizing diagram,
\begin{equation}\label{c:dual}
 S+\pa{W^a+W^b+G^a}{D}\ge-\EE^a-C_a-O\big(H^2(1+\log H)^2\big).
\end{equation}
\end{lemma}
\begin{proof}
Form the test from $G^a,P^a$. The dyadic cutoff gives
$q^2H^{2K_0}\le X$, and $\ell\ge b_z/(4H)$ gives
$X^2\le16H\lambda_z q$. The rescaled kernels have Fourier support in the prescribed
annulus and uniform Schwartz bounds by Lemma~\ref{c:transfer},
with the same spatial multiplier as in Lemma~\ref{lem:endpoint-linear}.
Thus \eqref{lin} and \eqref{quad} hold with circular energy
$\EE^a$ up to the $o(1)$ transfer error. Lemma~\ref{lem:endpoint-discrepancy}
and \eqref{boundary} give \eqref{edisc} for this family.
Take $\alpha=1/2$ only when a shifted pair can be primary,
and one otherwise. On windows with $\alpha=1$, let $a_0$ be
the supremum of $|e_0|$ on possible secondary pairs, zero for
an empty set. We claim
\[
 \widetilde J^*\ge 2v\mu-v^2-2|v|(e+2a_0)
 \qquad(\alpha=1).
\]
Indeed put $L(x)=\sum_{j\ge1}j(2\ind_{\{x>j\}}+\ind_{\{x=j\}})$.
For either choice of sign, pointwise on this window,
\[
 \widetilde J\ge L\big(\pm(D_{i'}-D_i)-2a_0\big)
\]
where $i,i'$ here are the realized endpoints. This holds on
ordinary edges by monotonicity. On a modified pair
$D_{i'}-D_i=n-e_0$. If $e_0\ne0$, the right side is at most
$|n|(|n|-1)$ for $n\ne0$ and zero otherwise. The corrected
slack is at least this much, using $J=|n|(|n|+1)$ for opposite
signs and $an\ge0$ for equal signs. At a tie $a=0$ by symmetry.
Now orient the endpoints according to the sign of $v$ and couple
them to independent variables uniform modulo one as in Lemma~\ref{lem:means}. Raise the first and lower the second by at most the
respective discrepancies, then lower the second by $2a_0$.
The last displacement is constant on the window. It preserves
independence and uniformity modulo one.
Their mean difference is at least $\sgn(v)\mu-e-2a_0$.
The unit-interval minimization of that lemma gives the square
of its positive part as a lower bound, proving the claim.
For $\alpha=1/2$ simply use $\widetilde J^*\ge J^*/2$ with the
ordinary comparison.

The weight comparison of \eqref{weights} now uses
$\sum w_{ld}\widetilde J^*\le\kappa(\sum_{r\ge2,i}w_r
\widetilde J+2M)$ by nonnegativity. Take $v=\kappa b_{ldi}/\alpha$.
Summing the two local inequalities, dividing by $\kappa$ and
using \eqref{lin} gives
\begin{align*}
 \sum_{r\ge2,i}w_r\widetilde J+\pa{G^a}{D}
  &\ge -2M-\kappa\sum_{l,d,i}w_{ld}b_{ldi}^2/\alpha\\
  &\quad -2\sum_{l,d,i}w_{ld}|b_{ldi}|e
           -4\sum_{\alpha=1}w_{ld}|b_{ldi}|a_0 .
\end{align*}
The factor $\alpha$ cancels in the linear term because
$\alpha v/\kappa=b_{ldi}$. The primary pairs satisfy
Lemma~\ref{lem:endpoint-tails} since $|x_z-y_{z,r}|\le r$,
$r\le r_z$ and the support multiple is fixed.
Thus $\sum_{\alpha=1/2}w_{ld} b_{ldi}^2\ll1$.

In particular the primary windows can be given half weight without
changing the energy at cubic order. Giving all windows that meet a
secondary correction half weight would require a separate estimate.
The shifted threshold above avoids that loss.

The two applications of the comparison of means have different
roles. In Proposition~\ref{c:low}, Lemma~\ref{c:soft} first estimates
the pairing against $D-P$ using the excess $\Gamma$ of \eqref{excess},
bounded in Section~\ref{mov:comparison}. The change to $D-P^a$
then uses \eqref{c:diagonal}. For the present test built from $G^a$
we use only the linear identity and the quadratic and discrepancy
bounds. No bound on an excess for this second test is needed.
The endpoint discrepancy sum in \eqref{edisc} costs
$O(H^2(1+\log H)^2)$. For the secondary correction
$a_0\ll H^{-97}\sqrt{l/s}$ by \eqref{c:secondary}.
On one packet the sum of $w_{ld}|b^{X,z}_{ldi}|$ over the
relevant windows is $O(H(1+\log H)/q)$ by \eqref{env}, and
$\sqrt{l/s}\ll H/\sqrt X$. Summing first over
$q\le\sqrt X/H^{K_0}$ and their numerators, then over $X$,
gives $O(H^{-94-K_0}(1+\log H))$ for the last sum.

For the quadratic term, \eqref{c:diagonal} gives $\EE^a\ll H^4$.
Indeed $|D_z(n)|\ll H/q$, the harmonic sum over its support is
$O(H)$ and $\sum_z q^{-2}\ll H$. Since $\kappa-1=O(H^{-8})$,
\eqref{quad} and the half-weight estimate \eqref{far} give
\[
 \kappa\sum_{l,d,i}w_{ld}b_{ldi}^2/\alpha=\EE^a+O(H^2).
\]
At a maximizer Corollary~\ref{cor:stability} with $b=0$ gives
$M\ll H^2$. The endpoint discrepancy therefore determines the error,
and we obtain
\[
 \sum_{r\ge2,i}w_r\widetilde J+\pa{G^a}{D}
       \ge-\EE^a-O\big(H^2(1+\log H)^2\big).
\]
Finally $\widetilde J=J+a(k-A_r(i))+ae_0$ on corrected edges.
Use Lemma~\ref{c:small} to obtain \eqref{c:dual}.
\end{proof}

\subsection{The difference between the two bounds}
Let $\mathcal F$ be the
arithmetic sum in Lemma~\ref{ar:eval}. By \eqref{c:diagonal}
and \eqref{c:rawpair} we have
\[
 \mathcal F=-\pa U{P^a}-\EE^a+O(H^2).
\]
Lemmas~\ref{c:slack}, \ref{c:small} and Proposition~\ref{c:low}
give, for a constant $C$ depending on the fixed profiles,
\begin{equation}\label{c:squeeze}
 \mathcal F-CH^2(1+\log H)\le 2R_N
 \le\mathcal F+C_a+\pa{W^a}{P^a}+CH^{5/2}.
\end{equation}
Indeed insert \eqref{c:dual} into \eqref{upper0} and replace
$D$ by $P^a$ in the residual only. The error $O(H+M)$ in
\eqref{upper0} is $O(H^2)$ by Corollary~\ref{cor:stability}.
The $H^{5/2}$ error comes from the residual pairing in
Proposition~\ref{c:low}, through Lemma~\ref{c:soft} and
the edge estimate \eqref{n:pair}. Use
$\pa{G^a}{P^a}=-2\EE^a+o(1)$ and
$|\pa{W^b}{P^a}|\ll\sqrt{\Q(W^b)\Q(P^a)}=o(1)$.
Proposition~\ref{c:trial} gives the lower bound.

Let $Z_A$ denote the distribution function of $\zeta_A$ and put
\[
 I_A=\int_{\R}2(Z_A(y)-\Theta(y))(V_A(y)-y)\,dy .
\]
This is nonnegative by oddness of $V_A$ and \eqref{c:curv}.
We claim
\begin{equation}\label{c:gap}
 C_a+\pa{W^a}{P^a}
       =H^2\sum_{\rm primary\ centers}\frac{A_q I_{A_q}}{q^2}
                   +O\big(H^2(1+\log H)\big).
\end{equation}
One may use $\Pi^a$ here by the tail estimate for the trial and
$\Q(W^a)\ll H^4$, the latter following from Proposition~\ref{n:norm},
\eqref{c:diagonal}, \eqref{n:low} and $\Q(U)\ll H^4$
(the exterior term has support $O(s)$ and squared seminorm $O(H^3)$
by variation). For $y=(i-y_{z,r})/b_z$ in a bounded interval,
\[
 e_0+\Delta_r\Pi^a(i)
    =\frac{rb_z}{\lambda_z}
       \left(-y+V_{A_q}(y)+O\left(\frac{1+\log H}H\right)\right).
\]
Indeed $|x_z-y_{z,r}|\le r$, $r/b_z\le H^{-20.5}$ and
$b_z/(sp_z^2)\ll H^4/\sqrt s$ uniformly. Apply the mean value
theorem and \eqref{c:local}, using the uniform bound for $V_A'$.
For the main integrand the normalized Riemann sum in $y$
has error $O(1/b_z)$ by bounded variation, and
$b_z\gg s^{1/3}H^{-2}$. The factor is $b_z^2/\lambda_z=H/q$.
Finally
\[
 \sum_{q\mid r,\ r\le r_z} r w_r
     =\frac{HA_q+O(1+\log H)}q
\]
since $r w_r=1/r+O(r^{-3})$ and
$\log(r_z/q)=HA_q+\tfrac12\log p_z-20\log H$ at every primary
center. Here $p_z\gg H^{-2}$. Using $\sum_z q^{-2}\ll H$,
both the harmonic approximation and the local error cost at most
$O(H^2(1+\log H))$ after summation.
This proves \eqref{c:gap}.

\section{The arithmetic evaluation at cubic order}\label{mov:arith}
For an even smooth probability density $f$ of compact support, set
\begin{equation}\label{ar:J}
 J(f)=\int_0^\infty
       \big(2\widehat f(v)-\widehat f(v)^2-\ind_{\{v<1\}}\big)
         \,\frac{dv}{v}.
\end{equation}
The combination of the linear gain and the quadratic cost removes
the dependence on the dyadic partition at this order.

\begin{lemma}\label{ar:eval}
For each fixed family of profiles as above, let
\[
 \mathcal F=\frac1{\pi^2}\sum_{z,\,n>0}\frac1n
 \left(\frac{2(\log(n/q^2)+2\gamma)}q D_z(n)-D_z(n)^2\right).
\]
Then
\begin{equation}\label{ar:result}
 \mathcal F=\frac{T_0^4}{48\pi^4}+\frac{B_{\varphi} T_0^3}{24\pi^2}
  +\frac{T_0^3}{6\pi^4}
    \left(2\gamma+\tfrac12\log\pi+
         3\int_0^1 u^2 J(\zeta_{u/4})\,du\right)+o(H^3).
\end{equation}
\end{lemma}

\begin{proof}
Write $Y_z=\lambda_z/b_z$, $x=\log(n/q^2)$, $L=x+2\gamma$ and
$B=\sum_{X\ge q^2H^{2K_0}}\psi(n/X)\log(X/q^2)$. Thus
$qD_z(n)=cB$ with $c=\chi_z(n/Y_z)$. Only $2\le q\le e^{T_0/3}$
need be considered by the support bound in Lemma~\ref{c:transfer}.
We include every reduced fraction in the slope interval with
denominator in this range, setting $D_z=0$ at inactive centers.
For fixed $z$ we claim
\begin{align}
 \sum_{n\ge1}\frac{2LcB-c^2B^2}{n}
 &=\int_0^\infty (x+2\gamma)^2
   F_z(e^{x-a_z})\,dx+O(H),\label{ar:replace}\\
 F_z(v)&=2\widehat\zeta_z(v)-\widehat\zeta_z(v)^2,\qquad
 a_z=\log(Y_z/q^2)=\tfrac12(T_0-3\log q+\log p_z).\notag
\end{align}
Indeed $B=0$ below $n=q^2$. Up to $2q^2H^{2K_0}$ replacing $B$ by
$L$ above this lower limit costs $O((1+\log H)^3)$ by the harmonic
sum. Beyond that interval $B-L=O(1)$ by the partition of unity and
\[
 2LcB-c^2B^2-L^2(2c-c^2)
    =2c(1-c)L(B-L)-c^2(B-L)^2.
\]
Here $|c(1-c)|\ll\min((n/Y_z)^2,(Y_z/n)^2)$ by evenness and
rapid decay, so the linear error costs $O(H)$, as does the square.
The cutoff $\chi$ can then be removed at cost $o(1)$ by summing
over dyadic $n/Y_z\ge H$. Passing from the resulting sum to the
integral costs $O(q^{-2})$ by total variation, since
$(x+2\gamma)^2e^{-x}$ on $x\ge0$ and $F_z$ on the positive axis
have uniformly bounded suprema and variations. This proves
\eqref{ar:replace}.

Write $m=(T_0-3\log q)/2$. The functions
$F_z(e^y)-\ind_{\{y<0\}}$ decay exponentially at both ends uniformly,
and their integrals are $J(\zeta_z)$. Thus the integral in
\eqref{ar:replace} equals
\[
 \frac{(a_z)_+^3}3+(a_z)_+^2\big(2\gamma+J(\zeta_z)\big)
                  +O(1+(a_z)_+).
\]
For the correction integral this follows by shifting $y=x-a_z$
and integrating the first two absolute moments of the difference.
The estimate also covers $a_z<0$. Replacing $a_z$ by
$m+\tfrac12\log p_z$ and expanding gives
\[
 \frac{m^3}3+
 m^2\big(2\gamma+\tfrac12\log p_z+J(\zeta_{A_q})\big)
        +O\big(H(1+|\log p_z|)^2\big).
\]
Indeed the derivative of $x_+^3/3$ is $x_+^2$, with Lipschitz
constant $O(H)$ on the range in use. This also covers a change of
sign at the lower endpoint. Since $\sum_{a=1}^{q-1}
(1+|\log p_{a/q}|)^2\ll q$, the total error with weights $q^{-2}$
is $O(H^2)$.

For the terms independent of $z$ at fixed $q$, restoring the excluded
numerators costs $O(H^2)$ since at most $2q/H^2$ are missing. For
the logarithmic weight, M\"obius inversion shows that the discrepancy
in the unnormalized count of reduced fractions in any interval is
$O(\tau(q))$, where $\tau$ is the divisor count. The function
$\log p_z$ truncated to the slope interval has variation
$O(1+\log H)$. Hence its sum can be replaced by $\varphi(q)$ times
its full integral $\log\pi$ at a total weighted cost
$O(H^2(1+\log H))$, using $\sum_q\tau(q)/q^2<\infty$ and the
$O(H^{-2}\log H)$ integral over the missing ends.

Finally, uniformly for $y\ge0$,
\[
 \sum_{2\le q\le e^y}\frac{\varphi(q)}{q^2}
   =\frac{y}{\zeta_{\rm R}(2)}+B_{\varphi}+O((1+y)e^{-y}).
\]
Indeed substitute $\varphi(q)/q=\sum_{d\mid q}\mu(d)/d$,
use the harmonic sum with constant $\gamma$ and extend the resulting
absolutely convergent series. The subtraction of one in $B_{\varphi}$ removes
$q=1$. Partial summation against $m^3/3$ now gives
$T_0^4/(48\pi^2)+B_{\varphi}T_0^3/24+O(H^2)$ before division by $\pi^2$.
For the quadratic terms put $u=1-3\log q/T_0$. Then
$A_q=u/4+o(1)$ uniformly, and $A\mapsto J(\zeta_A)$ is continuous
by dominated convergence. The same summatory formula, first for
step functions and then by uniform approximation, gives for every
continuous $g$ on $[0,1]$
\[
 \sum_{2\le q\le e^{T_0/3}}\frac{\varphi(q)}{q^2}m^2g(u)
   =\frac{T_0^3}{2\pi^2}\int_0^1u^2g(u)\,du+o(H^3).
\]
These evaluations yield \eqref{ar:result}.
\end{proof}

For use in passing to the limiting profiles, if $X_1,X_2$ are
independent with density $f$, then
\begin{equation}\label{ar:log}
 J(f)=-\gamma-\log(2\pi)-2\E\log|X_1|+\E\log|X_1-X_2|.
\end{equation}
To see this, insert $e^{-\epsilon v}$ in \eqref{ar:J}, use evenness
and apply
\[
 \int_0^\infty e^{-\epsilon v}
  \frac{\cos(2\pi v x)-e^{-v}}v\,dv
   =\log(1+\epsilon)-\tfrac12\log(\epsilon^2+4\pi^2x^2).
\]
The remaining scalar integral
$\int_0^\infty(e^{-v}-\ind_{\{v<1\}})\,dv/v=-\gamma$
follows by taking the constant term of the gamma integral at zero.
Bounded densities and compact support justify the limit by dominated
convergence. In particular dilation by a factor $b>0$ subtracts
$\log b$ from $J$. The logarithmic formula is continuous under weak
convergence of densities with a common compact support and a uniform
supremum bound, by truncating the logarithm at the origin. Thus for
such profiles dilated by $b\asymp\sqrt{A+\epsilon}$, $0<\epsilon<1$,
the bound $O(1+|\log A|)$ for $A>0$ suffices for convergence of the
weighted integral in \eqref{ar:result}.

\subsection{The two cubic coefficients for a fixed profile}
For a bounded compactly supported probability density $f$ put
\[
 U_f(y)=\int\log|y-x|f(x)\,dx,\quad
 L(f)=\int U_f(y)f(y)\,dy,\quad M_2(f)=\int x^2f(x)\,dx .
\]
Define for $A>0$
\[
 J_A^-(f)=J(f),\qquad
 J_A^+(f)=-\gamma-\log(2\pi)-L(f)+\frac{\pi^2}{A}M_2(f),
\]
using \eqref{ar:log} to extend $J$ to these densities.
The trial involves the point value $U_f(0)$ in \eqref{ar:log}.
It cancels from the upper bound. Write
\[
 \mathcal B_N=\frac{T_0^4}{48\pi^4}+\frac{B_{\varphi}T_0^3}{24\pi^2}
       +\frac{T_0^3}{6\pi^4}\left(2\gamma+\tfrac12\log\pi\right).
\]
\begin{proposition}\label{audit:fixed}
For a fixed admissible family let $\mathcal F_-=\mathcal F$ and
$\mathcal F_+=\mathcal F+C_a+\pa{W^a}{P^a}$ be the main expressions
in \eqref{c:squeeze}. Then
\begin{equation}\label{audit:limits}
 \lim_{N\to\infty}\frac{\mathcal F_\pm-\mathcal B_N}{H^3}
  =\frac{1}{16\pi^4}\int_0^1 u^2 J_{u/4}^\pm(\zeta_{u/4})\,du
  =:\mathcal C_\pm .
\end{equation}
If $A\mapsto\zeta_A$ is also Lipschitz in the supremum norm,
then $\mathcal F_\pm=\mathcal B_N+H^3\mathcal C_\pm+
O(H^2(1+\log H))$. In particular, for some $C$ depending on
the fixed family and all sufficiently large $N$,
\begin{equation}\label{g:finite}
 \mathcal C_--C\frac{1+\log H}{H}
 \ \le\ \frac{2R_N-\mathcal B_N}{H^3}
 \ \le\ \mathcal C_++\frac{C}{\sqrt H}.
\end{equation}
\end{proposition}
\begin{proof}
For $f=\zeta_A$ the principal value formula is
$V_A=A U_f'/\pi^2$. The difference $Z_A-\Theta$ has compact
support and distributional derivative $f-\delta_0$. Integrating
the two terms of $I_A$ by parts gives
\begin{equation}\label{audit:potential}
 I_A=M_2(f)-\frac{2A}{\pi^2}\big(L(f)-U_f(0)\big),\qquad
 J_A^+(f)-J(f)=\frac{\pi^2}{A}I_A\quad(A>0).
\end{equation}
The point mass at zero is essential for the second identity.

In \eqref{c:gap} the primary condition $q^3\le sp_z/H^{40}$
restricts $q$ to $q\le e^{T_0/3}$ and holds throughout the slope
interval for $q^3\le s/H^{43}$ for large $N$. Completing the
denominator range therefore costs $O(1+\log H)$ in total $q^{-2}$
weight. Restoring the missing numerators costs $O(H^{-1})$.
Both errors vanish after division by $H$ since $A I_A$ is
continuous and bounded. The summatory formula in
Lemma~\ref{ar:eval} and $T_0/H\to1/2$ give
\begin{equation}\label{audit:limitgap}
 \lim_{N\to\infty}\frac{\mathcal F_+-\mathcal F_-}{H^3}
  =\frac1{\pi^2}\int_0^1\frac u4 I_{u/4}\,du .
\end{equation}
The minus case of \eqref{audit:limits} follows from
\eqref{ar:result}. Adding this last limit proves the plus case
by \eqref{audit:potential}. The singularity at $u=0$ is
integrable with the displayed weight.

For the quantitative assertion, $J(\zeta_A)$ and $A I_A$
are Lipschitz on $[0,1/4]$ by \eqref{ar:log} and
\eqref{audit:potential}. Indeed the density differences can be
bounded in supremum norm, and the logarithmic kernels have finite
absolute integrals on the common support and its square. With
$u=1-3\log q/T_0$,
\[
 A_q=\frac{uT_0+\log H}{2H}=\frac u4+O((1+\log H)/H).
\]
For any fixed Lipschitz function $g$ on $[0,1]$ and $j=0,2$,
partial summation gives
\[
 \sum_{2\le q\le e^{T_0/3}}\frac{\varphi(q)}{q^2}m^j g(u)
 =\frac{T_0^{j+1}}{3\cdot2^j\zeta_{\rm R}(2)}
    \int_0^1 u^j g(u)\,du+O_g(H^j),\qquad m=uT_0/2 .
\]
Indeed the summatory error after the linear term is bounded
and the weight has height and variation $O_g(H^j)$.
Use $j=2$ in Lemma~\ref{ar:eval} and $j=0$ in \eqref{c:gap},
where the sum is multiplied by $H^2$. In both cases replacing
$A_q$ by $u/4$ and $T_0/H$ by $1/2$ in the normalized
profile terms costs $O((1+\log H)/H)$. The omitted denominators
in \eqref{c:gap} have the same normalized cost. The errors
through \eqref{ar:replace}, the expansion in $\log p_z$ and the
numerator summation in Lemma~\ref{ar:eval} cost at most
$O(H^2(1+\log H))$ before normalization. This proves the two
expansions for $\mathcal F_\pm$. Now use \eqref{c:squeeze}
to obtain \eqref{g:finite}.
\end{proof}

\subsection{The minimizing density}
Write
\[
 r_A=\sqrt{2A}/\pi,\qquad
 \sigma_b(x)=\frac{2}{\pi b^2}\sqrt{(b^2-x^2)_+}\quad(b>0).
\]
The Hilbert transform in our convention is
\begin{equation}\label{c:hilb}
 \mathscr H\sigma_b(y)=
 \frac{2}{\pi b^2}\left(y-\sgn(y)\sqrt{(y^2-b^2)_+}\right).
\end{equation}
Indeed substitution $x=b\cos\theta$ into the Cauchy integral
$\int \sigma_b(x)/(w-x)\,dx$ gives
$2(w-\sqrt{w^2-b^2})/b^2$, using the branch asymptotic to $w$
at infinity. This follows by division and
$\int_0^\pi (w-b\cos\theta)^{-1}d\theta=\pi/\sqrt{w^2-b^2}$
first for $w>b$ by the tangent half-angle substitution.
Take real boundary values and divide by $\pi$.
On $[-b,b]$ one has
\[
 U_{\sigma_b}(y)=\log(b/2)-\tfrac12+y^2/b^2.
\]
Indeed its derivative in the interior is $\pi\mathscr H\sigma_b$.
The value at zero follows by scaling and integrating
$4\pi^{-1}\int_0^{\pi/2}\cos^2\theta\log(\sin\theta)\,d\theta$
using the double-angle identity and integration by parts.
The second moment is $b^2/4$ by the same substitution. 

\begin{proposition}\label{audit:optimal}
For every $A>0$ the unique minimizer of $J_A^+$ among bounded
compactly supported probability densities, up to equality almost
everywhere, is $\sigma_{r_A}$. Moreover
\begin{equation}\label{audit:value}
 J_A^+(\sigma_{r_A})=J_A^-(\sigma_{r_A})
    =-\gamma-\log(\pi r_A)+\tfrac34 .
\end{equation}
\end{proposition}
\begin{proof}
Write $b=r_A$ and $\sigma=\sigma_b$. By \eqref{c:hilb} the function
$Q_A(y)=\pi^2 y^2/A-2U_\sigma(y)$ is constant on $[-b,b]$
and strictly increases with $|y|$ beyond this interval.
Indeed its derivative there is
$4\sgn(y)\sqrt{y^2-b^2}/b^2$. For $h=f-\sigma$,
\[
 J_A^+(f)-J_A^+(\sigma)=
 \int (Q_A(y)-Q_A(0))f(y)\,dy+
 \int_0^\infty |\widehat h(v)|^2\,\frac{dv}{v}.
\]
To verify the last term, apply the damped cosine identity used for
\eqref{ar:log} to the signed product $h(x)h(y)$ and $x-y$.
All constant terms disappear since $\int h=0$. The logarithm is
integrable against this product. The Fourier integral converges
by $\widehat h(v)=O(v)$ at zero and Plancherel at infinity.
Thus both terms are nonnegative, and equality forces $h=0$ almost
everywhere. Finally $U_\sigma(0)=\log(b/2)-1/2$,
$L(\sigma)=\log(b/2)-1/4$ and $M_2(\sigma)=b^2/4$ give
\eqref{audit:value}. This minimization concerns the comparison
functional. The limiting density itself need not obey the strict
curvature requirement for a trial.
\end{proof}

\subsection{Matching with strict curvature}
\begin{proof}[Proof of Theorem~\ref{th:main}]
Fix a smooth even probability density $\eta$ supported in $(-1,1)$.
For $0<\epsilon<1$ choose the profiles
\[
 b=r_{A+\epsilon},\qquad
 \zeta_A=\sigma_b*\eta_{\epsilon b},\qquad
 \eta_\delta(x)=\delta^{-1}\eta(x/\delta).
\]
For fixed $\epsilon$ the profiles are dilations of a single smooth
density by radii bounded away from zero. Thus they are Lipschitz
in $A$ in the supremum norm. For the curvature condition, the
continuous function in parentheses in \eqref{c:hilb} has
distributional derivative at most one because the subtracted
function is nondecreasing. Convolution therefore gives
$V_A'\le A/(A+\epsilon)\le 1/(1+4\epsilon)$.
For $|y|\le(1+\epsilon)b$ the explicit formula and convolution
also give
\[
 |y-V_A(y)|\ll b\big(\epsilon/(A+\epsilon)+\sqrt\epsilon\big).
\]
This already implies $\sup_A I_A\ll\sqrt\epsilon$. We now
evaluate both bounds separately to check their agreement at
cubic order.

Put $f_\epsilon=\sigma_1*\eta_\epsilon$, so $\zeta_A$ is its
dilation by $b$. Write $m_2=M_2(\eta)$. For $0<\epsilon<1/2$,
\begin{equation}\label{audit:moment}
\begin{aligned}
 U_{f_\epsilon}(0)&=U_{\sigma_1}(0)+m_2\epsilon^2,\qquad
 M_2(f_\epsilon)=\tfrac14+m_2\epsilon^2,\\
 L(f_\epsilon)&=L(\sigma_1)+2m_2\epsilon^2+O(\epsilon^3).
\end{aligned}
\end{equation}
The first line follows from the quadratic potential on $[-1,1]$
and centering. For the second set
$W(t)=\int U_{\sigma_1}(x+t)\sigma_1(x)\,dx$. By \eqref{c:hilb}
the distributional second derivative of $U_{\sigma_1}$ equals
two inside $(-1,1)$ and $2-2|y|/\sqrt{y^2-1}$ outside, with
no atoms. For $0<t<1$ only $1-t<x<1$ contributes to
$W''(t)-2$. Setting $r=1-x$ gives
\[
 |W''(t)-2|\ll\int_0^t\sqrt{r/(t-r)}\,dr\ll t .
\]
Thus by evenness $W(t)=W(0)+t^2+O(|t|^3)$ for $|t|<1$.
Average at $t=\epsilon(Y-Y')$ with $Y,Y'$ independent of density
$\eta$ to obtain the second line.

With $J_0(A)$ denoting the common value in \eqref{audit:value},
dilation and \eqref{audit:moment} give for $A>0$
\begin{align*}
 J_A^-(\zeta_A)-J_0(A)
   &=-\tfrac12\log(1+\epsilon/A)+O(\epsilon^3),\\
 J_A^+(\zeta_A)-J_0(A)
   &=-\tfrac12\log(1+\epsilon/A)+\frac{\epsilon}{2A}
      +O\big(\epsilon^3(1+1/A)\big).
\end{align*}
In the first line the changes in $-2U(0)$ and $L$ at order
$\epsilon^2$ cancel. In the second, the moment term contributes
$2m_2\epsilon^2(1+\epsilon/A)$ in addition to its value for
$\sigma_b$, cancelling the same order from $-L$.

To integrate through $A=0$ define
\[
 \mathfrak r(\epsilon)=\tfrac12\int_0^1u^2
    \big(4\epsilon/u-\log(1+4\epsilon/u)\big)\,du .
\]
We have $\mathfrak r(0)=0$ and
$\mathfrak r'(\epsilon)=8\epsilon(1-4\epsilon\log(1+1/(4\epsilon)))$,
so $\mathfrak r(\epsilon)=4\epsilon^2+O(\epsilon^3\log(1/\epsilon))$.
Putting $A=u/4$ gives
\begin{align}
 \int_0^1u^2\big(J_{u/4}^-(\zeta_{u/4})-J_0(u/4)\big)\,du
    &=-\epsilon+\mathfrak r(\epsilon)+O(\epsilon^3),\label{audit:lower}\\
 \int_0^1u^2\big(J_{u/4}^+(\zeta_{u/4})-J_0(u/4)\big)\,du
    &=\mathfrak r(\epsilon)+O(\epsilon^3).\label{audit:upper}
\end{align}
Indeed $\int_0^1u^2(2\epsilon/u)\,du=\epsilon$ and the weight
absorbs $1/A$. As a check, \eqref{audit:potential} and
\eqref{audit:moment} give $I_A=\epsilon/(2\pi^2)+O(\epsilon^3)$
uniformly, including at $A=0$ by continuity. Thus
\eqref{audit:limitgap} independently gives
\[
 \lim_{N\to\infty}\frac{\mathcal F_+-\mathcal F_-}{H^3}
       =\frac{\epsilon}{16\pi^4}+O(\epsilon^3).
\]

For fixed $\epsilon$, let $N\to\infty$ in \eqref{g:finite}.
The lower and upper limits of $(2R_N-\mathcal B_N)/H^3$ then
lie between $\mathcal C_-$ and $\mathcal C_+$.
Sending $\epsilon$ to zero in \eqref{audit:lower} and
\eqref{audit:upper} makes both bounds equal to
$(16\pi^4)^{-1}\int_0^1 u^2 J_0(u/4)\,du$. Since
\[
 3\int_0^1u^2 J_0(u/4)\,du
     =-\gamma+\tfrac12\log2+\tfrac{11}{12},
\]
where $11/12$ includes $-\frac32\int_0^1 u^2\log u\,du=1/6$,
the definition of $\mathcal B_N$ and $T_0/H\to1/2$ give
\[
 2R_N=\frac{T_0^4}{48\pi^4}
   +T_0^3\left(\frac{B_{\varphi}}{24\pi^2}
   +\frac{\gamma+\frac12\log(2\pi)+11/12}{6\pi^4}\right)
   +o(H^3).
\]
Finally $T_0=\tfrac12\log N-\log\log N+o(1)$.
Dividing by two and expanding proves \eqref{eq:main}.
\end{proof}

\begin{remark}
The constant $C_*$ refers to the saving $R_N$ for the maximal
degree of $S_N$. It is independent of the dyadic partition,
the auxiliary densities and the two smoothings used in the proof.
It occurs with sign $-C_*$ in $\log(\sqrt{N!}/d_N)$.
The estimates \eqref{audit:lower} and \eqref{audit:upper}
quantify the dependence of the limiting comparisons on $\epsilon$.
In \eqref{g:finite} the constant and the threshold for $N$
depend on the fixed profiles. No uniform control as $\epsilon$
tends to zero has been used. Thus the two successive limits
give no explicit rate in $N$ for the final remainder.
\end{remark}

\begin{corollary}[Bounds in the original normalization]\label{cor:normalized}
Let $x=\log N$ and let the error in the cubic coefficient be
\[
 \mathcal D_N=\frac{R_N}{x^3}-\frac{x}{1536\pi^4}
                +\frac{\log x}{192\pi^4}-C_* .
\]
Fix the mollifier above. For all sufficiently small $\epsilon>0$
there are constants $C_\epsilon,N_\epsilon$ such that for
$N\ge N_\epsilon$,
\begin{equation}\label{eq:normalized}
\begin{aligned}
 32\pi^4\mathcal D_N
   &\ge -\epsilon+\mathfrak r(\epsilon)-C\epsilon^3
                  -C_\epsilon\frac{(1+\log x)^2}{x},\\
 32\pi^4\mathcal D_N
   &\le \mathfrak r(\epsilon)+C\epsilon^3+\frac{C_\epsilon}{\sqrt x}.
\end{aligned}
\end{equation}
Here $C$ is independent of $\epsilon$ and
$\mathfrak r(\epsilon)=4\epsilon^2+O(\epsilon^3\log(1/\epsilon))$.
\end{corollary}
\begin{proof}
Put $\mathcal C_0=(16\pi^4)^{-1}\int_0^1 u^2J_0(u/4)\,du$.
Expanding $T_0=x/2-\log H$ in $\mathcal B_N$ and using
$H=x+O(1/N)$ gives
\[
 \mathcal B_N+H^3\mathcal C_0
   =\frac{x^4}{768\pi^4}-\frac{x^3\log x}{96\pi^4}
      +2C_*x^3+O\big(x^2(1+\log x)^2\big).
\]
Subtract this expression from $2R_N$ and use \eqref{g:finite}.
After division by $x^3$ and multiplication by $16\pi^4$, the
two main bounds are $16\pi^4(\mathcal C_\pm-\mathcal C_0)$,
up to an error $O_\epsilon(1/(Nx))$ from $(H/x)^3$.
Apply \eqref{audit:lower} and \eqref{audit:upper}. The expansion
error is $O((1+\log x)^2/x)$, which is also $O(x^{-1/2})$.
\end{proof}
\section{Evaluation of the leading constant and further questions}\label{sec:checks}

\subsection{A rapidly converging expression for the leading constant}
In terms of the Riemann zeta function, \eqref{eq:constant} takes the form
\begin{equation}\label{eq:digits}
 \dd=\frac{4\log\pi}{\pi^2}+\frac{\log2}{3}
 +\frac2{\pi^2}\sum_{a,b\ge1}
       \frac{\zeta(2a+2)}{4^a b}\big(\zeta(2a+2b)-1\big).
\end{equation}
We derive this series directly and bound the error of the rectangular truncation $a,b\le n$.

Put $I_r=\int_{-2}^2 V(rp(u))\,du$. The substitution $u=2\cos(\pi v)$ gives
$I_r=2\pi\int_0^1 V(rv)\sin(\pi v)\,dv$. Integrating twice by parts
on the intervals $[m/r,(m+1)/r]$ gives
\[
 I_r=\frac{8r^2}{\pi^2}-\frac{4r}{\pi}
         \sum_{m=1}^{r-1}\sin(\pi m/r)
     =\frac{8r^2}{\pi^2}-\frac{4r}{\pi}\cot\frac{\pi}{2r}.
\]
Indeed $V(rv)$ has second derivative $-2r^2$ between successive
division points and its first derivative jumps by $2r$ at each interior
one. In particular, $I_1=8/\pi^2$. To evaluate the remaining terms
of \eqref{eq:constant}, we use the absolutely convergent Fourier series
$V(y)=1/6-\pi^{-2}\sum_{k\ge1}\cos(2\pi ky)/k^2$. This gives
\[
 I_r=\frac23+\frac4{\pi^2}\sum_{k\ge1}\frac{1}{k^2(4r^2k^2-1)}
    =\frac23+\frac4{\pi^2}\sum_{a\ge1}\frac{\zeta(2a+2)}{(4r^2)^a}.
\]
Substitute in \eqref{eq:constant} and use $\sum_{r\ge2} w_r=\log 2$ and
$w_r=\sum_{b\ge1}r^{-2b}/b$. Positivity permits the interchange of sums and gives \eqref{eq:digits}.

Let $\dd_n$ denote the right side of \eqref{eq:digits} restricted to $a,b\le n$.
For $m\ge2$, integral comparison gives
$\zeta(2m)-1\le(1+2/(2m-1))4^{-m}<2\cdot4^{-m}$.
Since $\zeta(2a+2)<2$ and $8/\pi^2<1$, each summand, including the prefactor,
is bounded by $16^{-a}4^{-b}$. Summing over $a>n$ and over $b>n$ gives
\[
 0<\dd-\dd_n\le\frac{16^{-n}+4^{-n}}{45}<4^{-n}.
\]
For $n=24$, rational interval arithmetic gives
$0.70034234613444866<\dd_{24}<0.70034234613444867$. Hence
\[
                    0.7003423461344486<\dd<0.7003423461344488 .
\]
For this evaluation use Euler's formula for the even zeta values and
$\pi=16\arctan(1/5)-4\arctan(1/239)$. For each arctangent, the absolute value of the first omitted term bounds the error after 60 terms. For $x=2,\pi$ put
\mbox{$z=(x-1)/(x+1)$}. The first 120 terms of the series for $2\operatorname{arctanh} z=\log x$
leave a tail at most $2z^{241}/(241(1-z^2))$. Rounding interval endpoints
outwards to multiples of $10^{-72}$ suffices.

\begin{remark}[Finite sizes]
The two terms of cubic scale in \eqref{eq:main} cancel at
$x=\exp(192\pi^4 C_*)\simeq28.00$. At $N=10^{12}$ the three
displayed terms are approximately $3.896$, $-3.744$ and $3.759$,
with sum $3.911$. For a maximizing diagram, \eqref{eq:stirling} gives
\[
 R_N=\dd s-E_s(\eta)+\tfrac14\log(2\pi N)+O(N^{-1}).
\]
At this size the logarithmic term is about $7.367$, larger than
the sum above. It is $o(x^3)$, and the expansion does not determine
how much of it cancels against $\dd s-E_s(\eta)$. When $R_N$ is
computed from its definition using $d_N$, this term is already
accounted for. The asymptotic formula gives no numerical error
bound at this particular $N$.
\end{remark}

\subsection{The error after the cubic term}
Theorem~\ref{th:main} settles the size of the error after the first
logarithmic term. With $x=\log N$,
\[
 \frac{R_N-x^4/(1536\pi^4)}{x^3}
       =-\frac{\log x}{192\pi^4}+C_*+o(1)\longrightarrow-\infty .
\]
Thus an $O(x^3)$ bound requires removing the $x^3\log x$ term as
well. After subtracting all three terms in \eqref{eq:main}, what
explicit rate of decay holds for the error divided by $x^3$?
Corollary~\ref{cor:normalized} gives two bounds for this normalized
error. To use them with a smoothing parameter
depending on $N$, one would need to control the constants and the
threshold there as the strict curvature margin shrinks.

\subsection{Further questions on local rigidity}
Fix a compact interval $J\subset(-2,2)$ and take the $L$ starts closest to $su$
as in Corollary~\ref{cor:words}. For exact maximizers and fixed $k\ge2$, does
$\|\mu_{\lambda,I,k}-\nu_{p(u),k}\|_{\TV}$ tend to zero uniformly in $u\in J$
and $\lambda$ if $H^2=o(L)$ and $L=o(s)$?

For $k=1$ the distance is $|k_{i,L}/L-p(u)|$, where $i=\min I$.
Since $b_\lambda=0$, \eqref{eq:headline} and the bounded derivative of $p$
on a slightly larger interval give the bound $O_J(H^2/L+L/s)$.
For longer words, \eqref{eq:exc} controls the total number of exceptional
intervals of each fixed length but does not locate them. The resulting
bound in \eqref{eq:headlineword} requires $H^4=o(L)$ for convergence.

\appendix
\section{A divisor calculation of the energy removed by smoothing}\label{sec:energycheck}
Here we return to the fixed-margin notation of
Sections~\ref{sec:delete} and~\ref{sec:packets}.
We compute the coefficient of $t^4$ in the retained energy as the two
margins tend to zero. We use the frequency reduction of
Sections~\ref{sec:delete} and~\ref{sec:packets} and estimate the mixed
term directly on the circle. This calculation is independent of the
overlap identity \eqref{eq:orthpacket} and of the two variational bounds
in Sections~\ref{mov:start}--\ref{mov:arith}. For real periodic $f$ write
\[
          \cE(f)=\tfrac12[f]^2=\sum_{n>0}n|\widehat f(n)|^2,\qquad
          \mathcal E_0=\cE(\gc),\qquad t=\log s .
\]
We compute the energies of the full cutoff series $\raw$ and of the removed jumps $\wc$ separately. In particular, we will see that
\[
       \lim_{\delta\downarrow0}\lim_{s\to\infty}
          \frac{\cE(\wc)}{\cE(\raw)}=\frac12 .
\]
A bound on the mixed term is needed to deduce the surviving energy.

\subsection{Raw energy by an exact divisor identity}
For $n\ge1$ put $D_s(n)=\#\{r\mid n:nr\le s\}$. The count includes $r=1$, which is absent from \eqref{eq:effflux}. Its contribution is at most one. Since $r^2w_r=1+O(r^{-2})$ for $r\ge2$, the sum of the other weight errors is bounded uniformly in $n$. Hence
\[
 \pi\ii n\widehat{\raw}(n)=D_s(n)+O(1)\quad(n\le s),
 \qquad \widehat{\raw}(n)=0\quad(n>s).
\]
The weighted error after squaring and summing is $O(H^2)$, using $\sum_{n\le s}\tau(n)/n\ll H^2$. For a pair of divisors write $r=ga$, $r'=gb$ with $(a,b)=1$ and $n=gabk$. The conditions on both divisors are equivalent to one inequality, giving the exact identity
\begin{equation}\label{egcd}
 \sum_{n\ge1}\frac{D_s(n)^2}{n}
 =\sum_{\substack{g,a,b,k\ge1,\ (a,b)=1\\g^2abk\max(a,b)\le s}}
                   \frac1{gabk}.
\end{equation}
Let $J(y)$ denote the sum on the right with the coprimality condition removed and $s$ replaced by $y$. Möbius inversion gives $\sum_{d\le s^{1/3}}\mu(d)J(s/d^3)/d^2$. The cube is essential because the maximum also scales with $d$.

In $J(y)$ replace each of the four harmonic sums by its integral from one. Every fiber is an initial interval, so each replacement costs $O(1)$ times three harmonic factors. The total error is $O(\log^3(2y))$. Logarithmic coordinates scaled by $\log y$ give a volume with constraint
\[
              2x+u+v+w+\max(u,v)\le1,\qquad x,u,v,w\ge0 .
\]
On $u\ge v$, put $h=u-v$. The inequality is $2x+3v+2h+w\le1$. Doubling the volume gives $2/(4!\cdot2\cdot3\cdot2)=1/144$. Thus $J(y)=\log^4 y/144+O(\log^3(2y))$. The series $\sum_d\mu(d)/d^2=6/\pi^2$ and absolute summability with one additional $\log(2d)$ yield
\begin{equation}\label{eraw}
       \cE(\raw)=\frac{t^4}{24\pi^4}+O(H^3).
\end{equation}
In particular \eqref{eq:normflux} implies $\cQ(U)/t^4\to1/(6\pi^2)$, a useful check on the distinction between the lattice and circle normalizations.

\subsection{Energy of the removed jumps}
Let $W_z$ be the summand of $\wc$ for a reduced center $z=a/q$ in $[\delta,1-\delta]$. Write $B=B_q=c\sqrt{s/q}$ with $q\le B$ and $\tau_z=B/(2\pi s\sin(\pi z))$. Each $W_z$ has support of radius $O_\delta(B/s)$ and height $O(H/q)$. The enlarged supports with twice these radii are disjoint for $c$ small enough, as in Section~\ref{sec:delete}. For distinct centers the bilinear terms in the circle difference integral \eqref{eq:circle} have arguments in different supports. Bounding twice a product by the sum of squares and integrating the kernel beyond distance $\gg_\delta B/s$ from each point gives
\[
 \left|\cE(\wc)-\sum_z\cE(W_z)\right|
 \ll_\delta \sum_z\frac{s}{B_q}\|W_z\|_2^2
 \ll_\delta H^2\sum_{q\le (c^2s)^{1/3}}\frac1q
 \ll_\delta H^3 .
\]
In this estimate each fixed center is integrated against the union of the other supports just once.

Use $Z(v)=\int_\R\zeta(x)e^{-2\pi\ii vx}\,dx$ for the Fourier transform of the smoothing function. By differentiation of the jump and the smooth step, for $n>0$,
\[
  F_z(n):=\pi\ii n e^{2\pi\ii nz}\widehat W_z(n)
       =(1-Z(n\tau_z))\sum_{\substack{q\mid r\\2\le r\le B}}
                          r w_r Z(nr/s).
\]
Set $A=s/B$ and $D=s/q$. The relevant centers have $q\ge2$. Evenness, rapid decay of $Z$ and $Z(0)=1$ give
\[
 \begin{array}{ll}
 n<A:      & |F_z(n)|\ll_\delta (n/A)^2 H/q,\\[2pt]
 A\le n\le D: & F_z(n)=q^{-1}\log(D/n)
                         +O_\delta(q^{-1}(1+H(A/n)^2)),\\[2pt]
 n>D:      & |F_z(n)|\ll_\delta q^{-1}(D/n)^2 .
 \end{array}
\]
For the middle range, sum $1/r$ over multiples of $q$ through $s/n$. The error from $Z(nr/s)-1$ below $s/n$ is $O(1/q)$ by its quadratic bound. Above that threshold the rapidly decreasing tail is $O(1/q)$. The factor $Z(n\tau_z)$ is $O_\delta((A/n)^2)$. These estimates are uniform even for $B$ close to $q$.

Squaring and summing with weight $1/n$, the two tails and the error in the middle range together cost $O_\delta(H^2/q^2)$. Indeed the cross term against the constant error uses $\sum_{A\le n\le D}\log(D/n)/n\ll H^2$, and the factor $(A/n)^2$ is summable with weight $1/n$. Integral comparison for the monotone main term gives
\[
               \cE(W_z)=\frac{\log^3(B/q)}{3\pi^2q^2}
                                   +O_\delta(H^2/q^2).
\]
For $y=(c^2s)^{1/3}$ one has $\log(B/q)=\frac32\log(y/q)$. Apply \eqref{ephi} to the reduced numerator count by partial summation against $\log^3(B/q)$. The bounded remainder in the counting formula contributes $O_\delta(H^3)$ by monotonicity. The integral in $dq/q$ of this cube from $1$ to $y$ is $(27/32)(\log y)^4=t^4/96+O_\delta(H^3)$. Consequently
\begin{equation}\label{erem}
       \cE(\wc)=\frac{1-2\delta}{48\pi^4}\,t^4+O_\delta(H^3).
\end{equation}

\subsection{The mixed term on the circle}
For real periodic functions write
$(f,g)_{1/2}=\sum_n |n|\widehat f(n)\overline{\widehat g(n)}$.
We claim that, for fixed $\eta,\delta>0$ as in \eqref{eq:active},
\[
                  |(\wc,\gc)_{1/2}|\ll_{\eta,\delta}H^{7/2}.
\]
For positive frequencies $X\le n<2X$ put
\[
 C_X(n)=\pi\ii n d_n
   =\sum_{\substack{z'=a'/q'\ {\rm reduced}\\
          \delta\le z'\le1-\delta,\ q'\le Q_X}}
          \frac{\log(L/q')}{q'}e(-nz'),\qquad
 B_X(n)=\sum_{z=a/q\in\mathcal R_X}
          \frac{\log(X/q^2)}q e(-nz).
\]
Here $L=s/X$, $T=X^2/s$ and $Q_X=\min(T,L)$ as in
\eqref{eq:delsharp}. In either sum the denominators are at most
$\sqrt X$ and the squared weights sum to
$O(H^2\sum_{q\le\sqrt X}q^{-1})=O(H^3)$ on a nonempty block.
By \eqref{eq:delsieve} and the vanishing of both sums for $X>s$,
\[
 \sum_X\sum_{X\le n<2X}\frac{|C_X(n)|^2+|B_X(n)|^2}{n}\ll H^4 .
\]
Lemma~\ref{lem:delsharp} and \eqref{eq:blockreplace} give
\[
 \sum_X\sum_{X\le n<2X}
 \frac{|\pi\ii n\widehat{\wc}(n)-C_X(n)|^2+
       |\pi\ii n\widehat{\gc}(n)-B_X(n)|^2}{n}
 \ll_{\eta,\delta} H^3 .
\]
In the norm with weight $1/n$, each error is therefore
$O_{\eta,\delta}(H^{3/2})$ and each approximant is $O(H^2)$.
By Cauchy--Schwarz and conjugation at negative frequencies,
\[
 (\wc,\gc)_{1/2}
   =\frac{2}{\pi^2}\operatorname{Re}
      \sum_X\sum_{X\le n<2X}
       \frac{C_X(n)\overline{B_X(n)}}{n}
       +O_{\eta,\delta}(H^{7/2}).
\]

Suppose $\mathcal R_X\ne\varnothing$. By \eqref{eq:active},
$T\le\sqrt X\,s^{-2\eta}$. Since $TL=X$, we have $Q_X=T$.
The two families thus have disjoint denominator ranges
\[
 q'\le T,\qquad
 s^\eta\max(1,T)\le q\le\sqrt X\,s^{-\eta}.
\]
All denominators in their union are at most $\sqrt X\,s^{-\eta}$.
The reduced centers in the union have circular separation at least
$s^{2\eta}/X$. In particular there is no diagonal term in the product.
For $z\ne z'$ summation by parts gives
\[
 \left|\sum_{X\le n<2X}\frac{e(n(z-z'))}{n}\right|
 \ll\frac{1}{X\|z-z'\|_{\R/\Z}} .
\]
Ordering the centers on either side of a fixed point of the other
family bounds both the absolute row sums and the absolute column sums
by $O(Hs^{-2\eta})$. Applying $2|ab|\le |a|^2+|b|^2$ to the weights
bounds the mixed sum by $O(H^4s^{-2\eta})$ per block.
The total $O(H^5s^{-2\eta})$ is absorbed by the replacement error.
This proves the claim.

\emph{Comparison of the energies.}
Since $\cE(f)=\tfrac12[f]^2$, we have
\[
 \begin{aligned}
 \cE(\wc+\gc)&=\cE(\wc)+\mathcal E_0+(\wc,\gc)_{1/2},\\
 |\cE(\raw)-\cE(\wc+\gc)|
 &\le \tfrac12[\raw-\wc-\gc]\big([\raw]+[\wc+\gc]\big).
 \end{aligned}
\]
By \eqref{eq:circleres},
$[\raw-\wc-\gc]\le C\sqrt{\delta+\eta}\,H^2+O_{\eta,\delta}(H^{3/2})$.
The triangle inequality and \eqref{eraw} bound $[\wc+\gc]/t^2$ by an
absolute constant in the upper limit. Divide the preceding comparison
by $t^4$ and let $s\to\infty$ at fixed margins. The mixed term tends to
zero after normalization, so \eqref{eraw} and \eqref{erem} give

\begin{equation}\label{alt}
 \limsup_{s\to\infty}\left|\frac{\mathcal E_0}{t^4}
                   -\frac{1+2\delta}{48\pi^4}\right|
       \le C\sqrt{\eta+\delta}.
\end{equation}
The center of the estimate in \eqref{alt} comes from subtracting \eqref{erem} from \eqref{eraw}. At fixed margins the residual still contributes to the error. The expansion \eqref{eq:energy-vol} gives the exact leading term and the correction of order $t^3$ for the chosen cutoffs. Sending the margins to zero in \eqref{alt} recovers $1/(48\pi^4)$ for the normalized surviving energy.

The removed part can also be read from Figure~\ref{fig:window}. The interval $s/B\le n\le s/q$ becomes $(1+b)/2\le a\le1-b$ in limiting logarithmic coordinates, and $\log(D/n)/t=1-a-b$. Indeed
\[
   \int_0^{1/3}\int_{(1+b)/2}^{1-b}(1-a-b)^2\,da\,db
       =\frac1{24}\int_0^{1/3}(1-3b)^3\,db=\frac1{288}.
\]
This equals the weight of the retained region in \eqref{eq:volume}.

\section*{Statements and Declarations}

\noindent\emph{Data and code availability.}
The series, truncation bounds and interval arithmetic procedure in
Section~\ref{sec:checks} specify the numerical enclosure of $\dd$.
No external data are required. No theorem depends on numerical experiments or unpublished code.

\medskip
\noindent\emph{Use of AI and review status.} OpenAI ChatGPT and Codex contributed to the literature search, mathematical ideas and proof development, computational checks, writing and editing. Claude, an AI model, provided preliminary feedback on three drafts.

\end{document}